\documentclass[11pt,twoside,reqno]{amsart}

\usepackage{amsmath, amssymb, amsthm, enumitem}
\usepackage{xcolor}
\usepackage{mathtools,needspace}
\usepackage[hyperindex]{hyperref}
\usepackage{mathrsfs}

\hypersetup{bookmarksdepth=3}
\newcommand{\flexspaces}{\spaceskip=.33333em plus .19em minus .145em\relax}

\AddToHook{cmd/tableofcontents/before}{\begingroup\linespread{0.93}\selectfont}
\AddToHook{cmd/tableofcontents/after}{\endgroup}
\makeatletter
\def\l@subsection{\@tocline{2}{0pt}{2.5pc}{5pc}{}}
\makeatother

\hypersetup{
  pdftitle={Entire Allen-Cahn Solutions Whose Blow-Down Is a Cylinder with a One-Dimensional Axis},
  pdfauthor={Kelei Wang and Lubo Wang},hidelinks
}
\ifdefined\pdfgentounicode
  \IfFileExists{glyphtounicode.tex}{\input{glyphtounicode.tex}}{}
  \IfFileExists{glyphtounicode-cmr.tex}{\input{glyphtounicode-cmr.tex}}{}
\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\allowdisplaybreaks[2]
\AddToHook{cmd/subsection/before}{\Needspace*{5\baselineskip}}
\AddToHook{env/theorem/before}{\Needspace*{4\baselineskip}}
\AddToHook{env/lemma/before}{\Needspace*{4\baselineskip}}
\AddToHook{env/prop/before}{\Needspace*{4\baselineskip}}
\AddToHook{env/proposition/before}{\Needspace*{4\baselineskip}}
\AddToHook{env/cor/before}{\Needspace*{4\baselineskip}}
\AddToHook{env/corollary/before}{\Needspace*{4\baselineskip}}
\AddToHook{env/remark/before}{\Needspace*{4\baselineskip}}
\AddToHook{env/definition/before}{\Needspace*{4\baselineskip}}
\makeatletter
\def\@textbottom{\vskip\z@ plus 2\baselineskip}
\let\@texttop\relax
\makeatother

\numberwithin{equation}{section}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{DOI~\nolinkurl{#1}}}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\HH}{\mathcal H}
\newcommand{\NN}{\mathbb N}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\E}{\mathcal E}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diver}{\operatorname{div}}
\newcommand{\spt}{\operatorname{spt}}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\dsig}{\,d\mathcal H^k}
\newcommand{\Pp}{\mathcal P}
\newcommand{\TT}{\mathsf T}
\newcommand{\Sph}{\mathbb S}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cD}{\mathcal D}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\Prj}{\operatorname{proj}}
\newcommand{\ess}{\mathrm e}
\newcommand{\PP}{\mathsf P}
\newcommand{\FF}{\mathscr F}
\newcommand{\wt}{\widetilde}
\newcommand{\Cn}{R_n}
\newcommand{\Cyl}[1]{\mathcal C_n^{#1}}
\title[Allen--Cahn solutions with a cylindrical blow-down]
{Entire Allen--Cahn solutions whose blow-down\\
is a cylinder with a one-dimensional axis}

\author[K. Wang]{Kelei Wang$^{\dagger}$}
\address{$^{\dagger}$School of Mathematics and Statistics, Wuhan University,
Wuhan 430072, China}
\email{wangkelei@whu.edu.cn}

\author[L. Wang]{Lubo Wang$^{\ast}$}
\address{$^{\ast}$School of Mathematics and Statistics, Wuhan University,
Wuhan 430072, China}
\email{wanglubo@whu.edu.cn}

\subjclass[2020]{35K58, 53E10, 35B06, 35B40, 35C07}
\keywords{Parabolic Allen--Cahn equation, entire solutions, cylindrical
blow-downs of multiplicity one, traveling waves, oval solutions, mean curvature flow}

\makeatletter
\hypersetup{pdfkeywords={\@keywords}}
\makeatother

\begin{document}

\begin{abstract}
We classify entire solutions of the parabolic Allen--Cahn equation in
$\R^n\times\R$, $n\ge3$, whose normalized energy measures at rescaled
time $-1$ converge along a blow-down sequence to the multiplicity-one
cylinder $\Sph^{n-2}(\sqrt{2(n-2)})\times\R$. We show that, up to spatial isometries
and time translations, the solutions are exactly of three types: cylindrical solutions, traveling
wave solutions with asymptotically paraboloidal level sets, or oval type solutions.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}\label{sec:main}

The classification of ancient asymptotically cylindrical mean curvature
flows~\cite{CHH,CHHW,BL} suggests an analogous question for the parabolic
Allen--Cahn equation. Can one classify all entire solutions that admit a
round shrinking cylinder of multiplicity one as a blow-down limit?

We answer this question for cylinders with a one-dimensional axis.
We need only local weak convergence of the normalized energy measures
to the area measure of the cylinder at rescaled time $-1$ along a single sequence of scales. This implies the uniqueness of the blow-down limit, including its axis. The solutions are also only of three classes.

\emph{Cylindrical solutions} arise by extending radial solutions in
$\R^{n-1}$ trivially along the axis. The existence of  radial, ancient solutions was shown in 
del Pino and Gkikas~\cite{dPG} .

\emph{Traveling wave solutions} have asymptotically paraboloidal level
sets. Chen, Guo, Hamel, Ninomiya and Roquejoffre~\cite{CGHNR}
constructed such fronts for every positive speed.

\emph{Oval solutions} have compact interfaces whose tips recede in
opposite directions as $t\to-\infty$. Their leading asymptotics agree
both in the middle and at the tips. We distinguish these solutions by
the constant term at order $(\log |t|)^{-2}$ in the projection of the
rescaled radius onto the axial quadratic mode.

Fix $n\ge3$. Let $W$ be smooth on a neighborhood of $[-1,1]$ and satisfy
\[
 W(\pm1)=W'(\pm1)=0,\qquad W''(\pm1)>0,\qquad W>0\quad\text{in }(-1,1).
\]
We impose neither symmetry of $W$ nor a sign condition on $W'$ in the
interior. For example,
\begin{align*}
 W(q)&=(1-q^2)^2(2+q)
   &&\Longrightarrow\quad W'(0)=1,\\
 W(q)&=(1-q^2)^2(1+4q^2)
   &&\Longrightarrow\quad W'(q)=4q(1-q^2)(1-6q^2).
\end{align*}
The second potential has a strict local minimum at $q=0$ with $W(0)=1$.

We consider classical solutions of
\begin{equation}\label{eq:mainAC}
 u_t=\Delta u-W'(u),\qquad -1<u<1
 \quad\text{in }\R^n\times\R .
\end{equation}
For $\eps>0$ set
\[
 u_\eps(y,t)=u\bigg(\frac{y}{\eps},\frac{t}{\eps^2}\bigg),\qquad
 \sigma=\int_{-1}^{1}\sqrt{2W(s)}\dd s .
\]
The rescaled equation and the normalized energy measures are
\[
\begin{aligned}
 &(\partial_t-\Delta_y)u_\eps(y,t)=-\frac1{\eps^2}W'(u_\eps(y,t)),\\[3pt]
 &\begin{aligned}
 d\mu_t^\eps(y)&=\frac1{\sigma}
 \bigg(\frac{\eps}{2}|\nabla_yu_\eps(y,t)|^2+
             \frac{W(u_\eps(y,t))}{\eps}\bigg)\dd y\\[2pt]
 &=\frac1{\sigma\eps}\bigg(\frac12|\nabla_x u|^2+W(u)\bigg)
       \bigg(\frac y\eps,\frac t{\eps^2}\bigg)\dd y .
 \end{aligned}
\end{aligned}
\]
We call $(u_{\eps_i})$ a \emph{blow-down sequence} if $\eps_i\downarrow0$.
A family of Radon measures $(\mu_t)_{t<0}$ is a \emph{blow-down limit}
if $\mu_t^{\eps_i}\rightharpoonup\mu_t$ locally weakly for every $t<0$
along the same sequence.

Write $x=(x',x_n)\in\R^{n-1}\times\R$ and $r=|x'|$. Set
\[
 \Cn=\sqrt{2(n-2)},\qquad
 \Cyl{t}=\Sph^{n-2}(\Cn\sqrt{-t})\times\R,\qquad t<0.
\]
After an orthogonal change of coordinates, our only asymptotic hypothesis is
\begin{equation}\label{eq:mainhyp}
 \mu_{-1}^{\eps_i}\rightharpoonup \HH^{n-1}\lfloor \Cyl{-1}
 \quad\text{locally for some sequence }\eps_i\downarrow0 .
\end{equation}
We assume no rate of convergence and no bound on the ratios of successive scales.

\begin{theorem}[Classification]\label{th:main}
Suppose that \eqref{eq:mainAC} and \eqref{eq:mainhyp} hold.
For every $t<0$, the full family $\mu_t^\eps$ converges locally weakly
as $\eps\downarrow0$ to $\HH^{n-1}\lfloor\Cyl{t}$, with the same axis
as in \eqref{eq:mainhyp}. The convergence is uniform on compact time
intervals. More precisely, for every $\phi\in C_c(\R^n)$ and every
compact interval $I\Subset(-\infty,0)$,
\[
 \lim_{\eps\downarrow0}\sup_{t\in I}
 \left|\int\phi\dd\mu_t^\eps-\int_{\Cyl{t}}\phi\dd\HH^{n-1}\right|=0 .
\]
For each $0<\alpha<1$, the level sets $\{u_\eps=b\}$ converge locally
to the shrinking cylinder as single graphs in $C^{2+\alpha,1+\alpha/2}$,
uniformly for $b$ in compact subintervals of $(-1,1)$.
There is a fixed sign $\eta\in\{-1,1\}$, called the \emph{exterior phase},
such that
\[
 u_\eps(y,t)\longrightarrow
 \begin{cases}
   \eta  & |y'|>\Cn\sqrt{-t},\\
  -\eta  & |y'|<\Cn\sqrt{-t},
 \end{cases}
 \qquad\text{locally uniformly for }t<0\text{ off the cylinder}.
\]

If $\eta=+1$, then $u_t>0$. Up to spatial isometries and time
translations, $u$ belongs to exactly one of the following classes.
\begin{enumerate}[label=\textup{(\Alph*)},leftmargin=2.5em]
\item \textbf{Cylindrical solutions.}
There is exactly one solution independent of $x_n$.
It has the form $u(x',x_n,t)=v(r,t)$, where $v$ is a radial solution
in $\R^{n-1}$ with a spherical blow-down of multiplicity one.
\item \textbf{Traveling wave solutions.}
For each $c>0$, exactly one traveling wave of speed $c$ satisfies
\eqref{eq:mainhyp}. With a suitable orientation of the axis,
\[
 u(x',x_n,t)=U_c(r,x_n-ct),\qquad u_t=-c\,u_{x_n}>0,\qquad
 u_r>0\quad(r>0).
\]
Different positive speeds give inequivalent solutions.
\item \textbf{Oval solutions.}
The map $u\mapsto\mathscr O(u)$ defined in Subsection~\ref{sec:oval-parameter}
induces a bijection between the equivalence classes of oval solutions and~$\R$.
In a fixed spatial frame $u=u(r,x_n,t)=u(r,-x_n,t)$, and for $r,x_n>0$,
\[
 u_r>0,\qquad u_{x_n}>0,\qquad x_n u_r-r u_{x_n}>0 .
\]
For every $t\in\R$ and $b<1$, the sublevel set
$\{x:u(x,t)\le b\}$ is compact. For $b$ in any compact subinterval
of $(-1,1)$ and all sufficiently large $T$, the level sets
$\{u(\cdot,-T)=b\}$ are nonempty, smooth and strictly convex.
In the variables $(y',\zeta)=(x'/\sqrt T,x_n/\sqrt{T\log T})$
they converge in Hausdorff distance, uniformly in $b$, to the
ellipsoid $|y'|^2/\Cn^2+\zeta^2/2=1$. Under parabolic rescaling
about either tip at time $-T$ by the length $\sqrt{2T/\log T}$,
the interfaces converge locally to a bowl translating at unit speed
towards the middle. As $t\to+\infty$, $u$ converges uniformly in
space to $+1$.
\end{enumerate}
If $\eta=-1$, the same classification applies to $-u$ for the
reflected potential $\widetilde W(q)=W(-q)$.
\end{theorem}

\subsection{Spherical blow-downs and  the cylindrical solution}
In~\cite{WangWang},  for solutions with spherical blow-down limits, the authors 
proved the radial symmetry
 of solutions. More precisely,
if the normalized energy measures at time $-1$ converge along
one sequence to the round sphere of radius $\sqrt{2(N-1)}$ with
multiplicity one, then every blow-down is the shrinking sphere
and $u$ is radial about a fixed point
\cite[Theorems~2.9 and~2.11]{WangWang}.
The proof combines decay of the excess with a reverse
Lyapunov--Schmidt reduction. The resulting expansions of the
zero level and the transition profile allow the application of the sliding method by a comparison with
time translates of a radial solution
\cite[Proposition~9.6]{WangWang}.

For smooth $W$, the spherical classification follows from \textup{(A)}.
In the calculations below we write $j=n-2$, $R=\Cn$ and $Z=x_n$.
Set $N=j+1$ and extend $u$ constantly in $Z$.
For $\phi\in C_c(\R^n)$,
\begin{align*}
 \int_{\R^n}\phi\dd\mu_{-1}^\eps
 &=\int_\R\!\int_{\R^{j+1}}\phi(y',z)\,
      \frac1{\sigma\eps}
      \left(\tfrac12|\nabla_{x'}u|^2+W(u)\right)(\eps^{-1}y',0,-\eps^{-2})
      \dd y'\dd z\\
 &\longrightarrow\int_\R\!\int_{\Sph^j(R)}
       \phi(y',z)\dd\HH^j(y')\dd z
\end{align*}
along any sequence giving the spherical limit in $\R^{j+1}$.
Since $u_Z\equiv0$, both the traveling wave and the oval are
excluded. Corollary~\ref{p:cor:spherical} gives uniqueness up to
space and time translations for each exterior phase, as well as
strict monotonicity in time and in the radial variable away from
the center. For this corollary $W\in C^4$ near $[-1,1]$ suffices.
In particular, the corollary allows additional critical points of
$W$ in $(-1,1)$ and unequal curvatures at the wells.

We normalize the increasing heteroclinic $G$ by
\begin{equation*}
   G'=\sqrt{2W(G)},\quad
   G(\pm\infty)=\pm1,\qquad \int_{\R} s G'(s)^2\dd s=0 .
\end{equation*}
Separation of variables and a change of origin give
\begin{align*}
 a&=\int_{G(0)}^{G(a)}\frac{\dd s}{\sqrt{2W(s)}},&
 \int_\R G'(s)^2\dd s&=\int_{-1}^1\sqrt{2W(s)}\dd s=\sigma,\\
 \int_\R sG'(s-h)^2\dd s
 &=\int_\R sG'(s)^2\dd s+h\sigma,&
 |G(a)\mp1|+G'(a)&\le C\ess^{-c|a|}\quad(\pm a\ge0).
\end{align*}
Thus the first moment selects a unique translate.
We call $G(0)$ the \emph{centered level}. It may differ from zero for
an asymmetric potential. The vanishing first moment removes both
the leading displacement between energy and height and the
first-order speed correction at this level in \eqref{s:eq:speed}.

The profile vanishing at the origin used in~\cite{WangWang}
is $G(\,\cdot+G^{-1}(0))$. With our normalization and exterior
phase $+1$, the expansion of the spherical zero level in
\cite[Theorem~2.11]{WangWang} gives
\begin{equation*}
 u(r,0,-T)=0\quad\Longrightarrow\quad
 r=R\sqrt T+G^{-1}(0)
   +\frac{\log T}{2R\sigma\sqrt T}\int_\R s^2G'(s)^2\dd s
   +O(T^{-1/2}) .
\end{equation*}
The coefficient of $(\log T)/\sqrt T$ is precisely the one in
\eqref{n:eq:neck-sharp} for the product. A fixed time translation
changes the coefficient at the next order, since
\begin{equation*}
 R\sqrt{T+t_0}-R\sqrt T
   =\frac{Rt_0}{\sqrt{T+t_0}+\sqrt T}
   =\frac{Rt_0}{2\sqrt T}+O(T^{-3/2}).
\end{equation*}
For ovals the coefficient distinguishing two solutions in
\eqref{eq:mainco} is invariant under time translation.

\subsection{Traveling waves}
For a planar front propagating along the $Z$-axis, write
$u=u(Z,t)$ with $u_t=-c u_Z$ and $u(\pm\infty,t)=\mp1$.
At each fixed time,
\begin{align*}
 u_{ZZ}+c u_Z&=W'(u),\qquad \lim_{Z\to\pm\infty}u_Z(Z,t)=0,\\
 c\int_{-L}^L u_Z(s,t)^2\dd s
   &=\left[W(u)-\tfrac12u_Z^2\right]_{Z=-L}^{Z=L}
     \xrightarrow[L\to\infty]{} W(-1)-W(1)=0 .
\end{align*}
Thus equal well depths force $c=0$. For the stability of
one-dimensional bistable fronts see Fife and McLeod~\cite{FM}.
For traveling fronts in a homogeneous medium, Berestycki and
Hamel~\cite{BH} gave a criterion for planarity in terms of
convergence to the two states uniformly in the transverse variables.
For a homogeneous bistable reaction, Hamel~\cite{Hamel} proved
that every almost planar transition front joining the two wells
is a planar traveling wave.

For bistable reactions with unequal well depths, Ninomiya and
Taniguchi~\cite{NT05} constructed V-shaped fronts in the plane.
Hamel, Monneau and Roquejoffre~\cite{HMR05,HMR06} constructed
conical fronts in arbitrary dimension $n\ge2$. For $n\ge3$ they
proved uniqueness up to axial translation at fixed speed among
nonplanar axisymmetric fronts approaching the wells uniformly on
opposite sides of a globally Lipschitz graph. Guo and Wang~\cite{GW}
constructed entire solutions by combining finitely many planar
fronts. They also classified transition fronts whose interfaces
at all sufficiently negative times are boundaries of intersections
of finitely many half-spaces with fixed normals.

For equal well depths, Chen, Guo, Hamel, Ninomiya and
Roquejoffre~\cite[Theorems~1 and~2]{CGHNR} constructed
nonplanar fronts for every $c>0$. In $\R^2$ their zero levels
are asymptotic to hyperbolic cosine curves. For balanced bistable
reactions in $\R^2$, Gui~\cite{Gui} proved reflection symmetry
of traveling waves that join the two wells and are strictly
monotone in the direction of propagation.

In dimension $n=j+2\ge3$, the fronts of~\cite{CGHNR} satisfy,
with our choice of exterior phase,
\begin{align*}
 u_{rr}+\frac jr u_r+u_{ZZ}+cu_Z&=W'(u),\qquad u_t=-cu_Z,\\
 u(r,Z,0)=0\quad&\Longrightarrow\quad
 Z=\frac{c}{2j}r^2+o(r^2)\qquad(r\to\infty).
\end{align*}
Convergence to the wells is uniform in $r$ only as $Z\to-\infty$.
Indeed,
\begin{align*}
 \sup_{r\ge0}|1-u(r,Z,0)|&=1-u(0,Z,0)\longrightarrow0
                                  &&(Z\to-\infty),\\
 \lim_{Z\to+\infty}u(r,Z,0)&=-1\quad(r\ \text{fixed}),&
 \sup_{r\ge0}u(r,Z,0)&=1\quad(Z\ \text{fixed}).
\end{align*}
For bounded $z$ and $\eps\downarrow0$, the zero level satisfies
\begin{align*}
 0=u_\eps(y',z,-1)
   &=u(\eps^{-1}y',c\eps^{-2}+\eps^{-1}z,0)\\
 &\Longrightarrow\quad
 |y'|^2=\left(\frac{2j}{c}+o(1)\right)
             (c+\eps z)\longrightarrow R^2 .
\end{align*}
To obtain multiplicity one, Subsection~\ref{sec:realization}
uses the profile convergence and exponential decay
in~\cite[Lemmas~4.1 and~4.2]{CGHNR}. Each radial transition
then contributes exactly $\int_\R G'(s)^2\dd s=\sigma$ in the limit.

The speed $c$ measures translation along the axis. For the fronts
of~\cite{CGHNR}, the infimum of the Euclidean distances between
points on the zero levels at two fixed times is zero. Indeed,
the profile convergence in
Subsection~\ref{sec:realization} gives, as $Z\to+\infty$,
\begin{equation*}
 u(r,Z,t)=u(\widetilde r,Z,\tau)=0
 \quad\Longrightarrow\quad |r-\widetilde r|=o(1).
\end{equation*}
This explains how $c>0$ is compatible with Hamel's theorem
\cite{Hamel} that the global mean speed, defined using the
distance between interfaces, equals the absolute value of the
planar speed and hence vanishes in the balanced case.

For the cubic equation $u_t=\Delta u+u-u^3$, del Pino, Kowalczyk
and Wei~\cite[Theorems~1.1 and~1.2]{DPKW13} constructed traveling
waves of small positive speed with two disjoint fronts and others
with a nonconvex front. Their constructions use the translating
bowl and a catenoid-like translator for mean curvature flow,
respectively~\cite[Lemmas~2.2 and~2.3]{CSS}.
In the first example both components of the zero
level are asymptotically paraboloidal, but at each fixed point
\begin{equation*}
 \lim_{t\to\pm\infty}u(x',Z,t)
 =\lim_{t\to\pm\infty}u(x',Z-ct,0)=-1 .
\end{equation*}
Thus the two-front wave cannot satisfy \eqref{eq:mainhyp}, since
Theorem~\ref{th:main} gives strict time monotonicity for either
exterior phase.

Taniguchi~\cite{TanAxis} obtained axisymmetric fronts by passing
to the balanced limit of pyramidal fronts. He also constructed
axially asymmetric fronts of prescribed speed by fixing ratios
of transverse intercepts~\cite{TanAsym}. The uniqueness at fixed
speed in part~\textup{(B)} concerns waves satisfying
\eqref{eq:mainhyp}. For exterior phase $+1$, this hypothesis
also gives rotational symmetry and, after orienting the axis,
$u_r>0$ for $r>0$ and $u_Z<0$.

\subsection{The parameter of an oval}\label{sec:oval-parameter}

In the symmetry frame of an oval the minimum is at the origin.
Since $u_r>0$ for $r>0$, the radius of the centered level, taken
to be zero on an empty section, is
\begin{equation*}
 \rho_u(Z,t)=\int_0^\infty\one_{\{u(s,Z,t)<G(0)\}}\dd s,\qquad t\in\R .
\end{equation*}
With ${\mathfrak t}=\log T$, $z=Z/\sqrt T$ and
$\dd\gamma_1(s)=(4\pi)^{-1/2}\ess^{-s^2/4}\dd s$, we have
\begin{align*}
 \int_\R (s^2-2)\dd\gamma_1(s)&=0,\qquad
 \int_\R (s^2-2)^2\dd\gamma_1(s)=12-4\cdot2+4=8,\\
 q_u({\mathfrak t})&=\frac18\int_\R
      \left(\frac{\rho_u(\sqrt T s,-T)}{\sqrt T}-R\right)
                  (s^2-2)\dd\gamma_1(s)\\
 &=\frac18\int_\R\!\int_0^\infty
   \one_{\{u(\sqrt T s,\sqrt T z,-T)<G(0)\}}
        (z^2-2)\dd s\dd\gamma_1(z).
\end{align*}
For each oval we prove the expansion
\begin{equation}\label{eq:mainco}
 q_u({\mathfrak t})=-\frac R{4{\mathfrak t}}
       +\frac{R(5-j)}4\frac{\log {\mathfrak t}}{{\mathfrak t}^2}
       +\frac R4\frac{\mathscr O(u)+1/2}{{\mathfrak t}^2}+o({\mathfrak t}^{-2}) .
\end{equation}
In particular, the parameter can be recovered directly from $u$ by
\begin{equation*}
 \mathscr O(u)=\lim_{{\mathfrak t}\to\infty}
 \left(\frac{4{\mathfrak t}^2}{R}q_u({\mathfrak t})+{\mathfrak t}+(j-5)\log {\mathfrak t}-\tfrac12\right).
\end{equation*}
The logarithmic term vanishes for $j=5$. The shift $1/2$
reflects the change from the scale of the middle radius to the
ordinary time variable. For the product and the waves, take the last axis to be the
axis of rotational symmetry. On bounded $z$-intervals,
\begin{equation*}
 \frac{\rho_u(\sqrt T z,-T)}{\sqrt T}-R
  =
  \begin{cases}
    o(T^{-1/2}) & \text{in \textup{(A)}},\\
    \dfrac{Rz}{2c\sqrt T}+o(T^{-1/2}) & \text{in \textup{(B)}} .
  \end{cases}
\end{equation*}

For an oval, fix $\eps>0$ and dilate at the same level $G(0)$.
As ${\mathfrak t}=\log T\to\infty$,
\begin{align*}
 \rho_{u_\eps}(Z,-T)&=\eps\rho_u(\eps^{-1}Z,-\eps^{-2}T),\\
 q_{u_\eps}({\mathfrak t})
 &=\frac18\int_\R
    \left(\frac{\eps\rho_u(\eps^{-1}\sqrt T s,-\eps^{-2}T)}{\sqrt T}-R\right)
           (s^2-2)\dd\gamma_1(s)\\
 &=q_u({\mathfrak t}-2\log\eps)\\
 &=-\frac R{4{\mathfrak t}}
 +\frac R{4{\mathfrak t}^2}\left((5-j)\log {\mathfrak t}+\mathscr O(u)+\tfrac12-2\log\eps\right)
 +o({\mathfrak t}^{-2}).
\end{align*}
For the traveling wave,
\begin{equation*}
 u_\eps(x',Z,t)=U_c(\eps^{-1}r,\eps^{-1}Z-c\eps^{-2}t)
               =U_c\big(\eps^{-1}r,\eps^{-1}(Z-\eps^{-1}ct)\big).
\end{equation*}
The thickness changes to $\eps$, so both parameters are
intrinsic for \eqref{eq:mainAC} with $W$ fixed.

Fix $b>0$ and $\theta\in(-1,1)$. In this spatial frame, translate
each oval in time so that $u(b,0,0)=\theta$. For smooth convergence
on compact sets, $u\mapsto\mathscr O(u)$ is a homeomorphism from
these normalized representatives onto~$\R$. As $\mathscr O(u)\to+\infty$,
the ovals converge to the normalized product. As $\mathscr O(u)\to-\infty$,
they converge to the normalized solution that is radial in all
$n$ spatial variables. This last solution has a spherical blow-down
and lies outside \eqref{eq:mainhyp}.

The two intercepts at time zero satisfy
\begin{align*}
 u(0,b,0)-\theta
  &=\int_0^{\pi/2}(r u_Z-Zu_r)(b\cos s,b\sin s,0)\dd s<0,\\
 u_Z(0,Z,0)&>0\quad(Z>0),\qquad \lim_{Z\to\infty}u(0,Z,0)=1 .
\end{align*}
Consequently there is a unique $a>b$ with $u(0,a,0)=\theta$.
The map $\mathscr O(u)\mapsto a$ is continuous and onto $(b,\infty)$.
We do not assert that it is injective.

There is another way to construct entire solutions from traveling
waves. Letting the speed tend to infinity, Taniguchi~\cite{Tan}
obtained both radial and nonradial entire solutions in one lower
dimension for balanced bistable reactions. See Ninomiya and
Taniguchi~\cite{NT25} for the corresponding limit in the unbalanced
case. In~\cite{Tan} one can prescribe the coordinate intercepts
at a level near the upper well. Here we prescribe the two radii
$b<a$ at any interior level $\theta$. We evolve solutions from
ellipsoids and vary their aspect ratio. This construction gives
the connected family used in Section~\ref{r:sec:range} to realize
every value of $\mathscr O$.

\subsection{From energy measures to level sets}
Allen and Cahn~\cite{AC79} introduced the equation to describe
the motion of phase boundaries. In the elliptic setting,
De Giorgi's conjecture~\cite{DG} asks whether
\begin{equation*}
 \Delta u=u^3-u,\qquad |u|<1,\qquad
 \partial_{x_n}u>0\quad\text{in }\R^n,\quad n\le8
\end{equation*}
forces the level sets to be parallel hyperplanes.
Ghoussoub and Gui~\cite{GG} proved this in dimension two and
Ambrosio and Cabr\'e~\cite{AC00} in dimension three.
Savin~\cite{Savin} treated $n\le8$ under the additional assumption
$u(x',x_n)\to\pm1$ as $x_n\to\pm\infty$ for every $x'$.
In dimension three, every bounded stable solution is one-dimensional,
as proved by Liu, Luo, Wang, J.~Wei, Y.~Wei and Wu~\cite{LLWWWW3}
and by Chan, Fern\'andez-Real, Figalli, Florit-Simon and Serra~\cite{CFFFS}.
This rigidity result implies De Giorgi's conjecture in dimension four.
OpenAI~\cite{OpenAI} gave a proof of the conjecture in
dimension eight without the additional limit assumption.
The examples of del Pino, Kowalczyk and Wei~\cite{DPKW} show
that the dimension bound is sharp.
In the parabolic problem considered here, time monotonicity
follows from the prescribed backward limit.

In one space dimension, Chen, Guo and Ninomiya~\cite{CGN}
constructed an entire solution for balanced bistable reactions
in which two fronts approach each other and annihilate. They
proved uniqueness up to space and time translations in their
class of two-front solutions. Gui and Zhang~\cite{GZ} studied
the classification under time monotonicity. For the cubic
equation, del Pino and Gkikas~\cite{dPG1D} constructed ancient
solutions with arbitrarily many alternating layers.
At time $-T$ adjacent layers are separated by
$(\log T)/\sqrt2+O(1)$. Their separation after blow-down is
\begin{equation*}
 \eps\left(\frac{\log(\eps^{-2})}{\sqrt2}+O(1)\right)
   =\sqrt2\,\eps|\log\eps|+O(\eps)\longrightarrow0 .
\end{equation*}

The same loss of information occurs for spherical interfaces.
Bronsard and Stoth~\cite{BS} obtained limiting interfaces of
arbitrarily high multiplicity in the singular perturbation
limit of radial Allen--Cahn solutions. For the cubic equation,
del Pino and Gkikas~\cite{dPG} constructed ancient radial solutions
with any prescribed number of shrinking spherical layers.
The radii of these layers agree to leading
order. Extending the solution along a line gives layers with
the same limiting cylinder. The energy measure in
\eqref{eq:mainhyp} records their multiplicity.

The dilation in \eqref{eq:mainhyp} turns \eqref{eq:mainAC} into
a singular perturbation problem. Chen~\cite{Chen} studied the
formation and motion of interfaces for bistable reactions.
De Mottoni and Schatzman~\cite{dMS} derived asymptotic expansions
near smooth evolving interfaces. Evans, Soner and Souganidis~\cite{ESS} related
the limiting phases to the level set formulation
of mean curvature flow. For smooth compact flows and well-prepared
initial data, Fischer, Laux and Simon~\cite{FLS} used relative
entropy to obtain an $O(\eps)$ estimate in $L^1$ for the phase
variable. For a fixed unit normal $e_n$, the corresponding identity is
\begin{equation*}
 \frac{\eps}2|\nabla u_\eps|^2+\frac{W(u_\eps)}{\eps}
 -\sqrt{2W(u_\eps)}\,\partial_{y_n}u_\eps
 =\frac{|\eps\nabla u_\eps-\sqrt{2W(u_\eps)}\,e_n|^2}{2\eps}.
\end{equation*}
In the proof of rigidity at entropy one, we use the entropy bound
to control the Gaussian integral of this square in \eqref{s:eq:onex}.

Ilmanen~\cite{I} obtained subsequential
convergence of diffuse energy measures to a mean curvature flow
in the sense of Brakke~\cite{Brakke}. Tonegawa~\cite{T} proved
integrality of the limiting varifolds at almost every time.
For flows with a transport term, Takasao and Tonegawa~\cite{TT}
showed that the multiplicity is odd on the reduced phase boundary
and even away from it, almost everywhere. The corresponding
parity calculation here is \eqref{s:eq:fiberparity}. Hensel and
Laux~\cite{HL} coupled the limiting varifolds to the phase volumes
and proved weak-strong uniqueness in this class.
Theorem~\ref{s:th:bridge} gives compactness also when the centers
of dilation move with the tips.

Huisken's monotonicity formula~\cite{H} singles out self-shrinkers
as models for singularities of mean curvature flow. Colding and
Minicozzi~\cite{CM} introduced entropy in their study of generic
singularities. For the parabolic Allen--Cahn equation,
Sun~\cite{Sun} proved that entropy is nonincreasing
if the initial discrepancy is nonpositive. He also showed that a
uniform bound strictly below two on the normalized diffuse entropy
at a positive time implies unit density of the limiting flow from
that time onward.

Modica~\cite{Modica} proved the gradient bound $|\nabla u|^2\le 2W(u)$
for bounded entire solutions of the elliptic equation. Caffarelli,
Garofalo and Segala~\cite{CGS} extended this estimate to a class
of quasilinear elliptic equations. For entire solutions of
\eqref{eq:mainAC}, the same bound follows from the parabolic
estimate of Banerjee and Garofalo~\cite{BG}. We include a proof
in Subsection~\ref{s:sec:plane}.

For the potentials considered in~\cite{WangWang}, every blow-down
sequence of an entire solution of finite entropy has a subsequence
converging to a backward self-similar integral Brakke flow with
the same normalized entropy. In dimension $n\ge2$ the first two
entropy values, $0$ and $1$, are isolated. They characterize the
constant wells and the static one-dimensional layers, respectively
\cite[Theorems~2.6 and~2.8]{WangWang}. Writing $\E(u)$ for the
normalized entropy of Section~\ref{s:sec:setup}, the spherical
classification in~\cite[Theorem~2.9]{WangWang} applies in the ranges
\begin{equation*}
 1<\E(u)<2\quad(n=2),\qquad
 1<\E(u)<\sqrt{2\pi/\ess}\quad(n=3).
\end{equation*}
In dimensions $n\ge4$, the corresponding entropy interval begins
at the entropy of the round sphere and extends a small distance
above it. This case also requires finite total energy at one time.

In the spherical case, local weak convergence at time $-1$
already determines the entropy by a localized monotonicity
argument~\cite[Lemma~5.8 and Appendix~B.1]{WangWang}.
Proposition~\ref{s:prop:tailfree} proves this implication for
any limiting measure of finite centered Gaussian mass.
For the cylinders in Theorem~\ref{th:main}, integration along the
axis gives the Gaussian area of the spherical factor. By Stone's
calculation~\cite{Stone},
\begin{equation*}
 \eqref{eq:mainhyp}\quad\Longrightarrow\quad
 \E(u)=|\Sph^j(1)|\left(\frac{j}{2\pi\ess}\right)^{j/2}
 \le \sqrt{2\pi/\ess}<2 ,
\end{equation*}
with equality in the first inequality precisely for $j=1$.
Thus in $\R^3$ the cylindrical case occurs at the upper endpoint
of the spherical entropy interval. At or below this threshold,
Bernstein and Wang~\cite[Corollary~1.2]{BernsteinWang} classified
smooth, connected, properly embedded self-shrinkers in $\R^3$
as planes, round spheres or round cylinders.

The next step is to pass from weak convergence to estimates for
individual level sets. In the elliptic setting, Wang~\cite{Wang}
used decay of the tilt excess to give a new proof of Savin's
regularity theorem for flat level sets~\cite{Savin}. For stable
solutions, see Wang and Wei~\cite{WangWei} for second-order
estimates on transition layers and Liu, Luo, Wang, J.~Wei,
Y.~Wei and Wu~\cite{LLWWWW} for sheeting near a plane of
higher multiplicity. Under their assumptions on the potential,
Gui, Jin, Liu, Wang, Wei and Zhao~\cite{GJLWWZ1} proved the energy
bound $O(r^{n-1})$ on balls of radius $r$ for entire solutions of
finite Morse index in every dimension.
They also determined the least dimension in which a globally
stable solution can have a hyperplane of prescribed multiplicity $m\ge2$
as a blow-down~\cite{GJLWWZ2}.

For mean curvature flow, Brakke~\cite{Brakke} proved local
regularity near a plane of multiplicity one. White~\cite{White05}
derived curvature bounds for smooth flows with Gaussian density
ratios close to one. For the parabolic Allen--Cahn equation, Nguyen
and Wang studied Brakke regularity~\cite{NWBrakke} and
second-order estimates for transition layers~\cite{NWsecond}.

We give a direct proof of Theorem~\ref{s:th:single} in
Sections~\ref{s:sec:setup} and~\ref{s:sec:bounded}. For entire
solutions of uniformly bounded entropy converging in energy
to a smooth flow of multiplicity one, rigidity at entropy one
gives a bound on the defect in \eqref{s:eq:energy}. This leads
to an expansion of the difference between normal velocity and
mean curvature.

\subsection{Comparison with ancient mean curvature flows}
Even if one backward limit is cylindrical, another sequence of
scales could a priori give a different axis. For mean curvature
flow, Colding, Ilmanen and Minicozzi~\cite{CIM} proved rigidity
of cylindrical shrinkers, and Colding and Minicozzi~\cite{CMaxis}
proved uniqueness of cylindrical tangent flows, including the
direction of the axis. Here we dilate towards the remote past.
Corollary~\ref{n:cor:neck-unique} shows that the line in
\eqref{eq:mainhyp} is the limiting axis at all scales.

X.-J.~Wang~\cite{XW} proved that the blow-down of an ancient
convex mean curvature flow sweeping out the whole space is a
shrinking sphere or cylinder. For an ancient $\alpha$-Andrews flow,
Haslhofer and Kleiner~\cite{HK} showed that the boundary admits
a blow-down which is a static hyperplane, a shrinking round sphere
or a shrinking round cylinder.

Suppose an ancient unit-regular integral Brakke flow has a
multiplicity-one blow-down
$\Sph^j(\sqrt{-2jt})\times\R$, $t<0$.
In hypersurface dimension $j+1\ge3$, Choi, Haslhofer, Hershkovits
and White~\cite{CHHW} proved that the flow is a shrinking round
cylinder, a translating bowl or a compact ancient oval. Both
convexity and noncollapsing follow from the classification.
For surfaces in $\R^3$, Choi, Haslhofer and Hershkovits~\cite{CHH}
obtained the same list in the cylindrical case of their
low-entropy theorem for cyclic flows. Bamler and
Lai~\cite[Definition~1.1 and Theorem~1.2]{BL} classified
ancient flows smoothly asymptotic to round cylinders of arbitrary axis
dimension, without a cyclicity assumption. Their classification
includes the shrinking sphere when there is no Euclidean factor
and gives the three models above when the axis is a line.
For related work on higher-dimensional axes,
see~\cite{DH,DZ,CDDHS,CDZ}. In arbitrary codimension, Colding and
Minicozzi~\cite{CMcomplex} showed that an ancient flow with a
cylindrical tangent flow at infinity evolves as a hypersurface in
a fixed Euclidean subspace.

The dimension of the axis is important even for translators.
X.-J.~Wang~\cite{XW} proved rotational symmetry of entire convex
translating graphs over $\R^2$ and constructed nonrotational
examples over $\R^{n-1}$ for $n\ge4$. In $\R^4$, Choi, Haslhofer
and Hershkovits~\cite{CHH4} classified noncollapsed translators.
The round bowl has backward limit
$\Sph^2(\sqrt{-4t})\times\R$. Both the product of the
two-dimensional bowl with a line and the oval bowls of Hoffman,
Ilmanen, Mart\'in and White~\cite{HIMW} have backward limit
$\Sph^1(\sqrt{-2t})\times\R^2$.

For the construction of the rotationally symmetric translating
bowl, see Altschuler and Wu~\cite{AW} and Clutterbuck, Schn\"urer
and Schulze~\cite{CSS}. Mart\'in, Savas-Halilaj and Smoczyk~\cite{MSHS}
proved that a complete embedded translator of finite genus with
a single end smoothly asymptotic to the bowl must itself be a bowl.
Haslhofer~\cite{Has} characterized the bowl among noncollapsed
uniformly two-convex translators. In $\R^3$, Spruck and Xiao~\cite{SX}
proved convexity of complete two-sided mean-convex translators,
and Hershkovits~\cite{Hersh} proved that a properly embedded
translator with a cylindrical asymptotic shrinker is the bowl,
without assuming convexity.

Brendle and Choi~\cite{BC3,BCn}
characterized the bowl among smooth noncompact strictly convex
noncollapsed ancient flows, assuming uniform two-convexity in
higher dimensions.

The first correction to the paraboloid distinguishes the two
equations. By Clutterbuck, Schn\"urer and Schulze~\cite[Lemma~2.2]{CSS},
the bowl translating at speed $c>0$ satisfies
\begin{equation*}
 Z-ct=\frac{c}{2j}r^2-\frac1c\log r+O(1)\qquad(r\to\infty).
\end{equation*}
On the centered level $u(r,Z,t)=G(0)$ of the wave in \textup{(B)},
substitution of $B=R/(2c)$ and $S=Z/c-t$ into \eqref{n:eq:neck-sharp}
gives
\begin{align*}
 r^2
 &=2jS+\left(\frac{j}{c^2}+\frac1\sigma\int_\R s^2G'(s)^2\dd s\right)
        \log S+O(1),\\
 \log S&=2\log r-\log(2j)+o(1),\\
 Z-ct
 &=\frac{c}{2j}r^2-
   \left(\frac1c+\frac{c}{j\sigma}\int_\R s^2G'(s)^2\dd s\right)
   \log r+O(1).
\end{align*}
The additional term depends on the second moment of the
one-dimensional profile energy.

Compact ancient ovals were constructed by White~\cite{White03} and by
Haslhofer and Hershkovits~\cite{HH}. Angenent~\cite{Ang13} predicted
the ellipsoidal profile of symmetric ovals by formal matched
asymptotic expansions. Angenent, Daskalopoulos and {\v S}e{\v s}um
determined the asymptotic profiles of
rotationally symmetric ovals~\cite{ADS19} and proved uniqueness
up to rigid motions, time translation and parabolic scaling in
the uniformly two-convex noncollapsed class~\cite{ADS20}.

The correspondence with \textup{(A)}--\textup{(C)} extends to the
three asymptotic regions of the oval. In the variables of
Theorem~\ref{th:main}, the geometric oval of~\cite{ADS19,ADS20}
has the same leading quadratic term in the middle, the same
ellipsoidal profile at $Z=\sqrt{T\log T}\,\zeta$, and the same
unit-speed bowl at either tip on the scale $\sqrt{2T/\log T}$.
The geometric oval becomes extinct in finite time. In
\textup{(C)} each level disappears when the minimum of $u$ rises
above it, and $u$ remains smooth and nonconstant at every finite
time.

Parabolic scaling is a symmetry of mean curvature flow. For a
one-dimensional axis, the parameter obtained by Bamler and Lai
from the quadratic projection is a nonnegative scalar. It vanishes
on the cylinder and scales as a length on the ovals
\cite[Theorem~1.4]{BL}, \cite[Proposition~7.8]{ODI}.
Consequently one can normalize the scale of a geometric oval,
just as one can normalize the speed of a bowl. For
\eqref{eq:mainAC}, the same change of scale replaces $W'$ by
$\eps^{-2}W'$. At fixed $W$ the wave speed and the constant in
\eqref{eq:mainco} therefore distinguish inequivalent solutions.
In particular, for two ovals in their symmetry frames with the
same exterior phase $+1$,
\begin{equation*}
 \lim_{{\mathfrak t}\to\infty}{\mathfrak t}^2\big(q_{u_1}({\mathfrak t})-q_{u_2}({\mathfrak t})\big)
   =\frac R4\big(\mathscr O(u_1)-\mathscr O(u_2)\big).
\end{equation*}
Vanishing of this limit characterizes equality up to space and
time translations in the aligned frames.

The proofs share a spectral calculation on the cylinder.
In~\cite{CHH,CHHW} the analysis of the rescaled normal graph
separates the growing modes from the neutral mode. In particular,
the axial part of the linearized operator acts by
\begin{equation*}
 \left(\partial_{zz}-\tfrac z2\partial_z+1\right)
 \begin{pmatrix}1\\ z\\ z^2-2\end{pmatrix}
 =\begin{pmatrix}1\\ z/2\\ 0\end{pmatrix}.
\end{equation*}
The fast and slow rates of convergence to the cylinder are
studied in~\cite{CHfast}. Bamler and Lai~\cite{ODI,BL} control
the evolution of the projections by ordinary differential
inequalities and compare flows with matching asymptotics.
Here only the energy measures converge initially. We integrate
against $1$, $z$ and $z^2-2$ using the full diffuse energy,
including the part outside the region where the levels are
graphs. The linear alternative in Theorem~\ref{n:th:neck-main}
gives a wave when the coefficient is nonzero and the product
when it vanishes. The quadratic alternative gives the oval.

In the geometric uniqueness proof of~\cite{ADS20}, axial and
time translations and a dilation remove the three projections
of the localized graph difference at a fixed time. Weighted
estimates for the inverse profiles near the tips complement the
Gaussian estimates in the middle. Here we compare the times at
which the centered levels reach a given point. Even at a regular
point the normal velocity of a level of \eqref{eq:mainAC} differs
from its mean curvature by
\begin{equation*}
 -\frac{u_t}{|\nabla u|}
 +\diver\!\left(\frac{\nabla u}{|\nabla u|}\right)
 =\frac{\nabla\big(2W(u)-|\nabla u|^2\big)\cdot\nabla u}
        {2|\nabla u|^3}.
\end{equation*}
At thickness $\eps$ a speed correction of order $\eps^2$ over
one rescaled time unit can change the physical arrival time by
order one. Proposition~\ref{d:prop:smooth} identifies the cubic
curvature term in \eqref{d:eq:law} for smooth approximations to
the centered levels. After this correction the error in physical
arrival time is $o(1)$. The scalar comparison principle then
allows us to compare time translates on all of $\R^n$.

The moving plane argument in~\cite{CHHW} establishes regularity
and symmetry together for the Brakke flow. For an Allen--Cahn
oval, symmetry follows from uniqueness. We apply
Theorem~\ref{d:th:relative} to $u$ and its image under any
orthogonal transformation preserving the unoriented axis.
The relative quadratic coefficient vanishes. Strict decrease of
the sublevel volume fixes the time translation, and the barycenter
of one sublevel fixes the spatial translation.

We use the geometric classification~\cite[Theorem~1.2]{BL}
at the tips of the oval. The Brakke limit about a moving tip
is unit-regular by Corollary~\ref{n:in:neck-brakke}.
Proposition~\ref{n:prop:neck-bowl} verifies smooth backward
convergence to a multiplicity-one cylinder and identifies the
limit as the bowl. Rigidity of the original solution still
requires the comparison in Section~\ref{d:sec:relative}.

We treat higher-dimensional axes separately in the companion
paper \emph{Entire Allen--Cahn Solutions with a Cylindrical Blow-Down}.

\subsection{Outline of the proof}
The hypothesis \eqref{eq:mainhyp} prescribes only local weak
convergence. In
Sections~\ref{s:sec:setup} and~\ref{s:sec:bounded} we localize
the Gaussian monotonicity formula and prove
\begin{equation*}
 \eqref{eq:mainhyp}\quad\Longrightarrow\quad
 \sup_{\substack{x_0\in\R^n\\t<t_0}}\frac1\sigma
 \int_{\R^n}\frac{\ess^{-|x-x_0|^2/(4(t_0-t))}}{(4\pi(t_0-t))^{(n-1)/2}}
    \left(\tfrac12|\nabla u|^2+W(u)\right)(x,t)\dd x
 =\frac{|\Sph^j(R)|}{(4\pi)^{j/2}}\ess^{-R^2/4}.
\end{equation*}
Rigidity at entropy one and a rescaling at points of large
$2W(u)-|\nabla u|^2$ then give the local estimates of
Theorem~\ref{s:th:single}. The persistence argument of
Proposition~\ref{s:prop:twosides} yields unit regularity in
Theorem~\ref{s:th:bridge}.

Section~\ref{n:sec:neck-setup} uses moments of the diffuse energy
to exclude departure from the family of round cylinders and to
prove that the changes of axis are summable. After a fixed
transverse translation and a choice of orientation, the two possible
leading terms for the rescaled height of the centered level on
compact sets are
\begin{equation*}
 \frac{Bz}{\sqrt T}+o(T^{-1/2})
 \qquad\text{and}\qquad
 -\frac{R(z^2-2)}{4\log T}+o((\log T)^{-1}).
\end{equation*}
In the first case estimates along a line of moving poles give
$u_Z=0$ if $B=0$ and $u_t+(R/(2B))u_Z=0$ if $B>0$
(Section~\ref{n:sec:neck-bootstrap}). In the second case we
choose the time origin separately at each axial location.
Section~\ref{n:sec:neck-oval} connects the middle radius, the
distance to either tip and the length scale at the tip,
respectively,
\begin{equation*}
 R\sqrt T,\qquad \sqrt{2T\log T},\qquad \sqrt{2T/\log T}.
\end{equation*}
The classification in~\cite[Theorem~1.2]{BL} identifies the
last limit as a translating bowl.

In Section~\ref{d:sec:relative} a comparison of arrival times,
with the curvature correction in \eqref{d:eq:law}, bounds the
difference of two ovals near the tips by its values in the middle.
After accounting for translations, only the difference of the
quadratic coefficients remains. Section~\ref{p:sec:pro} constructs
solutions from ellipsoids and verifies \eqref{eq:mainhyp} for
traveling waves. Section~\ref{r:sec:range} derives the cubic
recurrence \eqref{r:eq:step} at equal middle radii. Its summable
error gives \eqref{eq:mainco} and continuity of $\mathscr O$.
Connectedness gives the full range of the parameter.
Subsection~\ref{sec:synthesis} completes the classification.
Appendix~\ref{s:sec:nodrop} proves an independent local energy
identity below density two.

\subsection{Notation}
Write $k=n-1$ for both the hypersurface dimension and the number
of transverse coordinates. In
Sections~\ref{n:sec:neck-setup}--\ref{n:sec:neck-oval} the sphere
dimension is written as $k-1$, leaving $j$ free to index discrete
times. We write $Z$ and $z$ for the physical and rescaled axial
coordinates, respectively. For a pole at time $t_0$ the similarity time
$\tau=-\log(t_0-t)$ increases with physical time $t$.
At $t=-T$ and $t_0=0$ we thus have $\tau=-\log T$,
whereas ${\mathfrak t}=\log T$ increases into the past. In
Section~\ref{r:sec:range} we distinguish ${\mathfrak t}_0=\log T$ from
${\mathfrak t}=\log L^2$, where $RL$ is the prescribed middle radius.
We use $s$ for the variable of integration in one-dimensional
integrals. When arguments are suppressed, subscripts on derivatives
still refer to the original coordinates.

\section{Gaussian monotonicity and rigidity at entropy one}\label{s:sec:setup}

Proposition~\ref{s:prop:tailfree} recovers the entropy from a single
sequence of slices. At entropy one we first obtain a plane as a
backward limit, then a fixed slab containing the transition at
every past time. The slab estimate is independent of the sequence
of dilations.

\subsection{The interior estimate and the entropy threshold}
The local theory also applies in dimension two. In this section
and Section~\ref{s:sec:bounded} we take $n\ge2$, put $k=n-1$ and
use the potential and the centered profile of Section~\ref{sec:main}.
In particular,
\begin{align*}
 S(q)&=\sqrt{2W(q)},&
 \sigma&=\int_{-1}^1 S(s)\dd s,&
 \Phi(q)&=\frac1\sigma\int_{-1}^q S(s)\dd s,\\
 G'(\xi)&=S(G(\xi)),&
 \int_{\R}s\,G'(s)^2\dd s&=0,&
 G(\pm\infty)&=\pm1.
\end{align*}
The one-sided extensions of $S$ to $\pm1$ are smooth, with
$S'(\pm1)=\mp\sqrt{W''(\pm1)}$.

By an entire solution of thickness $\eps$ we mean a function
$|u|\le1$ satisfying the first equation below on $\R^n\times\R$.
We use the following notation for the energy density, defect,
backward Gaussian and entropy.
\begin{align}
 \Pp u=(\partial_t-\Delta)u&=-\eps^{-2} W'(u),\notag\\
 e_\eps&=\tfrac{\eps}2|\nabla u|^2+\tfrac{W(u)}{\eps},&
 D_\eps&=\eps^{-2} S(u)^2-|\nabla u|^2,\label{s:eq:energy}\\
 \Gamma_{a,b}(x,t)&=(4\pi(b-t))^{-k/2}
       \exp(-|x-a|^2/(4(b-t))),&
\E(u)&=\sigma^{-1}\sup_{\substack{a\in\R^n\\t<b}}\int\Gamma_{a,b}e_\eps .\notag
\end{align}
All integrals here are with respect to spatial Lebesgue measure
at time $t$. Under the dilation $u^r(y,t)=u(ry,r^2t)$,
\begin{align*}
 e_{\eps/r}(u^r)(y,t)&=r e_\eps(u)(ry,r^2t),&
 D_{\eps/r}(u^r)(y,t)&=r^2D_\eps(u)(ry,r^2t),\\
 \Gamma_{a,b}(y,t)&=r^k\Gamma_{ra,r^2b}(ry,r^2t),&
 \E(u^r)&=r^{k+1-n}\E(u)=\E(u).
\end{align*}

Fix $0\le\beta<1$. We call $\{|u|\le\beta\}$ a \emph{central band}.
On a regular level we use the normal, velocity and mean curvature
\begin{align*}
 N&=\frac{\nabla u}{|\nabla u|},&
 V&=-\frac{u_t}{|\nabla u|},&
 H&=-\diver N=-\frac{\Delta u-D^2u(N,N)}{|\nabla u|}.
\end{align*}
Thus the equation gives the pointwise identities
\begin{equation*}
 V-H=\frac{\eps^{-2}W'(u)-D^2u(N,N)}{|\nabla u|}
     =\frac{\nabla D_\eps\cdot\nabla u}{2|\nabla u|^3}.
\end{equation*}

\begin{theorem}[Interior estimates]\label{s:th:single}
Let $u_i$ be entire solutions of thickness $\eps_i\downarrow0$ with
$\sup_i\E(u_i)<\infty$. Suppose that on an open set we have
\begin{equation*}
 \sigma^{-1} e_{\eps_i}(u_i)\dd x\dd t
 \ \rightharpoonup\ (\HH^k\lfloor M_t)\dd t ,
\end{equation*}
where the full space-time support of the limit is locally either
empty or a relatively closed smooth embedded mean curvature flow
of multiplicity one without interior boundary. On each compact
subset of this open set we have $0\le D_{\eps_i}\le C$ for
all sufficiently large $i$. Fix a central band. In smaller graph
boxes about the flow, each level in the band consists of a single
graph for all sufficiently large $i$. These graphs converge to
the given flow in $C^{2+\theta,1+\theta/2}$ for every $0<\theta<1$,
uniformly in the level. On the part of the band in the smaller
boxes, $\eps_i|\nabla u_i|\ge c_\beta>0$ for large $i$. The band
eventually misses every compact subset of the open complement
of the limiting support.

On the same portion of the band, for each $0<\gamma<1$ and
$\eps=\eps_i$,
\begin{align}
 D_\eps&=|A|^2 F(\xi)+O_{\gamma,\beta}(\eps^\gamma),
 &F(\xi)&=2\int_\xi^\infty s G'(s)^2\dd s,\label{s:eq:de}\\
 V-H&=-\eps \xi |A|^2+O_{\gamma,\beta}(\eps^{1+\gamma}),
 &\xi&=G^{-1}(u).
 \label{s:eq:speed}
\end{align}
Here $A$ is the second fundamental form of the level through
the point in question. Both estimates remain valid with $A$
evaluated at the nearest point of the $G(0)$-level. The constants
may depend on the nested graph boxes and the convergent family.
In particular, $|V-H|\le C_\gamma\eps^{1+\gamma}$ on the
$G(0)$-level in the smaller boxes.
\end{theorem}

\begin{remark}
The distinguished level need not be a critical point of $W$.
Choosing a translate that vanishes at the origin would generally change the
coefficient $-\xi$ in \eqref{s:eq:speed}. The estimates hold in
the interior in both space and time.
\end{remark}

\begin{theorem}[Rigidity at entropy one]\label{s:th:onerigid}
Let $u$ be an entire solution of thickness one with $\E(u)\le1$.
Then $u\equiv1$, $u\equiv-1$, or
\begin{equation*}
 u(x,t)=G(x\cdot\nu+a)\qquad (|\nu|=1,\ a\in\R).
\end{equation*}
\end{theorem}
The connection with Theorem~\ref{s:th:single} is the scaling
\begin{equation*}
 r=D_\eps(u)(0,0)^{-1/2}
 \quad\Longrightarrow\quad
 D_{\eps/r}(u^r)(0,0)=1,\qquad \eps/r\le\max_{[-1,1]}S
\end{equation*}
at any point of positive defect translated to the origin.
In Subsection~\ref{s:sec:selection} a positive limiting thickness
leads to Theorem~\ref{s:th:onerigid}. For vanishing thickness we
use the expansion on a single sheet.

\subsection{The Gaussian identity and a limiting plane}\label{s:sec:plane}
For the Modica bound, rescale to $\eps=1$. If $\inf D_1<0$,
translate along a minimizing sequence. Interior compactness gives
a limiting solution, still denoted by $u$, attaining this infimum
at $(0,0)$. On $\{D_1<0\}$,
\begin{align*}
 \Pp(2W(u))&=-2W'(u)^2-2W''(u)|\nabla u|^2,\\
 \Pp|\nabla u|^2&=-2|D^2u|^2-2W''(u)|\nabla u|^2,\\
 \partial_N D_1&=2|\nabla u|\big(W'(u)-D^2u(N,N)\big),\\
 \left(\Pp+2\frac{W'(u)}{|\nabla u|}\partial_N\right)D_1
   &=2|D^2u-W'(u)N\otimes N|^2\ge0 .
\end{align*}
At each minimizer $|\nabla u|^2\ge-\inf D_1>0$, so the drift
is locally bounded. By the strong minimum principle
$\{x:D_1(x,0)=\inf D_1\}$ is open as well as closed in $\R^n$.
Along a flow line of the bounded field $\nabla u(\cdot,0)$,
\begin{align*}
 \dot x(\lambda)&=\nabla u(x(\lambda),0),\\
 2&\ge u(x(\lambda),0)-u(x(0),0)
   =\int_0^\lambda|\nabla u(x(s),0)|^2\dd s
   \ge -\lambda\inf D_1\xrightarrow[\lambda\to\infty]{}\infty .
\end{align*}
Thus $D_\eps\ge0$, equivalently $\eps|\nabla u|\le S(u)$.

\begin{lemma}[The Gaussian identity with a test function]\label{s:lem:convex}
Let $u$ be an entire solution of thickness $\eps$ and let
$\Gamma=\Gamma_{y,T}$. Suppose that $\phi$ and its derivatives
through order two in space and one in time are continuous and
of at most polynomial growth in space, locally uniformly in time.
For $t<T$,
\begin{align}
 \frac{d}{dt}\int\Gamma\phi e_\eps
 &=\int\Gamma\left[e_\eps(\phi_t-\Delta\phi)
                    +\eps D^2\phi(\nabla u,\nabla u)\right]\notag\\
 &\quad-\int\Gamma\phi\left[
  \eps\left(u_t-\frac{(x-y)\cdot\nabla u}{2(T-t)}\right)^2
  +\frac{2W(u)-\eps^2|\nabla u|^2}{4\eps(T-t)}\right].
 \label{s:eq:convex}
\end{align}
For an ancient solution on all of $\R^n$ satisfying the gradient
bound, the integral on the left is nonincreasing for every
nonnegative, time-independent convex polynomial $\phi$.
\end{lemma}
\begin{proof}
With $\TT=e_\eps\Id-\eps\nabla u\otimes\nabla u$ and
$v=(x-y)/(2(T-t))$, the equation gives
\begin{align*}
 \diver\TT&=\nabla e_\eps-\eps D^2u\,\nabla u-\eps\Delta u\,\nabla u
 =(\eps^{-1}W'(u)-\eps\Delta u)\nabla u=-\eps u_t\nabla u,\\
 \partial_t e_\eps
 &=\diver(\eps u_t\nabla u)-\eps u_t^2
   =-\diver\diver\TT-\eps u_t^2,\\
 \nabla\Gamma&=-\Gamma v,\qquad
 D^2\Gamma=\Gamma\left(v\otimes v-\frac{\Id}{2(T-t)}\right),\qquad
 \Gamma_t=\Gamma\left(\frac{k}{2(T-t)}-|v|^2\right).
\end{align*}
Integration by parts against $\Gamma\phi v$ gives
\begin{align*}
 \int\Gamma\phi\eps u_t\,v\cdot\nabla u
 &=\int\TT:\nabla(\Gamma\phi v)\\
 &=\int\Gamma\left[\phi\left(\frac{\tr\TT}{2(T-t)}-\TT:(v\otimes v)\right)
          +\TT:(v\otimes\nabla\phi)\right].
\end{align*}
Using $\tr\TT=ne_\eps-\eps|\nabla u|^2=ke_\eps+\eps D_\eps/2$,
\begin{align*}
 &\frac{d}{dt}\int\Gamma\phi e_\eps
           -\int\Gamma(e_\eps\phi_t-\TT:D^2\phi)\\
 &=\int\phi(e_\eps\Gamma_t-\TT:D^2\Gamma-\eps\Gamma u_t^2)
             -2\int\TT:(\nabla\Gamma\otimes\nabla\phi)\\
 &=\int\Gamma\phi\left[\frac{ke_\eps-\tr\TT}{2(T-t)}
 -e_\eps |v|^2+\TT:(v\otimes v)
 +2\eps u_t\,v\cdot\nabla u-\eps u_t^2\right]\\
 &=-\int\Gamma\phi\left[\frac{\eps D_\eps}{4(T-t)}
            +\eps(u_t-v\cdot\nabla u)^2\right].
\end{align*}
Interior derivative bounds and Gaussian decay justify removal of
the spatial cutoffs. For $\phi_t=0$, $\phi\ge0$ and $D^2\phi\ge0$,
\begin{equation*}
 \TT\ge(e_\eps-\eps|\nabla u|^2)\Id=\tfrac\eps2D_\eps\Id\ge0,
 \qquad
 \frac{d}{dt}\int\Gamma\phi e_\eps\le-\int\Gamma\TT:D^2\phi\le0 .
 \qedhere
\end{equation*}
\end{proof}

The area and tail bounds at time $t$ follow by testing at scale $r$
and summing over dyadic annuli. For $M\ge1$,
\begin{align*}
 \frac1{\sigma}\int_{B_r(a)}e_\eps
 &\le\frac{(4\pi)^{k/2}\ess^{1/4}r^k}{\sigma}
         \int\Gamma_{a,t+r^2}e_\eps\le C r^k\E(u),\\
 \frac1{\sigma}\int_{\R^n\setminus B_{Mr}(a)}\Gamma_{a,t+r^2}e_\eps
 &\le C\E(u)\sum_{j\ge0}(2^j M)^k\ess^{-4^j M^2/4}
 \le C\E(u)\ess^{-M^2/8}.
\end{align*}
If $|u(a,t)|\le\beta$, then $|u(\cdot,t)|\le(1+\beta)/2$ on
$B_{c_\beta\eps}(a)$ by the gradient bound. For $\tau\le t$,
\begin{align*}
 \frac1{\sigma}\int\Gamma_{a,t+\eps^2}(x,\tau)e_\eps(x,\tau)\dd x
 &\ge\frac1{\sigma}\int_{B_{c_\beta\eps}(a)}
         \Gamma_{a,t+\eps^2}(x,t)\frac{W(u(x,t))}{\eps}\dd x\\
 &\ge c\eps^{-k-1}|B_{c_\beta\eps}|\ge c'>0 .
\end{align*}

\begin{prop}[Entropy from local weak convergence on one sequence of slices]\label{s:prop:tailfree}
Let $u$ be an entire solution of thickness one with $|u|\le1$.
For the normalized measures of Section~\ref{sec:main}, suppose
that along some sequence $\eps_i\downarrow0$,
\begin{equation*}
  \mu_{-1}^{\eps_i}\rightharpoonup \mu_\infty
\end{equation*}
locally weakly. If the centered Gaussian integral is finite, then
\begin{equation*}
 \E(u)=(4\pi)^{-k/2}\int\ess^{-|y|^2/4}\dd\mu_\infty(y)<\infty .
\end{equation*}
In particular the conclusion applies to a fixed finite multiple
of a round sphere or a cylinder.
\end{prop}
\begin{proof}
Fix $a\in\R^n$, $b\in\R$ and $t<b$. For large $i$ set
$\tau_i=-\eps_i^{-2}<t$. Choose $K>\sqrt{2n}$ and take
\begin{equation*}
          \phi_i(x,\tau)
             =\left(1-\frac{\eps_i^2}{K^2}\big(|x-a|^2+2n(\tau-\tau_i)\big)\right)_+^3,
             \quad \tau_i\le \tau\le t .
\end{equation*}
Since $0\le\TT\le e_1\Id$,
\begin{align*}
 \partial_\tau\phi_i&=-\frac{6n\eps_i^2}{K^2}\phi_i^{2/3},\\
 D^2\phi_i&=\frac{24\eps_i^4\phi_i^{1/3}}{K^4}(x-a)\otimes(x-a)
             -\frac{6\eps_i^2\phi_i^{2/3}}{K^2}\Id,\\
 e_1\partial_\tau\phi_i-\TT:D^2\phi_i
 &=\frac{6\eps_i^2\phi_i^{2/3}}{K^2}(\tr\TT-ne_1)
  -\frac{24\eps_i^4\phi_i^{1/3}}{K^4}\TT(x-a,x-a)\le0 .
\end{align*}
At $\tau_i=-\eps_i^{-2}$, the rescaled kernel has common compact support and
\begin{equation*}
 \eps_i^{-k}\Gamma_{a,b}(\eps_i^{-1}y,\tau_i)\phi_i(\eps_i^{-1}y,\tau_i)
 \longrightarrow (4\pi)^{-k/2}\ess^{-|y|^2/4}(1-|y|^2/K^2)_+^3
 \quad\text{uniformly in }y .
\end{equation*}
Fatou's lemma, \eqref{s:eq:convex} and $x=\eps_i^{-1}y$ give
\begin{align*}
 \frac{(1-2n/K^2)^3}{\sigma}\int\Gamma_{a,b}(x,t)e_1(x,t)\dd x
 &\le\liminf_i\frac1\sigma\int\Gamma_{a,b}(x,t)\phi_i(x,t)e_1(x,t)\dd x\\
 &\le\lim_i\int\eps_i^{-k}\Gamma_{a,b}(\eps_i^{-1}y,\tau_i)
                  \phi_i(\eps_i^{-1}y,\tau_i)\dd\mu_{-1}^{\eps_i}(y)\\
 &=(4\pi)^{-k/2}\int\ess^{-|y|^2/4}(1-|y|^2/K^2)_+^3\dd\mu_\infty(y).
\end{align*}
Letting $K\to\infty$ and taking the supremum, we obtain
\begin{align*}
 \E(u)&\le(4\pi)^{-k/2}\int\ess^{-|y|^2/4}\dd\mu_\infty(y)\\
 &\le\liminf_i(4\pi)^{-k/2}\int\ess^{-|y|^2/4}\dd\mu_{-1}^{\eps_i}(y)\\
 &=\liminf_i\frac1\sigma\int\Gamma_{0,0}(x,\tau_i)e_1(x,\tau_i)\dd x\le\E(u).
 \qedhere
\end{align*}
\end{proof}

\begin{remark}
The same identity holds under local weak space-time convergence on
an open interval of negative times to a homothetically shrinking
measure with finite centered Gaussian mass. Let $-I$ be a compact
subinterval and take $0\le\psi\in C_c^\infty(I)$, $\int_I\psi(s)\dd s=1$.
In the preceding proof set $\tau_i=-h\eps_i^{-2}$, $h\in I$, and
$K^2>2n\max I$. For each fixed $x$ and $t$,
\begin{align*}
 \phi_i(x,t)&\longrightarrow(1-2nh/K^2)^3
       \ge (1-2n\max I/K^2)^3,\\
 \eps_i^{-k}\Gamma_{a,b}(\eps_i^{-1}y,\tau_i)\phi_i(\eps_i^{-1}y,\tau_i)
 &=
 \frac{\exp\big(-|y-\eps_i a|^2/(4(h+\eps_i^2 b))\big)}
      {(4\pi(h+\eps_i^2 b))^{k/2}}
 \left(1-\frac{|y-\eps_i a|^2}{K^2}\right)_+^3\\
 &\longrightarrow(4\pi h)^{-k/2}\ess^{-|y|^2/(4h)}(1-|y|^2/K^2)_+^3 .
\end{align*}
Both limits are uniform in $h$, the second also in $y$, with
common compact support in $y$. Averaging against $\psi(s)\dd s$
and using homothety of the limiting slices $\mu_{-h}$ gives
\begin{align*}
 \int (4\pi h)^{-k/2}\ess^{-|y|^2/(4h)}\dd\mu_{-h}(y)
 &=\int (4\pi v)^{-k/2}\ess^{-|y|^2/(4v)}\dd\mu_{-v}(y),\qquad h,v\in I,\\
 \left(1-\frac{2n\max I}{K^2}\right)^3\E(u)
 &\le\int_I\psi(s)\int(4\pi s)^{-k/2}\ess^{-|y|^2/(4s)}
            (1-|y|^2/K^2)_+^3\dd\mu_{-s}(y)\dd s\\
 &\le\liminf_i\int_I\psi(s)\int(4\pi s)^{-k/2}\ess^{-|y|^2/(4s)}
                    \dd\mu_{-s}^{\eps_i}(y)\dd s\le\E(u).
\end{align*}
Let $K\to\infty$.
\end{remark}

\subsubsection{Compactness in the remote past}\label{s:sec:gcompact}
Fix a nonconstant entire solution of thickness one with finite entropy
and a central point at $(0,0)$. In similarity coordinates we use
the same solution $u$ at corresponding points,
\begin{equation*}
 \delta=\ess^{\tau/2},\quad (x,t)=(y/\delta,-\delta^{-2}),\quad
 \rho(y)=(4\pi)^{-k/2}\ess^{-|y|^2/4}.
\end{equation*}
Here $e_\delta$ and $D_\delta$ use the $y$-gradient. By the chain rule,
\begin{align}
 \nabla_y u&=\delta^{-1}\nabla_x u,\qquad
 u_\tau=\delta^{-2}u_t-\tfrac12 y\cdot\nabla_y u,\notag\\
 u_\tau&=\Delta_y u-\tfrac12 y\cdot\nabla_y u-\delta^{-2}W'(u),\notag\\
 \partial_\tau(\rho e_\delta)
 &=\diver_y(\rho\delta u_\tau\nabla_y u)
       -\rho\delta u_\tau^2-\tfrac14\rho\delta D_\delta .
 \label{s:eq:genergy}
\end{align}
Since $\delta'=\delta/2$,
\begin{align*}
 \delta'\left(\tfrac12|\nabla_y u|^2-\delta^{-2}W(u)\right)
    &=-\tfrac14\delta D_\delta,\\
 \frac d{d\tau}\frac1\sigma\int\rho e_\delta\dd y
    &=-\frac1\sigma\int\rho\delta\left(u_\tau^2+\tfrac14D_\delta\right)\dd y\le0 .
\end{align*}
For fixed $a,b$, the area and tail bounds give, as $\delta\downarrow0$,
\begin{align*}
 \int\Gamma_{a,b}(x,-\delta^{-2})e_1(x,-\delta^{-2})\dd x
 &=\int\frac{\exp(-|y-\delta a|^2/(4(1+b\delta^2)))}
               {(4\pi(1+b\delta^2))^{k/2}}e_\delta(u)\dd y\\
 &=\int\rho e_\delta(u)\dd y+o(1).
\end{align*}
By monotonicity at each pole and the definition of entropy,
\begin{equation*}
 0<\E(u)\le\lim_{\tau\to-\infty}\frac1\sigma\int\rho e_\delta(u)\dd y
          \le\E(u).
\end{equation*}

For intervals $I$ of fixed length with $\sup I\to-\infty$,
\begin{align*}
 \int_I\int\rho\delta\left(u_\tau^2+\tfrac14D_\delta\right)\dd y\dd\tau
 &=-\left[\int\rho e_\delta\dd y\right]_{\inf I}^{\sup I}=o(1),\\
 \sigma|\partial_\tau\Phi(u)|&=\sqrt{2W(u)}\,|u_\tau|,\qquad
 \delta|\nabla_y u|^2+\delta^{-1}2W(u)=2e_\delta .
\end{align*}
Consequently, on every compact spatial set $K$,
\begin{align*}
 &\int_I\int_K
  \big(\delta |u_\tau||\nabla_y u|+\sigma|\partial_\tau\Phi(u)|\big)
                        \dd y\dd\tau\\
 &\qquad\le C_K
   \left(\int_I\int\rho\delta u_\tau^2\dd y\dd\tau\right)^{1/2}
   \left(\int_I\int_K e_\delta\dd y\dd\tau\right)^{1/2}=o(1).
\end{align*}
For $K$ compact and $\phi\in C_c^1(K)$, \eqref{s:eq:genergy} gives
\begin{align*}
 &\sup_{\tau_1,\tau_2\in I}
 \left|\int\phi\rho\big(e_\delta(\cdot,\tau_2)-e_\delta(\cdot,\tau_1)\big)\dd y\right|\\
 &\qquad\le C_\phi\int_I\int_K\delta
       \big(|u_\tau||\nabla_y u|+u_\tau^2+D_\delta\big)\dd y\dd\tau=o(1),\\
 &\sup_{\tau_1,\tau_2\in I}
 \|\Phi(u(\cdot,\tau_2))-\Phi(u(\cdot,\tau_1))\|_{L^1(K)}
 \le\int_I\int_K|\partial_\tau\Phi(u)|\dd y\dd\tau=o(1).
\end{align*}
The pointwise bounds
\begin{align*}
 \sigma|\nabla_y\Phi(u)|&=S(u)|\nabla_y u|\le e_\delta,\\
 \int_K\Phi(u)(1-\Phi(u))\dd y
 &\le C\int_K W(u)\dd y\le C\delta\int_K e_\delta\dd y\le C_K\delta
\end{align*}
give $BV$ compactness and a binary phase limit on one slice.
Translating $I$ back to a fixed interval and extracting diagonally,
we obtain time-independent limits
\begin{equation*}
 e_\delta\dd y\rightharpoonup\sigma\mu,\qquad
 \Phi(u)\to\one_E\ \text{in } C_{\loc}(\R_\tau;L^1_{\loc}),\qquad
 |D\one_E|\le\mu ,
\end{equation*}
with weak convergence uniform on compact time intervals.

On each such translated interval of length one select a slice with
\begin{equation*}
 \int\rho\delta\left(u_\tau^2+\tfrac14D_\delta\right)\dd y
 \le\int_I\int\rho\delta\left(u_\tau^2+\tfrac14D_\delta\right)\dd y\dd\tau=o(1).
\end{equation*}
Along a further subsequence, on these slices,
\begin{align*}
 (e_\delta\Id-\delta\nabla_y u\otimes\nabla_y u)\dd y
     &\rightharpoonup \sigma A\dd\mu,\qquad 0\le A\le\Id,\\
 \tr\TT-ke_\delta&=e_\delta-\delta|\nabla_y u|^2
        =\tfrac12\delta D_\delta\to0\quad\text{in } L^1_{\loc},\\
 \diver(\rho\TT)
 &=-\rho\delta\left(u_\tau+\tfrac12 y\cdot\nabla_y u\right)\nabla_y u
      -\tfrac12\rho\TT y\\
 &=-\rho\delta u_\tau\nabla_y u-\tfrac12\rho e_\delta y,\\
 \int_K\delta|u_\tau||\nabla_y u|
 &\le\left(\int_K\delta u_\tau^2\right)^{1/2}
      \left(\int_K e_\delta\right)^{1/2}=o(1).
\end{align*}
Thus
\begin{equation}\label{s:eq:stat}
 0\le A\le\Id,\quad \tr A=k,\qquad
 \int\rho A:\nabla X\dd\mu=\int\rho\,\tfrac y2\cdot X\dd\mu
 \quad(X\in C_c^1).
\end{equation}
Using $\rho^{-1}X$ in \eqref{s:eq:stat} and returning to ordinary
rescaled coordinates gives
\begin{align*}
 \int A:\nabla X\dd\mu
    &=\frac12\int(\Id-A)y\cdot X\dd\mu,\\
 \mu_\tau&=(-\tau)^{k/2}(\sqrt{-\tau}\,\Id)_\#\mu,\qquad \tau<0,\\
 \int\Gamma_{a,b}(\cdot,\tau)\dd\mu_\tau&\le\E(u)\qquad(\tau<b)
\end{align*}
by slice convergence and the area bounds.

\subsubsection*{A flat tangent at an exterior contact point}
Fix $y\in\spt\mu$ and choose $\beta_0<1$ with $W''\ge c>0$ on
$\{\beta_0\le |q|\le1\}$. In ordinary rescaled coordinates,
points of $\{|u|\le\beta_0\}$ approach $(y,-1)$. Otherwise,
after extraction, a fixed cylinder about $(y,-1)$ lies entirely
in one well interval. For thickness $d$, on a spatial cube
with inward distances $l$ to its faces and initial time $t_0$,
\begin{align*}
 \pm u\ge\beta_0
 &\ \Longrightarrow\ 
 (\Pp+c/d^2)(1\mp u)=d^{-2}\big(\pm W'(u)+c(1\mp u)\big)\le0,\\
 1\mp u&\le 2\sum_{\rm faces}\ess^{-c_1 l/d}
                  +2\ess^{-c_1(t-t_0)/d^2},\qquad
                  \max\{c_1,c_1^2\}<c,\\
 0\le e_d(u)&\le 2W(u)/d\le C(1\mp u)^2/d\to0
                 \quad\text{locally in the interior}.
\end{align*}
This contradicts $(y,-1)$ being in the support. Passing the Gaussian
lower bound at approaching band points to time $-1-h^2$ and taking
$C$ large gives
\begin{align*}
 0<c&\le \int\Gamma_{y,-1}(\cdot,-1-h^2)\dd\mu_{-1-h^2}
 \le (4\pi h^2)^{-k/2}\mu_{-1-h^2}(B_{Ch}(y))+c/2,\\
 c'h^k&\le(1+h^2)^{-k/2}\mu_{-1-h^2}(B_{Ch}(y))
 =\mu\left(B_{Ch/\sqrt{1+h^2}}\left(y/\sqrt{1+h^2}\right)\right)
 \le\mu(B_{2Ch}(y))
\end{align*}
locally uniformly for small $h$. Packing disjoint balls of radius
$2Ch$ into a fixed ball in the support would give
\begin{equation*}
 \mu(B_R)\ge c_R h^{-n}h^k=c_R h^{-1}\xrightarrow[h\downarrow0]{}\infty .
\end{equation*}

Thus $\spt\mu$ has empty interior. It is nonempty since
$\int\rho\dd\mu=\E(u)>0$. Take an exterior ball tangent to
$\spt\mu$ at a nearest point $a$. We first prove existence of
the $k$-density without assuming that $A$ is a projection.
Let $r=|x-a|$. For a smooth nonnegative nonincreasing cutoff $\chi$
supported in $[0,1]$ and constant near zero, test with
$(x-a)\chi(r/\ell)$. Then
\begin{align*}
 &\int\left(k\chi(r/\ell)+\frac r \ell\chi'(r/\ell)
              \frac{(x-a)\cdot A(x-a)}{r^2}\right)\dd\mu
   =\frac12\int\chi(r/\ell)(\Id-A)x\cdot(x-a)\dd\mu,\\
 &\frac{d}{d\ell}\left(\ell^{-k}\int\chi(r/\ell)\dd\mu\right)\\
 &\quad=\ell^{-k-1}\int\left[-\frac r \ell\chi'(r/\ell)
    \frac{(x-a)\cdot(\Id-A)(x-a)}{r^2}
       -\frac12\chi(r/\ell)(\Id-A)x\cdot(x-a)\right]\dd\mu\\
 &\quad\ge -C \ell^{-k}\int\chi(r/\ell)\dd\mu .
\end{align*}
Hence $\ess^{C\ell}\ell^{-k}\int\chi(r/\ell)\dd\mu$ is nondecreasing.
With $\one_{[0,1-\theta]}\le\chi\le\one_{[0,1]}$ and
$0<\theta<1$,
\begin{align*}
 \ell^{-k}\int\chi(r/\ell)\dd\mu
 &\le \ell^{-k}\mu(B_\ell(a))
 \le \ell^{-k}\int\chi((1-\theta)r/\ell)\dd\mu,\\
 \limsup_{\ell\downarrow0}\ell^{-k}\mu(B_\ell(a))
 &\le(1-\theta)^{-k}\liminf_{\ell\downarrow0}\ell^{-k}\mu(B_\ell(a)).
\end{align*}
Let $\theta\downarrow0$.

Dilate about $a$ and take any simultaneous tangent limit
$(\mu_*,A_*\mu_*)$ of the rescaled measures and stresses.
The density bounds give $\mu_*\ne0$. For $Y\in C_c^1$, the unweighted
identity on scales $r_i\downarrow0$ gives
\begin{align*}
 \int A_*:\nabla Y\dd\mu_*
 &=\lim_i\frac{r_i^{1-k}}2
       \int(\Id-A)x\cdot Y((x-a)/r_i)\dd\mu=0,\\
 \ell^{-k}\int\chi(|X|/\ell)\dd\mu_*
 &=\lim_i(\ell r_i)^{-k}\int\chi(|x-a|/(\ell r_i))\dd\mu .
\end{align*}
The last limit is independent of $\ell$. The radial identity on the
tangent, for cutoffs decreasing on successive annuli, gives
\begin{equation*}
 0=\int-\chi'(|X|/\ell)\frac{X\cdot(\Id-A_*)X}{\ell|X|}\dd\mu_*
 \quad\Longrightarrow\quad A_*X=X\quad\mu_*\text{-a.e.}
\end{equation*}
The exterior ball gives a unit vector $b$ with $b\cdot X\ge0$
on $\spt\mu_*$. Testing first with $\chi(|X|)b$ and then with
$(b\cdot X)Y$ yields
\begin{align*}
 0&=\int\chi'(|X|)\frac{b\cdot X}{|X|}\dd\mu_*
       \quad\Longrightarrow\quad \spt\mu_*\subset b^\perp,\\
 0&=\int Y\cdot A_* b\dd\mu_*
       \quad\Longrightarrow\quad A_* b=0,\quad
       A_*=\Id-b\otimes b\qquad(\tr A_*=k).
\end{align*}
Thus for each $v\perp b$ and test $\phi$,
\begin{align*}
 \int\partial_v\phi\dd\mu_*&=\int A_*:\nabla(\phi v)\dd\mu_*=0,
 \qquad\mu_*=d\HH^k\lfloor b^\perp,\\
 0<d&=\int\rho\dd\mu_*
   =\lim_i r_i^{-k}\int\rho((x-a)/r_i)\dd\mu(x)\le\E(u).
\end{align*}

\subsubsection*{Counting on the flat tangent}
At the scales $r_i$ giving this tangent, consider
\begin{equation*}
 X\longmapsto u\big((a+r_iX)/\delta,-\delta^{-2}\big),\qquad
 y=a+r_iX,\qquad \eps=\delta/r_i .
\end{equation*}
For each fixed $r_i$ choose the slice sufficiently far along the
selected sequence. A diagonal choice on expanding balls gives
$\eps\to0$ and
\begin{align*}
 e_\eps(u)\dd X&\rightharpoonup\sigma d\,\HH^k\lfloor b^\perp,\\
 (e_\eps(u)\Id-\eps\nabla_Xu\otimes\nabla_Xu)\dd X
 &\rightharpoonup\sigma d\,(\Id-b\otimes b)\HH^k\lfloor b^\perp.
\end{align*}
For each fixed $R$ we have
\begin{align}
 \int_{B_R}\eps\big|\Delta u-\eps^{-2}W'(u)\big|^2&=o(1),\qquad
 \int_{B_R}\eps D_\eps=o(1),\label{s:eq:slicef}\\
 \eps|\nabla u|+\eps^2|D^2u|&\le C,\qquad
 \int_{B_R}e_\eps\le C R^k.\label{s:eq:sliceb}
\end{align}
Indeed, with $y=a+r_iX$,
\begin{align*}
 \Delta_Xu-\eps^{-2}W'(u)&=r_i^2(u_\tau+\tfrac12y\cdot\nabla_y u),\\
 \int_{B_R}\eps\big|\Delta_Xu-\eps^{-2}W'(u)\big|^2
 &\le 2r_i^{3-n}\int_{B_{Rr_i}(a)}\delta u_\tau^2
       +C_{a,R}r_i^{3-n}\int_{B_{Rr_i}(a)}e_\delta\\
 &\le o(1)+C_{a,R}r_i^2,\\
 \int_{B_R}\eps D_\eps&=r_i^{-k}\int_{B_{Rr_i}(a)}\delta D_\delta=o(1).
\end{align*}
The two terms involving the losses are $o(1)$ by the choice of
slices. Interior estimates at scale $\eps$ and the area bound
give \eqref{s:eq:sliceb}.

On every fixed interior box $K$ we have the following bound, with
$C_K$ independent of $b$ and the slice index,
\begin{equation}\label{s:eq:smallphase}
 \int_{K\cap\{|u|\ge1-b\}}e_\eps\le C_K b,\qquad 0<b<b_0.
\end{equation}
For the upper well, choose $q_0<q_1<1$ so close to $1$ that
$W''>0$ on $[q_0,1]$. Fix a compactly supported cutoff $\psi$
equal to one on $K$. For $0<b<1-q_1$, set $g(q)=q-1$ when
$q\ge1-b$, $g=-b$ on $[q_1,1-b]$ and $g=0$ below $q_0$.
Interpolate linearly on $[q_0,q_1]$. Since $|g|\le b$, $g'\ge-Cb$
and $W'g\ge cW\one_{[1-b,1]}$, integration by parts gives
\begin{align*}
 c\int_{K\cap\{u\ge1-b\}}e_\eps
 &\le \int\psi^2\left(\eps g'(u)|\nabla u|^2+
            \eps^{-1}W'(u)g(u)\right)+Cb\int_{\spt\psi}e_\eps\\
 &=-\int\eps\psi^2g(u)\big(\Delta u-\eps^{-2}W'(u)\big)
     -2\int\eps\psi g(u)\nabla\psi\cdot\nabla u
     +Cb\int_{\spt\psi}e_\eps\\
 &\le C_K b\left(1+\int_{\spt\psi}
      \big(\eps|\Delta u-\eps^{-2}W'(u)|^2+e_\eps\big)\right)
 \le C'_K b .
\end{align*}
Apply the same estimate to $-u$ with potential $W(-\,\cdot\,)$.

\begin{lemma}[Strong convergence of projected energy]\label{s:lem:project}
Consider a sequence of slices with $\eps=\eps_i\downarrow0$.
Suppose that in $D\times(-l,l)$ the measures $e_\eps\dd x$
converge to $c_0>0$ times area measure on the horizontal plane
and that $\TT\dd x$ converges to this measure times tangential
projection. Assume also that $\int\eps|\Delta u-\eps^{-2}W'(u)|^2$
is locally bounded. Let $0\le\zeta\le1$
be smooth, supported in $(-l,l)$ and equal to one near zero. Then
\begin{equation*}
 m_i(x')=\int_{-l}^l \zeta(s)e_\eps(x',s)\dd s\longrightarrow c_0
 \quad\text{in }L^1_\loc(D).
\end{equation*}
\end{lemma}
\begin{proof}
On compact interior boxes, stress convergence gives
$\int\eps|\nabla'u|^2\to0$. For a smooth interior cutoff $\omega$
on the base, the tangential stress identity yields
\begin{align*}
 \partial_a(\omega m_i)
 &=\sum_{b=1}^k\partial_b\left(\omega\int\zeta\eps u_a u_b\dd s\right)
     +(\partial_a\omega)m_i-\sum_{b=1}^k(\partial_b\omega)\int\zeta\eps u_a u_b\dd s\\
 &\quad-\omega\int\eps u_a
       \big[\zeta(\Delta u-\eps^{-2}W'(u))+\zeta' u_z\big]\dd s,\\
 \left\|\omega\int\zeta\eps u_a u_b\dd s\right\|_1
 &\le C\int_{\spt\omega\times\spt\zeta}\eps|\nabla'u|^2=o(1),\\
 \left\|\omega\int\eps u_a
      \big[\zeta(\Delta u-\eps^{-2}W'(u))+\zeta' u_z\big]\dd s\right\|_1
 &\le C\left(\int_{\spt\omega\times\spt\zeta}\eps|\nabla'u|^2\right)^{1/2}=o(1).
\end{align*}
The remaining terms, with derivatives of $\omega$, are bounded in
$L^1$ by the local area bound. After extension by zero, apply
$\sum_{a=1}^k\partial_a\Delta^{-1}$ to the equations for
$\partial_a(\omega m_i)$, using the fundamental solution on $\R^k$.
For $k\ge2$ the weak $(1,1)$ estimate of
Calder\'on and Zygmund~\cite{CZ} gives, for $\lambda>0$,
\begin{align*}
 &\left|\left\{x'\in\R^k:
 \left|\partial_a\partial_b\Delta^{-1}
     \left(\omega\int\zeta\eps u_a u_b\dd s\right)\right|>\lambda\right\}\right|\\
 &\qquad\le\frac{C}{\lambda}
   \left\|\omega\int\zeta\eps u_a u_b\dd s\right\|_{L^1(\R^k)}\to0 .
\end{align*}
For $k=1$, $\partial_1^2\Delta^{-1}F=F$ gives the same estimate.
For $\phi\in C_c^\infty(\R^k)$,
\begin{equation*}
 \left|\int_{\R^k}
  \left(\omega\int\zeta\eps u_a u_b\dd s\right)
  \partial_a\partial_b\Delta^{-1}\phi\dd x'\right|
 \le C_{\omega,\phi}\int_{\spt\omega\times\spt\zeta}\eps|\nabla'u|^2=o(1).
\end{equation*}
Thus the second derivative terms vanish both in measure and in
distributions. For any of the remaining terms $F$ before the
application of $\partial_a\Delta^{-1}$, with $\spt F\subset B_R$,
\begin{align*}
 \|\partial_a\Delta^{-1}F\|_{L^1(B_R)}
 &\le C\|F\|_1\int_{B_{2R}}|y|^{1-k}\dd y,\\
 \|\partial_a\Delta^{-1}F(\cdot+h)-\partial_a\Delta^{-1}F\|_{L^1(B_R)}
 &\le C\|F\|_1\int_{B_{2R}}
 \left|\frac{y_a+h_a}{|y+h|^k}-\frac{y_a}{|y|^k}\right|\dd y
 \xrightarrow[h\to0]{}0
\end{align*}
uniformly in $i$. The first derivative terms are therefore
precompact in $L^1_\loc$, and their sum has distributional
limit $\omega c_0$. Hence $m_i\to c_0$ locally in measure.
For $D'\Subset D$ with $|\partial D'|=0$, weak convergence and
$0\le\min(m_i,c_0)\le c_0$ give
\begin{equation*}
 \int_{D'}|m_i-c_0|
 =\int_{D'}m_i+c_0|D'|-2\int_{D'}\min(m_i,c_0)
 \longrightarrow 2c_0|D'|-2c_0|D'|=0 .
 \qedhere
\end{equation*}
\end{proof}

\subsubsection{Complete transitions on individual fibers}
Fix a subdomain $D'\Subset D$ of positive volume with boundary of
measure zero. In a smaller strip over $D'$ as in
Lemma~\ref{s:lem:project}, pass to a subsequence with the following
properties on almost every vertical fiber.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The mass in a fixed small middle strip tends to $c_0$.
In a slightly larger strip, the mass in the two buffer regions
away from the plane tends to zero.
\item In the larger strip
\begin{equation*}
 \int\eps^{-1}|S(u)^2-\eps^2u_z^2|\dd s
 =\int\eps(D_\eps+|\nabla'u|^2)\dd s\to0,\qquad
 \int\eps|\nabla'u|^2\dd s\to0 .
\end{equation*}
\end{enumerate}
For (a) use nested cutoffs and vanishing mass on compact sets
off the plane. For (b) use \eqref{s:eq:slicef} and vanishing
tangential energy. By \eqref{s:eq:sliceb} the nonnegative
integrands in the variable $z/\eps$ are uniformly Lipschitz.
On smaller intervals,
\begin{align*}
 \sup_z\big(S(u)^2-\eps^2u_z^2+\eps^2|\nabla'u|^2\big)^2
 &\le C\int\eps(D_\eps+2|\nabla'u|^2)\dd s=o(1),\\
 \big|\eps|u_z|-S(u)\big|
 &=\frac{S(u)^2-\eps^2u_z^2}{S(u)+\eps|u_z|}=o_b(1)
       \qquad (|u|\le1-b).
\end{align*}
No point $z_0$ of either closed buffer can satisfy $|u(z_0)|\le1-b$
for large $i$. Indeed, in a slightly enlarged buffer,
\begin{equation*}
 |z-z_0|\le c_b\eps
 \quad\Longrightarrow\quad |u(z)|\le1-b/2,\qquad
 \int_{z_0-c_b\eps}^{z_0+c_b\eps}e_\eps\dd s
 \ge 2c_b\min_{|q|\le1-b/2}W(q)>0 .
\end{equation*}

On each component of the band between the buffers,
$\eps|u_z|\ge\tfrac12\min_{[-1+b,1-b]}S>0$. Thus $u$ traverses
the whole interval monotonically and
\begin{align*}
 \eps e_\eps&=\tfrac12\big(\eps^2u_z^2+\eps^2|\nabla'u|^2+S(u)^2\big)
              =S(u)^2+o_b(1),\\
 \int_{\rm component}e_\eps\dd s
 &=\int_{-1+b}^{1-b}\left.\frac{\eps e_\eps}{\eps|u_z|}\right|_{u=s}\dd s
   =\int_{-1+b}^{1-b}S(s)\dd s+o_b(1).
\end{align*}
Choose $\zeta$ supported in the larger strip and equal to one
on the middle strip.
For fixed $b$, the number of crossings is bounded on almost every
fiber, since the middle-strip mass tends to $c_0=\sigma d$.
The component calculation and uniform integrability of $m_i$ in
Lemma~\ref{s:lem:project} give
\begin{equation*}
 \inf_{N=0,1,\ldots}
 \left|\int_{\{|u|\le1-b\}}\zeta(s)e_\eps\dd s
       -N\int_{-1+b}^{1-b}S(s)\dd s\right|
 \longrightarrow0\quad\text{in }L^1(D').
\end{equation*}
Indeed, the infimum is at most $m_i$ by taking $N=0$.
Consequently \eqref{s:eq:smallphase} gives
\begin{align}
 |D'|\inf_{N=0,1,\ldots}
 \left|\sigma d-N\int_{-1+b}^{1-b}S(s)\dd s\right|
 &\le\limsup_i\int_{D'}\int_{\{|u|>1-b\}}\zeta e_\eps\dd z\dd x'
 \le Cb .\label{s:eq:fibercount}
\end{align}
Dividing by $|D'|\int_{-1+b}^{1-b}S(s)\dd s$ and sending $b\downarrow0$ gives
$d\in\{1,2,\ldots\}$, since $d>0$.

If $\Phi(u)$ tends in $L^1$ on the two buffers to constants
$a_\pm\in\{0,1\}$, pass to a subsequence with this convergence on
almost every fiber. The buffer values lie eventually in the
corresponding well intervals. Each crossing interchanges the wells,
so the count belongs to $\{|a_+-a_-|+2N:N=0,1,\ldots\}$.
The restricted infimum is bounded by $m_i+\sigma$. The same
calculation yields
\begin{align}
 |D'|\inf_{N=0,1,\ldots}
 \left|\sigma d-(|a_+-a_-|+2N)\int_{-1+b}^{1-b}S(s)\dd s\right|
 &\le Cb,\notag\\
 d&\equiv |a_+-a_-|\pmod 2 .\label{s:eq:fiberparity}
\end{align}
In particular, $d=1$ forces opposite phases. Both calculations also
apply before the second dilation if the limiting measure is planar.
Only a local bound for $\int\eps|\Delta u-\eps^{-2}W'(u)|^2$ is
needed in \eqref{s:eq:smallphase} and Lemma~\ref{s:lem:project}.

\subsubsection*{Rigidity of the backward limit}
Assume $\E(u)\le1$, so $1\le d\le\E(u)\le1$. In the next
calculation evaluate $A$ at $x/\sqrt{-\tau}$. By \eqref{s:eq:stat},
\begin{align*}
 \int A:\nabla X\dd\mu_\tau&=-\int\frac{(\Id-A)x}{2\tau}\cdot X\dd\mu_\tau,\\
 \int(kf+Ax\cdot\nabla f)\dd\mu_\tau
 &=-\int\frac{x\cdot(\Id-A)x}{2\tau}f\dd\mu_\tau\qquad(X=xf),\\
 \frac{d}{d\tau}\int f\dd\mu_\tau
 &=\int\left(f_\tau+\frac{kf+x\cdot\nabla f}{2\tau}\right)\dd\mu_\tau\\
 &=\int\left(f_\tau+\frac{(\Id-A)x}{2\tau}\cdot\nabla f
                      -\frac{x\cdot(\Id-A)x}{4\tau^2}f\right)\dd\mu_\tau .
\end{align*}
For $f=\Gamma_{a,b}$ and $v=(x-a)/(2(b-\tau))$, test with $X=fv$.
The area bounds and Gaussian decay allow removal of spatial cutoffs.
\begin{align*}
 \int f_\tau\dd\mu_\tau
 &=\int f\left(\frac{k}{2(b-\tau)}-|v|^2\right)\dd\mu_\tau\\
 &=\int\big[A:\nabla(fv)-f v\cdot(\Id-A)v\big]\dd\mu_\tau\\
 &=-\int f v\cdot(\Id-A)\left(v+\frac{x}{2\tau}\right)\dd\mu_\tau,\\
 \frac{d}{d\tau}\int\Gamma_{a,b}\dd\mu_\tau
 &=-\int\Gamma_{a,b}\left(v+\frac{x}{2\tau}\right)\cdot
       (\Id-A)\left(v+\frac{x}{2\tau}\right)\dd\mu_\tau\le0 .
\end{align*}
At the contact pole $(a,-1)$, homothety gives
\begin{equation*}
 \int\Gamma_{a,-1}(\cdot,-1-r_i^2)\dd\mu_{-1-r_i^2}
 =\frac{(1+r_i^2)^{k/2}}{r_i^k}
   \int\rho\left(\frac{\sqrt{1+r_i^2}\,y-a}{r_i}\right)\dd\mu(y).
\end{equation*}
Since $(\sqrt{1+r_i^2}-1)a/r_i\to0$, tangent convergence and
the tail bound give, for $\tau<-1$,
\begin{align*}
 1&\ge\int\Gamma_{a,-1}(\cdot,\tau)\dd\mu_\tau
 \ge\lim_i\int\Gamma_{a,-1}(\cdot,-1-r_i^2)\dd\mu_{-1-r_i^2}
 =\int\rho\dd\mu_*=1,\\
 0&=(\Id-A)\left(\frac{x}{2\tau}-\frac{x-a}{2(\tau+1)}\right)
                   \qquad\mu_\tau\text{-a.e.}
\end{align*}
The vanishing of the integral of the square holds for every
$\tau<-1$ by continuity after pullback to $\mu$. For
$f=(-1-\tau)^{-k/2}g((x-a)/\sqrt{-1-\tau})$, $g\in C_c^\infty$,
\begin{align*}
 f_\tau&=\frac{kf+(x-a)\cdot\nabla f}{2(-1-\tau)},\\
 \frac d{d\tau}\int f\dd\mu_\tau
 &=\int\left[\frac{A:\nabla((x-a)f)}{2(-1-\tau)}
          -\frac{x\cdot(\Id-A)x}{4\tau^2}f\right]\dd\mu_\tau\\
 &=\int\left[\frac{(x-a)\cdot(\Id-A)x}{4\tau(\tau+1)}
          -\frac{x\cdot(\Id-A)x}{4\tau^2}\right]f\dd\mu_\tau=0,\\
 \int f\dd\mu_\tau&=\lim_i r_i^{-k}\int g((x-a)/r_i)\dd\mu_{-1-r_i^2}
                =\int_{b^\perp}g\dsig .
\end{align*}
Here $b$ again denotes the normal to the tangent plane. Hence
\begin{align*}
 \mu_\tau&=\HH^k\lfloor(a+b^\perp)\qquad (\tau<-1),\\
 |a\cdot b|&=\dist(0,\spt\mu_\tau)=\sqrt{-\tau}\,\dist(0,\spt\mu)
                  \qquad (\tau<-1),\\
 a\cdot b&=0,\qquad \mu_\tau=\HH^k\lfloor b^\perp\qquad(\tau<0).
\end{align*}

\begin{prop}\label{s:prop:oneflat}
Assume $\E(u)\le1$. Every sequence of backward dilations of the
fixed marked solution by lengths $\eps_i^{-1}\to\infty$ has a
subsequence on which the slice measures converge at negative times
to a static plane of multiplicity one through zero and the phases
converge to opposite wells on its two sides. The central bands
converge locally to the plane in space-time at negative times.
The upper inclusion extends to time zero.
\end{prop}
\begin{proof}
Test \eqref{s:eq:stat} with $(b\cdot y)Y$ for $Y\in C_c^1$.
On the original good slices in $(y,\tau)$ coordinates,
\begin{align*}
 0&=\int_{b^\perp}\rho\,Ab\cdot Y\dsig
       \quad\Longrightarrow\quad A=\Id-b\otimes b\quad\mu\text{-a.e.},\\
 \int_K\delta|\Delta_y u-\delta^{-2}W'(u)|^2
 &=\int_K\delta|u_\tau+y\cdot\nabla_y u/2|^2
 \le2\int_K\delta u_\tau^2+C_K\int_K e_\delta\le C'_K.
\end{align*}
Since $|D\one_E|\le\HH^k\lfloor b^\perp$, each open half-space has
constant phase. The unit-weight fiber count gives opposite phases.

If central points converged to $(y,t)$ with $y\cdot b\ne0$ and $t\le0$,
the Gaussian lower bound would give
\begin{equation*}
 0<c\le\int_{b^\perp}\Gamma_{y,t}(x,t-h^2)\dsig
       =\ess^{-|y\cdot b|^2/(4h^2)}\xrightarrow[h\downarrow0]{}0 .
\end{equation*}
Conversely, in any ball meeting both sides of the plane, phase
convergence in $L^1$ is uniform on compact intervals of negative
times. By continuity, each level in the band occurs in the ball
on every such slice for all sufficiently large indices.
\end{proof}

\subsection{An absolute height bound at entropy one}\label{s:sec:absolute}

\begin{proof}[Proof of Theorem~\ref{s:th:onerigid}]
The plane in Proposition~\ref{s:prop:oneflat} may depend on the
subsequence. Our first goal is a single slab of finite width containing
the transition for all past times.

For $u\equiv q$ with $|q|<1$,
\begin{equation*}
 \E(u)\ge\frac1\sigma\int\Gamma_{0,t+r^2}(x,t)W(q)\dd x
     =\frac{\sqrt{4\pi}\,rW(q)}{\sigma}\xrightarrow[r\to\infty]{}\infty .
\end{equation*}
Thus only the wells are constant solutions of finite entropy.
Suppose $u$ is nonconstant
and translate a central point to $(0,0)$. Take $\beta<1$
sufficiently close to one that $|u(0,0)|<\beta$ and
$W''\ge\kappa>0$ on $\{\beta\le|q|\le1\}$.
For the closed backward cylinders set
\begin{equation*}
 Q_r^-=\overline B_r\times[-r^2,0],\qquad
 H(r)=\min_{|\nu|=1}\ \max_{\substack{(x,t)\in Q_r^-\\ |u(x,t)|\le\beta}}
                        |x\cdot\nu| .
\end{equation*}
The upper inclusion in Proposition~\ref{s:prop:oneflat} gives
$H(r)=o(r)$. We prove $\sup_{r>0}H(r)<\infty$.

\subsubsection*{Choice of radii and control away from the center}
Fix $1<\gamma<2$. If $H$ is unbounded, use $H(r)=o(r)$ to choose
$0<\eps_i\le i^{-1}$ with
\begin{align}
 \eps_i^\gamma H(\eps_i^{-1})&\ge\tfrac12\sup_{r\ge i}\frac{H(r)}{r^\gamma},
 \qquad H(\eps_i^{-1})\ge H(i)\to\infty,\notag\\
 H(\lambda\eps_i^{-1})&\le 2\lambda^\gamma H(\eps_i^{-1})\qquad(\lambda\ge1).\label{s:eq:chooseheight}
\end{align}
Rotate a minimizing normal at radius $\eps_i^{-1}$ to the last coordinate
direction and write $x=(x',z)$. In these coordinates,
\begin{equation*}
 u_i(x,t)=u_{\eps_i}(x,t)=u(\eps_i^{-1}x,\eps_i^{-2}t),\quad
 \alpha_i=\eps_i H(\eps_i^{-1})\to0,\quad
 \frac{\eps_i}{\alpha_i}=\frac1{H(\eps_i^{-1})}\to0 .
\end{equation*}
The rescaled
transition set satisfies
\begin{equation}\label{s:eq:globalheight}
 |z|\le C\alpha_i(1+|x|+\sqrt{-t})^\gamma\qquad(t\le0,\ |u_i|\le\beta).
\end{equation}
Let $\nu_r$ minimize the expression for $H(r)$. For all large $r$
there are $k$ central points $(x_j,t_j)\in Q_r^-$ with
\begin{equation*}
 \det\left(\frac{x_a\cdot x_b}{r^2}\right)_{a,b=1}^k\ge 8^{-k}.
\end{equation*}
Otherwise along a failing sequence Proposition~\ref{s:prop:oneflat}
would give points at time $-r^2/2$ with $x_j/r$ converging to
half an orthonormal frame of a limiting plane, hence determinant
tending to $4^{-k}$. Choosing signs successively,
\begin{align*}
 \max_{1\le j\le k}\big(|x_j\cdot\nu_r|+|x_j\cdot\nu_{2r}|\big)
   &\le 2H(2r),\\
 |\nu_{2r}-\nu_r|
 &\le C\sum_{v\in\{\nu_r,\nu_{2r}\}}
   |\Prj_{\operatorname{span}\{x_1,\ldots,x_k\}}v|
 \le C'\frac{H(2r)}r,\\
 |\nu_{2^j\eps_i^{-1}}-\nu_{\eps_i^{-1}}|
 &\le C\sum_{a=1}^j\frac{\eps_i H(2^a\eps_i^{-1})}{2^{a-1}}
 \le C'\alpha_i 2^{j(\gamma-1)}
\end{align*}
by \eqref{s:eq:chooseheight}. For the least $j\ge0$ with
$2^j\ge\max\{|x|,\sqrt{-t}\}$, each central point satisfies
\begin{align*}
 |z|&\le \eps_i H(2^j\eps_i^{-1})+C|x|\alpha_i2^{j(\gamma-1)}
 \le C\alpha_i2^{j\gamma}
 \le C'\alpha_i(1+|x|+\sqrt{-t})^\gamma .
\end{align*}
On every compact set the bound tends to zero, so the limiting
plane from Proposition~\ref{s:prop:oneflat} must be $\{z=0\}$.
Pass to a subsequence and orient the normal towards the high phase.

In the estimates below we suppress the index on $\eps_i$ and
$\alpha_i$. Fix $T>1$ and put $L_i=\alpha^{-\lambda}$ with
$0<\lambda<1/\gamma$. For $-T\le t\le0$, $|x|\le L_i$ and
\begin{equation*}
 |z|\ge C_T\alpha(1+|x'|)^\gamma
\end{equation*}
with $C_T$ sufficiently large, we have
\begin{equation}\label{s:eq:oneabsorb}
 |u_i-\operatorname{sign}z|+\eps|\nabla u_i|\le C \ess^{-c|z|/\eps}.
\end{equation}
Indeed, a backward cylinder of radius $c_0|z|$ about such a point
misses the central band. By \eqref{s:eq:globalheight} any band
point in this cylinder would have last coordinate of magnitude at most
\begin{equation*}
 C_T'\alpha\big((1+|x'|)^\gamma+|z|^\gamma\big)<|z|/2
\end{equation*}
for large $C_T$, small $c_0$ and large $i$, since
$\alpha L_i^{\gamma-1}\to0$. This exclusion holds also with
$3L_i$ in place of $L_i$. On the positive side the path
\begin{equation*}
 (x',z,t)\longrightarrow(x',2L_i,t)\longrightarrow(0,2L_i,t)
 \longrightarrow(0,2L_i,-1)\longrightarrow(0,1,-1)
\end{equation*}
misses the band, as does its reflection for $z<0$. Phase convergence
near $(0,\pm1,-1)$ and the well barriers therefore give
\begin{align*}
 |u_i-\operatorname{sign}z|+\eps|\nabla u_i|
 &\le C|u_i-\operatorname{sign}z|
 \le C'\left(\ess^{-c|z|/\eps}+\ess^{-cz^2/\eps^2}\right)
 \le C''\ess^{-c'|z|/\eps},
\end{align*}
where $\eps|\nabla u_i|\le S(u_i)$ and $|z|/\eps\ge C_T\alpha/\eps\to\infty$.

\subsubsection*{A quadratic bound from entropy}
Completing the square gives
\begin{equation}\label{s:eq:onex}
 e_\eps(u_i)-\sigma\,\partial_z\Phi(u_i)
 =\tfrac{\eps}2|\nabla u_i|^2+\frac{S(u_i)^2}{2\eps}-S(u_i)(u_i)_z
 =\frac{|\eps\nabla u_i-S(u_i)e_n|^2}{2\eps}\ge0 .
\end{equation}
Since $\int_{\{z=0\}}\rho\dsig=1$ and $\int\rho e_\eps(u_i)\le\sigma$,
integration by parts and \eqref{s:eq:oneabsorb} give, for $-T\le t\le0$,
\begin{align}
 \int\rho\frac{|\eps\nabla u_i-S(u_i)e_n|^2}{2\eps}
 &\le\sigma\int\rho\,\partial_z(\one_{\{z>0\}}-\Phi(u_i))\notag\\
 &\le\tfrac\sigma2\int |z|\rho |\Phi(u_i)-\one_{\{z>0\}}|\notag\\
 &\le C_T\alpha^2\int_{\R^k}\ess^{-|x'|^2/4}(1+|x'|)^{2\gamma}\dd x'
      \notag\\
 &\quad+C\int_0^\infty s\ess^{-cs/\eps}\dd s+C\ess^{-L_i^2/8}
 \le C_T'\alpha^2 .\label{s:eq:oneXbound}
\end{align}
For $\chi\in C_c^\infty$ with $\chi=1$ on a compact set $K$,
\begin{align*}
 \partial_t(e_\eps(u_i)-\sigma\partial_z\Phi(u_i))
 &=\diver\big((\eps\nabla u_i-S(u_i)e_n)(u_i)_t\big)-\eps (u_i)_t^2,\\
 \frac d{dt}\int\chi^2\frac{|\eps\nabla u_i-S(u_i)e_n|^2}{2\eps}
   +\int\chi^2\eps (u_i)_t^2
 &=-2\int\chi\nabla\chi\cdot(\eps\nabla u_i-S(u_i)e_n)(u_i)_t\\
 &\le\tfrac12\int\chi^2\eps (u_i)_t^2+
   2\int|\nabla\chi|^2\frac{|\eps\nabla u_i-S(u_i)e_n|^2}{\eps}.
\end{align*}
Integrating in time and using \eqref{s:eq:oneXbound},
\begin{align}
 \int_{-T}^0\int_K\eps (u_i)_t^2\dd x\dd t
 &\le\left.\int\chi^2\frac{|\eps\nabla u_i-S(u_i)e_n|^2}{\eps}\right|_{t=-T}
   \notag\\
 &\quad+4\int_{-T}^0\int|\nabla\chi|^2
     \frac{|\eps\nabla u_i-S(u_i)e_n|^2}{\eps}\dd x\dd t
 \le C_{K,T}\alpha^2 .\label{s:eq:onetime}
\end{align}

\subsubsection*{Rescaling the height}
On compact space-time cylinders $K$,
\begin{align*}
 \sigma|\partial_z\Phi(u_i)|&\le e_\eps(u_i),&
 \sigma(\partial_z\Phi(u_i))_-&\le e_\eps(u_i)-\sigma\partial_z\Phi(u_i),\\
 \iint_K\eps|\nabla'u_i|^2&\le
 \iint_K\frac{|\eps\nabla u_i-S(u_i)e_n|^2}{\eps}\le C_K\alpha^2 .
\end{align*}
Thus \eqref{s:eq:onetime} and Cauchy--Schwarz give
\begin{align*}
 &\iint_K\big(|\nabla'\Phi(u_i)|+|\partial_t\Phi(u_i)|\big)\\
 &\qquad\le C\left(\iint_K S(u_i)^2/\eps\right)^{1/2}
       \left(\iint_K\eps(|\nabla'u_i|^2+|(u_i)_t|^2)\right)^{1/2}
 \le C_K\alpha .
\end{align*}
For $z=\alpha w$ the corresponding bounds on a compact cylinder in
$(x',w,t)$ are, with $K$ containing its image in $(x',z,t)$,
\begin{align*}
 \iiint\big(|\nabla'\Phi(u_i)|+|\partial_t\Phi(u_i)|\big)\dd x'\dd w\dd t
 &\le\frac1\alpha\iint_K
    \big(|\nabla'\Phi(u_i)|+|\partial_t\Phi(u_i)|\big)\le C_K,\\
 \iiint|\partial_w\Phi(u_i)|\dd x'\dd w\dd t
 &\le\frac1\sigma\iint_K e_\eps(u_i)\le C_K,\\
 \iiint(\partial_w\Phi(u_i))_-\dd x'\dd w\dd t
 &\le\frac1\sigma\iint_K
     \frac{|\eps\nabla u_i-S(u_i)e_n|^2}{2\eps}\le C_K\alpha^2 .
\end{align*}
Moreover,
\begin{equation*}
 \frac1\alpha\iint_K\Phi(u_i)(1-\Phi(u_i))
 \le\frac C\alpha\iint_K W(u_i)\le C_K\eps/\alpha\to0.
\end{equation*}
The $BV$ limit is binary and nondecreasing in $w$, with the two end
values fixed by \eqref{s:eq:oneabsorb}. Along a subsequence,
\begin{equation}\label{s:eq:step}
 \Phi(u_i(x',\alpha w,t))\to\one_{\{w>h(x',t)\}}\ \text{in }L^1_\loc,\qquad
 |h(x',t)|\le C(1+|x'|+\sqrt{-t})^\gamma .
\end{equation}
Indeed, for $(x',w,t)$ fixed with $|w|>C(1+|x'|+\sqrt{-t})^\gamma$,
\eqref{s:eq:globalheight} excludes the band on a backward cylinder
of radius $c\alpha|w|$ centered at $(x',\alpha w,t)$. The same
continuation and comparison give
\begin{equation*}
 |u_i(x',\alpha w,t)-\operatorname{sign}w|
 \le C'\ess^{-c\alpha|w|/\eps}\longrightarrow0 .
\end{equation*}
This proves the growth bound with an absolute constant.

For $\chi\in C_c^\infty(\R)$ equal to one near zero, \eqref{s:eq:step}
gives the signed height in $L^1_\loc$,
\begin{align*}
 h_i(x',t)&=\alpha^{-1}\int_{\R}\chi(s)(\one_{\{s>0\}}-\Phi(u_i(x',s,t)))\dd s\\
 &=\int_\R\chi(\alpha s)(\one_{\{s>0\}}-\Phi(u_i(x',\alpha s,t)))\dd s\\
 &\longrightarrow\int_\R(\one_{\{s>0\}}-\one_{\{s>h(x',t)\}})\dd s=h(x',t).
\end{align*}
On compact sets of $(x',t)$ the contribution of $|w|\ge M$ for large
fixed $M$ is bounded by
$C\int_M^\infty\ess^{-c\alpha s/\eps}\dd s
 \le C'\eps\ess^{-cM\alpha/\eps}/\alpha$ by \eqref{s:eq:oneabsorb}.
In distributions on the base,
\begin{align*}
 \sigma\alpha\,\partial_t h_i
 &=-\int\chi S(u_i)(u_i)_t\dd s\\
 &=-\int\chi\eps (u_i)_z (u_i)_t\dd s+O_{L^1_\loc}(\alpha^2)\\
 &=\sum_{a=1}^k\partial_a\int\chi\TT_{an}\dd s-\int\chi'\TT_{nn}\dd s
     +O_{L^1_\loc}(\alpha^2),\\
 \int\chi\TT_{an}\dd s
 &=-\int\chi\eps (u_i)_a(u_i)_z\dd s
   =\sigma\alpha\,\partial_a h_i+O_{L^1_\loc}(\alpha^2).
\end{align*}
Indeed, on each compact cylinder $K$,
\begin{align*}
 &\iint_K|\eps(u_i)_z-S(u_i)|\big(|(u_i)_t|+|\nabla'u_i|\big)\\
 &\qquad\le C\left(\iint_K\frac{|\eps\nabla u_i-S(u_i)e_n|^2}{\eps}\right)^{1/2}
   \left(\iint_K\eps(|(u_i)_t|^2+|\nabla'u_i|^2)\right)^{1/2}
 \le C_K\alpha^2 .
\end{align*}
Since $\int\chi'\TT_{nn}\dd s=O(\ess^{-c/\eps})$ by \eqref{s:eq:oneabsorb},
\begin{align*}
 (\partial_t-\Delta_{x'})h_i
 &=O_{L^1_\loc}(\alpha)+\diver_{x'} O_{L^1_\loc}(\alpha)
   \longrightarrow0\quad\text{in distributions},\\
 (\partial_t-\Delta_{x'})h&=0,\qquad
 |D^2_{x'}h|+|h_t|\le C_{x',t} r^{\gamma-2}\xrightarrow[r\to\infty]{}0
\end{align*}
by interior heat estimates and \eqref{s:eq:step}. Hence $h(x',t)=a+b\cdot x'$.

\subsubsection*{From integral to pointwise height bounds}
For $\phi\in C_c^1$, \eqref{s:eq:onex}, \eqref{s:eq:oneXbound} and
\eqref{s:eq:step} yield
\begin{align*}
 &\iint\phi(x',z/\alpha,t)e_\eps(u_i)\dd x\dd t\\
 &=\sigma\iint\phi(x',z/\alpha,t)\partial_z\Phi(u_i)\dd x\dd t+O_\phi(\alpha^2)\\
 &=-\sigma\iiint\partial_w\phi(x',w,t)\Phi(u_i(x',\alpha w,t))
                     \dd w\dd x'\dd t+O_\phi(\alpha^2)\\
 &\longrightarrow\sigma\iint\phi(x',a+b\cdot x',t)\dd x'\dd t .
\end{align*}
We also need the quadratic moment for Gaussian centers and scales
in compact subsets of $\R^n$ and $(0,\infty)$, respectively.
All such weights are bounded by $C\ess^{-c|x|^2}$. For $-T\le t\le0$,
\begin{align*}
 &\int_{|x|>L_i}\ess^{-c|x|^2}
    |z/\alpha-a-b\cdot x'|^2e_\eps(u_i)\dd x
 \le C\alpha^{-2}\ess^{-cL_i^2/2}=o(1),\\
 &\int_{\substack{|x|>M\\ |z|\le C_T\alpha(1+|x'|)^\gamma}}
 \ess^{-c|x|^2}|z/\alpha-a-b\cdot x'|^2e_\eps(u_i)\dd x\\
 &\qquad\le C_T\int_{|x|>M}\ess^{-c|x|^2}(1+|x|)^{2\gamma}
 e_\eps(u_i)\dd x\le C'_T\ess^{-cM^2/2}
\end{align*}
by the area bound. On the remaining part of $B_{L_i}$ outside
$|z|\le C_T\alpha(1+|x'|)^\gamma$, use \eqref{s:eq:oneabsorb} and
\begin{align*}
 \int_{|s|\ge C_T\alpha}
 \left(\frac{s^2}{\alpha^2}+1+|x'|^2\right)
 \frac{\ess^{-c|s|/\eps}}{\eps}\dd s
 &\le C\left(\frac{\eps^2}{\alpha^2}+1+|x'|^2\right)
             \ess^{-c'C_T\alpha/\eps}.
\end{align*}
The right side tends to zero in $L^1(\ess^{-c|x'|^2}\dd x')$.
On the remaining compact part, $|x|\le M$ and $|w|\le C_T(1+M)^\gamma$,
so the compactly supported convergence applies by truncation.

At any central point $(x_i,t_i)\in Q_1^-$ of the rescaled solution,
use \eqref{s:eq:convex} with $\phi=(z-\alpha(a+b\cdot x'))^2$.
After extraction the centers and times converge, and the Gaussian
scales on $[-4,-3]$ stay in a compact subinterval of $(0,\infty)$.
The mass bound on $B_{c\eps}(x_i)$ and moment convergence give
\begin{align*}
 c'\big(|z_i-\alpha(a+b\cdot x_i')|-C\eps\big)_+^2
 &\le\int\Gamma_{x_i,t_i+\eps^2}(x,t_i)\phi e_\eps(u_i)(x,t_i)\dd x\\
 &\le\int_{-4}^{-3}\int\Gamma_{x_i,t_i+\eps^2}\phi e_\eps(u_i)\dd x\dd t
 =o(\alpha^2).
\end{align*}
Since $\eps=o(\alpha)$ and $(0,0)$ is marked,
\begin{align*}
 \alpha|a|&\le\sup_{(x,t)\in Q_1^-,\,|u_i|\le\beta}
                 |z-\alpha(a+b\cdot x')|=o(\alpha),\qquad a=0,\\
 \alpha&=\eps_i H(\eps_i^{-1})
 \le\sup_{(x,t)\in Q_1^-,\,|u_i|\le\beta}
       \frac{|z-\alpha b\cdot x'|}{\sqrt{1+\alpha^2|b|^2}}=o(\alpha).
\end{align*}
This contradiction proves $\sup H<\infty$.

\subsubsection*{Sliding in a fixed slab}
Take a subsequential limit of the minimizing normals and rotate
it to $e_n$. By the slab estimate, Proposition~\ref{s:prop:oneflat}
and the well barriers, after choosing the sign of $e_n$,
\begin{align*}
 |u(x',z,t)|\le\beta,\quad t\le0
 &\quad\Longrightarrow\quad |z|\le\sup_{r>0}H(r),\\
 \sup_{x',\,t\le0}|u(x',\pm z,t)\mp1|
 &\le C\exp\big(-c(z-\sup_{r>0}H(r))\big)
       \qquad (z>\sup_{r>0}H(r)).
\end{align*}

Fix a tangential displacement $b$ and a time shift $\delta$.
On the common past $t,t+\delta\le0$, we seek to prove
\begin{equation*}
 u(x'+b,z+h,t+\delta)\ge u(x',z,t).
\end{equation*}
For $h$ greater than the width of the slab, a violation can occur
only when both values lie in the same convex well interval.
Indeed, either the lower point lies below the slab or the upper
point lies above it. Wherever $u(x',z,t)>u(x'+b,z+h,t+\delta)$,
\begin{align*}
 (\partial_t-\Delta)\big(u(x',z,t)-u(x'+b,z+h,t+\delta)\big)
 &=-\int_{u(x'+b,z+h,t+\delta)}^{u(x',z,t)}W''(s)\dd s\\
 &\le-\kappa\big(u(x',z,t)-u(x'+b,z+h,t+\delta)\big).
\end{align*}
For $t_0<t$ and $\eta>0$, comparison on all of space gives
\begin{align*}
 \big(u(x',z,t)-u(x'+b,z+h,t+\delta)\big)_+
 &\le2\ess^{-\kappa(t-t_0)}+\eta(1+|x|^2+2n(t-t_0))\\
 &\xrightarrow[\eta\downarrow0]{}2\ess^{-\kappa(t-t_0)}
 \xrightarrow[t_0\to-\infty]{}0 .
\end{align*}
The quadratic term confines any positive maximum to a finite point.

We also have
\begin{equation*}
 \sup_{x',\,|z|\le R,\,t\le0}|u(x',z,t)|<1
 \qquad (R<\infty).
\end{equation*}
Otherwise translates in $x'$ and $t$ would touch a well in the
limit. Strong comparison would force a constant past, contrary
to the two uniform limits above.

Let $h_0$ be the infimum of the $h\ge0$ for which the order
holds at all larger shifts. Suppose $h_0>0$. Continuity gives
the order at $h_0$. For shifts $h_i\uparrow h_0$ at which order fails,
the preceding absorption estimate gives violating pairs outside a
common convex well interval. At the lower points $(x'_i,z_i,t_i)$,
\begin{align*}
 |z_i|&\le \sup_{r>0}H(r)+h_0,\qquad t_i,t_i+\delta\le0,\\
 0&<u(x_i',z_i,t_i)-u(x_i'+b,z_i+h_i,t_i+\delta)\\
 &\le\int_{h_i}^{h_0}u_z(x_i'+b,z_i+s,t_i+\delta)\dd s
 \le(h_0-h_i)\max S\longrightarrow0 .
\end{align*}
Passing to a subsequence, $z_i\to z_*$ and
\begin{align*}
 u(x'+x_i',z,t+t_i)&\longrightarrow U(x',z,t)
       \quad\text{locally smoothly},\\
 U(x'+b,z+h_0,t+\delta)&\ge U(x',z,t)\quad(t\le0),\\
 U(b,z_*+h_0,\delta)&=U(0,z_*,0).
\end{align*}
Strong comparison gives equality for $t\le0$. Iterating with
nonpositive base times,
\begin{align*}
 \delta\le0:\quad U(x',z,t)&=U(x'+mb,z+mh_0,t+m\delta)\xrightarrow[m\to\infty]{}1,\\
 \delta>0:\quad U(x',z,t)&=U(x'-mb,z-mh_0,t-m\delta)\xrightarrow[m\to\infty]{}-1 .
\end{align*}
Both contradict separation on bounded strips. Hence $h_0=0$.
Apply the order with $(b,\delta)$ and $(-b,-\delta)$ to obtain
\begin{align*}
 u(x',z,t)&\le u(x'+b,z,t+\delta)\le u(x',z,t)\qquad(t,t+\delta\le0),\\
 u_t&=0,\qquad \nabla'u=0,\qquad u_{zz}=W'(u),\\
 \partial_z\left(\tfrac12u_z^2-W(u)\right)&=u_z(u_{zz}-W'(u))=0,\qquad
 \lim_{z\to\pm\infty}\left(\tfrac12u_z^2-W(u)\right)=0 .
\end{align*}
The orientation fixes $u_z>0$, so
\begin{equation*}
 u_z=\sqrt{2W(u)},\qquad
 \partial_z G^{-1}(u)=\frac{u_z}{\sqrt{2W(u)}}=1,\qquad
 u(z)=G(z+G^{-1}(u(0))) .
\end{equation*}
Forward uniqueness extends this identity to all times.
\end{proof}

\section{Local regularity and limits of diffuse interfaces}\label{s:sec:bounded}
We first assume a local bound for $D_\delta$ and derive compactness
of level graphs and the expansion of $V-H$ on an isolated graph.
Subsection~\ref{s:sec:selection} removes this assumption by rescaling
at points of large defect. The same argument gives a two-sided
estimate from a single earlier Gaussian bound.

\subsection{Geometry under a uniform defect bound}
In this subsection and the next, assume uniform entropy bounds as
$\delta\downarrow0$ and $D_\delta\le K$ on compact interior boxes.
We evaluate $u$ at corresponding physical and microscopic points,
\begin{align*}
 (x,t)&=(x_0+\delta X,t_0+\delta^2\tau),\\
 (\partial_\tau-\Delta_X)u
 &=\delta^2(\partial_t-\Delta_x)u=-W'(u),\\
 \delta^2 D_\delta&=2W(u)-|\nabla_Xu|^2 .
\end{align*}
Estimates on
fixed microscopic boxes hold uniformly as their centers vary
in a slightly smaller interior box.

\subsubsection{Quantitative microscopic control in a central band}
At a point in a fixed central band, microscopic interior estimates
give a two-sided cylinder of fixed radius in a slightly wider band.
There $\xi=G^{-1}(u)$ has bounded derivatives of every fixed order. We use
\begin{align*}
 \nabla_X\xi&=\frac{\nabla_Xu}{S(u)},\qquad
 \xi_\tau=\frac{u_\tau}{S(u)},\qquad
 b(\xi)=\frac{G''(\xi)}{G'(\xi)}=\frac{W'(u)}{S(u)}=S'(u),\\
 D_X^2\xi&=\frac{D_X^2u}{S(u)}
        -\frac{W'(u)}{S(u)^3}\nabla_Xu\otimes\nabla_Xu,\\
 0\le q&=1-|\nabla_X\xi|^2
       =\frac{2W(u)-|\nabla_Xu|^2}{2W(u)}
       =\frac{\delta^2D_\delta(u)}{2W(u)}\le C\delta^2 .
\end{align*}
In the following calculation $\Pp=\partial_\tau-\Delta_X$ and
all spatial derivatives act in the microscopic variables.
Since $G''=W'(G)$,
\begin{align}
 \Pp \xi&=\frac{(\partial_\tau-\Delta_X)u}{S(u)}
     +\frac{W'(u)}{S(u)^3}|\nabla_Xu|^2\notag\\
 &=-\frac{W'(u)}{S(u)}
    \left(1-\frac{|\nabla_Xu|^2}{2W(u)}\right)
 =-b(\xi)q,\label{s:eq:Req}\\
 \Pp q&=2|D_X^2\xi|^2-2\nabla_X\xi\cdot\nabla_X(\Pp \xi)\notag\\
 &=2|D_X^2\xi|^2+2b'(\xi)|\nabla_X\xi|^2q
                 +2b(\xi)\nabla_X\xi\cdot\nabla_X q .\label{s:eq:Boeq}
\end{align}
For a nonnegative cutoff $\chi$ equal to one on a smaller cylinder,
\begin{align*}
 2\iint\chi|D_X^2\xi|^2
 &=\iint q\big(-\chi_\tau-\Delta_X\chi
      +2\diver_X(\chi b(\xi)\nabla_X\xi)-2\chi b'(\xi)|\nabla_X\xi|^2\big)
 \le C\delta^2,\\
 \iint\chi|\xi_\tau|^2&\le2\iint\chi\big(n|D_X^2\xi|^2+b(\xi)^2q^2\big)
 \le C\delta^2.
\end{align*}
On the smaller cylinder take a smooth spatial weight $\psi$ of
integral one, centered at the origin. The affine approximation on
each slice satisfies
\begin{align*}
 l(X,\tau)&=\int \xi(y,\tau)\psi(y)\dd y+X\cdot\int\nabla_y \xi(y,\tau)\psi(y)\dd y,\\
 \iint\big(|\xi-l|^2+|\nabla_X(\xi-l)|^2\big)
 &\le C\iint |D_X^2\xi|^2\le C\delta^2,\\
 \partial_\tau l(X,\tau)&=\int \xi_\tau(y,\tau)\psi(y)\dd y
                        -X\cdot\int \xi_\tau(y,\tau)\nabla\psi(y)\dd y,\\
 \iint\big(|\partial_\tau l|^2+|\partial_\tau\nabla_X l|^2\big)
 &\le C\iint |\xi_\tau|^2\le C\delta^2 .
\end{align*}
Here we used the spatial Poincar\'e inequality twice. For the time
average of $l$, still denoted by $l$, Poincar\'e in time gives
\begin{align*}
 \|\xi-l\|_{L^2}+\|\nabla_X(\xi-l)\|_{L^2}&\le C\delta,\\
 \big||\nabla_Xl|-1\big|
 &\le C\left(\|\nabla_X(\xi-l)\|_{L^2}
                   +\|1-|\nabla_X\xi|^2\|_{L^2}\right)\le C'\delta .
\end{align*}
Normalize the slope to unit length. The same estimates hold and
\begin{equation*}
 \Pp(\xi-l)=b(\xi)(|\nabla \xi|^2-1)
         =b(\xi)(\nabla \xi+\nabla l)\cdot\nabla(\xi-l).
\end{equation*}
Interior parabolic estimates for this homogeneous equation and
then for \eqref{s:eq:Boeq}, on successively smaller cylinders,
give for every fixed $j$
\begin{align}
 \|\xi-l\|_{C^j_{X,\tau}}&\le C_j\|\xi-l\|_{L^2}\le C'_j\delta,\notag\\
 \|q\|_{C^j_{X,\tau}}&\le C_j\left(\|q\|_{L^\infty}
       +\|D_X^2(\xi-l)\|_{C^{j+1}_{X,\tau}}^2\right)
       \le C'_j\delta^2 .\label{s:eq:micro}
\end{align}
In physical variables,
\begin{align}
 \delta|\nabla_x\xi|&=\frac{\delta|\nabla_xu|}{S(u)}
   =\sqrt{1-q}=1+O(\delta^2),\qquad
 \delta(|D_x^2\xi|+|\xi_t|)\le C,\notag\\
 \Pp_{x,t}\xi&=-\frac{b(\xi)q}{\delta^2},\qquad
 D_x^2\xi\,N=-\frac{\nabla_x q}{2\delta^2|\nabla_x \xi|},\notag\\
 V-H&=\frac{\delta^{-2}W'(u)-D_x^2u(N,N)}{|\nabla_xu|}
   =-\frac{\Pp_{x,t}\xi+D_x^2\xi(N,N)}{|\nabla_x\xi|}\notag\\
 &=\frac{b(\xi)q}{\delta\sqrt{1-q}}+
   \frac{\partial_N^X q}{2\delta(1-q)} .\label{s:eq:geom}
\end{align}
Here $\Pp_{x,t}=\partial_t-\Delta_x$ and
$\partial_N^X=N\cdot\nabla_X$. In particular,
\begin{align*}
 |V|+|A|&\le
 \frac{|\xi_t|+|D_x^2\xi|}{|\nabla_x\xi|}\le C,\qquad
 \|V-H\|_{C^j_{X,\tau}}\le C_j\delta .
\end{align*}

\begin{prop}[Graph compactness]\label{s:prop:graphs}
Assume locally uniform area bounds and $D_\delta\le K$. Near any
interior accumulation point of a fixed central band, we can pass
to a subsequence and choose a single spatial rotation in which
each level in the band consists of finitely many ordered graphs.
Each graph converges locally in $C^{2+\theta,1+\theta/2}$,
$0<\theta<1$, to a smooth mean curvature graph without interior
boundary. Convergence is uniform in the level. All levels on the
same sheet have the same limit. Distinct sheets may also have
coincident limits.
\end{prop}
\begin{proof}
Enlarge the band to have positive width and contain $G(0)$ in
its interior. On this larger band the flow of $\nabla u/|\nabla u|^2$ satisfies
\begin{align*}
 \delta^2|\nabla u|^2&=2W(u)-\delta^2D_\delta\ge c^2,\\
 \frac{d}{dq}u(x(q),t)&=\nabla u\cdot\frac{\nabla u}{|\nabla u|^2}=1,
 \qquad |x(q)-x(G(0))|\le\int_{\min(q,G(0))}^{\max(q,G(0))}
       \frac{\dd s}{|\nabla u(x(s),t)|}\le 2\delta/c .
\end{align*}
Lift a straight segment in the tangent plane of the $G(0)$-level
by local inversion of the orthogonal projection. With $\lambda$ denoting
arclength on the lift, \eqref{s:eq:geom} gives
\begin{align*}
 |N(x(\lambda),t)-N(x(0),t)|
 &\le\int_0^\lambda|A(x(s),t)|\dd s\le C\lambda,\\
 |\dot x(\lambda)\cdot N(x(0),t)|
 &=|\dot x(\lambda)\cdot(N(x(0),t)-N(x(\lambda),t))|\le C\lambda,\\
 |\dot x(\lambda)-(\dot x(\lambda)\cdot N(x(0),t))N(x(0),t)|
 &\ge\sqrt{1-C^2\lambda^2}\ge\tfrac12\qquad(C\lambda\le\tfrac12).
\end{align*}
Continuation and smooth dependence on the segment give a graph
of small slope on a disk of fixed radius, independently of the
distance to other sheets.

Transport a disk of radius $\ell$ by normal velocity, extended by
a cutoff in the larger regular band. For $|t-t_0|\le\ell^2$,
\begin{align*}
 \dot x(t)&=-\frac{u_t\nabla u}{|\nabla u|^2}(x(t),t),&
 \frac d{dt}u(x(t),t)&=u_t-\frac{u_t|\nabla u|^2}{|\nabla u|^2}=0,\\
 |x(t)-x(t_0)|&\le\left|\int_{t_0}^t |V(x(s),s)|\dd s\right|\le C\ell^2 .
\end{align*}
For small $\ell$ the transported disk lies well inside the fixed
graph radius at its new center. Local uniqueness and compactness
over a closed subdisk make the branch through the center relatively
open and closed in the smaller ball. The connected disk stays on it.

Choose coordinates with the initial tangent plane horizontal and
transport the center $x_0$ and points $x_j$ above $\ell e_j/2$
relative to the center, $1\le j\le k$. By the curvature and displacement bounds,
\begin{align*}
 x_j(t)-x_0(t)&=x_j(t_0)-x_0(t_0)+O(\ell^2)
              =\tfrac\ell2 e_j+O(\ell^2),\\
 |N(x_0(t),t)\cdot(x_j(t)-x_0(t))|
 &\le C|x_j(t)-x_0(t)|^2\le C'\ell^2,\\
 \tfrac\ell2 |N(x_0(t),t)\cdot e_j|&\le C\ell^2,\qquad
 |N(x_0(t),t)-N(x_0(t_0),t_0)|\le C'\ell .
\end{align*}
The vertical component keeps its sign by continuity. The normal
thus varies by $O(\ell)$ over time $\ell^2$ at a fixed base point
as well, since the horizontal displacement is $O(\ell^2)$ and
$|A|\le C$. On the common smaller disk the graph equation follows
by differentiating $u(x',h(x',t),t)=G(0)$,
\begin{align*}
 h_a&=-\frac{u_a}{u_n},\qquad h_t=-\frac{u_t}{u_n},\qquad
 h_{ab}=-\frac{u_{ab}+u_{an}h_b+u_{bn}h_a+u_{nn}h_a h_b}{u_n},\\
 \left(\Id-\frac{\nabla h\otimes\nabla h}{1+|\nabla h|^2}\right):D^2h
 &=-\frac{\Delta u-D^2u(N,N)}{u_n}.
\end{align*}
Consequently
\begin{align}
 h_t-\left(\Id-\frac{\nabla h\otimes\nabla h}{1+|\nabla h|^2}\right):D^2h
 &=\frac{\delta^{-2}W'(u)-D^2u(N,N)}{u_n}\notag\\
 &=\sqrt{1+|\nabla h|^2}\,(V-H)_{\uparrow},\label{s:eq:graph}
\end{align}
where the last subscript denotes the upward orientation.
At parabolic distance $r$, \eqref{s:eq:micro}, \eqref{s:eq:geom}
and the graph speed bound give, for $0<\alpha<1$,
\begin{equation*}
 r^{-\alpha}\operatorname{osc}_{Q_r}(V-H)
 \le C\begin{cases}
 r^{-\alpha}(r+r^2/\delta), &0<r\le\delta,\\
 r^{-\alpha}\delta,&r\ge\delta
 \end{cases}
 \le 2C\delta^{1-\alpha}.
\end{equation*}
Uniform parabolicity and interior Schauder estimates
give a bound in $C^{2+\alpha,1+\alpha/2}$. Choose $\alpha>\theta$
and use compact embedding. The limit solves the mean curvature
equation and is smooth by interior regularity.

Pass to a subsequence on which the tangent planes at the marked
points converge. For two sequences on the $G(0)$-level tending
to the same space-time point, transport to a common time changes
their positions by $O(|t_1-t_2|)$ and their normals by
$O(|t_1-t_2|^{1/2})$. Distinct limiting planes would therefore
give transverse intersection of the limiting disks and hence of
the approximating disks. This contradicts $\nabla u\ne0$ on
$\{u=G(0)\}$.

Shrink the neighborhood so that all branches are graphs in the
common direction. Choose the vertical margins larger than the
base radius times the slope bound plus the time length times the
speed bound. Each branch entering the smaller box then extends
over a larger base cylinder, where the graphs are ordered.
Fix a closed interval $J$ of positive length about $G(0)$ inside
the enlarged band. Along each trajectory of $\nabla u/|\nabla u|^2$
used above, \eqref{s:eq:geom} implies
\begin{align*}
 \frac{d}{dq}N(x(q),t)
 &=\frac{(\Id-N\otimes N)D_x^2u\,N}{|\nabla_xu|^2}
 =\frac{(\Id-N\otimes N)D_x^2\xi\,N}{S(u)|\nabla_x\xi|^2},\\
 \sup_{q\in J}\big(|x(q)-x(G(0))|+|N(x(q),t)-N(x(G(0)),t)|\big)
 &\le C\delta .
\end{align*}
Different disks remain disjoint by uniqueness in the level
parameter. Their projections contain a common smaller disk $D'$,
since maps differing from the identity by $O(\delta)$ have degree
one there. On each branch the coarea formula gives
\begin{equation*}
 \int e_\delta(u)\dd x
 \ge\int S(u)|\nabla u|\dd x
 \ge\int_J S(s)\HH^k(\{u=s\}\cap\text{branch})\dd s
 \ge |D'|\int_J S(s)\dd s>0.
\end{equation*}
The area bound therefore limits the number of branches.

Pass to a subsequence along which the heights converge. Place
the upper and lower edges of the box away from the finitely many
limiting heights and shrink the base cylinder to keep the number
of branches fixed. By compactness and the
$O_\beta(\delta)$ distance bound, all central levels have the
same limiting graphs. The argument allows both the level and the
marked point to vary along the sequence, giving uniformity. A
countable cover and a diagonal argument give compatible local limits.
\end{proof}

\subsubsection*{Isolated profiles}
Consider a box containing just one graph at level $G(0)$. On a
smaller box let $d$ be the signed spatial distance to that graph,
positive towards increasing $u$. Each point in a tube of fixed
radius has a unique nearest point, called its foot. Within this
local argument write $Z=d/\delta$ for the distance in microscopic
units, distinguishing it from the profile coordinate $\xi=G^{-1}(u)$.
We claim that in a smaller tube
\begin{align}
 &|u-G(Z)|+|\nabla_X(u-G(Z))|+|D_X^2(u-G(Z))|
             +|\partial_\tau(u-G(Z))|\le C\delta^2,\notag\\
 &0\le D_\delta(u)\le C(G'(Z)+\delta^2).
 \label{s:eq:tail}
\end{align}
Rotate to make the slope small on a fixed disk. For the spatial
normal map the differential acts on tangent vectors $v$ by
\begin{equation*}
 v\longmapsto(\Id+d A_{\rm foot})v,\qquad
 \partial_d\big((y,h(y,t))+dN(y,t)\big)=N(y,t).
\end{equation*}
For small $|d|$, the full differential in $(y,d)$ is uniformly
close to a fixed isometry. The map is injective with uniformly
bounded inverse derivative. Restriction to a smaller disk excludes
minimizers on the outer boundary.

First fix $B$ and consider $|Z|\le B$. Any microscopic limit
centered on the $G(0)$-graph is entire, takes the value $G(0)$
at the origin and lies strictly between the wells by strong
comparison and forward uniqueness. In this limit
\eqref{s:eq:Boeq} and \eqref{s:eq:Req} yield
\begin{equation*}
 q=0\quad\Longrightarrow\quad
 2|D_X^2\xi|^2=0,\qquad \xi_\tau=\Delta_X\xi-b(\xi)q=0 .
\end{equation*}
Hence on each fixed microscopic cylinder the solutions stay in a
larger central band. Along the normal segment from the nearest
point, where $u=G(0)$ and $\xi=0$, \eqref{s:eq:geom} implies
\begin{align*}
 |N-N_{\rm foot}|&\le |Z|\sup |D_XN|
 \le B\sup\frac{|D_X^2\xi|}{|\nabla_X\xi|}\le C_B\delta,\\
 N\cdot N_{\rm foot}&=1-\tfrac12|N-N_{\rm foot}|^2=1+O_B(\delta^2),\\
 \xi&=\int_0^Z\nabla_X\xi(X_{\rm foot}+sN_{\rm foot},\tau)\cdot N_{\rm foot}\dd s
 =Z+O_B(\delta^2).
\end{align*}

In the tube we have the distance identity, with $\Pp$ acting
in physical variables,
\begin{equation}\label{s:eq:ds}
 \Pp d=-(V-H)_{\rm foot}
    +d\sum_{a=1}^k\frac{\kappa_a^2}{1+d\kappa_a},\qquad
 (\partial_\tau-\Delta_X)Z=\delta\Pp d .
\end{equation}
Here $\kappa_a$ are the eigenvalues of the tangential derivative of
the chosen unit normal at the foot. In principal directions the normal map stretches by $1+d\kappa_a$, so
\begin{align*}
 d_t-\Delta_xd
 &=-V_{\rm foot}-\sum_{a=1}^k\frac{\kappa_a}{1+d\kappa_a}
 =-(V-H)_{\rm foot}+d\sum_{a=1}^k\frac{\kappa_a^2}{1+d\kappa_a},\\
 (\partial_\tau-\Delta_X)G(Z)+W'(G(Z))
 &=G'(Z)\delta\Pp d-G''(Z)|\nabla_XZ|^2+W'(G(Z))\\
 &=G'(Z)\delta\Pp d=O\big(\delta^2(1+|Z|)G'(Z)\big).
\end{align*}

Choose a band wide enough that $W$ is uniformly convex on both
components of its complement. Each point of this band in a
smaller box is within $C\delta$ of the unique $G(0)$-graph, by
integration along the normalized gradient as in
Proposition~\ref{s:prop:graphs}. Choose $B>C$ sufficiently large.
Starting at $Z=\pm B$ and following the normal shows that $u$
and $G(Z)$ stay in the same well interval for $|Z|\ge B$ in the tube.
On this part of the tube,
\begin{align*}
 (\partial_\tau-\Delta_X)(u-G(Z))
  &=-W'(u)+W'(G(Z))-G'(Z)\delta\Pp d,\\
 W'(u)-W'(G(Z))
  &=(u-G(Z))\int_0^1W''\big((1-s)G(Z)+s u\big)\dd s,\\
 (\partial_\tau-\Delta_X+c)|u-G(Z)|
  &\le G'(Z)\delta|\Pp d|\le C\delta^2
\end{align*}
in distributions, since $W''\ge c>0$ on the well interval.
About any point with $|Z|>B$ in a
smaller tube, choose a backward box of fixed physical radius
$r_0>0$ whose closure lies inside the larger tube. Intersect
this box with $|Z|>B$. Translate the point to the origin and put
$L_0=r_0/\delta$, using a spatial cube of half-side $L_0$ in
microscopic coordinates. On $|Z|=B$ use $|u-G(Z)|\le C_B\delta^2$.
On the other faces use $|u-G(Z)|\le2$. A common upper barrier is
\begin{equation*}
 C'\delta^2+2\exp(-c'(\tau+L_0^2))
 +2\sum_{m=1}^n\big(\exp(-c'(L_0-X_m))+\exp(-c'(L_0+X_m))\big),
\end{equation*}
where $c'>0$ is small enough that $c',(c')^2<c$. Choose $C'$
to control both the residual and the data on $|Z|=B$. Comparison
at the origin gives
\begin{equation*}
 |u-G(d/\delta)|\le C'\delta^2+2\ess^{-c'r_0^2/\delta^2}
                    +4n\ess^{-c'r_0/\delta}\le C\delta^2 .
\end{equation*}

On a microscopic unit cylinder, the spatial Lipschitz bound for
the inverse normal map and the graph estimates give
\begin{align*}
 |h(y,t+\delta^2\Delta\tau)-h(y,t)|
 &\le C\delta^2|\Delta\tau|,\\
 |N(y,t+\delta^2\Delta\tau)-N(y,t)|
 &\le C\delta|\Delta\tau|^{1/2},\\
 \delta^{-1}|\Delta x_{\rm foot}|
 &\le C\big(|\Delta X|+\delta|\Delta\tau|+
                     |d|\,|\Delta\tau|^{1/2}\big).
\end{align*}
By \eqref{s:eq:ds},
\begin{align*}
 \frac{G'(Z)}{\delta}\Pp d
 &=-G'(Z)\frac{(V-H)_{\rm foot}}{\delta}
   +ZG'(Z)\sum_{a=1}^k\frac{\kappa_a^2}{1+d\kappa_a},\\
 \left\|\frac{G'(Z)}{\delta}\Pp d\right\|_{C^{\alpha,\alpha/2}_{X,\tau}}
 &\le C_\alpha \qquad(0<\alpha<1).
\end{align*}
Indeed, $|\nabla_XZ|=1$, $|\partial_\tau Z|\le C\delta$, and
$G'(Z),ZG'(Z)$ have bounded first derivatives. The first microscopic
derivatives of $(V-H)/\delta$ are bounded by \eqref{s:eq:geom}.
The sum is a smooth function of $d$ and the uniformly
$C^{\alpha,\alpha/2}$ curvature matrix at the nearest point.
The coefficient $\int_0^1W''((1-s)G(Z)+s u)\dd s$
is uniformly H\"older as well. Interior Schauder estimates on a
smaller cylinder give
\begin{align*}
 \|u-G(Z)\|_{C^{2+\alpha,1+\alpha/2}_{X,\tau}}
 &\le C_\alpha\left(\|u-G(Z)\|_\infty
       +\|\delta G'(Z)\Pp d\|_{C^{\alpha,\alpha/2}_{X,\tau}}\right)
 \le C'_\alpha\delta^2 .
\end{align*}
Finally,
\begin{equation*}
 \delta^2 D_\delta=S(u)^2-|\nabla_X u|^2
    =(G'(Z)+O(\delta^2))^2-
       |G'(Z)\nabla_X Z+O(\delta^2)|^2
    =O(\delta^2 G'(Z)+\delta^4).
\end{equation*}
If a box misses the $G(0)$-level, integration along
$\nabla u/|\nabla u|^2$ excludes each fixed central band on smaller
boxes. In either convex well interval, comparison then gives
\begin{equation*}
 0\le\delta e_\delta(u)+\delta^2D_\delta(u)
 \le 4W(u)\le C(1-|u|)^2\le C'\ess^{-c/\delta}.
\end{equation*}

\subsection{A uniform expansion on one sheet}\label{s:sec:speed}
We derive \eqref{s:eq:de}--\eqref{s:eq:speed} with $\delta$ in
place of $\eps$ in the tube of \eqref{s:eq:tail}.

Take a point of that band as the microscopic origin $(0,0)$.
We evaluate $A_{\rm foot}(0,0)$ at its foot on the $G(0)$-graph.
Put $L=\log(1/\delta)$ and fix
\begin{equation*}
   0<\gamma<a<1,\qquad \gamma<\alpha<1,\qquad
   L_\pm=a L/\sqrt{W''(\pm1)} .
\end{equation*}
Taylor expansion at $1$ gives
\begin{align*}
 \frac{d}{dZ}\log(1-G(Z))
 &=-\frac{\sqrt{2W(G(Z))}}{1-G(Z)}
   =-\sqrt{W''(1)}+O(1-G(Z)),\\
 1-G(Z)&\le C\ess^{-cZ}\qquad(Z\ge0),\\
 \left|\log(1-G(Z))+Z\sqrt{W''(1)}\right|
 &\le C+C\int_0^\infty(1-G(s))\dd s\le C'.
\end{align*}
The analogous expansion at $-1$ yields
\begin{align*}
 G'(Z)&\asymp 1\mp G(Z)\asymp\ess^{-\sqrt{W''(\pm1)}|Z|}
                    \qquad(Z\to\pm\infty),\\
 G'(\pm L_\pm)&\asymp\delta^a,\qquad
     \inf_{-L_-\le Z\le L_+}G'(Z)\ge c\delta^a .
\end{align*}
Restrict to $-L_-<Z<L_+$, $|X|_\infty<L^4$ and $-L^8<\tau\le0$.
Since $\delta L^4\to0$ this region lies in the tube.
By \eqref{s:eq:tail},
\begin{align}
 N&=\frac{G'(Z)\nabla_XZ+O(\delta^2)}{G'(Z)+O(\delta^2)}
    =\nabla_X Z+O(\delta^2/G'(Z)),\notag\\
 \frac{W'(u)}{|\nabla_X u|}
 &=\frac{W'(G(Z))+O(\delta^2)}{G'(Z)+O(\delta^2)}
 =b(Z)+O(\delta^2/G'(Z)).
 \label{s:eq:drift}
\end{align}
Since $W'(G(Z))=b(Z)G'(Z)$,
\begin{align}
 D_X^2u&=W'(G(Z))\nabla_XZ\otimes\nabla_XZ
             +G'(Z)D_X^2Z+O(\delta^2),\notag\\
 D_X^2 u-W'(u)N\otimes N
 &=G'(Z)D_X^2Z+O(\delta^2),\notag\\
 D_X^2Z&=\delta\, A_{\rm foot}(\Id+d A_{\rm foot})^{-1},
 \label{s:eq:d2}
\end{align}
where $A_{\rm foot}$ acts by zero in the normal direction
$\nabla_X Z$. Throughout the box $|d|\le C\delta L$ and the foot
moves by at most $C\delta L^4$ in physical parabolic distance.
By the uniform $C^{\alpha,\alpha/2}$ curvature bound,
\begin{align*}
 \delta^{-2}|D_X^2 Z|^2
 &=\sum_{a=1}^k\frac{\kappa_a^2}{(1+d\kappa_a)^2}
   =|A_{\rm foot}|^2+O(\delta L)\\
 &=|A_{\rm foot}(0,0)|^2+O(\delta^\alpha L^{4\alpha}+\delta L).
\end{align*}

Using $(\partial_\tau-\Delta_X)u=-W'(u)$,
\begin{align*}
 \delta^2(\partial_\tau-\Delta_X)D_\delta
 &= -2W'(u)^2-2W''(u)|\nabla_X u|^2
       +2W''(u)|\nabla_X u|^2+2|D_X^2u|^2,\\
 \delta^2\partial_N^X D_\delta
 &=2|\nabla_X u|\big(W'(u)-D_X^2u(N,N)\big).
\end{align*}
Writing $\mathscr L=\partial_\tau-\Delta_X+
 2W'(u)|\nabla_X u|^{-1}N\cdot\nabla_X$, we obtain
\begin{align}
 \mathscr L D_\delta
 &=2\delta^{-2}\big(|D_X^2u|^2+W'(u)^2-2W'(u)D_X^2u(N,N)\big)\notag\\
 &=2\delta^{-2}|D_X^2u-W'(u)N\otimes N|^2.\label{s:eq:exactD}
\end{align}
By \eqref{s:eq:drift} and \eqref{s:eq:ds},
\begin{equation*}
 \mathscr L Z=2b(Z)+O(\delta^{2-a}+\delta^2 L).
\end{equation*}
By centering, $F(Z)=-2\int_{-\infty}^Z s G'(s)^2\dd s$.
Since $G''=bG'$, $|\nabla_XZ|=1$ and \eqref{s:eq:d2} holds,
\begin{align*}
 F'(Z)&=-2ZG'(Z)^2,\qquad F''(Z)=-2G'(Z)^2+2b(Z)F'(Z),\\
 \mathscr L F(Z)&=-F''(Z)+F'(Z)\mathscr L Z
 =2G'(Z)^2+O(\delta^{2-a}+\delta^2L),\\
 \mathscr L D_\delta&=2G'(Z)^2\delta^{-2}|D_X^2Z|^2+O(\delta)\\
 &=2|A_{\rm foot}(0,0)|^2G'(Z)^2+O(\delta^\alpha L^{4\alpha}+\delta L).
\end{align*}
Consequently
\begin{equation}\label{s:eq:res}
 |\mathscr L(D_\delta-|A_{\rm foot}(0,0)|^2F(Z))|
 \le C(\delta^\alpha L^{4\alpha}+\delta^{2-a}+\delta L).
\end{equation}
On $Z=\pm L_\pm$ we have $D_\delta=O(\delta^a)$ by \eqref{s:eq:tail}
and $F(Z)=O(L\delta^{2a})$ by its tail integrals. On the rest
of the parabolic boundary the difference is bounded.

We construct a barrier using only the behavior of the profile at
the two ends. Define
\begin{equation*}
 J(0)=0,\qquad
 J'(Z)=G'(Z)^2\int_0^Z G'(s)^{-2}\dd s,\qquad
 B_L(Z)=C_0 L^2-J(Z).
\end{equation*}
Using $G''=bG'$ and l'H\^opital's rule,
\begin{align*}
 J''(Z)&=2b(Z)J'(Z)+1,\\
 \lim_{Z\to\pm\infty}J'(Z)
 &=\lim_{Z\to\pm\infty}\frac{\int_0^ZG'(s)^{-2}\dd s}{G'(Z)^{-2}}
 =\lim_{Z\to\pm\infty}\frac{-G'(Z)}{2G''(Z)}
 =\frac{\pm1}{2\sqrt{W''(\pm1)}}.
\end{align*}
Thus $\|J'\|_\infty<\infty$ and $|J(Z)|\le C|Z|$. For large $C_0$,
\begin{align*}
 1\le B_L&\le C L^2,\qquad |\nabla_X B_L|\le C,\\
 \mathscr L B_L&=J''(Z)-J'(Z)\mathscr L Z
 =1+O(\delta^{2-a}+\delta^2L)\ge1/2 .
\end{align*}
On the remaining faces the drift bound and $|\nabla_XB_L|\le C$ give
\begin{align*}
 \ess^{c(L^4\pm X_j)/L^2}\mathscr L
     \left(B_L\ess^{-c(L^4\pm X_j)/L^2}\right)
 &\ge\mathscr L B_L-\frac{2c}{L^2}|\partial_{X_j}B_L|
              -\left(\frac{Cc}{L^2}+\frac{c^2}{L^4}\right)B_L\\
 &\ge\tfrac12-C'(c+c^2)\ge0,\\
 \ess^{c(\tau+L^8)/L^2}\mathscr L
      \left(B_L\ess^{-c(\tau+L^8)/L^2}\right)
 &=\mathscr L B_L-\frac{c}{L^2}B_L\ge\tfrac12-Cc\ge0
\end{align*}
for small fixed $c>0$. Each exponential is one on its corresponding
face. By comparison in \eqref{s:eq:res}, on fixed smaller microscopic cylinders,
\begin{align*}
 &\left|D_\delta(u)-|A_{\rm foot}(0,0)|^2F(Z)\right|\\
 &\quad\le C\delta^a+C(\delta^\alpha L^{4\alpha}+\delta^{2-a}+\delta L)B_L\\
 &\qquad+CB_L\left(\ess^{-c(\tau+L^8)/L^2}
      +\sum_{j=1}^n\left(\ess^{-c(L^4+X_j)/L^2}+
                         \ess^{-c(L^4-X_j)/L^2}\right)\right)\\
 &\quad\le C\delta^a+C L^2(\delta^\alpha L^{4\alpha}+\delta^{2-a}+\delta L)
          +C L^2\ess^{-c' L^2}=O_\gamma(\delta^\gamma).
\end{align*}
On nested fixed cylinders, the interior $W^{2,1}_m$ estimate
and parabolic embedding, with $m>n+2$, give
\begin{align*}
 &\left\|\nabla_X\big(D_\delta-|A_{\rm foot}(0,0)|^2F(Z)\big)\right\|_\infty\\
 &\quad\le C\left\|D_\delta-|A_{\rm foot}(0,0)|^2F(Z)\right\|_{W^{2,1}_m}\\
 &\quad\le C'\left(\delta^\gamma+\delta^\alpha L^{4\alpha}
                         +\delta^{2-a}+\delta L\right)\le C_\gamma\delta^\gamma
\end{align*}
by \eqref{s:eq:res} and the drift bound.

On a fixed central band, \eqref{s:eq:tail} and \eqref{s:eq:d2} give
\begin{align*}
 Z&=G^{-1}(u)+O_\beta(\delta^2),\qquad
 |\nabla_Xu|=G'(Z)+O_\beta(\delta^2),\\
 \delta A
 &=\frac{(\Id-N\otimes N)D_X^2u(\Id-N\otimes N)}{|\nabla_Xu|}\\
 &=D_X^2Z+O_\beta(\delta^2)
 =\delta A_{\rm foot}+O_\beta(\delta^2).
\end{align*}
At the microscopic origin,
\begin{align*}
 \partial_N^X D_\delta
 &=|A_{\rm foot}(0,0)|^2 F'(Z)\nabla_X Z\cdot N+O_{\gamma,\beta}(\delta^\gamma)
 =-2|A|^2ZG'(Z)^2+O_{\gamma,\beta}(\delta^\gamma),\\
 V-H&=\frac{W'(u)-D_X^2u(N,N)}{\delta|\nabla_X u|}
 =\frac{\delta\,\partial_N^X D_\delta}{2|\nabla_X u|^2}\\
 &=-\delta G^{-1}(u)|A|^2+O_{\gamma,\beta}(\delta^{1+\gamma}),\\
 D_\delta&=|A|^2 F(G^{-1}(u))+O_{\gamma,\beta}(\delta^\gamma).
\end{align*}
This calculation applies on every scale on which the defect is
bounded and the graph is isolated.

\subsection{Selection of the defect scale}\label{s:sec:selection}
\begin{proof}[Proof of Theorem~\ref{s:th:single}]
Consider centers $(x_i,t_i)$ tending to an interior point
$(x_*,t_*)$. We claim that for any $h_i\downarrow0$,
\begin{equation}\label{s:eq:small}
 \limsup_i\sigma^{-1}\int\Gamma_{x_i,t_i+h_i^2}(x,t_i)e_{\eps_i}(x,t_i)\dd x\le1 .
\end{equation}
Choose a spatial cutoff $0\le\chi\le1$ supported in the given box,
equal to one near $x_*$, and $\psi\ge0$ smooth of integral one on
$[1,2]$, supported in its interior. By \eqref{s:eq:convex}, the
Gaussian tail bound and space-time convergence, for small fixed $\ell>0$,
\begin{align*}
 &\limsup_i\frac1\sigma\int\Gamma_{x_i,t_i+h_i^2}(x,t_i)e_{\eps_i}(x,t_i)\dd x\\
 &\le\limsup_i\frac1\sigma\int_1^2\psi(s)\int
      \big(\Gamma_{x_i,t_i+h_i^2}e_{\eps_i}\big)(x,t_*-s\ell^2)\dd x\dd s\\
 &\le\int_1^2\psi(s)\int_{M_{t_*-s\ell^2}}\chi(x)
         \Gamma_{x_*,t_*}(x,t_*-s\ell^2)\dsig\dd s+o_\ell(1).
\end{align*}
Off the support the local integral vanishes for small $\ell$. On the
support use a graph over the tangent plane at $(x_*,t_*)$. At
time $t_*-v\ell^2$ the height and slope on each fixed disk after
division of lengths by $\ell$ are $O(\ell)$, uniformly in $v$. By the
area and tail bounds,
\begin{equation*}
 \lim_{\ell\downarrow0}\int_{M_{t_*-v\ell^2}}\chi\,\Gamma_{x_*,t_*}\dsig
     =(4\pi v)^{-k/2}\int_{\R^k}\ess^{-|y|^2/(4v)}\dd y=1 .
\end{equation*}
This proves \eqref{s:eq:small} uniformly on compact interior sets.
Suppose the defect is unbounded on some compact interior set. After
extraction choose an interior box $Q$ around an accumulation point of
the sequence with diverging defect. Use parabolic distance to
$\partial Q$, including both time faces. At a maximizer $(x_i,t_i)$,
\begin{align*}
 r_i^{-2}&=D_{\eps_i}(u_i)(x_i,t_i),\\
 \frac{\dist((x_i,t_i),\partial Q)^2}{r_i^2}
 &=\max_{(x,t)\in Q}\dist((x,t),\partial Q)^2D_{\eps_i}(u_i)(x,t)
     \longrightarrow\infty .
\end{align*}
Hence $r_i\to0$. For $(x,t)=(x_i+r_i y,t_i+r_i^2\tau)$ on any fixed
bounded set of $(y,\tau)$ and all large $i$,
\begin{align*}
 r_i^2D_{\eps_i}(u_i)(x,t)
 &\le\frac{\dist((x_i,t_i),\partial Q)^2}{\dist((x,t),\partial Q)^2}\le4,\\
 1&=r_i^2D_{\eps_i}(u_i)(x_i,t_i)
 \le r_i^2\eps_i^{-2}\max_{[-1,1]}S^2 .
\end{align*}
Writing $u_i$ again for the dilated solutions, on exhausting boxes
\begin{equation}\label{s:eq:pick}
  D_{\delta_i}(u_i)(0,0)=1,\qquad D_{\delta_i}(u_i)\le4,\qquad
  \delta_i=\eps_i/r_i\le\max S .
\end{equation}
At each fixed pole $(a,b)$ and time $\tau<b$ in the new coordinates,
the original Gaussian scale is $r_i\sqrt{b-\tau}\to0$. Thus
\begin{align*}
 \frac1\sigma\int\Gamma_{a,b}(y,\tau)e_{\delta_i}(u_i)(y,\tau)\dd y
 &=\frac1\sigma\int
     \Gamma_{x_i+r_i a,t_i+r_i^2 b}(x,t_i+r_i^2\tau)
     e_{\eps_i}(x,t_i+r_i^2\tau)\dd x\\
 &\le1+o(1)
\end{align*}
by \eqref{s:eq:small}. If $\delta_i\to\delta>0$ along a subsequence,
interior compactness and Fatou's lemma give an entire limit $u$ with
\begin{equation*}
 \E(u)\le1,\qquad
 D_1(u^\delta)(0,0)=\delta^2 D_\delta(u)(0,0)=\delta^2>0,
\end{equation*}
contrary to Theorem~\ref{s:th:onerigid}.

Suppose now $\delta_i\downarrow0$. Apply Proposition~\ref{s:prop:graphs}
using \eqref{s:eq:pick}. For $\phi\ge0$ supported in a graph box,
coarea on the disjoint branches gives at each time
\begin{align*}
 \liminf_i\int\phi e_{\delta_i}(u_i)\dd x
 &\ge\liminf_i\int_{-\beta}^{\beta}S(s)
                       \int_{\{u_i=s\}}\phi\dsig\dd s\\
 &\ge\left(\int_{-\beta}^{\beta}S(s)\dd s\right)
                     \sum_{\mathrm{branches}}\int_{\mathrm{graph}}\phi\dsig\\
 &\xrightarrow[\beta\uparrow1]{}\sigma
                     \sum_{\mathrm{branches}}\int_{\mathrm{graph}}\phi\dsig .
\end{align*}
If two limiting graphs met at $(a,b)$, their tangent planes would give
\begin{equation*}
 1\ge\limsup_{h\downarrow0}\liminf_i\frac1\sigma\int
      \Gamma_{a,b+h^2}(x,b)e_{\delta_i}(u_i)(x,b)\dd x
 \ge 2(4\pi)^{-k/2}\int_{\R^k}\ess^{-|y|^2/4}\dd y=2
\end{equation*}
by \eqref{s:eq:small} at each fixed $h$ in the dilated coordinates.

Thus each limiting graph is isolated locally. In its tube, with
$Z=d/\delta_i$, \eqref{s:eq:tail} gives
\begin{align*}
 \delta_i e_{\delta_i}(u_i)
 &=\tfrac12|\nabla_Xu_i|^2+W(u_i)
   =G'(Z)^2+O(\delta_i^2G'(Z)+\delta_i^4),\\
 \dd x&=\delta_i\prod_{a=1}^k(1+\delta_i Z\kappa_a)
                            \dd Z\,d\HH^k(x_{\rm foot}),\\
 \int_{\{\lvert Z\rvert>B\}\cap\mathrm{tube}}e_{\delta_i}(u_i)\dd x
 &\le C\int_{|s|>B}\ess^{-c|s|}\dd s+C\delta_i^3,\\
 \lim_i\int\phi e_{\delta_i}(u_i)\dd x
 &=\int_{\R}G'(s)^2\dd s\int_{\mathrm{graph}}\phi\dsig
   =\sigma\int_{\mathrm{graph}}\phi\dsig .
\end{align*}
Here absorption applies off the graphs. The bounds hold also along
sequences of times converging in an interior interval.
The limiting graphs therefore form a smooth locally embedded flow,
possibly empty, on all of space-time. Their union is relatively
closed in space-time by construction. The area ratios are
uniformly bounded by the entropy bound. Curvatures and speeds
are uniformly bounded since \eqref{s:eq:pick} holds on exhausting
boxes. At every point $(a,b)$ of this flow the Gaussian mass
tends to one as $t\uparrow b$, while \eqref{s:eq:small} bounds
every earlier mass at this pole by one.
Consequently equality holds in Huisken's formula~\cite{H},
\begin{equation*}
 \frac{d}{dt}\int_{M_t}\Gamma_{a,b}\dsig
 =-\int_{M_t}\Gamma_{a,b}
        \left|\vec H+\frac{(x-a)^\perp}{2(b-t)}\right|^2\dsig
\end{equation*}
where $\dsig$ denotes area on the slice. To verify the formula,
integrate the tangential divergence and differentiate the area integral.
\begin{equation*}
 \int_{M_t}\Gamma_{a,b}
 \left(\frac{k}{2(b-t)}-\frac{|(x-a)^\top|^2}{4(b-t)^2}\right)\dsig
 =-\int_{M_t}\Gamma_{a,b}\frac{(x-a)\cdot\vec H}{2(b-t)}\dsig,
\end{equation*}
\begin{align*}
 \frac d{dt}\int_{M_t}\Gamma_{a,b}\dsig
 &=\int_{M_t}\big(\partial_t\Gamma_{a,b}+\nabla\Gamma_{a,b}\cdot\vec H
      -\Gamma_{a,b}|\vec H|^2\big)\dsig\\
 &=-\int_{M_t}\Gamma_{a,b}\left(
 \frac{|(x-a)^\perp|^2}{4(b-t)^2}
 +\frac{(x-a)\cdot\vec H}{b-t}+|\vec H|^2\right)\dsig .
\end{align*}
One may first
cut off the tests in space. On compact time intervals below $b$,
the area ratios, curvature bounds and Gaussian tails justify
removing the cutoffs.

By \eqref{s:eq:small} and smoothness at $(a,b)$,
\begin{align*}
 1&\ge\int_{M_t}\Gamma_{a,b}\dsig
 \ge\lim_{\tau\uparrow b}\int_{M_\tau}\Gamma_{a,b}\dsig=1,\\
 \left(\frac{d}{dt}\frac{x-a}{\sqrt{b-t}}\right)^\perp
 &=\frac1{\sqrt{b-t}}\left(\vec H+\frac{(x-a)^\perp}{2(b-t)}\right)=0
      \qquad(x\in M_t).
\end{align*}
For each fixed position in the dilated flow the set of times of
membership is open by the graph equation and closed by relative
closedness of the space-time support. Thus
\begin{equation*}
 \frac{M_t-a}{\sqrt{b-t}}=\lim_{\tau\uparrow b}\frac{M_\tau-a}{\sqrt{b-\tau}}
 =T_a M_b,\qquad t<b .
\end{equation*}
Choosing a pole slightly later on each graph gives $A=0$ everywhere
on the limiting flow. At the selected origin \eqref{s:eq:de} and
\eqref{s:eq:tail} therefore give
\begin{equation*}
 1=D_{\delta_i}(u_i)(0,0)\le
 \begin{cases}
  |A|^2 F(G^{-1}(u_i))+C_\gamma\delta_i^\gamma,& |Z|\le C,\\
  C(G'(Z)+\delta_i^2),& |Z|\to\infty\ \text{in the tube},\\
  C\delta_i^{-2}\ess^{-c/\delta_i},&\text{in a box free of graphs}
 \end{cases}
 \longrightarrow0 .
\end{equation*}
In the first line the level curvatures tend to zero by graph
convergence. The last line follows by absorption.
This contradiction proves the defect bound. In the original
coordinates, coarea and space-time convergence give, for each
nonnegative test $\phi$ supported in a graph box,
\begin{equation*}
 \sum_{\mathrm{branches}}\iint_{\mathrm{graph}}\phi\dsig\dd t
 \le\liminf_i\frac1\sigma\iint\phi e_{\eps_i}(u_i)\dd x\dd t
 =\int\int_{M_t}\phi\dsig\dd t .
\end{equation*}
Thus all limiting graphs lie on $M_t$, with multiplicity at most
one. Absorption excludes missing patches. Each smaller box about
the flow therefore contains a single graph at each central level,
and the expansion on an isolated graph applies.
\end{proof}

\subsubsection*{Persistence across a slice of density one}
The hypothesis of Theorem~\ref{s:th:single} gives information
both before and after the time of interest. At moving centers we
need to deduce such control from a single earlier slice. Write $Q_r(a,b)=B_r(a)\times(b-r^2,b+r^2)$.
The next estimate requires only one Gaussian upper bound on a
\emph{past} slice. The limiting interface at the center time and
at later times may still be unknown.

\begin{prop}[A two-sided estimate from one Gaussian]\label{s:prop:twosides}
Fix $W,n$ and $\Lambda<\infty$. There are $\eta\in(0,1/4)$ and
$C<\infty$ such that every entire solution with $\E(u)\le\Lambda$
satisfies
\begin{equation}\label{s:eq:twosidedD}
 \frac1\sigma\int\Gamma_{a,b}(x,b-r^2)e_\eps(x,b-r^2)\dd x\le 1+\eta
 \quad\Longrightarrow\quad
 \sup_{Q_{\eta r}(a,b)} r^2 D_\eps\le C .
\end{equation}
For each sufficiently wide fixed band $|u|\le\beta<1$ there is
also a constant $c>0$ depending on the band and the same data. If
\begin{equation*}
   \frac1\sigma\int\Gamma_{a,b}(x,b-r^2)e_\eps(x,b-r^2)\dd x\le 1+\eta,\qquad
   \eps\le cr,\qquad |u(a,b)|\le\beta ,
\end{equation*}
then for every $|\tau-b|\le c^2r^2$ the level $u(a,b)$ has a
graph patch inside $B_{\eta r}(a)$ at time $\tau$, and
\begin{equation}\label{s:eq:twosidemass}
      \sigma^{-1}\int_{B_{\eta r}(a)}e_\eps(x,\tau)\dd x\ \ge c r^k .
\end{equation}
No lower bound on the mass at a later time is assumed.
\end{prop}

\begin{proof}
By translation and dilation take $(a,b)=(0,0)$ and $r=1$.
Failure of the first assertion would give $\eta_i\downarrow0$ with
\begin{equation*}
 \frac1\sigma\int\Gamma_{0,0}(x,-1)e_{\eps_i}(x,-1)\dd x\le1+\eta_i,\qquad
 \eta_i^{-4}\le\sup_{Q_{\eta_i}}D_{\eps_i}\le\eps_i^{-2}\max S^2 .
\end{equation*}
Thus $\eps_i\to0$. For $(x_i,t_i)\to(0,0)$, even with $t_i>0$,
and $h_i\downarrow0$, monotonicity gives
\begin{align*}
 \frac1\sigma\int\Gamma_{x_i,t_i+h_i^2}(x,t_i)e_{\eps_i}(x,t_i)\dd x
 &\le\frac1\sigma\int\Gamma_{x_i,t_i+h_i^2}(x,-1)e_{\eps_i}(x,-1)\dd x\\
 &\le1+\eta_i+o(1).
\end{align*}
Indeed, the kernels converge uniformly on compact sets and the
tails are uniformly small by the area bounds. At a maximizer in
$Q_{2\eta_i}$, with both time faces included in its boundary,
\begin{align*}
 r_i^{-2}&=D_{\eps_i}(u_i)(x_i,t_i),\\
 \frac{\dist((x_i,t_i),\partial Q_{2\eta_i})^2}{r_i^2}
 &=\max_{Q_{2\eta_i}}\dist(\cdot,\partial Q_{2\eta_i})^2D_{\eps_i}(u_i)
 \ge\eta_i^2\sup_{Q_{\eta_i}}D_{\eps_i}(u_i)
 \ge\eta_i^{-2}\to\infty .
\end{align*}
The centers converge to zero and the dilated boxes exhaust
space-time. Each fixed Gaussian in these units satisfies the
preceding upper bound. The contradiction following
\eqref{s:eq:pick} applies.

For the second assertion take $r=1$ again. Once $\eps$ is small
enough, \eqref{s:eq:twosidedD} gives $\eps|\nabla u|\ge c_\beta$
on a fixed larger band inside $Q_\eta$. Equation
\eqref{s:eq:geom} bounds the curvature and speed on smaller
boxes uniformly in $\eps$. At the marked point of the actual
solution, start the ordinary differential equation
\begin{equation}\label{s:eq:continue}
          \dot x=-u_t\,\nabla u/|\nabla u|^2,\qquad x(b)=a .
\end{equation}
Along the trajectory, while $x(t)$ remains in $Q_{\eta/2}$,
\begin{align*}
 \frac d{dt}u(x(t),t)&=u_t+\nabla u\cdot\dot x
   =u_t-u_t\frac{|\nabla u|^2}{|\nabla u|^2}=0,\\
 |x(t)-a|&\le |t-b|\sup_{Q_{\eta/2}\cap\{u=u(a,b)\}}|V|
 \le C_1 c^2<\eta/4\qquad(|t-b|\le c^2<\eta^2/4).
\end{align*}
The gradient lower bound gives continuation in both time directions.
At each such time the disk construction of
Proposition~\ref{s:prop:graphs} gives a graph of uniform radius
inside $B_{\eta/2}$. As there, the levels in a fixed interval $J$
about $u(a,b)$ project onto a common smaller disk $D'$.
Thus
\begin{align*}
 \frac1\sigma\int_{B_\eta}e_\eps(u)(x,\tau)\dd x
 &\ge\frac1\sigma\int_J S(s)
       \HH^k\big(B_\eta\cap\{u(\cdot,\tau)=s\}\big)\dd s\\
 &\ge\frac{|D'|}\sigma\int_J S(s)\dd s\ge c>0 .
\end{align*}
Decreasing $c$ if necessary and rescaling gives \eqref{s:eq:twosidemass}.
\end{proof}

\begin{remark}
A central point gives a positive lower mass at microscopic scale
and at all earlier scales by monotonicity. To propagate the
transition into the future we use \eqref{s:eq:twosidedD} and the
nonzero gradient in \eqref{s:eq:continue}. This distinction matters
for limits of integral Brakke flows.
\end{remark}
\subsection{Compactness at moving centers and large scales}\label{s:sec:bridge}
When the center moves with the scale, we may have no advance
information about the regularity of the limit. Following Ilmanen
and Tonegawa~\cite{I,T}, we first construct a limiting flow under
our assumptions on $W$. We prove convergence of the measures at
every time and integrality on almost every slice. At a point of
density one, Proposition~\ref{s:prop:twosides} then gives control
both before and after the given time.

\begin{theorem}\label{s:th:bridge}
Let $u_i$ be entire solutions of thickness $\eps_i\downarrow0$ with
$\sup_i\E(u_i)\le\Lambda<\infty$. Along a subsequence the measures
$\mu^i_t=\sigma^{-1}e_{\eps_i}\dd x$ converge for every $t\in\R$
to the slices of a unit-regular integral Brakke flow $(\mu_t)_{t\in\R}$
of entropy at most $\Lambda$. Along the same subsequence,
$\Phi(u_i)\to\one_{E_t}$ in $L^1_\loc$ in space, locally uniformly
in time, and $|D\one_{E_t}|\le\mu_t$ for every $t$. If the
Gaussian supremum of the limiting flow is strictly below two, as
happens when $\Lambda<2$, then $\mu_t=|D\one_{E_t}|$ for almost
every $t$. In particular the flow is cyclic modulo two in this case.

The conclusions of Theorem~\ref{s:th:single} hold wherever the full
space-time support is a smooth flow of multiplicity one without
interior boundary. On compact subsets of its open complement,
$\operatorname{dist}(u_i,\{-1,1\})\to0$ uniformly. In particular,
each such compact set eventually misses any fixed central band.
\end{theorem}

\subsubsection*{Slice limits and energy transport}
For smooth $\phi$ of compact spatial support,
\begin{align}
 \partial_t e_{\eps_i}(u_i)
   &=\diver(\eps_i u_{i,t}\nabla u_i)-\eps_i u_{i,t}^2,\notag\\
 [\mu_t^i(\phi(\cdot,t))]_a^b
   &=\int_a^b\int\partial_t\phi\dd\mu_t^i\dd t
     -\frac1\sigma\int_a^b\int\eps_i u_{i,t}
         \big(\nabla\phi\cdot\nabla u_i+\phi u_{i,t}\big)\dd x\dd t .
     \label{s:eq:energylocal}
\end{align}
With $\phi=\chi^2$, $\chi\in C_c^\infty(\R^n)$, the gradient and
area bounds give
\begin{align*}
 2\eps_i|\chi u_{i,t}\nabla\chi\cdot\nabla u_i|
 &\le\tfrac12\chi^2\eps_i u_{i,t}^2+2|\nabla\chi|^2 e_{\eps_i}(u_i),\\
 \frac{d}{dt}\mu_t^i(\chi^2)
   +\frac1{2\sigma}\int\chi^2\eps_i u_{i,t}^2\dd x
 &\le 2\int|\nabla\chi|^2\dd\mu_t^i\le C_\chi,\\
 \frac1{2\sigma}\int_a^b\int\chi^2\eps_i u_{i,t}^2\dd x\dd t
 &\le\mu_a^i(\chi^2)+C_\chi(b-a).
\end{align*}
Thus
$t\mapsto\mu_t^i(\chi^2)-C_\chi t$ is nonincreasing. For a countable
determining family of squares, apply Helly's selection theorem
and extract diagonally at the countably many possible times of discontinuity.
Polarization and the area bound extend convergence at every time
to all continuous, compactly supported spatial tests.

The area and entropy bounds pass to $\mu_t$ by exhaustion. By dominated
convergence and local weak compactness, along a further subsequence,
\begin{align*}
 \dd\mu_t^i\dd t&\rightharpoonup\dd\mu_t\dd t=\dd\mu,\qquad
 \frac{\eps_i}{\sigma}u_{i,t}^2\dd x\dd t\rightharpoonup\dd\nu,\\
 \frac{\eps_i}{2\sigma}D_{\eps_i}(u_i)\dd x\dd t
 &=\dd\mu_t^i\dd t-\frac{\eps_i}{\sigma}|\nabla u_i|^2\dd x\dd t
 \rightharpoonup\dd\xi,\qquad 0\le\xi\le\mu .
\end{align*}
For $\psi\ge0$ continuous of compact support and continuous $X$,
\begin{align*}
 \left|\frac1\sigma\iint\psi\eps_i u_{i,t}\nabla u_i\cdot X\dd x\dd t\right|^2
 &\le\left(\iint\psi|X|^2\dd\mu_t^i\dd t\right)
       \left(\frac1\sigma\iint\psi\eps_i u_{i,t}^2\dd x\dd t\right)\\
 &\longrightarrow\left(\int\psi|X|^2\dd\mu\right)\left(\int\psi\dd\nu\right).
\end{align*}
By weak compactness, Riesz representation in $L^2(\psi\mu)$ and
uniqueness on overlapping cutoffs,
\begin{equation}\label{s:eq:brq}
 -\frac{\eps_i}{\sigma}u_{i,t}\nabla u_i\dd x\dd t
       \rightharpoonup \vec H\,\dd\mu,\qquad |\vec H|^2\mu\le\nu .
\end{equation}
On a compact spatial set $K$ and a bounded time interval,
\begin{align*}
 \frac1\sigma\int_t^{t+h}\!\int_K\eps_i|\partial_s u_i||\nabla u_i|\dd x\dd s
 &\le\left(\int_t^{t+h}\mu_s^i(K)\dd s\right)^{1/2}
       \left(\frac1\sigma\int_t^{t+h}\!\int_K\eps_i|\partial_s u_i|^2\dd x\dd s\right)^{1/2}\\
 &\le C_K\sqrt h .
\end{align*}
Thus the flux converges up to both endpoints. For $\phi\ge0$,
lower semicontinuity on $(a,b)$ in \eqref{s:eq:energylocal} gives
\begin{align*}
 [\mu_t(\phi(\cdot,t))]_a^b
 &\le\int_a^b\int(\phi_t+\nabla\phi\cdot\vec H)\dd\mu_t\dd t
                -\int_{\R^n\times(a,b)}\phi\dd\nu\\
 &\le\int_a^b\int\big(\phi_t+\nabla\phi\cdot\vec H-\phi|\vec H|^2\big)
                           \dd\mu_t\dd t .
\end{align*}
We identify $\vec H$ with the mean curvature below.

For $\tau<t$ on the same compact box,
\begin{align*}
 \int_K|\nabla\Phi(u_i(x,t))|\dd x&\le\mu_t^i(K),\qquad
 \int_K W(u_i(x,t))\dd x\le\sigma\eps_i\mu_t^i(K),\\
 \int_K|\Phi(u_i(x,t))-\Phi(u_i(x,\tau))|\dd x
 &\le\frac1\sigma\int_\tau^t\int_K S(u_i(x,s))|u_{i,t}(x,s)|\dd x\dd s\\
 &\le\left(\frac1\sigma\int_\tau^t\int_K\eps_i u_{i,t}(x,s)^2\dd x\dd s\right)^{1/2}
        \left(2\int_\tau^t\mu_{s}^i(K)\dd s\right)^{1/2}\\
 &\le C_K|t-\tau|^{1/2}.
\end{align*}
By $BV$ compactness, diagonal extraction and lower semicontinuity,
\begin{equation*}
 \Phi(u_i)\to\one_{E_t}\quad\text{in }C_{\loc}(\R_t;L^1_{\loc}),
 \qquad |D\one_{E_t}|\le\mu_t\quad(t\in\R).
\end{equation*}

\subsubsection*{Vanishing of the discrepancy by parabolic differentiation}
For every $(x,t)$ in the support of $\mu$, we claim
\begin{equation}\label{s:eq:volpar}
  c r^{k+2}\le\mu(Q_r(x,t))\le C r^{k+2}.
\end{equation}
The upper bound follows by integrating the area ratios in time.
For the lower bound choose a wide central band whose complement
lies in the strictly convex well intervals. Every support point
is approached by points of this band, since well comparison in
a cylinder missing the band gives vanishing mass in its interior.
At each approaching
point $(x_i,t_i)$ use monotonicity with pole $(x_i,t_i+\eps_i^2)$.
By the gradient bound, $W(u_i(\cdot,t_i))\ge c>0$ on
$B_{c\eps_i}(x_i)$. For each fixed $\tau<t$, slice convergence and
the tail bound give
\begin{align*}
 \int\Gamma_{x,t}(\cdot,\tau)\dd\mu_\tau
 &=\lim_i\int\Gamma_{x_i,t_i+\eps_i^2}(\cdot,\tau)\dd\mu_\tau^i\\
 &\ge\liminf_i\frac1\sigma\int_{B_{c\eps_i}(x_i)}
  \Gamma_{x_i,t_i+\eps_i^2}(y,t_i)\frac{W(u_i(y,t_i))}{\eps_i}\dd y\\
 &\ge c'\liminf_i\eps_i^{n-k-1}=c'>0 .
\end{align*}
For large fixed $M$, $h=r/(2M)$ and $h^2/2<t-\tau<h^2$,
\begin{align*}
 c'&\le C h^{-k}\mu_\tau(B_{Mh}(x))+C\Lambda\ess^{-M^2/8},
      \qquad\mu_\tau(B_{Mh}(x))\ge c_1h^k,\\
 \mu(Q_r(x,t))&\ge\int_{t-h^2}^{t-h^2/2}\mu_s(B_{Mh}(x))\dd s
     \ge\tfrac12 c_1h^{k+2}.
\end{align*}
For an individual slice, $\mu_\tau(\chi^2)\ge\mu_t(\chi^2)-C_\chi(t-\tau)>0$
for $\tau<t$ sufficiently close to $t$ whenever $\mu_t(\chi^2)>0$. Thus
$\spt\mu=\overline{\bigcup_t(\spt\mu_t\times\{t\})}$.

At each pole $(x,t)$ use \eqref{s:eq:convex} first on compact subsets
of $\tau<t$, then exhaust this half-space. For fixed $M$,
\begin{align*}
 \int_{\tau<t}\frac{\Gamma_{x,t}(y,\tau)}{t-\tau}\dd\xi(y,\tau)
 &\le\liminf_i\frac1{2\sigma}\int_{\tau<t}
     \frac{\Gamma_{x,t}(y,\tau)\eps_i D_{\eps_i}(u_i)}{t-\tau}\dd y\dd \tau
 \le2\Lambda,\\
 \frac{\xi(B_{Mh}(x)\times(t-h^2,t-h^2/2))}{h^{k+2}}
 &\le C_M\int_{t-h^2<\tau<t}\frac{\Gamma_{x,t}(y,\tau)}{t-\tau}\dd\xi(y,\tau)
 \xrightarrow[h\downarrow0]{}0 .
\end{align*}
By \eqref{s:eq:volpar}, $\mu$ is doubling in the parabolic metric.
At each Lebesgue point of $d\xi/d\mu$ on its support, for $M$ large,
\begin{align*}
 0\le c\,\frac{d\xi}{d\mu}(x,t)
 &\le\frac{\xi(B_{Mh}(x)\times(t-h^2,t-h^2/2))}{h^{k+2}}\\
 &\quad+\frac1{h^{k+2}}\int_{Q_{2Mh}(x,t)}
   \left|\frac{d\xi}{d\mu}(y,\tau)-\frac{d\xi}{d\mu}(x,t)\right|\dd\mu(y,\tau)
 \longrightarrow0 .
\end{align*}
Since $0\le\xi\le\mu$, this proves $\xi=0$.

\subsubsection*{Rectifiability and integrality for almost every time}
We first bound the dissipation near $\mu$-almost every point.
For such a point $(x,t)$, we claim
$\nu(\overline Q_r(x,t))\le C(x,t)r^{k+2}$ for all small $r$.
Fix a compact set $K$ and consider its points at which
$\nu(\overline Q_r)>M r^{k+2}$ for arbitrarily small $r$.
Use the open boxes $Q_{2r}$, so the lower bound still holds
even if $\nu$ charges $\partial Q_r$. A disjoint
subfamily $Q_{2r_j}$ has fivefold enlargements covering the
points in question. By \eqref{s:eq:volpar} the $\mu$-mass of
these points is at most
\begin{equation*}
 C\sum_j r_j^{k+2}\le(C/M)\sum_j\nu(Q_{2r_j})
       \le (C/M)\nu(K'),
\end{equation*}
where $K'$ is a fixed compact neighborhood of $K$. Let $M$
tend to infinity and exhaust space-time.

Fix such a point $(x,t)$ and take $M$ as in the Gaussian lower
bound. Choose $0\le\chi\le1$ equal to one on $B_{Mh}(x)$,
supported in $B_{2Mh}(x)$ with $|\nabla\chi|\le C/h$.
For $t-h^2<\tau<t-h^2/2$, \eqref{s:eq:energylocal} gives
\begin{align*}
 |\mu_t(\chi)-\mu_\tau(\chi)|
 &\le \limsup_i\frac1\sigma\int_\tau^t\int_{B_{2Mh}(x)}\eps_i
 \left(|\partial_{t'}u_i|^2+\frac C h|\partial_{t'}u_i||\nabla u_i|\right)\dd y\dd t'\\
 &\le \nu(\overline Q_{3Mh})
    +\frac C h\sqrt{\nu(\overline Q_{3Mh})\,\mu(\overline Q_{3Mh})}
    = O_{x,t}(h^{k+1}),\\
 \mu_t(B_{2Mh}(x))&\ge\mu_\tau(B_{Mh}(x))-C(x,t)h^{k+1}\ge c h^k .
\end{align*}
The use of closed boxes in the upper bound includes possible
endpoint atoms of $\nu$.

Identify $k$-planes with their orthogonal projections. For each
$u_i$ use $N=\nabla u_i/|\nabla u_i|$ where the gradient is nonzero
and any fixed unit vector elsewhere. A subsequence of the lifted
measures converges to a family of varifolds $V_t$ with
$\|V_t\|=\mu_t$ for almost every $t$. For compactly supported
continuous $\phi$,
\begin{equation*}
 \lim_i\iint\phi(x,\Id-N\otimes N,t)\dd\mu_t^i(x)\dd t
   =\iint\phi(x,P,t)\dd V_t(x,P)\dd t .
\end{equation*}
For compactly supported $C^1$ fields $X$,
\begin{align*}
 e_{\eps_i}(u_i)(\Id-N\otimes N)
 &=e_{\eps_i}(u_i)\Id-\eps_i\nabla u_i\otimes\nabla u_i
             -\tfrac{\eps_i}2D_{\eps_i}(u_i)N\otimes N,\\
 \int\delta V_s(X(\cdot,s))\dd s
 &=\iint P:\nabla X(x,t)\dd V_t(x,P)\dd t\\
 &=\lim_i\frac1\sigma\iint
    (e_{\eps_i}(u_i)\Id-\eps_i\nabla u_i\otimes\nabla u_i):\nabla X\dd x\dd t\\
 &=\lim_i\frac1\sigma\iint\eps_i u_{i,t}\nabla u_i\cdot X\dd x\dd t
 =-\int\vec H\cdot X\dd\mu
\end{align*}
by $\xi=0$ and \eqref{s:eq:brq}. Using time cutoffs and a countable
dense family of spatial fields on exhausting balls, for almost every $t$,
\begin{align*}
 \delta V_t(X)&=-\int\vec H(x,t)\cdot X(x)\dd\mu_t(x),\\
 |\delta V_t(X)|&\le\|X\|_\infty\mu_t(K)^{1/2}
       \left(\int_K|\vec H|^2\dd\mu_t\right)^{1/2}
        \qquad(\spt X\subset K).
\end{align*}
The positive lower density above holds for $\mu_t$-almost every
point by disintegration. Allard's criterion~\cite{Allard} gives
rectifiability of $V_t$.

To identify $V_t$ from diffuse slices at the same time, extract a
subsequence with summable discrepancy on compact boxes and choose
$c_m>0$ using the dissipation bound. For each $m\ge1$,
\begin{align*}
 &\sum_i\int_{-m}^m\int_{B_m}\eps_i D_{\eps_i}(u_i)\dd x\dd t<\infty,\\
 &\int_\R\liminf_i\sum_{m\ge\max(1,|t|)}
         c_m\int_{B_m}\eps_i u_{i,t}^2\dd x\dd t
 \le\sum_{m=1}^\infty c_m\sup_i
       \int_{-m}^m\int_{B_m}\eps_i u_{i,t}^2\dd x\dd t<\infty .
\end{align*}
Thus for almost every fixed $t$, along a further subsequence depending on $t$,
\begin{align*}
 \eps_i D_{\eps_i}(u_i)(\cdot,t)&\to0\quad\text{in }L^1_{\loc},&
 \frac{\eps_i}{\sigma}u_{i,t}^2\dd x&\rightharpoonup\dd\nu_t^*,\\
 \int\phi(x,\Id-N\otimes N)\dd\mu_t^i(x)
 &\longrightarrow\int\phi(x,P)\dd V_t^*(x,P),&
 \|V_t^*\|&=\mu_t=\|V_t\| .
\end{align*}
For fixed $X\in C_c^1(\R^n;\R^n)$ with $K=\spt X$,
\begin{align*}
 \left|\int(\Id-N\otimes N):\nabla X\dd\mu_t^i
   -\frac1\sigma\int\eps_i u_{i,t}\nabla u_i\cdot X\dd x\right|
 &\le\frac{\|\nabla X\|_\infty}{2\sigma}\int_K\eps_i D_{\eps_i}(u_i)\dd x\to0,\\
 |\delta V_t^*(X)|
 &\le\limsup_i\left(\int |X|^2\dd\mu_t^i\right)^{1/2}
              \left(\frac1\sigma\int_K\eps_i u_{i,t}^2\dd x\right)^{1/2}\\
 &\le\left(\int |X|^2\dd\mu_t\right)^{1/2}\nu_t^*(K)^{1/2}.
\end{align*}
Taking the supremum over fields supported in a fixed compact set
with $|X|\le1$ gives locally bounded first variation. By Allard's
criterion both varifolds are rectifiable. For the approximate
tangent projection $P(x)$ of $\mu_t$,
\begin{equation*}
 \int\phi(x,P)\dd V_t^*(x,P)
 =\int\phi(x,P(x))\dd\mu_t(x)
 =\int\phi(x,P)\dd V_t(x,P).
\end{equation*}

At $\mu_t$-almost every $x$ the tangent varifold is a plane of
constant positive density $d$. Differentiation and the area bound
also give $\nu_t^*(\overline B_r(x))=O_x(r^k)$. Fix such an $x$.
Rescale about $x$ by $1/r$. At fixed $r$ and $R$,
\begin{align*}
 \Delta_y u_i(x+ry,t)-(r/\eps_i)^2 W'(u_i(x+ry,t))
 &=r^2u_{i,t}(x+ry,t),\\
 \int_{B_R}\frac{\eps_i}r|r^2u_{i,t}(x+ry,t)|^2\dd y
 &=r^{2-k}\int_{B_{Rr}(x)}\eps_i u_{i,t}(y,t)^2\dd y\\
 &\le\sigma r^{2-k}\nu_t^*(\overline B_{Rr}(x))+o_i(1)
 =O_{x,R}(r^2)+o_i(1),\\
 \int_{B_R}\frac{\eps_i}r r^2D_{\eps_i}(u_i)(x+ry,t)\dd y
 &=r^{-k}\int_{B_{Rr}(x)}\eps_i D_{\eps_i}(u_i)(y,t)\dd y\to0.
\end{align*}
Choose indices diagonally on expanding balls with $\eps_i/r\to0$.
This gives \eqref{s:eq:slicef} and the scale-invariant bounds
\eqref{s:eq:sliceb}. The energy and stress converge to $\sigma d$
times plane measure and its tangential projection, respectively.

In particular, \eqref{s:eq:fibercount} applies on the rescaled
slices. Thus
\begin{equation*}
 \dist(d,\{0,1,\ldots\})
 =\lim_{b\downarrow0}\dist\left(
    \frac{\sigma d}{\int_{-1+b}^{1-b}S(s)\dd s},\{0,1,\ldots\}\right)
 \le\lim_{b\downarrow0}\frac{Cb}{|D'|\int_{-1+b}^{1-b}S(s)\dd s}=0 .
\end{equation*}
Thus $d\in\NN$ at $\mu_t$-almost every point, proving integrality.

For normality, as in Brakke's perpendicularity theorem~\cite{Brakke},
let $P$ be the approximate tangent projection of $\mu_t$.
By varifold convergence and $\xi=0$, for $\psi\ge0$ continuous
of compact support and continuous $X$,
\begin{align*}
 2\int\psi X\cdot\vec H\dd\mu
 &=-\lim_i\frac2\sigma\iint\psi\eps_i u_{i,t}(X\cdot\nabla u_i)\dd x\dd t\\
 &\le\lim_i\frac1\sigma\iint\psi\eps_i\big(u_{i,t}^2+
                      (X\cdot\nabla u_i)^2\big)\dd x\dd t\\
 &=\int\psi\dd\nu+\int\psi|(\Id-P)X|^2\dd\mu .
\end{align*}
By density in $L^2(\psi\mu)$ the choice $X=NP\vec H$ gives
\begin{equation*}
 0\le\int\psi|P\vec H|^2\dd\mu
 \le\frac1{2N}\int\psi\dd\nu\xrightarrow[N\to\infty]{}0,
 \qquad P\vec H=0\quad\mu\text{-a.e.}
\end{equation*}

The same fiber count determines the parity of the multiplicity.
Fix a point $x$ as above where the density is $d$ and
$\dd D\one_{E_t}/\dd\mu_t$ has Lebesgue value $v$.
For any compactly supported smooth vector field $X$ with
$\spt X\subset B_R$, differentiation and the area bound give
\begin{align*}
 &\left|r^{-k}\int X((y-x)/r)\cdot
      \left(\frac{dD\one_{E_t}}{d\mu_t}(y)-v\right)\dd\mu_t(y)\right|\\
 &\qquad\le\frac{\|X\|_\infty}{r^k}\int_{B_{Rr}(x)}
      \left|\frac{dD\one_{E_t}}{d\mu_t}-v\right|\dd\mu_t\longrightarrow0 .
\end{align*}
By local $BV$ compactness the rescaled phases have a binary
$L^1_\loc$ limit. Rotating the tangent plane to $\{z=0\}$,
\begin{align*}
 D_y[\one_{E_t}(x+ry)]&\rightharpoonup d v\,\HH^k\lfloor\{z=0\},\\
 \one_{E_t}(x+ry)&\longrightarrow a_+\one_{\{z>0\}}+a_-\one_{\{z<0\}},
      \qquad a_\pm\in\{0,1\},\\
 d v&=(a_+-a_-)e_n,\qquad d|v|=|a_+-a_-| .
\end{align*}
With $r$ fixed, phase convergence on the chosen time slice gives
\begin{equation*}
 \int_{B_R}|\Phi(u_i(x+ry,t))-\one_{E_t}(x+ry)|\dd y
 =r^{-n}\int_{B_{Rr}(x)}|\Phi(u_i(y,t))-\one_{E_t}(y)|\dd y\to0 .
\end{equation*}
Include these limits in the diagonal choice of indices.
By \eqref{s:eq:fiberparity},
\begin{equation*}
 d\equiv |a_+-a_-|=d|v|\pmod 2 .
\end{equation*}
If the Gaussian supremum of the limiting flow is strictly below two,
then by tangent convergence and the Gaussian tails,
\begin{align*}
 1\le d&=\lim_{r\downarrow0}\int\Gamma_{x,t+r^2}(\cdot,t)\dd\mu_t<2,\\
 d=1&\quad\Longrightarrow\quad
 \frac{d|D\one_{E_t}|}{d\mu_t}(x)=|v|=|a_+-a_-|=1 .
\end{align*}
Hence $|D\one_{E_t}|=\mu_t$ for almost every $t$. The associated
local mod-two chain is the boundary of the phase and has zero boundary.

\subsubsection*{Unit regularity at every time}
Following Bamler and Lai~\cite{ODI}, we take the support of
the flow to be the closure in space-time of the union of its
slice supports. At a regular point, the measures agree with area on a
smooth properly embedded patch at \emph{every} time in a neighborhood.
If the backward Gaussian density at $(a,b)$ is positive, the
Gaussian tail bound puts $(a,b)$ in this support even when
we do not know whether $a\in\spt\mu_b$. Write
\begin{equation*}
    \Theta(a,b;r)=\int\Gamma_{a,b}(x,b-r^2)\dd\mu_{b-r^2}(x),
    \qquad \Theta(a,b)=\lim_{r\downarrow0}\Theta(a,b;r).
\end{equation*}
Passing the monotonicity inequality to the limit on each pair
of fixed slices gives monotonicity and existence of this limit.

If $\Theta(a,b)=1$, choose $r>0$ as in Proposition~\ref{s:prop:twosides}.
Slice convergence and the Gaussian tail bound give
\begin{align*}
 \frac1\sigma\int\Gamma_{a,b}(x,b-r^2)e_{\eps_i}(u_i)(x,b-r^2)\dd x
 &\longrightarrow\Theta(a,b;r)<1+\eta/2,\\
 \sup_{Q_{\eta r}(a,b)}D_{\eps_i}(u_i)&\le C/r^2\qquad(i\gg1).
\end{align*}

For $M$ large and $h$ small,
\begin{align*}
 1\le\Theta(a,b;h)
 &\le (4\pi h^2)^{-k/2}\mu_{b-h^2}(B_{Mh}(a))
           +C\Lambda\ess^{-M^2/8},\\
 \liminf_i\mu^i_{b-h^2}(B_{Mh}(a))
 &\ge\mu_{b-h^2}(B_{Mh}(a))\ge ch^k .
\end{align*}
If $B_{2Mh}(a)\times(b-2h^2,b-h^2]$ missed a fixed sufficiently
wide band along a subsequence, well comparison would give
\begin{equation*}
 \mu^i_{b-h^2}(B_{Mh}(a))\le C_M h^n\eps_i^{-1}
                       \ess^{-ch/\eps_i}\longrightarrow0 .
\end{equation*}
A diagonal choice as $h\downarrow0$ therefore gives central points
approaching $(a,b)$ from earlier times.

For central points $(x_i,t_i)\to(a,b)$, $t_i<b$, start the path
in \eqref{s:eq:continue} at $x_i(t_i)=x_i$. On the smaller box
the speed is at most $C/r$ for a time of order $r^2$, so
\begin{equation*}
 |x_i(b)-a|\le|x_i-a|+\int_{t_i}^b|\dot x_i(s)|\dd s
 \le|x_i-a|+C(b-t_i)/r\to0 .
\end{equation*}
Proposition~\ref{s:prop:graphs} gives at least one limiting
graph through $(a,b)$. By coarea and smooth convergence to the
tangent plane on each branch, two such graphs would give
\begin{equation*}
 1=\Theta(a,b)=\lim_{h\downarrow0}
       \int\Gamma_{a,b}(x,b-h^2)\dd\mu_{b-h^2}(x)
 \ge 2(4\pi)^{-k/2}\int_{\R^k}\ess^{-|y|^2/4}\dd y=2 .
\end{equation*}

The finite graph representation therefore isolates a single
graph on a smaller two-sided box. The profile estimate
\eqref{s:eq:tail} and absorption identify the measure with its
area on every slice, including $b$. This proves unit regularity
without any continuity assumption on $\mu_t$ at $b$. On smooth
and empty open sets the remaining conclusions follow from
Theorem~\ref{s:th:single}, completing the proof of
Theorem~\ref{s:th:bridge}.

\section{The cylindrical axis and the leading modes}\label{n:sec:neck-setup}

The blow-down hypothesis specifies the axis along one sequence.
On a bounded segment, the transition is a graph over the limiting
cylinder. To compare axes on successive scales we use moments
of the full energy measure, including the energy outside the
graph region.

\subsection{Similarity coordinates and the two alternatives}
Return to $n\ge3$ and write $x=(x',Z)\in\R^k\times\R$,
$r=|x'|$ and $\theta=x'/r$ for $r>0$. Recall that
$R=\sqrt{2(k-1)}$. The shrinking cylinder is
$C_t=\Sph^{k-1}(R\sqrt{-t})\times\R$, $t<0$. With the
centering of Section~\ref{sec:main}, denote the second moment of the
profile energy by
\begin{equation*}
 \nu_2=\sigma^{-1}\int_\R s^2 G'(s)^2\dd s .
\end{equation*}
Unless otherwise indicated, the cylindrical analysis assumes
\eqref{eq:mainAC} and \eqref{eq:mainhyp}. By
Subsection~\ref{s:sec:plane} we have
\begin{equation}\label{n:eq:neck-ac}
 |\nabla u|^2\leq 2W(u).
\end{equation}
Once we have identified the exterior phase, we take it to be $+1$.
If necessary we replace $(u,W)$ by $(-u,W(-\,\cdot\,))$. The
centered profile then becomes $-G(-\xi)$ and the centered level
becomes $-G(0)$. This change preserves $\sigma$, $\nu_2$, the
energy and the stress. It is also available locally before the
exterior phase has been fixed.

At a pole $(x_0,t_0)$ we use $u$ in both coordinate systems,
as in Subsection~\ref{s:sec:gcompact}. At corresponding points
\begin{align*}
 \tau&=-\log(t_0-t),\qquad \eps=\ess^{\tau/2},\qquad
 (x,t)=(x_0+y/\eps,t_0-\eps^{-2}),\\
 e&=\tfrac{\eps}2|\nabla_y u|^2+\eps^{-1}W(u)
   =\eps^{-1}\big(\tfrac12|\nabla_xu|^2+W(u)\big),\\
 \rho(y)&=(4\pi)^{-k/2}\exp(-|y|^2/4),\qquad
 \lambda=\int_{C_{-1}}\rho\dd\HH^k .
\end{align*}
In the similarity variables $y=(r\theta,z)$, $\nabla$ and
$\nabla'$ in the moment identities act on $y$ and $y'$.
The derivatives $u_t,u_Z,u_r=\theta\cdot\nabla_{x'}u$ are
physical derivatives. In particular,
\begin{equation*}
 \partial_r[u(x_0+(r\theta,z)/\eps,t_0-\eps^{-2})]=\eps^{-1}u_r,
 \qquad u_z=\eps^{-1}u_Z .
\end{equation*}
Write
\begin{equation*}
 \av f=\frac1{\sigma\lambda}\int_{\R^n}\rho f\dd y,\qquad
 \dd\gamma=\frac{\dd\theta}{|\Sph^{k-1}|}\dd\gamma_1(z).
\end{equation*}
The brackets denote a weighted integral over the ambient space.
The probability measure $\gamma$ on $C_{-1}$ is the product of
uniform angular measure and the axial Gaussian of
Section~\ref{sec:main}. Given $\tau_i\to-\infty$ and poles $(x_i,t_i)$,
the ordinary parabolic rescaling acts on the solution and energy by
\begin{equation}\label{n:eq:neck-ordinary}
 \begin{aligned}
 \eps_i&=\exp(\tau_i/2),\qquad
 (x,{\hat t})=(x_i+y/\eps_i,t_i+t/\eps_i^2),\\
 e_{\eps_i}\big(u(x_i+\cdot/\eps_i,t_i+t/\eps_i^2)\big)(y)
 &=\eps_i^{-1}\left(\tfrac12|\nabla_x u|^2+W(u)\right)(x,{\hat t}).
 \end{aligned}
\end{equation}
\begin{lemma}[Entropy and cylindrical subsequences]\label{n:in:neck-limits}
Under \eqref{eq:mainAC} and \eqref{eq:mainhyp} we have
$\cF=\av e\leq1$ at every pole and every similarity time.
At the zero pole $(x_i,t_i)=(0,0)$, each sequence
$\tau_i\to-\infty$ has a subsequence along which the ordinary
rescalings converge to a centered round cylinder of multiplicity
one with a one-dimensional axis. The axis may depend on the
subsequence. More precisely, in suitable rotated coordinates,
\begin{equation*}
 \eps_i^{-1}\left(\tfrac12|\nabla_x u|^2+W(u)\right)
    (y/\eps_i,t/\eps_i^2)\dd y\dd t
 \ \rightharpoonup\ \sigma\,\HH^k\lfloor C_t\dd t
 \quad\text{locally on }\R^n\times(-\infty,0).
\end{equation*}
\end{lemma}

\begin{proof}[Proof of the entropy bound]
By Proposition~\ref{s:prop:tailfree} and \eqref{eq:mainhyp},
\begin{align*}
 \lambda\cF
 &=\frac{1}{\sigma}\int_{\R^n}\rho(y)
       \left(\tfrac{\eps}2|\nabla_y u|^2+\tfrac{W(u)}{\eps}\right)\dd y\\
 &=\frac{1}{\sigma}\int_{\R^n}\Gamma_{x_0,t_0}(x,t)
       \left(\tfrac12|\nabla_x u|^2+W(u)\right)(x,t)\dd x
 \leq \E(u)=\lambda .
\end{align*}
\end{proof}

We defer the second assertion, on cylindrical subsequences, to
Proposition~\ref{n:prop:neck-one}. The following local estimates
use only finite entropy and the local convergence specified below.

\begin{corollary}[Estimates near a smooth limit of multiplicity one]\label{n:in:neck-local}
Let $u$ satisfy \eqref{eq:mainAC} with $\E(u)<\infty$.
Consider any sequence \eqref{n:eq:neck-ordinary} with $\eps_i\to0$,
allowing the poles to move. Suppose that on an open set
$\sigma^{-1}\eps_i^{-1}(\tfrac12|\nabla_x u|^2+W(u))(x,{\hat t})\dd y\dd t$
converges locally weakly
to the space-time area measure of a flow as in
Theorem~\ref{s:th:single}. Thus the full support is locally empty
or a relatively closed smooth embedded mean curvature flow of
multiplicity one without interior boundary. The following statements
hold on compact interior subsets.
\begin{enumerate}[label=(\roman*)]
\item In each smaller graph box the levels in any fixed compact band
in $(-1,1)$ form a single ordered family of graphs. They converge
in $C^{2,1}$ with uniform parabolic $C^{2+\alpha,1+\alpha/2}$
bounds for some $\alpha>0$. On compact subsets of the open
complement of the support, the distance of $u(x,{\hat t})$ to $\{-1,1\}$
tends uniformly to zero. On a connected two-sided graph patch,
the normal towards increasing $u$ points to the $+1$ side for
that index. The labels of the two sides in ambient coordinates
may become fixed only after passage to a subsequence.
\item On the $G(0)$-graph the speed and mean curvature defined in
Section~\ref{s:sec:setup} satisfy $|V-H|\leq C\eps_i$. The normalized
defect $\eps_i^{-2}(2W(u)-|\nabla_x u|^2)(x,{\hat t})$ is locally bounded.
\item In a fixed small tube about the $G(0)$-graph, let $d$ be
its signed spatial distance, positive on the side of larger values.
Then
\begin{equation}\label{n:eq:neck-profile}
 |u(x,{\hat t})-G(d/\eps_i)|+|\nabla_x u(x,{\hat t})-G'(d/\eps_i)\nabla_y d|\leq C\eps_i^2.
\end{equation}
\end{enumerate}
The constants are local and uniform along the given sequence.
No rate of geometric convergence is required.
\end{corollary}

\begin{proof}
Under \eqref{n:eq:neck-ordinary},
\begin{align*}
 \nabla_y u(x,{\hat t})&=\eps_i^{-1}\nabla_x u(x,{\hat t}),&
 (\partial_t-\Delta_y)u(x,{\hat t})&=-\eps_i^{-2}W'(u(x,{\hat t})),\\
 \E\big(u(x_i+\cdot/\eps_i,t_i+\cdot/\eps_i^2)\big)&=\E(u),&
 D_{\eps_i}&=\eps_i^{-2}(2W(u)-|\nabla_x u|^2)(x,{\hat t}).
\end{align*}
Theorem~\ref{s:th:single} gives (i)--(ii), with a consistent
orientation on each connected patch since $|\nabla_x u|>0$
throughout the band. Estimate \eqref{s:eq:tail} gives (iii).
\end{proof}

Until Proposition~\ref{n:prop:neck-one}, we carry out the global
mode analysis assuming the second assertion of
Lemma~\ref{n:in:neck-limits}. To prove that assertion, we use
only the local estimates, identities in a fixed frame and the
construction of \eqref{n:eq:neck-gauge} on a single slice.
Different sequences may still give different axes at that stage.
Only then do we apply the mode analysis to obtain a common line
in Corollary~\ref{n:cor:neck-unique}. The alternatives have geometric
precedents in~\cite{CHHW,BL,ODI}. Here we compute the coefficients
for the diffuse equation.

\begin{theorem}[Cylindrical alternative]\label{n:th:neck-main}
Suppose \eqref{eq:mainAC} and \eqref{eq:mainhyp} hold.
Then $\cF\leq1$ at every pole and the limiting unoriented axis is
unique. Choose the exterior phase $+1$ as in Section~\ref{sec:main}.
Use the limiting line as the last coordinate axis. After a fixed
transverse translation, write the $G(0)$-level at the zero pole
as $r=R+h(\theta,z,\tau)$ on each compact subset of the cylinder
for sufficiently negative $\tau$. Exactly one of the following
alternatives holds as $\tau\to-\infty$. Both expansions hold in
spatial $C^1$ on compact sets.
\begin{enumerate}[label=(\roman*)]
\item On the quadratic branch we have
\begin{equation}\label{n:eq:neck-neutral}
 h(\theta,z,\tau)=\frac{R}{4\tau}(z^2-2)+o(|\tau|^{-1}).
\end{equation}
\item On the fast branch we have
\begin{equation}\label{n:eq:neck-plus}
 h(\theta,z,\tau)=B\eps z+o(\eps)
\end{equation}
for some $B\geq0$ after choosing the orientation of the axis.
If $B=0$, the solution is independent of $Z$ and radial in the
transverse variables. The resulting transverse solution has a
spherical blow-down of multiplicity one and satisfies the global
defect bound $2W(u)-|\nabla u|^2\leq C/|t|$ for $t\ll-1$.
If $B>0$, the solution is a rotationally symmetric translator
\begin{equation*}
 u(x',Z,t)=U(|x'|,Z-ct),\qquad U_Z<0,\qquad c=\frac{R}{2B}.
\end{equation*}
For each $B\geq0$, the potential and the assignment of the wells
determine at most one solution on the fast branch up to Euclidean
motions and time translation.
\end{enumerate}
\end{theorem}

On the fast branch let $\varrho(S)$ denote the physical $G(0)$
radius, where $S=2BZ/R-t$. As $S\to+\infty$ we shall prove that
\begin{equation}\label{n:eq:neck-sharp}
 \varrho(S)=R\sqrt S+
 \frac{1}{\sqrt S}\left(\frac{\nu_2+2B^2}{2R}\log S+\Lambda_0+\frac{B^2}{R}\right)
 +o(S^{-1/2}).
\end{equation}
The time origin determines $\Lambda_0$ in \eqref{n:eq:neck-Lambda}.
In Section~\ref{n:sec:neck-bootstrap} we prove rigidity and derive
the expansion on the fast branch. We construct the corresponding
solutions in Subsection~\ref{sec:realization}.

On the quadratic branch, Theorem~\ref{n:th:neck-oval} gives global
confinement. The compactness theorem (Theorem~\ref{s:th:bridge})
and the estimates in Section~\ref{n:sec:neck-oval} then yield the
pointed limits, time monotonicity and two-sided bounds for the
smallest curvature. This information will allow us to compare any
two solutions on this branch in Section~\ref{d:sec:relative}.

\subsubsection{Area growth, marked points and absorption}\label{n:sub:neck-elem}

On every similarity slice and every ordinary rescaling,
\begin{equation}\label{n:eq:neck-growth}
 \int_{B_b(y)} e
 \leq \ess^{1/4}\int_{\R^n}\exp\!\left(-\frac{|w-y|^2}{4b^2}\right)e(w)\dd w
 \leq \ess^{1/4}(4\pi b^2)^{k/2}\sigma\,\E(u)\leq C b^k
 \qquad (b>0).
\end{equation}
By truncation, local weak convergence therefore extends to tests
of polynomial growth times any strictly decaying Gaussian.
The bounds on $u$ and interior regularity for \eqref{eq:mainAC}
give uniform bounds for $\nabla u$ and $u_t$ on space-time.

At a marked point $|u(x_0,t_0)|\le\beta<1$ take $b>0$ so small
that $\beta+b\|\nabla u\|_\infty\le(1+\beta)/2$. By \eqref{s:eq:convex},
for $t\le t_0$ we have the marked-point lower bound
\begin{align*}
 \int_{\R^n}\Gamma_{x_0,t_0+1}(x,t)
     \left(\tfrac12|\nabla u|^2+W(u)\right)(x,t)\dd x
 &\ge\int_{B_b(x_0)}\Gamma_{x_0,t_0+1}(x,t_0)W(u(x,t_0))\dd x\\
 &\ge(4\pi)^{-k/2}\ess^{-b^2/4}|B_b|\min_{|q|\le(1+\beta)/2}W(q)>0.
\end{align*}
In \eqref{n:eq:neck-ordinary} the pole time lies $\eps_i^2$
after the marked point.

Suppose a backward parabolic ball of ordinary radius
$b\gtrsim\eps_i$ stays in a sufficiently small interval about
a single well $a\in\{-1,1\}$. Then absorption gives
\begin{equation}\label{n:eq:neck-absorb}
 |u(x,{\hat t})-a|+|\nabla_x u(x,{\hat t})|+|\partial_{\hat t} u(x,{\hat t})|
 \leq C\exp(-c b/\eps_i)
\end{equation}
at its center. In rescaled coordinates centered at this point,
$W''\ge\kappa>0$ in the well interval gives
\begin{align*}
 (\partial_t-\Delta_y+\kappa/\eps_i^2)|u(x,{\hat t})-a|
 &=\eps_i^{-2}|u(x,{\hat t})-a|\left(\kappa-\frac{W'(u(x,{\hat t}))}{u(x,{\hat t})-a}\right)\le0,\\
 |u(x,{\hat t})-a|
 &\le 2\ess^{-\kappa(t+b^2)/\eps_i^2}
   +2\sum_{j=1}^n
    \frac{\cosh(\sqrt\kappa\,y_j/\eps_i)}
         {\cosh(\sqrt\kappa\,b/(\sqrt n\,\eps_i))}.
\end{align*}
The comparison holds on $|y_j|\le b/\sqrt n$, $-b^2\le t\le0$.
Microscopic interior estimates give the derivative bounds on
the concentric half cube.
On a smooth isolated sheet we may take $b\asymp |d|$ when
$C\eps_i\leq |d|\ll1$. Indeed, the speed is bounded and the
boundary levels of a sufficiently wide central band lie within
$O(\eps_i)$ of the $G(0)$-graph by \eqref{n:eq:neck-profile}
at bounded microscopic distances. The same absorption gives
uniform exponential decay on compact sets disjoint from the
limiting interface.
\subsection{Weighted height and moments of the diffuse energy}\label{n:sec:neck-mom}

We measure the displacement from the cylinder by a polynomial in
the transverse radius, smooth even on the axis. A Gaussian slightly
broader than the one defining entropy will control the errors
from the ends of the cylinder.

In a fixed frame, \eqref{eq:mainAC} and \eqref{n:eq:neck-ac} give
\begin{align*}
 \eps\nabla_y u&=\nabla_x u,\qquad \eps^2 u_\tau=u_t-\tfrac\eps2 y\cdot\nabla_x u,\\
 u_\tau
 &=\eps^{-2}u_t-\tfrac1{2\eps}y\cdot\nabla_x u
   =\Delta_y u-\tfrac12 y\cdot\nabla_y u-\eps^{-2}W'(u),\\
 e-\eps|\nabla_y u|^2&=\tfrac{\eps}2D_\eps(u)
   =\frac{2W(u)-|\nabla_x u|^2}{2\eps}\ge0,\\
 0\le\TT&=e\Id-\eps\nabla_y u\otimes\nabla_y u
   =e\Id-\eps^{-1}\nabla_x u\otimes\nabla_x u\le e\Id,\\
 \cD&=\eps u_\tau^2+\tfrac{\eps}4D_\eps(u)
   =\eps^{-3}\big(u_t-\tfrac{\eps}2 y\cdot\nabla_x u\big)^2
     +\frac{2W(u)-|\nabla_x u|^2}{4\eps}.
\end{align*}
Since $\eps'=\eps/2$ and $\nabla\rho=-\rho y/2$,
\begin{align*}
 e_\tau&=\eps\nabla u\cdot\nabla u_\tau+\eps^{-1}W'(u)u_\tau
             +\tfrac\eps4|\nabla u|^2-\tfrac1{2\eps}W(u)\\
 &=\rho^{-1}\diver(\rho\eps u_\tau\nabla u)
       -\eps u_\tau\left(\Delta_y u-\tfrac12 y\cdot\nabla_y u-\eps^{-2}W'(u)\right)
       -\tfrac\eps4D_\eps(u),\\
 \rho^{-1}\diver(\rho\TT)&=\left(\eps^{-1}W'(u)-\eps\Delta u\right)\nabla u
                  -\tfrac12\TT y
    =-\eps u_\tau\nabla u-\tfrac12 e y .
\end{align*}
Thus
\begin{equation}\label{n:eq:neck-stress}
 \begin{aligned}
 \rho e_\tau&=\diver(\rho\eps u_\tau\nabla u)-\rho\cD,&
 \cF'&=-\av{\cD},\\
 \rho\eps u_\tau\nabla u&=-\diver(\rho\TT)-\tfrac12\rho e y .
 \end{aligned}
\end{equation}
The physical derivative bounds and Gaussian decay justify all
integrations on bounded time intervals, including those with the
broader weights below.

Define
\begin{align*}
 P&=\tfrac12(r^2-R^2),\qquad
 \omega=e-\eps^{-1}u_r^2=\tfrac\eps2D_\eps(u)+\eps u_z^2+\eps r^{-2}|\nabla_\theta u|^2,\\
 W_a&=\exp(a|y|^2),\qquad J_a=R^{-2}\av{W_a P^2 e},\qquad
 H=J_{a_*}^{1/2},\qquad a_*=\tfrac1{32}.
\end{align*}
The polynomial $P/R$ agrees to first order with $r-R$. Thus $H$
measures the weighted root mean square displacement, including
the width of the transition. Throughout the moment estimates $H$
has this meaning except in the speed error $V-H$.

\begin{lemma}[Changing the Gaussian weight]\label{n:lem:neck-wide}
For a differentiable function $a=a(\tau)\in[0,1/4)$ we have
\begin{align}
 R^2 J_a'={}&\av{W_a\big[(a'-a+4a^2)|y|^2P^2e+P^2(2a\tr \TT-\tfrac\eps4D_\eps(u))\big]}\nonumber\\
 &+\av{W_a\big[2P(Pe-e+\eps|\nabla' u|^2)-2r^2\omega\big]}\nonumber\\
 &-\av{W_a P^2\eps(u_\tau+2a y\cdot\nabla u)^2}.\label{n:eq:neck-wid}
\end{align}
Consequently
\begin{equation}\label{n:eq:neck-coer}
 (H^2)'+c\av{W_{a_*}\big(\omega+|y|^2P^2e+P^2\cD\big)}\leq C H^2.
\end{equation}
For $b(\tau_0)=a_*$ and $b'=b-4b^2$,
\begin{equation}\label{n:eq:neck-broad}
 J_{b(\tau_0+\ell)}(\tau_0+\ell)\leq\ess^{C\ell}H(\tau_0)^2\qquad(\ell>0).
\end{equation}
Thus after any fixed positive delay we can estimate the quadratic
height with a strictly broader Gaussian weight.
\end{lemma}

\begin{proof}
By \eqref{n:eq:neck-stress},
\begin{align*}
 \TT:D^2P-\tfrac12 ey\cdot\nabla P
 &=ke-\eps|\nabla' u|^2-\tfrac12r^2e=e-\eps|\nabla' u|^2-Pe,\\
 \TT(\nabla P,\nabla P)&=r^2(e-\eps^{-1}u_r^2)=r^2\omega,\\
 R^2J_a'&=\av{W_a P^2(a'|y|^2e-\cD)}
       -\av{\eps u_\tau\nabla u\cdot\nabla(W_aP^2)} .
\end{align*}
Integrating the two flux terms by parts gives
\begin{align*}
 -2\av{W_aP\eps u_\tau\nabla u\cdot\nabla P}
 &=2\av{W_a\big[P(Pe-e+\eps|\nabla' u|^2)-r^2\omega\big]}
   -2\av{P\TT(\nabla P,\nabla W_a)},\\
 \av{P^2\eps u_\tau\nabla u\cdot\nabla W_a}
 &=2\av{P\TT(\nabla P,\nabla W_a)}
   +\av{P^2(\TT:D^2W_a-\tfrac12 ey\cdot\nabla W_a)} .
\end{align*}
For the terms with $P^2$ we obtain
\begin{align*}
 &W_a(a'|y|^2e-\cD)+\TT:D^2W_a-\tfrac12 ey\cdot\nabla W_a
              -2\eps u_\tau\nabla u\cdot\nabla W_a\\
 &\quad=W_a\big[(a'-a)|y|^2e-\cD+2a\tr\TT
       +4a^2\TT(y,y)-4a\eps u_\tau\,y\cdot\nabla u\big]\\
 &\quad=W_a\big[(a'-a+4a^2)|y|^2e+2a\tr\TT
       -\tfrac\eps4 D_\eps(u)-\eps(u_\tau+2a y\cdot\nabla u)^2\big].
\end{align*}
This gives \eqref{n:eq:neck-wid}. Since $0\le e-\eps|\nabla' u|^2\le\omega\le e$,
\begin{align*}
 -2P(e-\eps|\nabla' u|^2)-2r^2\omega
 &\le 2(|P|-r^2)\omega
 \le\begin{cases}
 -R^2\omega,& |P|\le R^2/6,\\
 CP^2e-R^2\omega,& |P|>R^2/6,
 \end{cases}\\
 \eps(u_\tau+2a_* y\cdot\nabla u)^2+\tfrac\eps4D_\eps(u)
 &\ge\tfrac12\cD-4a_*^2|y|^2e .
\end{align*}
Now $-a_*+8a_*^2<0$ yields \eqref{n:eq:neck-coer}, while
\begin{equation*}
 b(\tau_0+\ell)=\frac1{4+28\ess^{-\ell}},\quad\tr\TT\le ne
 \quad\Longrightarrow\quad
 (\ess^{-C\tau}J_b)'\le0
 \quad\Longrightarrow\quad
 J_{b(\tau_0+\ell)}(\tau_0+\ell)\le\ess^{C\ell}H(\tau_0)^2 .
\end{equation*}
\end{proof}

\begin{lemma}[Energy gap from a collar]\label{n:lem:neck-gap}
Fix $0<d_0<R/4$ and two sufficiently narrow annuli about
$r=R-d_0$ and $r=R+d_0$ in the slice $z=0$. Suppose that $u$
is within $O(\exp(-c/\eps))$ of opposite wells on the two annuli
and that $H\ge c_0\eps$. Then
\begin{equation}\label{n:eq:neck-cal}
 0\leq1-\cF\leq C J_0+C\exp(-c/\eps)\leq C H^2.
\end{equation}
Consequently, for each fixed $L>0$, if the assumptions hold at the
terminal time $\tau_0+L$, then
\begin{equation}\label{n:eq:neck-block}
 \sup_{[\tau_0,\tau_0+L]} H^2+
 \int_{\tau_0}^{\tau_0+L}\av{\cD+W_{a_*}(\omega+P^2\cD)}\dd s
 \leq C_L H(\tau_0)^2 .
\end{equation}
\end{lemma}

\begin{proof}
Choose the phase locally so that the outer annulus lies near the
upper well. If its values are near $-1$, use $1-\Phi(u)$ in
place of $\Phi(u)$ throughout this proof. This leaves both the
energy and the bound $\sigma|\nabla\Phi(u)|\le e$ unchanged.
Using $R^2=2(k-1)$ we get
\begin{align*}
 \partial_r(r^{k-1}\rho)&=\left(\frac{k-1}r-\frac r2\right)r^{k-1}\rho
                    =-\frac P r r^{k-1}\rho,\\
 \lambda(\cF-1)&\ge\int\rho\,\partial_r\big(\Phi(u)-\mathbf1_{\{r>R\}}\big)\dd y
 =\int\rho\frac Pr\big(\Phi(u)-\mathbf1_{\{r>R\}}\big)\dd y.
\end{align*}
There is no boundary term at $r=0$ since $k\ge2$. In this
calculation $u(r,\theta,z)$ stands for
$u(x_0+(r\theta,z)/\eps,t_0-\eps^{-2})$ at fixed $\tau$.
Choose $r_0$ in the annulus on the same side of $R$ as $r$.

For fixed $\theta,z$ and $(r-R)(r_0-R)>0$,
\begin{align*}
 |\Phi(u(r,\theta,z))-\mathbf1_{\{r>R\}}|
 &\le\left|\int_{r_0}^r|\partial_s\Phi(u(s,\theta,z))|\dd s\right|
 +\left|\int_0^z|\partial_s\Phi(u(r_0,\theta,s))|\dd s\right|
 +C\ess^{-c/\eps}.
\end{align*}
By Fubini, the coefficient of $|\partial_b\Phi(u(b,\theta,z))|$
in the radial integral satisfies
\begin{equation*}
 \begin{cases}
 \displaystyle\int_0^b |P(s)|s^{k-2}\ess^{-s^2/4}\dd s,& b<r_0<R,\\
 \displaystyle\left|\int_b^R |P(s)|s^{k-2}\ess^{-s^2/4}\dd s\right|,&
          b\text{ between }r_0\text{ and }R,\\
 \displaystyle\int_b^\infty |P(s)|s^{k-2}\ess^{-s^2/4}\dd s,& R<r_0<b
 \end{cases}
 \ \le C P(b)^2b^{k-1}\ess^{-b^2/4}.
\end{equation*}
The three integrals are respectively $O(b^{k-1})$ near zero,
$O((b-R)^2)$ near $R$ and $O(b^{k-1}\ess^{-b^2/4})$ at infinity.
For the axial integral,
\begin{align*}
 \int_\R\ess^{-z^2/4}\left|\int_0^z|\partial_s\Phi(u(r_0,\theta,s))|\dd s\right|\dd z
 &=\int_\R|\partial_s\Phi(u(r_0,\theta,s))|
            \int_{|s|}^\infty\ess^{-z^2/4}\dd z\dd s\\
 &\le C\int_\R|\partial_s\Phi(u(r_0,\theta,s))|\ess^{-s^2/4}\dd s .
\end{align*}
Averaging in $r_0$ with $|P(r_0)|\ge c$ gives \eqref{n:eq:neck-cal}
\begin{align*}
 0\le1-\cF
 &\le C\int\rho P^2(|\partial_r\Phi(u)|+|\partial_z\Phi(u)|)\dd y+C\ess^{-c/\eps}\\
 &\le C J_0+C\ess^{-c/\eps}\le CH^2 .
\end{align*}
Integrating \eqref{n:eq:neck-coer}
bounds the supremum and the weighted integral in
\eqref{n:eq:neck-block}. For the remaining term use
\begin{equation*}
 \int_{\tau_0}^{\tau_0+L}\av{\cD}\dd s
 \le1-\cF(\tau_0+L)\le C H(\tau_0+L)^2\le C_L H(\tau_0)^2 .
\end{equation*}
\end{proof}

For the next two paragraphs only, assume the second assertion of
Lemma~\ref{n:in:neck-limits}. At the zero pole the annular condition
then holds on every block of fixed length sufficiently far in the
past, in any frame sufficiently close to that of the cylinder
on the block. This follows from Corollary~\ref{n:in:neck-local}
and \eqref{n:eq:neck-absorb}. The center remains a uniform distance
from the interface, so continuity fixes its phase for all sufficiently
negative times. The local graph description gives the opposite
phase on the exterior.

On each radial line of a fixed central patch, write $R+h$ for
the $G(0)$ radius. By \eqref{n:eq:neck-profile} and radial
transversality, for $1\le|\xi|\le2$,
\begin{align*}
 r&=R+h+\eps\xi,\qquad
 \eps e(r,\theta,z)=\tfrac12|\nabla_x u|^2+W(u)\ge c,\\
 \int P^2e\dd s
 &\ge c\int_{1\le|s|\le2}(h+\eps s)^2\dd s
   =c\left(2h^2+\tfrac{14}3\eps^2\right).
\end{align*}
Thus $H\ge c\eps$. This estimate also holds at moving poles
whenever the same local convergence holds.

\subsubsection{The scalar moments}

We return to an arbitrary fixed frame. The moment identity below
requires no convergence to a cylinder. For a smooth test
$\varphi(\theta,z)$ with derivatives through order two of polynomial
growth, put $\tilde\varphi=\zeta(r)\varphi(\theta,z)$, where
$\zeta$ is smooth, supported in $(R/2,2R)$ and equal to $1$ near $R$. For
axial polynomials we also use the extension independent of $r$.
We specify below which moments use this full extension. The two
choices differ by $O(H^2)$ in the moments, since $|P|$ is bounded
below on the support of $1-\zeta$ and $W_{a_*}$ absorbs any fixed
polynomial. Define
\begin{align*}
 M_\varphi&=R^{-1}\av{P\tilde\varphi e},\qquad
 \Pi=\Id-(\theta,0)\otimes(\theta,0),\\
 \cL&=1+R^{-2}\Delta_{\Sph^{k-1}}+\partial_{zz}-\tfrac z2\partial_z .
\end{align*}
For $N\ge0$, $\|\varphi\|_{2,N}$ denotes the supremum on
$\Sph^{k-1}\times\R$ of the magnitudes of the spatial derivatives
through order two, including $\varphi$, divided by $(1+|z|)^N$.

\begin{lemma}[Moment equations]\label{n:lem:neck-mom}
For every fixed test there is an exact identity
\begin{align}
 R M_\varphi'={}&\av{P e\big(\tilde\varphi+\Pi:D^2\tilde\varphi
                 -\tfrac12 y\cdot\nabla\tilde\varphi\big)-\tilde\varphi(e-\eps|\nabla' u|^2)}
                  \nonumber\\
 &+\av{P(\TT-e\Pi):D^2\tilde\varphi-2P\eps u_\tau\nabla u\cdot\nabla\tilde\varphi
                 -P\tilde\varphi\cD}.\label{n:eq:neck-mom}
\end{align}
On every block satisfying \eqref{n:eq:neck-block},
\begin{equation}\label{n:eq:neck-err}
 \int_{\tau_0}^{\tau_0+L}\sup_{\|\varphi\|_{2,N}\leq1}|M_\varphi'(s)-M_{\cL\varphi}(s)|\dd s
 \leq C_{L,N} H(\tau_0)^2 .
\end{equation}
The same estimate with an extra factor $C\exp(-c A^2)$ holds
for the terms of $M_\varphi'-M_{\cL\varphi}$ integrated over $|y|>A$ in
\eqref{n:eq:neck-mom}. The identity and estimates also hold for
full axial extensions.
\end{lemma}

\begin{proof}
Two applications of \eqref{n:eq:neck-stress} give
\begin{align*}
 R M_\varphi'
 &=-\av{\eps u_\tau\nabla u\cdot\nabla(P\tilde\varphi)+P\tilde\varphi\cD},\\
 -\av{\eps u_\tau\tilde\varphi\,\nabla u\cdot\nabla P}
 &=\av{\tilde\varphi(Pe-e+\eps|\nabla' u|^2)-\TT(\nabla P,\nabla\tilde\varphi)},\\
 -\av{\TT(\nabla P,\nabla\tilde\varphi)}
 &=\av{P\big(\TT:D^2\tilde\varphi-\tfrac12 e y\cdot\nabla\tilde\varphi
             -\eps u_\tau\nabla u\cdot\nabla\tilde\varphi\big)} .
\end{align*}
Substituting gives \eqref{n:eq:neck-mom} and
\begin{equation*}
 R|M_\varphi'-M_{\cL\varphi}|\leq C_N\|\varphi\|_{2,N}
 \av{(1+|y|)^{N+2}\big[P^2e+\omega+|P|\sqrt{e\omega}
 +|P|\sqrt{e\cD}+|P|\cD\big]}.
\end{equation*}
In fact, on the support of $\zeta$,
\begin{align*}
 &\tilde\varphi+\Pi:D^2\tilde\varphi-\tfrac12 y\cdot\nabla\tilde\varphi
       -\widetilde{\cL\varphi}\\
 &\qquad=\left(\tfrac{k-1}{r}-\tfrac r2\right)\zeta'\varphi
    +\zeta(r)(r^{-2}-R^{-2})\Delta_{\Sph^{k-1}}\varphi
 =-\frac Pr\zeta'\varphi-\frac{2P\zeta}{r^2R^2}\Delta_{\Sph^{k-1}}\varphi .
\end{align*}
For full axial extensions the difference vanishes identically.
Consequently,
\begin{align*}
 \big|\tilde\varphi+\Pi:D^2\tilde\varphi-\tfrac12 y\cdot\nabla\tilde\varphi
       -\widetilde{\cL\varphi}\big|
 &\le C_N\|\varphi\|_{2,N}|P|(1+|y|)^{N+2},\\
 |\TT-e\Pi|&\le C(\omega+|u_r||\Pi\nabla u|)\le C\sqrt{e\omega},\\
 |\eps u_\tau\nabla u|&\le\sqrt{e\cD}.
\end{align*}
For example, on $|y|>A$,
\begin{align*}
 &\int_{\tau_0}^{\tau_0+L}\av{\one_{\{|y|>A\}}(1+|y|)^{N+2}
      \left(|P|\sqrt{e\cD}+|P|\cD\right)}\dd s\\
 &\qquad\le C_N\ess^{-cA^2}
 \left(\int_{\tau_0}^{\tau_0+L}\av{W_{a_*}P^2(e+\cD)}\dd s\right)^{1/2}
 \left(\int_{\tau_0}^{\tau_0+L}\av{\cD}\dd s\right)^{1/2}
 \le C_{L,N}\ess^{-cA^2}H(\tau_0)^2
\end{align*}
by \eqref{n:eq:neck-block}. The remaining terms satisfy
$2|P|\sqrt{e\omega}\le P^2e+\omega$, giving \eqref{n:eq:neck-err}.
\end{proof}

We always use full extensions for the following three moments,
\begin{equation*}
 M=M_1,\qquad M_z,\qquad M_Q,\qquad Q(z)=z^2-2 .
\end{equation*}
Since $\cL 1=1$, $\cL z=z/2$ and
$\cL Q=(z^2-2)+2-z^2=0$, \eqref{n:eq:neck-mom} gives
\begin{equation}\label{n:eq:neck-Q}
 R M_Q'=-\av{(z^2-2)(e-\eps|\nabla' u|^2)+2P\eps u_z^2+4zP\eps u_\tau u_z+P Q\cD}.
\end{equation}
For $\varphi=1$ and $a=0$, \eqref{n:eq:neck-mom} and \eqref{n:eq:neck-wid} yield
\begin{align*}
 R(M'-M)&=-\av{e-\eps|\nabla' u|^2+P\cD},\\
 \tfrac12(J_0'-J_0)&=\tfrac12J_0
   -R^{-2}\av{P(e-\eps|\nabla' u|^2)+r^2\omega+\tfrac12P^2\cD}.
\end{align*}
Subtracting and using $r^2=R^2+2P$ gives
\begin{align}
 R\left(\frac{d}{d\tau}-1\right)\left(M-\frac{J_0}{2R}\right)
 ={}&-\tfrac12 J_0+
 \av{\eps r^{-2}|\nabla_\theta u|^2+\tfrac{2P}{R^2}\omega}\nonumber\\
 &+\av{\tfrac P{R^2}(e-\eps|\nabla' u|^2)
 +\left(\tfrac{P^2}{2R^2}-P\right)\cD}.\label{n:eq:neck-mean}
\end{align}
The term $-J_0/2$ includes the variance of the one-dimensional
layer.
\subsection{Choice of axis and quantization of the leading term}\label{n:sec:neck-quant}

The global argument of this subsection assumes that every sequence
of scales has a cylindrical subsequence, the assertion deferred in
Lemma~\ref{n:in:neck-limits}. We first identify the linear evolution
at the scale of the weighted height. We then select a frame in which
the mixed moments $M_{z\theta_i}$ vanish, leaving only the axial
quadratic as a neutral mode.

\subsubsection{Local graph bounds and linear limits}

The local estimates require only the convergence in
Corollary~\ref{n:in:neck-local} to one cylindrical sheet on a
bounded segment over a bounded interval of similarity times.
We take slightly larger segments and intervals, so that the
ordinary graph boxes about both endpoint slices are interior.
Derivative estimates for the normalized heights also require a
positive delay from the initial slice of the block. The estimates
apply after recentering at a physical pole and normalizing the
reference time to $-1$.

\begin{lemma}[Local height estimates]\label{n:lem:neck-local}
Consider a sequence of blocks as above. On each block suppose
that $H,\eps\leq C_0d$, where $d>0$ is constant on the block
and tends to zero along the sequence. On each slice the height
$h=r-R$ of the $G(0)$-graph has local spatial $L^2$ norm at most
$Cd$. After any fixed positive delay,
\begin{equation}\label{n:eq:neck-reg}
 \|h\|_{C^{1+\alpha_0,(1+\alpha_0)/2}}\leq C d
\end{equation}
locally for every fixed $0<\alpha_0<1$. A local bound
$\int P^2e\dd y\leq C_0d^2$ on each slice of a slightly larger
patch suffices in place of the bound on $H$.

Suppose $\ell=\|\nabla_{\theta,z}h\|_\infty=o(1)$ on a slightly
larger graph patch. In a fixed narrow annulus about $R$, the
radial integrals on the smaller patch then satisfy
\begin{align}
 \int \frac{P}{R}e\,\frac{f(s)}{f(R)}\dd s
   &=\sigma\left[h+O\big((|h|+\eps)^2+\ell^2(|h|+\eps)\big)\right],\label{n:eq:neck-rad1}\\
 \int \frac{P^2}{R^2}e\,\frac{f(s)}{f(R)}\dd s
   &=\sigma\left[h^2+\nu_2\eps^2+
       O\big((|h|+\eps)^3+\ell^2(|h|+\eps)^2\big)\right],\label{n:eq:neck-rad2}
\end{align}
where $f(r)=r^{k-1}\exp(-(1/4-a)r^2)$ for any fixed $0\leq a<1/4$.
For $a=0$, the right side of \eqref{n:eq:neck-rad1} admits the
sharper expansion
\begin{equation}\label{n:eq:neck-rad3}
 \sigma\left[h+\frac{h^2+\nu_2\eps^2}{2R}
       +O\big((|h|+\eps)^3+\ell^2(|h|+\eps)\big)\right].
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{n:eq:neck-profile}, on each radial line in the patch
we have $\eps e\ge c$ for $|r-R-h|\le\eps$ and hence
\begin{equation*}
 \int P^2e\dd s\ge\frac c\eps\int_{R+h-\eps}^{R+h+\eps}(s-R)^2\dd s
 =2c(h^2+\eps^2/3).
\end{equation*}

Differentiating the level equation in the physical variables gives
\begin{align*}
 u\left(x_0+\eps^{-1}((R+h)\theta,z),t_0-\eps^{-2}\right)&=G(0),\\
 h_z=-\frac{u_Z}{u_r},\qquad
 \nabla_\theta h&=-(R+h)\frac{\nabla_{x'}u-\theta u_r}{u_r},\\
 h_\tau&=\frac{R+h-zh_z}{2}-\frac{u_t}{\eps u_r},
 \qquad u_r=\theta\cdot\nabla_{x'}u .
\end{align*}
Here the radial derivative is taken about the transverse pole.
On $r=R+h$, Corollary~\ref{n:in:neck-local}(ii) yields
\begin{align*}
 \frac{u_t}{\eps u_r}
 &=|\nabla(r-R-h)|\diver\frac{\nabla(r-R-h)}{|\nabla(r-R-h)|}
          +O(\eps)\\
 &=\frac{k-1}{r}-r^{-2}\Delta_{\Sph^{k-1}}h-h_{zz}
   -\frac{(\theta-r^{-1}\nabla_\theta h,-h_z)
          \cdot\nabla(r^{-2}|\nabla_\theta h|^2+h_z^2)}
          {2(1+r^{-2}|\nabla_\theta h|^2+h_z^2)}+O(\eps).
\end{align*}
The gradient in the numerator is taken before setting $r=R+h$.
Since $R^2=2(k-1)$,
\begin{align*}
 \frac{R+h-zh_z}{2}-\frac{k-1}{R+h}
   &=h-\frac z2h_z-\frac{h^2}{2(R+h)},\\
 h_\tau-\cL h
   &=-\frac{h^2}{2(R+h)}
     +\big((R+h)^{-2}-R^{-2}\big)\Delta_{\Sph^{k-1}}h\\
   &\quad+O\big(|\nabla_{\theta,z}h|^2(1+|\nabla_{\theta,z}^2h|)+\eps\big).
\end{align*}
Linearizing the exact smooth graph operator along the segment
from $0$ to $h$ gives a uniformly parabolic equation on smaller
boxes. The unnormalized $C^{2+\alpha,1+\alpha/2}$ estimates give
uniform H\"older bounds for the coefficients, since the principal
coefficients depend only on position, height and first derivatives.
The changes from ordinary to similarity coordinates on a bounded
time interval are smooth, with spatial dilation factors bounded
above and away from zero.

On nested parabolic boxes $\Omega''\Subset\Omega'\Subset\Omega$,
the interior estimates and Sobolev embedding give
\begin{align*}
 \|h\|_{L^q(\Omega'')}
 &\le C\|h\|_{W^{2,1}_p(\Omega')}
 \le C\big(\|h\|_{L^p(\Omega)}+\sup_\Omega\eps\big),
 \qquad 0\le\frac1p-\frac1q<\frac{2}{k+2}.
\end{align*}
Starting at $p=2$ and iterating up to $p>(k+2)/(1-\alpha_0)$
gives \eqref{n:eq:neck-reg} by parabolic embedding.

For the radial integrals, choose the upper phase on the outside
of the local graph. If necessary, reflect the field and the
potential together for this calculation. This preserves the radius
of the centered level and the first two moments $0,\nu_2$
of $G'(s)^2\dd s/\sigma$.
Let $d_{\rm sign}$ denote signed distance to the graph
and put $\xi=(r-R-h)/\eps$. On the smaller patch,
\begin{equation*}
 |d_{\rm sign}|\le |r-R-h|\le(1+C\ell^2)^{1/2}|d_{\rm sign}|
 \quad\Longrightarrow\quad |d_{\rm sign}/\eps-\xi|\le C\ell^2|\xi| .
\end{equation*}
Here $|\nabla(r-R-h)|^2\le1+C\ell^2$ on the larger
annulus. If the original exterior phase was $-1$, the reflected
profile is $-G(-\xi)$ with derivative $G'(-\xi)$, and $d_{\rm sign}$
is the negative of the original signed distance. In this case
we use $G$ and $G'$ below for the reflected profile and its derivative.
By \eqref{n:eq:neck-profile}, $|W'(G)|\le CG'$ and exponential decay,
\begin{align*}
 \eps e&=\tfrac12|\eps\nabla u|^2+W(u)
 =G'(d_{\rm sign}/\eps)^2+O(\eps^2\ess^{-c|\xi|}+\eps^4)\\
 &=G'(\xi)^2+O\big((\eps^2+\ell^2|\xi|)\ess^{-c|\xi|}+\eps^4\big).
\end{align*}
With $r=R+h+\eps\xi$,
\begin{align*}
 P/R&=h+\eps\xi+(h+\eps\xi)^2/(2R),\\
 \sigma^{-1}\int_\R(h+\eps s)G'(s)^2\dd s&=h,\qquad
 \sigma^{-1}\int_\R(h+\eps s)^2G'(s)^2\dd s=h^2+\nu_2\eps^2,\\
 f'(R)/f(R)&=(k-1)/R-(1/2-2a)R=2aR.
\end{align*}
In particular $f(r)/f(R)=1+O((h+\eps\xi)^2)$ when $a=0$.
For $m=1,2$ the error in replacing $\eps e$ by $(G')^2$ is bounded by
\begin{align*}
 \int_{\text{annulus}} |P|^m\big|\eps e-G'\big((s-R-h)/\eps\big)^2\big|\frac{\dd s}{\eps}
 &\le C\int_\R (|h|+\eps|s|)^m(\eps^2+\ell^2|s|)\ess^{-c|s|}\dd s
      +C\eps^3\\
 &\le C(\eps^2+\ell^2)(|h|+\eps)^m+C\eps^3.
\end{align*}
These estimates yield \eqref{n:eq:neck-rad1}--\eqref{n:eq:neck-rad3}.
The part outside a sufficiently small fixed tube is exponentially
small by \eqref{n:eq:neck-absorb} on a larger compact patch.
\end{proof}

\begin{lemma}[Linear limit after a delay]\label{n:lem:neck-linear}
Fix $L>0$ and let $\tau_i\to-\infty$. On each block
$[\tau_i,\tau_i+L]$ use a fixed frame in which the cylinder
is the local limit on every compact spatial set, with convergence
in slightly larger ordinary boxes at both endpoints.
Put $d_i=H(\tau_i)$ and take a subsequence with
$\eps(\tau_i)/d_i\to\kappa$. After further extraction the
initial graphs divided by $d_i$ converge weakly in $L^2_\loc$
to some $h_0$ with $\|h_0\|_{L^2(\gamma)}\leq1$.
On every compact spatial set and
every closed subinterval of $(0,L]$,
\begin{equation*}
 d_i^{-1} h(\cdot,\tau_i+t)\longrightarrow h_*(t)=\exp(t\cL)h_0
\end{equation*}
in spatial $C^1$, uniformly in $t$. For each test $\varphi$ that
is the product of a spherical harmonic and an axial polynomial,
\begin{equation}\label{n:eq:neck-linear-m}
 M_\varphi(\tau_i+t)/d_i\ \longrightarrow\ \int h_*(t)\varphi\dd\gamma
 \qquad(0\leq t\leq L),
\end{equation}
with $h_*(0)=h_0$. At the terminal time,
\begin{equation}\label{n:eq:neck-linear-h}
 \lim_{i\to\infty}\frac{H(\tau_i+L)^2}{d_i^2}
 =\int \exp(a_*(R^2+z^2))\big(h_*(L)^2+\nu_2\ess^L\kappa^2\big)\dd\gamma .
\end{equation}
\end{lemma}

\begin{proof}
The lower bound $H(\tau_i)\ge c\eps(\tau_i)$,
\eqref{n:eq:neck-block} and Lemma~\ref{n:lem:neck-local}
give local weak compactness at the initial time and local $C^1$
compactness after a delay. At $\tau_i$, on every fixed patch,
$\ell+\|h\|_\infty=o(1)$ and $\|h\|_2+\eps=O(d_i)$. Hence for
$m=1,2$ the errors in \eqref{n:eq:neck-rad1}--\eqref{n:eq:neck-rad2}
satisfy
\begin{align*}
 \int\big((|h|+\eps)^{m+1}+\ell^2(|h|+\eps)^m\big)\dd\gamma
 &\le C(\|h\|_\infty+\eps+\ell^2)(\|h\|_2+\eps)^m=o(d_i^m).
\end{align*}
Since $W_{a_*}\ge1$ and $R^{k-1}\rho(R\theta,z)\dd\theta\dd z
=\lambda\dd\gamma$, weak lower semicontinuity gives
\begin{equation*}
 \int_{|z|\le A}h_0^2\dd\gamma
 \le\liminf_i\int_{|z|\le A}\frac{h(\tau_i)^2}{d_i^2}\dd\gamma
 \le\liminf_i\frac{H(\tau_i)^2}{d_i^2}=1 .
\end{equation*}
Letting $A\to\infty$ gives the initial bound. At positive times
\eqref{n:eq:neck-block} replaces $1$ by a constant depending on $L$.

For such a product test, the contribution from $|y|>A$ to
$|M_\varphi|/d_i$ is bounded by
\begin{equation*}
 \frac{H}{d_i}\,
   \av{\mathbf1_{\{|y|>A\}}W_{a_*}^{-1}\tilde\varphi^2e}^{1/2}
 \le C_\varphi\exp(-c A^2)
\end{equation*}
by \eqref{n:eq:neck-growth} and \eqref{n:eq:neck-block}.
For the terminal second moment choose
$a'=b(\tau_i+L)>a_*$ in \eqref{n:eq:neck-broad}. Then
\begin{align*}
 \frac{\av{\one_{\{|y|>A\}}W_{a_*}P^2e}(\tau_i+L)}{R^2d_i^2}
 &\le\ess^{-(a'-a_*)A^2}\frac{J_{a'}(\tau_i+L)}{d_i^2}
 \le C_L\ess^{-(a'-a_*)A^2},\\
 \nu_2\frac{\eps(\tau_i+L)^2}{d_i^2}
 &=\nu_2\ess^L\frac{\eps(\tau_i)^2}{d_i^2}\longrightarrow\nu_2\ess^L\kappa^2.
\end{align*}
On bounded sets apply \eqref{n:eq:neck-rad1}--\eqref{n:eq:neck-rad2}
in the graph patches and \eqref{n:eq:neck-absorb} off them.
Sending $A\to\infty$ gives \eqref{n:eq:neck-linear-m} and
\eqref{n:eq:neck-linear-h} for the subsequential limit.

Take a spherical harmonic of degree $m$ times a Hermite polynomial
of degree $l$ for the Gaussian of variance two. The eigenvalue of
$\cL$ on this product is
\begin{equation}\label{n:eq:neck-spectrum}
 \mu_{ml}=1-\frac{m(m+k-2)}{2(k-1)}-\frac l2 .
\end{equation}
By \eqref{n:eq:neck-mom}--\eqref{n:eq:neck-err},
\begin{align*}
 \left|\ess^{-t\mu_{ml}}\frac{M_\varphi(\tau_i+t)}{d_i}
 -\frac{M_\varphi(\tau_i)}{d_i}\right|
 &\le\frac1{d_i}\int_0^t\ess^{-s\mu_{ml}}
       |M_\varphi'-M_{\cL\varphi}|(\tau_i+s)\dd s\le C_{L,\varphi}d_i,\\
 \int h_*(t)\varphi\dd\gamma
 &=\ess^{t\mu_{ml}}\int h_0\varphi\dd\gamma .
\end{align*}
Completeness in $L^2(\gamma)$ gives $h_*(t)=\exp(t\cL)h_0$.
\end{proof}

\subsubsection{Selecting a line on one slice and following it in time}

The choice of a line at a single time uses only weak slice
convergence and the area bound \eqref{n:eq:neck-growth}.
Let $a_0$ be a unit vector along the limiting line. Parametrize
nearby directions by $a(\xi)=(a_0+\xi)/|a_0+\xi|$ for small
$\xi\perp a_0$ and choose a smooth orthonormal transverse frame.
Let $F(\xi)$ be the vector of the $k$ moments $M_{z\theta_i}$
in this frame. Here $z=y\cdot a(\xi)$ and
$P=(|y|^2-z^2-R^2)/2$. At the exact cylinder $P=0$,
$\zeta=1$ and $F(0)=0$. For $b\perp a_0$,
\begin{align*}
 \partial_b z&=y\cdot b=R\theta\cdot b,\qquad
 \partial_b P=-z\,\partial_b z=-Rz\,\theta\cdot b,\\
 DF(0)b&=R^{-1}\int\big((\partial_bP)z\theta
                      +P\,\partial_b(\zeta z\theta)\big)\dd\gamma\\
 &=-\int s^2\dd\gamma_1(s)\int_{\Sph^{k-1}}\theta(\theta\cdot b)
              \frac{\dd\theta}{|\Sph^{k-1}|}=-\frac{2b}{k}.
\end{align*}
Derivatives of the cutoff extensions with respect to
the frame parameters are smooth even across the axis and satisfy
fixed polynomial bounds through order two. Thus under weak slice convergence the moment
maps converge in $C^1$ on a fixed small chart. To see this,
truncate the Gaussian integrals using \eqref{n:eq:neck-growth}.
Convergence for each parameter then suffices by the uniform
second derivative bounds.

On a sufficiently small closed parameter ball,
$\|\Id+(k/2)DF\|\leq1/2$ for every sufficiently close slice, with
uniform constants by rotational invariance. The contraction
$\xi\mapsto\xi+(k/2)F(\xi)$ maps this ball into itself once
$|F(0)|$ is sufficiently small. Its unique fixed point $\xi_*$
gives the condition
\begin{equation}\label{n:eq:neck-gauge}
 M_{z\theta_i}=0\qquad(1\leq i\leq k).
\end{equation}
Moreover
$|\xi-\xi_*|\le k|F(\xi)|$ throughout the ball, since the
contraction estimate gives
$|\xi-\xi_*|\le (k/2)|F(\xi)|+|\xi-\xi_*|/2$.
In particular $|\xi_*|\le k|F(0)|$. The condition is independent
of the transverse basis and of the orientation of the axis.
Uniqueness is local among nearby lines. This part of the
construction uses only the given slice.

To choose the line continuously in time, we now invoke the
cylindrical-subsequence assertion of Lemma~\ref{n:in:neck-limits}.
On each slice minimize $H$ over the compact space of unoriented
lines through the origin. Along a sequence converging to a cylinder,
the minimum tends to zero by \eqref{n:eq:neck-growth}. Every
minimizing line tends to the axis of this cylinder, since the
limiting $P$ must vanish on the full cylinder. In particular, any
two minimizing lines on the same slice make an angle of $o(1)$
as $\tau\to-\infty$.

For all sufficiently early times, the nearby roots obtained from
any two minimizing lines on the same slice agree. Otherwise, a
sequence of counterexamples would have a subsequence with two
distinct roots approaching the center of one chart for a limiting
cylinder, contrary to the contraction estimate. This common root
depends continuously on time. Indeed, as times approach a fixed
early time, any limit of minimizing lines still minimizes $H$ by
continuity. All these lines lie in the same neighborhood of
uniqueness, where the root depends continuously
on the moments. Lift the resulting line continuously to a unit
vector on the past time interval.

Hold the frame selected at $\tau$ fixed for a time $L$.
As $\tau\to-\infty$, all slices in this frame approach the same
cylinder uniformly on the block. Indeed, from any sequence of
translated blocks we can extract a subsequence with a cylindrical
limit on a slightly larger block. The initial lines approach its
axis. Corollary~\ref{n:in:neck-local} gives convergence on each slice,
so one chart contains all the selected lines on the block.
In the initial frame, \eqref{n:eq:neck-err} gives
\begin{align*}
 \cL(z\theta_i)&=\left(1-\tfrac12-\tfrac{k-1}{R^2}\right)z\theta_i=0,\\
 |M_{z\theta_i}(\tau+t)|
 &\le |M_{z\theta_i}(\tau)|+\int_\tau^{\tau+L}|M_{z\theta_i}'(s)|\dd s
 \le C_LH(\tau)^2.
\end{align*}
The contraction estimate and continuous orientation now yield
\begin{equation}\label{n:eq:neck-frame}
 |a(\tau+t)-a(\tau)|\leq C_L H(\tau)^2\qquad(0\leq t\leq L).
\end{equation}
Transport the transverse frames by shortest rotations. Each of
the finitely many moments we use changes by $O_L(H(\tau)^2)$.
The same holds for $H$, by the triangle inequality in weighted
$L^2$ and $|\Delta P|\leq C|y|^2|\Delta a|$. Thus
\eqref{n:eq:neck-linear-h} holds also in the terminal frame.
At integer times transport a transverse basis successively by
shortest rotations in both time directions. On a block of fixed
integer length this changes the bounds by at most a fixed factor.

\subsubsection{Reduction to finitely many coefficients}

At negative integers $j$ write $H_j=H(j)$ in the chosen frame. Define
\begin{equation}\label{n:eq:neck-vector}
 \begin{gathered} X_j=(M(j),b_j,\eps_j,q_j),\qquad
 b_j=(M_z/2,k M_\theta)(j),\\
 \eps_j=\ess^{j/2},\quad q_j=M_Q(j)/8.\end{gathered}
\end{equation}
The axial coefficient is the first component of $b_j$.
The normalizing factors follow from $\int s^2\dd\gamma_1(s)=2$,
$\int Q(s)^2\dd\gamma_1(s)=8$ and $\int\theta_i^2\dd\gamma=1/k$.

\begin{lemma}[Finite-dimensional control]\label{n:lem:neck-finite}
For all sufficiently negative $j$,
\begin{equation}\label{n:eq:neck-rec}
 C^{-1}H_j\leq |X_j|\leq C H_j,\qquad
 X_{j+1}=\operatorname{diag}\big(\ess,\ess^{1/2}\Id,\ess^{1/2},1\big)X_j+O(H_j^2).
\end{equation}
\end{lemma}

\begin{proof}
The upper bound and recurrence follow from Cauchy--Schwarz,
\eqref{n:eq:neck-growth}, $H_j\ge c\eps_j$,
\eqref{n:eq:neck-err} and \eqref{n:eq:neck-frame}.
To prove the lower bound, first choose an integer $L$ large
enough that
\begin{equation}\label{n:eq:neck-con}
 H_{j+L}\leq \tfrac14 H_j+C_L|X_j|.
\end{equation}
To see why such an $L$ exists, recall \eqref{n:eq:neck-spectrum}.
The moments in \eqref{n:eq:neck-vector} and \eqref{n:eq:neck-gauge}
give all the nonnegative modes, and $\eps_j$ accounts separately
for the variance in \eqref{n:eq:neck-linear-h}. Every remaining
eigenvalue is at most $-\min(1/(k-1),1/2)$. To retain exponential
decay in the stronger norm, evolve these modes for $L-1$ time
units in $L^2(\gamma)$ and use the final unit to map this space
into $L^2(\exp(a_*(R^2+z^2))\dd\gamma)$.
For the axial operator $\partial_{zz}-(z/2)\partial_z$,
Mehler's formula gives the kernel relative to $\gamma_1$ as
\begin{equation*}
 K_t(z,w)=(1-\ess^{-t})^{-1/2}
 \exp\left(\frac{w^2}{4}
   -\frac{(w-\ess^{-t/2}z)^2}{4(1-\ess^{-t})}\right).
\end{equation*}
This kernel is symmetric. By the semigroup law, the squared norm of
$K_1(z,\cdot)$ in $L^2(\gamma_1)$ equals $K_2(z,z)$, which is
\begin{equation*}
 (1-\ess^{-2})^{-1/2}
 \exp\!\left(\frac{\ess^{-1}z^2}{2(1+\ess^{-1})}\right).
\end{equation*}
In particular,
\begin{align*}
 \int\ess^{a_*z^2}\int K_1(z,s)^2\dd\gamma_1(s)\dd\gamma_1(z)
 &=\frac1{\sqrt{4\pi(1-\ess^{-2})}}\int_{\R}
 \exp\left[-\left(\tfrac14-a_*-\tfrac1{2(\ess+1)}\right)s^2\right]\dd s
 <\infty .
\end{align*}
The angular heat kernel is bounded at time one. Thus for $f$ in
the negative spectral subspace, Cauchy--Schwarz gives
\begin{align*}
 \|\exp(L\cL)f\|_{L^2(\exp(a_*(R^2+z^2))\dd\gamma)}
 &\le C\|\exp((L-1)\cL)f\|_{L^2(\gamma)}\\
 &\le C\ess^{-(L-1)\min(1/(k-1),1/2)}\|f\|_{L^2(\gamma)}
 \le\tfrac18\|f\|_{L^2(\gamma)}
\end{align*}
for $L$ sufficiently large. The remaining contribution,
including $\kappa$, is bounded by $C_L\lim |X_j|/H_j$ along a
subsequence on which the ratios converge. If \eqref{n:eq:neck-con}
failed for arbitrarily negative $j$, dividing by $H_j$ and taking
such a limit would contradict the strict gap between $1/8$ and $1/4$.

Choose $K>4C_L$. By \eqref{n:eq:neck-rec}, \eqref{n:eq:neck-block}
and \eqref{n:eq:neck-frame}, for all sufficiently negative $j$,
\begin{align*}
 H_j\le K|X_j|
 &\ \Longrightarrow\
 |X_{j+L}|\ge|X_j|-C_L'H_j^2\ge(1-C_L'KH_j)|X_j|\ge\tfrac12|X_j|,\\
 &\hphantom{\ \Longrightarrow\ }
 H_{j+L}\le(K/4+C_L)|X_j|\le K|X_{j+L}|.
\end{align*}
Conversely,
\begin{align*}
 H_{j+L}>K|X_{j+L}|
 &\ \Longrightarrow\ H_j>K|X_j|,\quad
 H_{j+L}\le(\tfrac14+C_L/K)H_j\le H_j/2\\
 &\ \Longrightarrow\ H_{j-mL}\ge2^{m+1}H_{j+L}\quad(m\ge0),
\end{align*}
contrary to $H_{j-mL}\to0$.
\end{proof}

\begin{proposition}[Mode selection]\label{n:prop:neck-mode}
Exactly one of the following possibilities occurs.
\begin{enumerate}[label=(\alph*)]
\item $H_j\asymp |q_j|$, $q_{j+1}/q_j\to1$, and the other
components of $X_j$ are $o(|q_j|)$. In the frame at $j$,
\begin{equation}\label{n:eq:neck-qshape}
 h(\theta,z,j+t)=q_j Q(z)+o(|q_j|)\qquad (0\leq t\leq1).
\end{equation}
\item $H_j=O(\eps_j)$, $q_j=O(\eps_j^2)$,
$M(j)=O((1+|j|)\eps_j^2)$ and
$b_j=\eps_j b_\infty+O(\eps_j^2)$. The frame converges with
error $O(\eps_j^2)$. In the limiting frame, with
$b_\infty=(B,b')$,
\begin{equation}\label{n:eq:neck-bshape}
 h(\theta,z,\tau)=\eps\,(Bz+b'\cdot\theta)+o(\eps).
\end{equation}
\end{enumerate}
Both expansions hold in spatial $C^1$ on compact sets, uniformly
on the indicated time intervals.
\end{proposition}

\begin{proof}
Fix $\delta>0$ and $1/4<\beta<1/2$. For $j<J$ with $J$ sufficiently
negative, \eqref{n:eq:neck-rec} gives, whenever
$|(M(j),b_j,\eps_j)|\ge\delta|q_j|$,
\begin{align*}
 |(M(j+1),b_{j+1},\eps_{j+1})|
 &\ge(\ess^{1/2}-C_\delta H_j)|(M(j),b_j,\eps_j)|
 \ge\ess^\beta |(M(j),b_j,\eps_j)|,\\
 \delta|q_{j+1}|&\le(1+C_\delta H_j)|(M(j),b_j,\eps_j)|
              \le |(M(j+1),b_{j+1},\eps_{j+1})|.
\end{align*}
If this cone contains the data at arbitrarily negative indices,
it contains them for all $j\le J$. Hence
\begin{align*}
 H_j&\le C_\delta|(M(j),b_j,\eps_j)|
       \le C_\delta\ess^{\beta(j-J)}|(M(J),b_J,\eps_J)|,\\
 |q_j|&\le C\sum_{i<j}H_i^2=O(\ess^{2\beta j}),\\
 |M(j)|&\leq \ess^{j-J}|M(J)|+
 C\sum_{i=j}^{J-1}\ess^{j-1-i}H_i^2=O(\ess^{2\beta j}),\\
 \left|\frac{b_{j+1}}{\eps_{j+1}}-\frac{b_j}{\eps_j}\right|
 &\le C H_j^2/\eps_j\le C\ess^{(2\beta-1/2)j}.
\end{align*}
Since $2\beta>1/2$, $b_j/\eps_j$ converges to $b_\infty$ and
\eqref{n:eq:neck-rec} gives $H_j=O(\eps_j)$. Substituting back,
\begin{align*}
 |q_j|+\sum_{i<j}|a(i+1)-a(i)|&\le C\sum_{i<j}\ess^i=O(\eps_j^2),\\
 \left|b_j/\eps_j-b_\infty\right|&\le C\sum_{i<j}\ess^{i/2}=O(\eps_j),\\
 |M(j)|&\le\ess^{j-J}|M(J)|+C(J-j)\ess^{j-1}
             =O((1+|j|)\eps_j^2).
\end{align*}
Otherwise $|(M(j),b_j,\eps_j)|=o(|q_j|)$. Now \eqref{n:eq:neck-rec} yields
\begin{align*}
 H_j&\asymp |q_j|,\qquad q_{j+1}/q_j=1+O(|q_j|)\to1,\\
 \log|q_j|&=\log|q_J|-\sum_{i=j}^{J-1}\log|q_{i+1}/q_i|=o(|j|),\\
 \eps_j/|q_j|^N&=\exp(j/2-o(|j|))\to0\qquad(N>0).
\end{align*}

For the graph limits, start at $j-L$, with $L\geq2$ a fixed integer,
and continue up to $j+1$. In case (a),
$\limsup_{j\to-\infty}H_{j-L}/|q_j|$ is bounded independently of
$L$, because $q_{j-L}/q_j\to1$ for each fixed $L$.
In case (b), $H_{j-L}/\eps_j\leq C \ess^{-L/2}$.
The rotations on a fixed block have size $O_L(H_{j-L}^2)$
by \eqref{n:eq:neck-frame}. By radial transversality and the
uniform unnormalized $C^2$ bound, the change in the local graph
in $C^1$ is at most a constant times the rotation angle. This
change is negligible after division by $|q_j|$ or $\eps_j$.
Taking $L=2$ gives precompactness of the normalized graphs
on $[j,j+1]$.

\begingroup\flexspaces In each resulting limit the negative spectral projection has
$L^2(\gamma)$ norm at most $C \ess^{-L\min(1/(k-1),1/2)}$ by
Lemma~\ref{n:lem:neck-linear}. Indeed, from any subsequence with
a terminal limit, extract diagonally for all integers $L\ge2$.
The preceding estimates give a bound independent of $L$ for
the limiting initial norms after normalization. The decay estimate
holds on the entire terminal unit interval, since
each coefficient evolves continuously by the semigroup law.
Letting $L\to\infty$ makes the negative projection vanish.
The nonnegative coefficients are determined by
\eqref{n:eq:neck-vector}, \eqref{n:eq:neck-gauge} and linear
evolution over $[j,j+1]$. This proves \eqref{n:eq:neck-qshape}
and \eqref{n:eq:neck-bshape}.\par\endgroup
\end{proof}

\subsubsection{The quadratic coefficient and the fixed line}

\begin{proposition}\label{n:prop:neck-q}
In case (a),
\begin{equation}\label{n:eq:neck-qrec}
 q_{j+1}-q_j=-\frac4R q_j^2+o(q_j^2),\qquad
 |a(j+1)-a(j)|=o(q_j^2).
\end{equation}
Consequently $q_j\sim R/(4j)$, the axis converges with error
$o(|j|^{-1})$, and \eqref{n:eq:neck-neutral} holds in the limiting
frame.
\end{proposition}

\begin{proof}
Keep the frame at $j$ fixed on $[j,j+1]$. After division by
$q_j^2$, the contribution to \eqref{n:eq:neck-Q} from $|y|>A$
has absolute time integral at most $C\exp(-c A^2)$ by
Lemma~\ref{n:lem:neck-mom}. On compact sets $\eps$ is smaller
than any fixed positive power of $|q_j|$. In particular, the
local defect bound gives $\eps D_\eps(u)=O(\eps)=o(q_j^2)$. In a fixed tube,
\eqref{n:eq:neck-profile} and \eqref{n:eq:neck-qshape} imply the
following local convergence of measures, with $t$ denoting the
time elapsed since $j$,
\begin{equation}\label{n:eq:neck-tilt}
 \frac{\rho}{\sigma\lambda}\,\frac{\eps u_z^2}{q_j^2}\dd y\dd t\ \rightharpoonup\
 4z^2\dd\gamma\dd t,\qquad
 \frac{\rho}{\sigma\lambda}\,\frac{\eps r^{-2}|\nabla_\theta u|^2}{q_j^2}\dd y\dd t
 \ \rightharpoonup\ 0,\quad 0\leq t\leq1 .
\end{equation}
Indeed, at the foot of each normal segment,
\begin{align*}
 \partial_z d&=\frac{u_Z}{|\nabla_x u|}
   =-\frac{h_z}{\sqrt{1+r^{-2}|\nabla_\theta h|^2+h_z^2}}
   =-2q_j z+o(|q_j|),\\
 r^{-1}|\nabla_\theta d|&=\frac{|\nabla_{x'}u-\theta u_r|}{|\nabla_x u|}
   =\frac{r^{-1}|\nabla_\theta h|}{\sqrt{1+r^{-2}|\nabla_\theta h|^2+h_z^2}}
   =o(|q_j|).
\end{align*}
Along the segment $\nabla d$ is constant and the transverse
direction changes by $O(|d|)o(|q_j|)$ since $r\ge R/2$.
With $d=\eps\xi$, on a fixed compact tube,
\begin{align*}
 \eps u_z&=u_Z=G'(\xi)\partial_z d+O(\eps^2),\\
 \int\frac{|u_Z-G'(\xi)\partial_z d|^2}{\eps}\dd y&\le C\eps^3,\qquad
 \int\frac{G'(\xi)^2|\partial_z d|^2}{\eps}\dd y\le Cq_j^2,\\
 \int\left|\eps u_z^2-\eps^{-1}G'(\xi)^2|\partial_z d|^2\right|\dd y
 &\le C\big(\eps^3+\eps^{3/2}|q_j|\big)=o(q_j^2).
\end{align*}
The same estimates hold for the angular component. The normal
Jacobian $1+O(\eps|\xi|)$, $\int_\R G'(s)^2\dd s=\sigma$ and
\eqref{n:eq:neck-absorb} off the tube give \eqref{n:eq:neck-tilt}.

On compact subsets of the block, \eqref{n:eq:neck-tilt},
\eqref{n:eq:neck-block} and \eqref{n:eq:neck-absorb} imply
\begin{align*}
 \iint |P|\eps u_z^2+\iint P^2\eps u_z^2&=o(q_j^2),\\
 \iint|zP|\eps|u_\tau u_z|
 &\le C\left(\iint\eps u_\tau^2\right)^{1/2}
         \left(\iint P^2\eps u_z^2\right)^{1/2}
 =O(|q_j|)o(|q_j|),\\
 \limsup_{j\to-\infty}q_j^{-2}\iint |P|\cD
 &\le C d_0+C\limsup_{j\to-\infty}q_j^{-2}
                   \iint_{\{|P|\ge d_0\}}\cD
 = C d_0\longrightarrow0\quad(d_0\downarrow0).
\end{align*}
The tail estimate of Lemma~\ref{n:lem:neck-mom} now gives, in the fixed frame,
\begin{equation*}
 \lim_{j\to-\infty}\frac R{q_j^2}\int_j^{j+1}M_Q'(s)\dd s
 =-\int (z^2-2)(2z)^2\dd\gamma=-4(12-4)=-32 .
\end{equation*}
At the cylinder, differentiating the moment with respect to
the axis in a direction $b$ yields
\begin{equation*}
 \partial_b M_Q=R^{-1}\int\big((\partial_bP)Q+P\,\partial_bQ\big)\dd\gamma
 =-\int z(\theta\cdot b)(z^2-2)\dd\gamma=0 .
\end{equation*}
This derivative tends to zero uniformly along the intervening rotations
by compact convergence and \eqref{n:eq:neck-growth}. Thus
\begin{equation*}
 8R(q_{j+1}-q_j)=R\int_j^{j+1}M_Q'(s)\dd s+o(1)O(q_j^2)
               =-32q_j^2+o(q_j^2).
\end{equation*}

For $\varphi=z\theta_i$, $\cL\varphi=0$ and, where $\zeta=1$,
\begin{align*}
 \tilde\varphi+\Pi:D^2\tilde\varphi-\tfrac12 y\cdot\nabla\tilde\varphi
 &=\left(\tfrac12-\frac{k-1}{r^2}\right)z\theta_i
 =\frac P{r^2}z\theta_i,\\
 |\nabla u\cdot\nabla\tilde\varphi|
 &\le C(1+|z|)\big(|u_z|+r^{-1}|\nabla_\theta u|\big).
\end{align*}
By \eqref{n:eq:neck-rad2} and \eqref{n:eq:neck-tilt}, the first
bracket in \eqref{n:eq:neck-mom} integrated over the block and
divided by $q_j^2$ tends to
\begin{equation*}
 \int z\theta_i\big((z^2-2)^2-4z^2\big)\dd\gamma=0 .
\end{equation*}
The flux and dissipation estimates above apply to this test as well.

The radial-axial entry of $\TT-e\Pi$ can be of order $q_j$
after integration. Its contraction with $D^2(z\theta_i)$
vanishes exactly where the cutoff is one, since
$\partial_r\partial_z(z\theta_i)=0$. For entries with one
radial and one angular index, multiplication by $P$ and
Cauchy--Schwarz bound the integral over a compact set by
\begin{equation*}
 C\left(\iint P^2e\right)^{1/2}
    \left(\iint\eps r^{-2}|\nabla_\theta u|^2\right)^{1/2}
      =O(|q_j|)o(|q_j|).
\end{equation*}
All remaining entries are bounded by $C\omega$. On compact
sets $\omega/q_j^2$ has bounded integral and its limiting
measure is supported on $P=0$ by \eqref{n:eq:neck-tilt}.
Thus the additional $P$ suffices. Outside the annulus and in
the spatial tails we use the estimates for $Q$. The integrated
derivative of $M_{z\theta_i}$ is therefore $o(q_j^2)$. Since the
moment vanishes at the initial time, the contraction estimate after
\eqref{n:eq:neck-gauge} proves the second assertion of
\eqref{n:eq:neck-qrec}.

For any sufficiently negative fixed $J$,
\begin{align*}
 \frac1{q_{j+1}}-\frac1{q_j}
 &=-\frac{q_{j+1}-q_j}{q_jq_{j+1}}=\frac4R+o(1),\\
 \frac1{q_j}&=\frac1{q_J}-\sum_{i=j}^{J-1}
     \left(\frac1{q_{i+1}}-\frac1{q_i}\right)=\frac{4j}R+o(|j|),\\
 \sup_{0\le t\le1}|a(j+t)-\lim_{i\to-\infty}a(i)|
 &\le CH_j^2+\sum_{i<j}o(i^{-2})=o(|j|^{-1}).
\end{align*}
Here the limit of the axes exists by absolute summability and
\eqref{n:eq:neck-frame}. The
$o(1/|j|)$ rotation to the limiting frame changes the graph
by $o(1/|j|)$ locally in $C^1$, again by the uniform $C^2$
bounds and radial transversality. Substituting in
\eqref{n:eq:neck-qshape} gives \eqref{n:eq:neck-neutral}.
\end{proof}

In case (b), translate the transverse origin to $b'$. Locally in
spatial $C^1$,
\begin{equation*}
 |(R+h)\theta-\eps b'|-R
   =h-\eps b'\cdot\theta+O(\eps^2)=B\eps z+o(\eps).
\end{equation*}
The angular change is $O(\eps)$ in $C^1$. Choosing the sign of
the axis so that $B\ge0$ gives \eqref{n:eq:neck-plus}.
For $a'>a_*$ from \eqref{n:eq:neck-broad} with delay one,
\begin{align*}
 P(y-\eps(b',0))&=P(y)-\eps y'\cdot b'+\tfrac12\eps^2|b'|^2,\\
 (\rho W_{a_*})(y-\eps(b',0))&\le C(\rho W_{a'})(y),\\
 R^{-2}\av{W_{a_*}(y-\eps(b',0))P(y-\eps(b',0))^2
       \frac{\rho(y-\eps(b',0))}{\rho(y)}e}
 &\le C J_{a'}(\tau)+C\eps^2\av{W_{a'}(1+|y|^2)e}\\
 &\le C H^2(\tau-1)+C\eps^2=O(\eps^2).
\end{align*}
Here the $O(\eps^2)$ rotation from the integer frame to the
limiting frame changes $P$ by $O(\eps^2|y|^2)$, absorbed by
\eqref{n:eq:neck-growth}. We now keep this frame fixed.
\subsection{From a single weak slice to cylindrical limits}\label{n:sec:neck-enter}

We now prove the deferred assertion of Lemma~\ref{n:in:neck-limits}.
Small weighted height on one slice gives cylindrical convergence
over a bounded interval of subsequent times. A first departure
from the family of cylinders would then produce a nonzero axial
quadratic. For this mode the flux and stress formulas would give
incompatible rates of change. The proof uses a fixed frame on
each block and allows different frames on different blocks.

\begin{proposition}[One-sequence criterion]\label{n:prop:neck-one}
Let $u$ solve \eqref{eq:mainAC}. Suppose that for some
$\tau_i\to-\infty$ the measures $e(\cdot,\tau_i)\dd y$ at the
zero pole converge locally weakly to $\sigma\,\HH^k\lfloor C_{-1}$.
Then the minimum of $H(\tau)$ over lines through the origin
tends to zero as $\tau\to-\infty$. In particular, every sequence
of scales has a cylindrical subsequence as in
Lemma~\ref{n:in:neck-limits}. No prior bound on area ratios or
Gaussian tails is required.
\end{proposition}

\begin{proof}
\emph{Control at infinity.}
Applying Proposition~\ref{s:prop:tailfree} at lengths
$\exp(-\tau_i/2)$ gives $\E(u)=\lambda$. Thus $\cF\leq1$ at every
pole, \eqref{n:eq:neck-growth} holds and the entropy hypothesis of
Corollary~\ref{n:in:neck-local} is satisfied. We record the localized
identity in these coordinates. For any pole $(x_0,t_0)$ put
$\widehat\psi(y,\tau)=\psi(x_0+y/\eps,t_0-\eps^{-2})$ for a smooth
test with compact spatial support. Then
\begin{equation}\label{n:eq:neck-localized}
 \frac{d}{d\tau}\av{\widehat\psi\,e}
 =\av{\eps^{-2}\big(e\widehat{\partial_t\psi}-\TT:\widehat{D_x^2\psi}\big)
          -\widehat\psi\,\cD}.
\end{equation}
Indeed,
\begin{align*}
 \partial_\tau\widehat\psi
 &=\eps^{-2}\widehat{\partial_t\psi}-\tfrac12y\cdot\nabla_y\widehat\psi,\\
 -\av{\eps u_\tau\nabla u\cdot\nabla_y\widehat\psi}
 &=-\eps^{-2}\av{\TT:\widehat{D_x^2\psi}}
          +\tfrac12\av{ey\cdot\nabla_y\widehat\psi}.
\end{align*}
The cutoff in Proposition~\ref{s:prop:tailfree} makes the first
term in \eqref{n:eq:neck-localized} nonpositive. The comparison
therefore uses only compactly supported tests of the initial slices.

The bound \eqref{n:eq:neck-growth} now permits every polynomial
times a strictly decaying Gaussian as a test. In particular,
$\cF(\tau_i)\to1$ at the zero pole, so \eqref{n:eq:neck-stress} gives
\begin{equation}\label{n:eq:neck-total}
 1-\cF(\tau)=\int_{-\infty}^\tau\av{\cD}\dd s\longrightarrow0
 \quad(\tau\to-\infty).
\end{equation}
Here $\nu$ denotes the running similarity time.
With the axis specified by the hypothesis, we also have $H(\tau_i)\to0$.

\emph{Cylindrical convergence on blocks of small height.}
Translate a sequence of blocks tending to $-\infty$ to the same
bounded time interval, using a fixed frame on each block. If the
height at the left endpoint tends to zero, \eqref{n:eq:neck-coer}
gives $\sup H\to0$ and $\int\av\omega\dd s\to0$ on the block.
We show that in these frames the space-time energy in the interior
converges to the product of $\sigma$ times the area measure of the
cylinder and Lebesgue measure in similarity time. The cylinder is
static in these coordinates.

By \eqref{n:eq:neck-growth}, disintegrating any subsequential
limit $\mu$ of $e\dd y\dd\tau$ in time gives
\begin{equation*}
 \dd\mu=\dd\mu_\tau\dd\tau,\qquad
 \int\rho P^2\dd\mu_\tau=0,\qquad
 \int\rho\dd\mu_\tau=\sigma\lambda
 \quad\text{for a.e. }\tau ,
\end{equation*}
by Gaussian tightness, $\sup H\to0$ and \eqref{n:eq:neck-total}.
On each compact subset of the block,
\begin{align*}
 \iint (|\TT-e\Pi|+|\eps u_\tau\nabla u|)\dd y\dd\tau
 &\le C\left(\iint e\dd y\dd\tau\right)^{1/2}
        \left(\iint(\omega+\cD)\dd y\dd\tau\right)^{1/2}\longrightarrow0 .
\end{align*}
Thus \eqref{n:eq:neck-stress} gives, for almost every slice and
every smooth compactly supported vector field $Y$,
\begin{equation*}
 \int \rho\big(\Pi:DY-y\cdot Y/2\big)\dd\mu_\tau=0 .
\end{equation*}
It suffices to test away from $r=0$. First take a countable dense
set of compactly supported $C^1$ fields on a compact exhaustion,
then extend by local finiteness to obtain a common exceptional set
of measure zero. For tangential $Y$ on $C_{-1}$ the integrand is
$\diver_{C_{-1}}(\rho Y)$. In local coordinates take the contravariant
components of $\rho Y$ to be arbitrary test functions divided by the
area density. The coordinate measure divided by that density then
has vanishing distributional derivatives. By connectedness
$\mu_\tau$ is a constant multiple of $\HH^k\lfloor C_{-1}$. The
Gaussian mass fixes this constant at $\sigma$.

In fact the slice convergence is uniform on the fixed block $I$,
including the endpoints. For a smooth compactly supported
$\phi$, \eqref{n:eq:neck-stress} gives
\begin{align}
 \sup_{\nu,\tau\in I}\left|\av{\phi e}(\nu)-\av{\phi e}(\tau)\right|
 &\le \int_I\av{\eps|u_\tau\nabla u\cdot\nabla\phi|+|\phi|\cD}\dd s\nonumber\\
 &\le C_{\phi,I}\left(\int_I\av{\cD}\dd s\right)^{1/2}
       +\|\phi\|_\infty\int_I\av{\cD}\dd s\longrightarrow0 .
       \label{n:eq:neck-timeflux}
\end{align}
Here $\int_I\av{e|\nabla\phi|^2}\dd s\le C_{\phi,I}^2$ by
\eqref{n:eq:neck-growth}, and we used \eqref{n:eq:neck-total}.
Average in $\nu$ against a smooth probability density supported in
the interior. This gives the asserted uniform convergence, first for
Gaussian-weighted tests and then for arbitrary compactly supported
continuous tests. The growth bound also permits polynomial Gaussian
tests and their rotations.

Let $c_i$ be the original similarity time corresponding to zero
on the translated block. At offset $b$, the energy measure in
\eqref{n:eq:neck-ordinary} with $\eps_i=\exp(c_i/2)$ and ordinary
time $-\exp(-b)$ is
\begin{equation*}
 \exp(-k b/2)(y\mapsto \ess^{-b/2}y)_\#
    [e(\cdot,c_i+b)\dd y] .
\end{equation*}
Indeed, the dilation has ratio $\ess^{-b/2}$ and the energy element
scales with its $k$th power. Integrating in $b$ with time Jacobian
$\ess^{-b}$ gives the space-time convergence required by
Corollary~\ref{n:in:neck-local} in the interior of the ordinary
interval. The frames may vary with $i$, since their orthogonal
matrices converge on a subsequence and the estimates are invariant
under rigid motions.

\emph{Exclusion of a first departure.}
The minimum of $H(\tau)$ over unoriented lines through the
center is continuous by compactness and Gaussian integrability.
Suppose $\min_{\text{lines}}H(\tau_i')\geq c_0>0$ along some sequence
$\tau_i'\to-\infty$. Pass to a strictly decreasing sequence and set
\begin{equation*}
 d_i=\left(1-\cF(\tau_i'+2)+\exp((\tau_i'+2)/2)\right)^{1/8}.
\end{equation*}
These thresholds decrease to zero by \eqref{n:eq:neck-total}.
Both the entropy gap and the thickness up to time $\tau_i'+2$
are bounded by $d_i^8=o(d_i^4)$. The given sequence of good
slices extends arbitrarily far into the past, regardless of the
gaps between successive times. Choose $a_i<\tau_i'-i$ among
them with
$\min_{\text{lines}}H(a_i)\le d_i/i$. Since $d_i<c_0$ for large $i$,
there is a first time $b_i\in(a_i,\tau_i')$ with
$\min_{\text{lines}}H(b_i)=d_i$. In the minimizing frame at $a_i$, kept
fixed until $b_i$, \eqref{n:eq:neck-coer} gives
\begin{equation*}
 d_i=\min_{\text{lines}}H(b_i)\leq H(b_i)
 \leq \exp(C(b_i-a_i)/2)\,d_i/i .
\end{equation*}
Thus $b_i-a_i\ge (2/C)\log i\to\infty$. We have used only
evolution in a fixed frame and continuity of the minimum.

Take a minimizing frame at $b_i-3$ and keep it fixed on
$I_i=[b_i-3,b_i+1]$. By the choice of the first departure time,
the initial height is at most $d_i$, so $H\leq C d_i$ on $I_i$.
The block argument gives convergence to the cylinder of multiplicity
one in this frame, including on the departure slice $b_i$ by
\eqref{n:eq:neck-timeflux}. Thus the local estimates apply on
$[b_i-2,b_i+1/2]$. After passing to a subsequence we may fix the
exterior label on the connected graph patches, taking it to be
$+1$ by simultaneous reflection if necessary.

Rotate once more, through an angle $O(d_i)$, so that
$M_{z\theta}(b_i)=0$. This uses only the single-slice argument
leading to \eqref{n:eq:neck-gauge} and the bound
$|M_{z\theta}(b_i)|\leq C H(b_i)$. Keep the new frame fixed on
the entire block. Its initial height is still $O(d_i)$ by
$|\Delta P|\leq C|\Delta a||y|^2$ and \eqref{n:eq:neck-growth},
and $H(b_i)\geq d_i$ by minimality. We have
\begin{equation}\label{n:eq:neck-brackets}
 H(b_i)\geq d_i,\quad \sup H\leq C d_i,\quad
 \int\av{\cD}\dd s=o(d_i^4),\quad
 \int\av{W_{a_*}(\omega+P^2\cD)}\dd s=O(d_i^2)
\end{equation}
on the block, by \eqref{n:eq:neck-total} and
\eqref{n:eq:neck-coer}.

By Lemma~\ref{n:lem:neck-local}, the graphs divided by $d_i$ are
locally precompact in spatial $C^1$ on $[b_i-1,b_i]$.
Let $f(t)$ be a limit, with $t\in[-1,0]$ now measuring the
offset from $b_i$. Equations
\eqref{n:eq:neck-rad1}--\eqref{n:eq:neck-rad2} give the local
moment limits. The tails of the first moments are controlled by
\eqref{n:eq:neck-brackets}. For the terminal second moment we
claim
\begin{equation*}
 1\leq\lim_i H(b_i)^2/d_i^2
  =\int \exp(a_*(R^2+z^2)) f(0)^2\dd\gamma .
\end{equation*}
Here we may pass to a further subsequence. The variance term
vanishes since $\eps=o(d_i^4)$. To retain the lower bound in the
limit, apply \eqref{n:eq:neck-broad} from $b_i-1$ to get
$J_{a'}(b_i)\le C d_i^2$ with $a'>a_*$ fixed. The part of
$H(b_i)^2/d_i^2$ on $|y|>A$ is then at most
$C\exp(-(a'-a_*)A^2)$. At each $t\in[-1,0]$, exhaustion and
\eqref{n:eq:neck-brackets} give $\|f(t)\|_{L^2(\gamma)}\leq C$
and the first-moment limits are
\begin{equation*}
 M_\varphi(b_i+t)/d_i\longrightarrow\int f(t)\varphi\dd\gamma .
\end{equation*}

For each spherical harmonic times an axial polynomial, including
full axial extensions, \eqref{n:eq:neck-stress} gives
\begin{align*}
 R M_\varphi'&=-\av{\eps u_\tau\nabla u\cdot\nabla(P\tilde\varphi)
                             +P\tilde\varphi\cD},\\
 R\int_{I_i}|M_\varphi'(s)|\dd s
 &\le C_\varphi\left(1+\left(\int_{I_i}\av{W_{a_*}P^2\cD}\dd s\right)^{1/2}\right)
       \left(\int_{I_i}\av{\cD}\dd s\right)^{1/2}\\
 &\le C_\varphi(1+O(d_i))o(d_i^2)
\end{align*}
by \eqref{n:eq:neck-growth} and \eqref{n:eq:neck-brackets}. In particular,
\begin{equation}\label{n:eq:neck-freeze}
 \int_{b_i-1}^{b_i}|M_\varphi'(s)|\dd s=o(d_i^2).
\end{equation}
By completeness of the harmonic tests, $f$ is independent of $t$.
For $\cL\varphi=\mu\varphi$, the proof of \eqref{n:eq:neck-err}
applies with \eqref{n:eq:neck-brackets}. Hence
\begin{align*}
 \mu\int f\varphi\dd\gamma
 &=\lim_i\frac1{d_i}\int_{b_i-1}^{b_i}M_{\cL\varphi}(s)\dd s
 =\lim_i\left(\frac{M_\varphi(b_i)-M_\varphi(b_i-1)}{d_i}+O(d_i)\right)=0,\\
 \int f z\theta_m\dd\gamma&=\lim_i M_{z\theta_m}(b_i)/d_i=0\qquad(1\le m\le k).
\end{align*}
By \eqref{n:eq:neck-spectrum} and the terminal lower bound,
\begin{equation*}
 f=q(z^2-2),\qquad
 1\le q^2\int\exp(a_*(R^2+z^2))(z^2-2)^2\dd\gamma,\qquad q\ne0 .
\end{equation*}

We evaluate the full axial quadratic moment \eqref{n:eq:neck-Q}
directly. On compact sets of the last unit block
$\eps D_\eps(u)=O(\eps)=o(d_i^2)$ by Corollary~\ref{n:in:neck-local}(ii).
The axial component of the graph normal is $-2q d_i z+o(d_i)$
by the $C^1$ limit. The normal to the distance surfaces is constant
along each normal segment. Hence \eqref{n:eq:neck-profile} and
normal integration give
\begin{equation*}
 \frac{\rho\,\eps u_z^2}{\sigma\lambda d_i^2}\dd y\dd t
       \ \rightharpoonup\ 4q^2 z^2\dd\gamma\dd t .
\end{equation*}
Indeed, the squared error in $\eps\nabla u$, divided by $\eps$
and integrated over a compact tube, contributes $O(\eps^3)$
before division by $d_i^2$. Cauchy--Schwarz bounds its cross
term with the leading axial derivative by $O(\eps^{3/2}d_i)$.
Both errors are $o(d_i^2)$. Off the tube use
\eqref{n:eq:neck-absorb}. The contribution of $P\eps u_z^2$
vanishes in the normalized limit
since $P=0$ on the cylinder. The weighted $\omega$ bound controls
the tails by $C\exp(-cA^2)$ after division by $d_i^2$.

By \eqref{n:eq:neck-brackets},
\begin{align*}
 \int_{I_i}\av{|Pz|\eps|u_\tau u_z|}\dd s
 &\le\left(\int_{I_i}\av{\cD}\dd s\right)^{1/2}
       \left(\int_{I_i}\av{z^2P^2e}\dd s\right)^{1/2}=o(d_i^2),\\
 \int_{I_i}\av{|PQ|\cD}\dd s
 &\le C\left(\int_{I_i}\av{\cD}\dd s\right)^{1/2}
       \left(\int_{I_i}\av{W_{a_*}P^2\cD}\dd s\right)^{1/2}=o(d_i^2).
\end{align*}
Thus \eqref{n:eq:neck-freeze} and \eqref{n:eq:neck-Q} contradict each other,
\begin{equation*}
 0=\lim_i\frac{R(M_Q(b_i)-M_Q(b_i-1))}{d_i^2}
    =-4 q^2\int (z^2-2)z^2\dd\gamma=-32q^2<0 .
\end{equation*}
We conclude that $\min_{\text{lines}}H(\tau)\to0$ as $\tau\to-\infty$.
The contradiction uses the small dissipation at the hypothetical
departure. The quadratic branch of
Proposition~\ref{n:prop:neck-mode} remains possible.

\emph{Convergence on arbitrary compact time intervals.}
Given $c_i\to-\infty$, extract a subsequence with convergent minimizing
frames at $c_i$. The block from $c_i$ to $c_i+1$ gives a limiting
cylinder with this axis, including on the slice $c_i$.

For each integer $L\geq1$, pass to a further subsequence on which
the minimizing frames at $c_i-L-1$ converge. The enlarged block
from $c_i-L-1$ to $c_i+L+1$ gives a single cylinder throughout
$[-L,L]$ relative to $c_i$. All these cylinders agree at relative
time zero. Their axes therefore agree, since the translations
preserving the common slice are precisely those parallel to
its axis. Diagonal extraction in $L$ and the return to ordinary
time give the second assertion of Lemma~\ref{n:in:neck-limits}.
Different initial sequences $c_i$ may still give different lines.
\end{proof}

\begin{corollary}[One fixed axis on every scale]\label{n:cor:neck-unique}
Under the hypotheses of Proposition~\ref{n:prop:neck-one}, the axis
of the given limiting cylinder is the unique unoriented axis of all
backward dilations. More precisely, let $r$ be the distance from
that line. In the original coordinates, as $L\to\infty$ the measures
$e_{1/L}(u(L\,\cdot,L^2t))\dd y$ converge locally to
$\sigma\,\HH^k\lfloor\{r=R\sqrt{-t}\}$, uniformly on compact intervals
of negative times. The local single-sheet conclusions hold as well.
\end{corollary}

\begin{proof}
Proposition~\ref{n:prop:neck-one} now allows us to apply the frame
construction and spectral analysis of Subsection~\ref{n:sec:neck-quant}.
On the fast branch Proposition~\ref{n:prop:neck-mode} gives
$H_j^2=O(\exp j)$. On the quadratic branch the first recurrence in
\eqref{n:eq:neck-qrec} gives $H_j^2=O(j^{-2})$. That recurrence uses
only the $O(H_j^2)$ bound on rotations and the vanishing of the
frame derivative of $M_Q$ at a cylinder. In both cases
\begin{equation*}
 \sum_{j=-\infty}^{j_0} H_j^2<\infty,\qquad
 \sup_{0\leq t\leq1}|a(j+t)-a(j)|\leq C H_j^2.
\end{equation*}
It follows that $a(\tau)$ is Cauchy as $\tau\to-\infty$.
This proves convergence of the line. The sharper $o(q_j^2)$
rotation estimate in \eqref{n:eq:neck-qrec} serves to identify
the leading coefficient in a fixed frame.

Every sequence of scales has a subsequence as in
Lemma~\ref{n:in:neck-limits}. Local uniqueness of the solution of
\eqref{n:eq:neck-gauge} forces the selected line to approach the
axis of that limiting cylinder. Thus every subsequential axis
equals the limiting line just found. On the given sequence it
equals the axis specified by weak convergence of the slice.

If convergence in these fixed coordinates failed for some compactly
supported test on a compact interval of negative times, a sequence
witnessing the failure would admit a subsequence with the asserted
limit, uniformly on that interval by \eqref{n:eq:neck-timeflux}.
The same subsequence argument gives the graph conclusions.
\end{proof}

\section{Rigidity of products and traveling waves}\label{n:sec:neck-bootstrap}

For $B\ge0$ the axial linear term determines a line of poles.
Uniform estimates along this line will allow us to compare
translates of $u$ in the original variables.

\subsection{Estimates along a line of moving poles}
Assume case (b) of Proposition~\ref{n:prop:neck-mode} and use the
fixed centered frame obtained there. For a physical axial pole
$X=(Z,t_0)$ we evaluate $u$ at
\begin{equation*}
 (x,t)=\big((y'/\eps,Z+z/\eps),t_0-\eps^{-2}\big)
\end{equation*}
and write $H_X$ for the corresponding weighted height. We attach
a superscript $X$ to moments and densities when we need to specify
the pole. At each \emph{fixed} pole, as $\tau\to-\infty$,
\begin{equation}\label{n:eq:neck-Xfixed}
 H_X=O_X(\eps),\qquad h^X/\eps\longrightarrow Bz,\qquad M_z^X/\eps\longrightarrow 2B.
\end{equation}
Use the change of variables in \eqref{n:eq:neck-shift} below
and $a'>a_*$ from \eqref{n:eq:neck-broad} with delay one.
Since $\beta=1+O_X(\eps^2)$, completing the square gives
\begin{align*}
 (\rho W_{a_*})(\beta\hat y-\eps Z e_z)
 &\le C_X(\rho W_{a'})(\hat y),\qquad
 P(y)^2\le C_X(P(\hat y)^2+\eps^4),\\
 H_X^2&\le C_X\big(J_{a'}^0(\tau')+\eps^4\av{W_{a'}e^0}(\tau')\big)
 \le C_X\big(H_0^2(\tau'-1)+\eps^4\big)=O_X(\eps^2),\\
 \frac{h^X}{\eps}
 &=\frac{\beta}{\eps}h^0\left(\theta,\frac{z+\eps Z}{\beta},\tau'\right)
           +R\frac{\beta-1}{\eps}\longrightarrow Bz .
\end{align*}
The graph convergence is locally in spatial $C^1$. Applying
\eqref{n:eq:neck-rad1} and the first-moment tail bound yields
$M_z^X/\eps\to B\int z^2\dd\gamma=2B$. Moreover
\begin{equation}\label{n:eq:neck-Xinit}
 \begin{gathered}
 M^X=O_X((1+|\tau|)\eps^2),\\
 \lim_{\tau\to-\infty} H_X^2/\eps^2
 =\int \exp(a_*(R^2+z^2))(\nu_2+B^2z^2)\dd\gamma .
 \end{gathered}
\end{equation}
For the first estimate, cylindrical convergence at the fixed pole
gives the two annuli and the lower height bound required in
Lemma~\ref{n:lem:neck-gap}. Fix a sufficiently early time
$\tau_0$ at that pole. By \eqref{n:eq:neck-err},
\begin{align*}
 \ess^{-\tau} M^X(\tau)
 &=\ess^{-\tau_0} M^X(\tau_0)-
       \int_\tau^{\tau_0}\ess^{-s}\big((M^X)'(s)-M^X(s)\big)\dd s,\\
 \int_a^{a+1}\ess^{-s}|(M^X)'(s)-M^X(s)|\dd s
 &\le C\ess^{-a} H_X(a)^2=O_X(1),\qquad a\le\tau_0-1,\\
 \ess^{-\tau}|M^X(\tau)|&\le\ess^{-\tau_0}|M^X(\tau_0)|+C_X(1+\tau_0-\tau).
\end{align*}
For the second assertion in \eqref{n:eq:neck-Xinit}, use
\eqref{n:eq:neck-rad2} on fixed compact sets with $h^X/\eps\to Bz$.
By \eqref{n:eq:neck-broad}, the tail after division by $\eps^2$ is
bounded by $C_X\exp(-(a'-a_*)A^2)$ on $|y|>A$.

We need estimates uniform on the line
\begin{equation}\label{n:eq:neck-pole}
 t_0=2BZ/R .
\end{equation}
The forcing in the equation for $M^X-J_0^X/(2R)$ is of order
$\eps^2=\ess^\tau$. The coefficient of $\tau\ess^\tau$ will be
independent of the pole. We compute the coefficient of $\ess^\tau$
in Lemmas~\ref{n:lem:neck-res} and \ref{n:lem:neck-change}.

\subsubsection{Local convergence under a provisional bound}

Choose
\begin{equation*}
 K>2\left(1+\left[\int \exp(a_*(R^2+z^2))(\nu_2+B^2z^2)\dd\gamma\right]^{1/2}\right).
\end{equation*}
At a pole $X$ take $\tau=-\log(t_0-t)$ as the right endpoint of an interval and
consider the provisional bounds
\begin{equation}\label{n:eq:neck-prov}
 H_X(\nu)\leq K\eps(\nu),\qquad |M^X(\nu)|\leq\eps(\nu)^{5/4}
 \qquad(-\infty<\nu\leq \tau).
\end{equation}
By \eqref{n:eq:neck-Xinit}, each fixed pole satisfies these bounds
on some early half-line whose endpoint may depend on the pole.
In Lemma~\ref{n:lem:neck-growing} through Lemma~\ref{n:lem:neck-res},
we take $\tau$ sufficiently negative, with a threshold depending
only on $K$ and the original solution. The estimates are uniform
over all poles satisfying \eqref{n:eq:neck-prov}, including those
off the line \eqref{n:eq:neck-pole}.

\begin{lemma}[Local control on a growing interval]\label{n:lem:neck-growing}
Assume \eqref{n:eq:neck-prov} and write $\eps=\ess^{\tau/2}$.
Fix $\ell>0$ sufficiently small. For any
$|z_*|\leq2\ell\sqrt{|\log\eps|}+2$, recenter at
\begin{equation*}
 X_*=(Z+z_*/\eps,t_0).
\end{equation*}
For every sequence $\tau\to-\infty$ with these choices, the
energy measures in \eqref{n:eq:neck-ordinary} at thickness $\eps$
and pole $X_*$, normalized by $\sigma$, converge locally at negative
times to the shrinking cylinder of multiplicity one. The exterior
well is $+1$. Thus Corollary~\ref{n:in:neck-local} and
\eqref{n:eq:neck-absorb} apply with uniform constants on fixed boxes.
At time $\tau$ we have, on unit boxes in $|z|\leq 2\ell\sqrt{|\log\eps|}$,
\begin{equation}\label{n:eq:neck-grown}
 \|h^X(\cdot,\tau)\|_{C^{1,1/2}}\leq C_K\eps^{\,1-C\ell^2}
\end{equation}
with a fixed $C$ independent of small $\ell$. Here $C^{1,1/2}$
refers to spatial derivatives at that time. On every interval
of fixed length ending at $\tau$, \eqref{n:eq:neck-block} holds
uniformly in $X$.
\end{lemma}

\begin{proof}
Let $e_z$ be the unit axial vector. With
$\zeta_*=z_*\exp((\nu-\tau)/2)$, we have
\begin{align*}
 &u\left(\frac{y'}{\eps(\nu)},Z+\frac{z_*}{\eps(\tau)}
     +\frac{z-\zeta_*}{\eps(\nu)},t_0-\eps(\nu)^{-2}\right)\\
 &\qquad=u\left(\frac{y'}{\eps(\nu)},Z+\frac z{\eps(\nu)},
      t_0-\eps(\nu)^{-2}\right),\qquad P(y-\zeta_*e_z)=P(y).
\end{align*}
For $\nu\le\tau$, $|\zeta_*|\le|z_*|$ and
\begin{equation*}
 -|y-\zeta_*e_z|^2/4
 \le -(1/4-a_*)|y|^2+\big(1/(16a_*)-1/4\big)\zeta_*^2 .
\end{equation*}
Thus $J_0^{X_*}(\nu)\le C_K\eps^{-C\ell^2}\exp(\nu)$ by
\eqref{n:eq:neck-prov}. For $\nu\ge\tau$ use
$(J_0^{X_*})'\le C J_0^{X_*}$ from \eqref{n:eq:neck-wid}
directly at the new pole. Consequently, for every fixed $L>0$
and compact box $\Omega$,
\begin{equation}\label{n:eq:neck-localwt}
 \int_\Omega P^2 e^{X_*}(\nu)\dd y
 \leq C_{\Omega,L,K}\eps^{-C\ell^2}\exp(\nu)
 \quad\text{for }\nu\leq \tau+L .
\end{equation}
The exponent loss is independent of $L$. In particular, we may
choose $\ell$ before specifying the compact interval of negative
ordinary times.

For the phase estimate at $X_*$, evaluate $u$ at
\begin{equation*}
 \left(\frac{y'}{\eps(\nu)}, Z+\frac{z_*}{\eps(\tau)}
       +\frac z{\eps(\nu)},t_0-\eps(\nu)^{-2}\right),\qquad
 \partial_\nu u=\eps(\nu)^{-2}u_t-
      \frac{y\cdot\nabla_x u}{2\eps(\nu)} .
\end{equation*}
For $0\le\psi\in C_c^\infty(\{P\ne0\})$, we have
\begin{align*}
 \left|\frac{d}{d\nu}\int\psi\Phi(u)\dd y\right|
 &=\frac1\sigma\left|\int\psi\sqrt{2W(u)}\,\partial_\nu u\dd y\right|\\
 &\le C_\psi\left(\int_{\operatorname{supp}\psi}\eps(\nu)|\partial_\nu u|^2\dd y\right)^{1/2}
       \left(\int_{\operatorname{supp}\psi}\frac{P^2 W(u)}{\eps(\nu)}\dd y\right)^{1/2}\\
 &\leq C_\psi \av{\cD^{X_*}}^{1/2}
       \left(\int_{\operatorname{supp}\psi} P^2e^{X_*}\dd y\right)^{1/2}.
\end{align*}
Here $|P|$ is bounded below on the support and $X_*$ is fixed
during integration from $-\infty$ to $\tau+L$. At this individual
pole we know the phase in the remote past by convergence at fixed
poles. By \eqref{n:eq:neck-stress},
$\int\av{\cD^{X_*}}\dd s\le1$ independently of $X_*$. Combining
this with \eqref{n:eq:neck-localwt} and applying Cauchy--Schwarz
in time bounds the total variation by
\begin{equation*}
 C_{\psi,L,K}
 \left(\int_{-\infty}^{\tau+L}\eps(\tau)^{-C\ell^2}\exp(s)\dd s
 \right)^{1/2}\le C_{\psi,L,K}\eps^{1-C'\ell^2}.
\end{equation*}
With tests supported on either side, for every compact
$\Omega$ and every sufficiently small $b>0$,
\begin{align*}
 \sup_{|\nu-\tau|\le L}\int_\Omega
     |\Phi(u)-\one_{\{P>0\}}|\dd y
 &\le |\Omega\cap\{|P|\le b\}|+C_{\Omega,b,L,K}\eps^{1-C'\ell^2}
 \longrightarrow0
\end{align*}
by letting $\eps\downarrow0$ and then $b\downarrow0$.
By \eqref{n:eq:neck-growth}, along any sequence of slices in
this block, every local weak limit $\mu$ of $e^{X_*}\dd y$
satisfies
\begin{align*}
 \mu&\ge\sigma|D\one_{\{P>0\}}|=\sigma\HH^k\lfloor C_{-1},\\
 0&\le\int\rho\dd\mu-\sigma\int_{C_{-1}}\rho\dd\HH^k
 \le\sigma\lambda-\sigma\lambda=0 .
\end{align*}
Here $e^{X_*}\ge\sigma|\nabla_y\Phi(u)|$ and $\cF^{X_*}\le1$.
Since $\rho>0$, equality holds in the measure inequality.
The change to ordinary coordinates in
Proposition~\ref{n:prop:neck-one} gives the space-time convergence
required by Corollary~\ref{n:in:neck-local}. In these
coordinates the estimates hold on fixed interior boxes with
constants uniform over all the indicated choices. Otherwise a
sequence of counterexamples would have the same smooth limit, and
the same local estimates would hold along that sequence.

To get \eqref{n:eq:neck-grown}, apply
Lemma~\ref{n:lem:neck-local} in fixed boxes at $X_*$ with the
bound \eqref{n:eq:neck-localwt} and a fixed delay. Then translate
back at time $\tau$. At $X$ the convergence gives the collar and
height assumptions of Lemma~\ref{n:lem:neck-gap}, hence the
asserted block estimate.
\end{proof}

We also need exponential absorption outside a fixed annulus
about $R$ in $|y|\leq\ell\sqrt{|\log\eps|}$, both at $\tau$
and on earlier slices satisfying \eqref{n:eq:neck-prov}.
For bounded $r$ this follows from Lemma~\ref{n:lem:neck-growing}.

Now take a sequence of points with $r\to\infty$ in this region.
In ordinary coordinates normalized at $X$ with thickness $\eps$,
consider the ball of any fixed radius about each spatial point at
the earlier time $-2$. Its energy tends to zero. Indeed, the
corresponding similarity time is $\tau-\log2$, and the spatial
coordinates are divided by $\sqrt2$. On the resulting box
$|P|\ge1$ for large indices. Removing the weight $\rho W_{a_*}$
in \eqref{n:eq:neck-prov} costs at most
$C\eps^{-C\ell^2}$ there. The energy is therefore bounded by
$C_K\eps^{2-C\ell^2}$, which tends to zero for our choice of
$\ell$.

By the marked-point lower bound on the earlier slice $-2$ and
the tail estimate from \eqref{n:eq:neck-growth}, the chosen central
band misses a fixed small parabolic neighborhood of the original
point at time $-1$. Hence \eqref{n:eq:neck-absorb} applies there.
Its exponential decay absorbs all powers of $\eps^{-1}$ and $1+|y|$
introduced by differentiation in similarity coordinates.

\Needspace*{12\baselineskip}
\subsubsection{A weak estimate to second order}

\begin{lemma}[Testing against the backward semigroup]\label{n:lem:neck-weak}
Under \eqref{n:eq:neck-prov}, for every function $\psi$ on
$\Sph^{k-1}\times\R$ with bounded continuous spatial derivatives
through order two, we have
\begin{equation}\label{n:eq:neck-weak}
 \left|M_\psi^X(\tau)-M^X(\tau)\int\psi\dd\gamma
             -B\eps\int z\psi\dd\gamma\right|
 \leq C_K\eps^2\|\psi\|_{C^2}.
\end{equation}
Here $M_\psi$ uses the radial cutoff and $M$ is the full constant
moment.
\end{lemma}

\begin{proof}
First take $\psi$ smooth and bounded with bounded derivatives
and $\int\psi\dd\gamma=0$. For $t\ge0$ the spherical heat
semigroup and the axial Ornstein--Uhlenbeck semigroup give
\begin{equation}\label{n:eq:neck-S}
 \|\exp(t\cL)\psi\|_{2,1}\leq C\exp(t/2)\|\psi\|_{C^2},\qquad
 \exp(-t/2)\exp(t\cL)\psi\longrightarrow\Prj_{1/2}\psi
\end{equation}
locally uniformly in the second assertion. Here $\Prj_{1/2}$
denotes orthogonal projection onto the span of
$z,\theta_1,\ldots,\theta_k$. On data of angular mean zero,
the spherical heat operator and its first two angular derivatives
have sup norm bounds $C\exp(-t/2)$ for $t\geq1$, by the spectrum
and smoothing at time one. For the angular average, denoted here by $\psi(z)$, Mehler's
formula gives
\begin{align*}
 \big|\ess^{-t}\exp(t\cL)\psi(z)\big|
 &=\left|\int_\R
  \big[\psi(\ess^{-t/2}z+\sqrt{1-\ess^{-t}}\,s)-\psi(s)\big]\dd\gamma_1(s)\right|\\
 &\le\|\psi\|_{C^1}\int_\R\big(\ess^{-t/2}|z|+\ess^{-t}|s|\big)\dd\gamma_1(s)
 \le C\ess^{-t/2}(1+|z|)\|\psi\|_{C^1},\\
 \partial_z^m\exp(t\cL)\psi
 &=\ess^{-mt/2}\exp(t\cL)\partial_z^m\psi,\qquad m=1,2 .
\end{align*}
Spectral convergence
followed by local smoothing gives the limit. On short intervals
use boundedness on $C^2$.

In \eqref{n:eq:neck-mom} use $\varphi=\exp((\tau-\nu)\cL)\psi$.
By \eqref{n:eq:neck-err} and Lemma~\ref{n:lem:neck-growing},
\begin{align*}
 \frac{d}{d\nu}M^X_{\exp((\tau-\nu)\cL)\psi}(\nu)
 &=(M^X_\varphi)'(\nu)+M^X_{\partial_\nu\varphi}(\nu)
  =(M^X_\varphi)'(\nu)-M^X_{\cL\varphi}(\nu),\\
 \big|M^X_\psi(\tau)-M^X_{\exp(L\cL)\psi}(\tau-L)\big|
 &\le C_K\|\psi\|_{C^2}\sum_{j\ge0}\ess^{j/2}\eps^2\ess^{-j}
 \le C_K'\|\psi\|_{C^2}\eps^2.
\end{align*}
Approximation in $C^2$ on compact sets with uniformly bounded
$C^2$ norms extends the integral identity and the error estimate
to the stated tests. Now let $L\to\infty$ at \emph{fixed} $X$.
In the initial term,
$\eps\exp(-L/2)$ from \eqref{n:eq:neck-Xfixed} combines with
$\exp(L/2)$ from \eqref{n:eq:neck-S} to give $\eps$.
Since the normalized tests grow at most linearly,
\eqref{n:eq:neck-rad1} and the Gaussian tail bound give
\begin{equation*}
 \lim_{L\to\infty} M^X_{\exp(L\cL)\psi}(\tau-L)
 = B\eps\int z\Prj_{1/2}\psi\dd\gamma=B\eps\int z\psi\dd\gamma.
\end{equation*}
For general $\psi$ apply this to $\psi-\int\psi\dd\gamma$.
Replacing the cutoff extension of the constant by the full one
costs $O(H_X(\tau)^2)\|\psi\|_{C^0}$. This proves
\eqref{n:eq:neck-weak} uniformly. Only the evaluation of the
initial term used a limit at a fixed pole.
\end{proof}

\begin{corollary}[Uniform graph rate]\label{n:cor:neck-rate}
There exist fixed $\ell,\delta>0$ such that, under \eqref{n:eq:neck-prov},
\begin{equation}\label{n:eq:neck-rate}
 \|h^X(\cdot,\tau)-B\eps z\|_{C^1(\{|z|\leq\ell\sqrt{|\log\eps|}\})}
 \leq C_K\eps^{1+\delta}.
\end{equation}
\end{corollary}

\begin{proof}
At the point under consideration take a smooth nonnegative
mollifier $\psi$ supported in a ball of radius $\eps^\alpha$,
with integral one against $\gamma$. Since the cylinder has
dimension $k$, $\|\psi\|_{C^2}\leq C\eps^{-(k+2)\alpha-C\ell^2}$
uniformly for small fixed $\ell$. In \eqref{n:eq:neck-weak} replace the first
moment by $\int h^X\psi\dd\gamma$. By \eqref{n:eq:neck-rad1},
Lemma~\ref{n:lem:neck-growing} and the exponential bound away
from the layer on the support of the radial cutoff, the error
is $O_K(\eps^{2-C\ell^2})$. By \eqref{n:eq:neck-grown}, replacing
the average of $h^X-B\eps z$ by its value at the center costs
$C_K\eps^{1+\alpha-C\ell^2}$. The absolute value at the center
is therefore bounded by
\begin{equation*}
 C_K\left(\eps^{5/4}
  +\eps^{2-(k+2)\alpha-C\ell^2}
  +\eps^{1+\alpha-C\ell^2}\right).
\end{equation*}
Take $\alpha=1/(4(k+2))$ and then $\ell$ sufficiently small that
each exponent loss $C\ell^2$ is less than $\alpha/12$.
On slightly larger boxes the value estimate and the difference
quotient with step $\eps^{\alpha/3}$ give
\begin{align*}
 \|h^X-B\eps z\|_\infty&\le C_K\eps^{1+\alpha/2},\\
 \|\nabla_{\theta,z}(h^X-B\eps z)\|_\infty
 &\le C_K\left(\eps^{-\alpha/3}\eps^{1+\alpha/2}
        +\eps^{\alpha/6}\eps^{1-C\ell^2}\right)
 \le C_K'\eps^{1+\alpha/12}
\end{align*}
by \eqref{n:eq:neck-grown}. This proves \eqref{n:eq:neck-rate}.
\end{proof}

\subsubsection{The resonant mean and its dependence on the pole}

\begin{lemma}[The resonant mean]\label{n:lem:neck-res}
Under \eqref{n:eq:neck-prov}, for a possibly smaller $\delta>0$
we have, for $a=0,a_*$,
\begin{gather}
 J_a^X(\tau)=\eps^2\int\exp(a(R^2+z^2))(\nu_2+B^2z^2)\dd\gamma+O_K(\eps^{2+\delta}),
       \label{n:eq:neck-Jrate}\\
 \frac{M^X(\tau)-J_0^X(\tau)/(2R)}{\eps^2}+\frac{\nu_2+2B^2}{2R}\tau
    =\Lambda_X+O_K(\eps^\delta),\label{n:eq:neck-Lambda}
\end{gather}
where $\Lambda_X$ is the limiting value of the left side as $\tau\to-\infty$.
\end{lemma}

\begin{proof}
Work on the growing region $|y|\leq A=\ell\sqrt{|\log\eps|}$,
decreasing $\ell$ by a fixed factor if necessary. For $J_a$,
\eqref{n:eq:neck-broad} from $\tau-1$ bounds the outer integral by
$C_K\exp(-cA^2)\eps^2$. In the inner region use
\eqref{n:eq:neck-rate} and \eqref{n:eq:neck-rad2}, together with
the exponential absorption outside the annulus proved after
Lemma~\ref{n:lem:neck-growing}. Integrate over a full fixed
annulus for $|z|\le A/2$ and use the outer estimate with
$A/2$ for the rest. On the annulus we have
\begin{equation*}
 (h^X)^2=B^2\eps^2 z^2+O_K(\eps^{2+\delta}(1+|z|)),\qquad
 |\nabla_{\theta,z}h^X|\le C_K\eps .
\end{equation*}
By \eqref{n:eq:neck-rad2}, for $a=0,a_*$,
\begin{align*}
 &\left|J_a^X(\tau)-\eps^2\int\ess^{a(R^2+z^2)}(\nu_2+B^2z^2)\dd\gamma\right|\\
 &\quad\le C_K\int_{|s|\le A/2}\ess^{a s^2}
  \big[\eps^3(1+|s|)^3+\eps^{2+\delta}(1+|s|)\big]\dd\gamma_1(s)\\
 &\qquad+C_K\eps^2\left(\ess^{-cA^2}
         +\int_{|s|> A/2}\ess^{a s^2}(1+s^2)\dd\gamma_1(s)\right)\\
 &\quad\le C_K'\eps^2\big(\eps+\eps^\delta+\eps^{c'\ell^2}\big).
\end{align*}
This proves \eqref{n:eq:neck-Jrate} after decreasing $\delta$.

For the remainder in \eqref{n:eq:neck-mean}, \eqref{n:eq:neck-block} gives
\begin{align*}
 &\int_{\tau-1}^\tau\av{\one_{\{|y|>A/2\}}\big((1+|P|)\omega+P^2\cD\big)}\dd s
 \le C_K\ess^{-cA^2}\eps^2,\\
 &\int_{\tau-1}^\tau\av{\one_{\{|y|>A/2\}}|P|\cD}\dd s\\
 &\qquad\le\ess^{-a_* A^2/8}
 \left(\int_{\tau-1}^\tau\av{W_{a_*}P^2\cD}\dd s\right)^{1/2}
 \left(\int_{\tau-1}^\tau\av{\cD}\dd s\right)^{1/2}
 \le C_K\ess^{-cA^2}\eps^2.
\end{align*}

In the inner region use the ordinary chart at each slice,
recentered axially as in Lemma~\ref{n:lem:neck-growing}. Slightly
larger boxes about each point still lie in the available axial
window. In the fixed graph annulus, at any point outside the tube
$|d_{\rm sign}|\leq\eps^{1/2}$, a
backward ball of radius $c\eps^{1/2}$ stays clear of a wide
central band. Indeed, the graph speed is uniformly bounded in that
chart, so the sheet moves by at most $C\eps$ over the time interval,
and every point of the band lies within $C\eps$ of the sheet.
Outside the annulus use the absorption
already proved after Lemma~\ref{n:lem:neck-growing}. Thus
\eqref{n:eq:neck-absorb} gives exponential decay at least
$\exp(-c'/\sqrt\eps)$, including for the ordinary time
derivative. This absorbs all powers of $\eps^{-1}$ and
$1+|y|$ in the change to similarity variables and in $\cD$.
Inside the tube, by \eqref{n:eq:neck-rate} and
\eqref{n:eq:neck-block},
\begin{align*}
 |P|&\le C\big(|h^X|+|d_{\rm sign}|\big)
   \le C_K\big(\eps(1+A)+\eps^{1/2}\big)\le C_K'\eps^{1/2},\\
 \int_{\tau-1}^\tau\av{\one_{\{|P|\le C_K'\eps^{1/2}\}}
       \left[|P|\omega+(|P|+P^2)\cD\right]}\dd s
 &\le C_K\eps^{1/2}\int_{\tau-1}^\tau\av{\omega+\cD}\dd s
 \le C_K'\eps^{5/2}.
\end{align*}

At time $\nu\in[\tau-1,\tau]$ it remains to estimate
$\eps(\nu)r^{-2}|\nabla_\theta u|^2$. By \eqref{n:eq:neck-rate}
the angular component of the normal at the foot of the normal segment
is $O_K(\eps^{1+\delta})$. As in \eqref{n:eq:neck-tilt},
the direction of the transverse position changes by
$O_K(|d_{\rm sign}|\eps^{1+\delta})$ along that segment. Thus
\eqref{n:eq:neck-profile} gives in the tube
\begin{align*}
 \eps(\nu)r^{-1}|\nabla_\theta u|
 &\le C_K\big(\eps^{1+\delta}G'(d_{\rm sign}/\eps(\nu))+\eps^2\big),\\
 \av{\one_{\{|d_{\rm sign}|\le\eps^{1/2}\}}\eps(\nu)r^{-2}|\nabla_\theta u|^2}
 &\le C_K\left(\eps^{2+2\delta}\int_\R G'(s)^2\dd s+\eps^3\right)
\end{align*}
with the integral restricted to the inner region.

By \eqref{n:eq:neck-mean}, \eqref{n:eq:neck-Jrate} and
$\int z^2\dd\gamma=2$,
\begin{align*}
 &\int_{\tau-1}^\tau\left|\frac{d}{ds}
  \left[\ess^{-s}\left(M^X(s)-\frac{J_0^X(s)}{2R}\right)
  +\frac{\nu_2+2B^2}{2R}s\right]\right|\dd s\\
 &\qquad\le\frac1{2R}\int_{\tau-1}^\tau
   \big|\nu_2+2B^2-\ess^{-s}J_0^X(s)\big|\dd s
   +C_K\eps^{-2}\eps^{2+\delta}
 \le C_K'\eps^\delta .
\end{align*}
The same bound on $[\tau-j-1,\tau-j]$ is
$C_K'\eps^\delta\ess^{-j\delta/2}$ by \eqref{n:eq:neck-prov}. Thus
\begin{equation*}
 \sum_{j\ge0} C_K'\eps^\delta\ess^{-j\delta/2}
 =\frac{C_K'\eps^\delta}{1-\ess^{-\delta/2}} ,
\end{equation*}
which proves existence of the limit and \eqref{n:eq:neck-Lambda}.
\end{proof}

\begin{lemma}[Change of pole]\label{n:lem:neck-change}
For every fixed axial pole,
\begin{equation}\label{n:eq:neck-Lambda-law}
 \Lambda_X=\Lambda_0+BZ-\tfrac R2 t_0 .
\end{equation}
\end{lemma}

\begin{proof}
For each fixed $X$ the provisional bounds hold on a sufficiently
early half-line, so both constants are defined. Compare the two
coordinate systems at the same physical time. We have
\begin{equation}\label{n:eq:neck-shift}
 \beta=\sqrt{1-t_0\eps^2},\qquad
 \tau'=\tau-2\log\beta,\qquad
 y=\beta\hat y-\eps Z e_z,\qquad
 P(y)=\beta^2 P(\hat y)-\tfrac12 t_0\eps^2 R^2 .
\end{equation}
Here $e_z$ is the unit axial vector, and the hatted coordinates
are based at the zero pole at time $\tau'$. The thickness there
is $\eps/\beta$. At the common physical point,
\begin{align*}
 e^X(y,\tau)\dd y
 &=\eps^{-1}\big(\tfrac12|\nabla_x u|^2+W(u)\big)
                    \beta^{k+1}\dd\hat y
   =\beta^k e^0(\hat y,\tau')\dd\hat y.
\end{align*}
The Gaussian ratio is
\begin{equation*}
 \exp\!\big(t_0\eps^2|\hat y|^2/4+\beta\eps Z\hat z/2
            -\eps^2 Z^2/4\big)
 =1+\tfrac12\eps Z\hat z
   +O_X\big(\eps^2(1+|\hat y|^4)\exp(b|\hat y|^2)\big)
\end{equation*}
for each fixed small $b>0$ and all sufficiently negative $\tau$.
Take $2b<a_*$ and apply Cauchy--Schwarz with the bound for $H_0$.
For $J_0$ the change of Gaussian contributes $O_X(\eps H_0^2)$ and
the change of $P$ contributes $O_X(\eps^2 H_0+\eps^4)$. Evaluating the
moments on the right at $\tau'$ gives
\begin{align*}
 M^X(\tau)&=M^0+\tfrac12\eps Z M_z^0-\tfrac R2 t_0\eps^2\cF^0+O_X(\eps^3),\\
 J_0^X(\tau)&=J_0^0+O_X(\eps^3).
\end{align*}
By \eqref{n:eq:neck-Xinit} and \eqref{n:eq:neck-shift},
\begin{align*}
 (\ess^{-\tau}-\ess^{-\tau'})\left(M^0-\frac{J_0^0}{2R}\right)
 &=t_0\left(M^0-\frac{J_0^0}{2R}\right)=O_X((1+|\tau|)\eps^2),\\
 \Lambda_X-\Lambda_0
 &=\lim_{\tau\to-\infty}\left[\frac{Z M_z^0}{2\eps}-\frac R2t_0\cF^0
          +\frac{\nu_2+2B^2}{2R}(\tau-\tau')\right]
 =BZ-\frac R2t_0.
\end{align*}
\end{proof}

\begin{proposition}[Uniformity on a line of poles]\label{n:prop:neck-uniform}
There is a time $\tau_*$, independent of $Z$, such that every
pole on \eqref{n:eq:neck-pole} satisfies \eqref{n:eq:neck-prov}
up to $\tau_*$. Thus Lemmas~\ref{n:lem:neck-growing},
\ref{n:lem:neck-weak} and \ref{n:lem:neck-res} and
Corollary~\ref{n:cor:neck-rate} hold uniformly on the line for
$\tau\leq \tau_*$.
\end{proposition}

\begin{proof}
On \eqref{n:eq:neck-pole}, \eqref{n:eq:neck-Lambda-law} gives
$\Lambda_X=\Lambda_0+BZ-\tfrac R2(2BZ/R)=\Lambda_0$.
Under \eqref{n:eq:neck-prov}, \eqref{n:eq:neck-Jrate}--\eqref{n:eq:neck-Lambda} give
\begin{align*}
 H_X(\tau)^2/\eps^2
 &=\int\exp(a_*(R^2+z^2))(\nu_2+B^2z^2)\dd\gamma+O_K(\eps^\delta)<K^2/4,\\
 |M^X(\tau)|&\leq C_K(1+|\Lambda_0|+|\tau|)\eps^2
              <\tfrac12\eps^{5/4}
\end{align*}
for all $\tau\le\tau_*$ with a common sufficiently negative
$\tau_*$. Fix any pole on the line. By \eqref{n:eq:neck-Xinit}
the provisional inequalities hold strictly on an early half-line.
If either failed before or at $\tau_*$, continuity would give
a first equality with both bounds valid throughout its past,
contradicting the strict improvements. The endpoint $\tau_*$ is
therefore common to all poles even though the starting times may
vary.
\end{proof}
\subsection{Rigidity on the fast branch}\label{n:sec:neck-fast}

For a point $(x',Z,t)$ set
\begin{equation*}
 S=\frac{2B}{R}Z-t .
\end{equation*}
If $S>0$, use the pole $(Z,2BZ/R)$ on
\eqref{n:eq:neck-pole}. The point then has normalized axial
coordinate $z=0$ on the slice with $\eps=S^{-1/2}$.
Proposition~\ref{n:prop:neck-uniform} gives a common lower
threshold for $S$ at all axial locations.

\begin{lemma}[All central levels]\label{n:lem:neck-central}
Fix a compact interval $I\Subset(-1,1)$ containing $G(0)$.
For all sufficiently large $S$, the levels $\alpha\in I$ form
a single ordered family of radial graphs. Uniformly as $S\to+\infty$,
\begin{equation}\label{n:eq:neck-phys}
 r=\rho_\alpha(\theta,Z,t)=R\sqrt S+G^{-1}(\alpha)+O(S^{-\delta/2}),\qquad
 \|\nabla_\theta\rho_\alpha\|_{C^0}=o(1),\qquad\alpha\in I.
\end{equation}
Here we may decrease the exponent $\delta>0$ in
\eqref{n:eq:neck-rate}. On these levels,
\begin{equation}\label{n:eq:neck-grad}
 \begin{split}
 u_r&=G'(G^{-1}(\alpha))+o(1),\\
 \sqrt S\,u_Z&=-B G'(G^{-1}(\alpha))+o(1),\\
 \sqrt S\,u_t&=\tfrac R2 G'(G^{-1}(\alpha))+o(1).
 \end{split}
\end{equation}
As $S\to+\infty$, the solution tends uniformly to $-1$ for bounded
$r$. If $B>0$, the part of the central band in $\{S\leq S_0\}$
has $r$ bounded and $S$ bounded below for every fixed $S_0$.
More precisely, $u\to+1$ uniformly as $r+\sqrt{|S|}\to\infty$
within this region.
\end{lemma}

\begin{proof}
We first exclude central points far from the axis in rescaled
coordinates. Suppose $S_i\to+\infty$ and $r_i/\sqrt{S_i}\to\infty$
at such points. Rescale about the pole $(Z_i,2BZ_i/R)$ by the
length $L_i=r_i$. The marked point has
radial coordinate one, axial coordinate zero and normalized time
$-S_i/L_i^2\to0$. By Proposition~\ref{n:prop:neck-uniform} and
Lemma~\ref{n:lem:neck-growing} the energy converges to that of the
shrinking cylinder on each fixed earlier slice $-b$, $b>0$.
Apply the Gaussian lower bound for marked points from
Subsection~\ref{n:sub:neck-elem} on this slice. The pole lies
one physical time unit after the mark, so its normalized time
tends to zero. Along a subsequence its rescaled transverse
position tends to a unit vector $v$. The area ratios
\eqref{n:eq:neck-growth} allow passage to the limit for the
varying Gaussian. On the limiting cylinder, integrating out
the axial direction bounds the normalized integral by
\begin{equation*}
 (4\pi b)^{-(k-1)/2}|\Sph^{k-1}|(R\sqrt b)^{k-1}
       \exp\!\left(-\frac{(1-R\sqrt b)^2}{4b}\right).
\end{equation*}
This tends to zero as $b\downarrow0$, contrary to the uniform
lower bound.

Next suppose $B>0$ and $S_i\leq S_0$, with
$r_i+\sqrt{|S_i|}\to\infty$ at central points. Rescale about the
same poles with $L_i=\max(r_i,\sqrt{|S_i|})$. Along a subsequence
the rescaled times $-S_i/L_i^2$ tend to $t_*\ge0$ and the transverse
radii to $r_*\in[0,1]$. If $t_*=0$ then $r_*=1$, so the preceding
argument applies. If $t_*>0$, the width of the limiting Gaussian
on the slice at $-b$ stays bounded below as $b\downarrow0$.
Integration in the axial variable bounds its mass on the
cylinder by
\begin{equation*}
 |\Sph^{k-1}|(R\sqrt b)^{k-1}
       (4\pi(t_*+b))^{-(k-1)/2}\longrightarrow0 ,
\end{equation*}
since $k\ge2$. Again we contradict the lower bound.

For large positive $S$, convergence at the axial pole is uniform
for bounded normalized radii. The first exclusion confines all
central levels to this region. At $z=0$, \eqref{n:eq:neck-rate},
\eqref{n:eq:neck-profile} and Lemma~\ref{n:lem:neck-local} give
\begin{align*}
 \rho_{G(0)}&=\sqrt S\,(R+h^X(\theta,0,\tau))=R\sqrt S+O(S^{-\delta/2}),\\
 \alpha&=G(d/\eps)+O(\eps^2),\qquad d/\eps=G^{-1}(\alpha)+O(\eps^2),\\
 \rho_\alpha-\rho_{G(0)}
 &=\sqrt S\,d(1+O(\eps^2))=G^{-1}(\alpha)+O(S^{-1}).
\end{align*}
Here $\min_{\alpha\in I}G'(G^{-1}(\alpha))>0$ and
$|\nabla_{\theta,z}h^X|=O(\eps)$. Evaluate the slopes of $h^X$ at the foot of
the normal and the derivatives of $u$ on the $\alpha$-level.
\begin{align*}
 \partial_z h^X&=B\eps+O(\eps^{1+\delta}),\qquad
 |\nabla_\theta h^X|=O(\eps^{1+\delta}),\\
 \nabla_x u&=G'(G^{-1}(\alpha))\nabla_y d+O(\eps^2),\\
 u_r&=G'(G^{-1}(\alpha))(1+O(\eps^2))+O(\eps^2),\\
 u_Z&=-B\eps G'(G^{-1}(\alpha))+O(\eps^{1+\delta}),\\
 |\nabla_\theta\rho_\alpha|&=|\nabla_\theta u|/u_r
        \le C r\eps^{1+\delta}=O(\eps^\delta).
\end{align*}
The normal is constant along each normal segment, with the angular
estimate of Lemma~\ref{n:lem:neck-res}. With pole and scale held
fixed during differentiation, convergence of the rescaled radial
velocities at time $-1$ gives
\begin{align*}
 \sqrt S\,\partial_t\rho_\alpha&=-R/2+o(1),\\
 0&=\partial_t[u(\rho_\alpha\theta,Z,t)]=u_t+u_r\partial_t\rho_\alpha,\\
 \sqrt S\,u_t&=(R/2+o(1))u_r=\tfrac R2G'(G^{-1}(\alpha))+o(1).
\end{align*}
The lower well is on the
inside by the orientation at the recentered pole, and bounded
$r$ corresponds to a normalized transverse coordinate tending
to zero. The local well estimate then gives uniform convergence
to $-1$ there.

Finally, let $B>0$ and consider $S\leq S_0$. Choose $S_1>S_0$
large enough for the graph description. Apply the second exclusion
with upper bound $S_1$ to a band containing both $I$ and $G(0)$
in its interior. At $S_1$ the high phase lies outside the graph.
Starting at a point with $r+\sqrt{|S|}$ sufficiently large, first
increase $r$ and then change $S$ to $S_1$ by varying $t$ at fixed
$Z$ and fixed large radius. The path misses the band and ends
outside the graph at $S_1$. Taking arbitrarily wide bands gives
the asserted uniform convergence to $+1$.
\end{proof}

Choose $\eta_0>0$ so small that $G(0)$ lies in the interior of
$I=[-1+\eta_0,1-\eta_0]$ and $W''\geq\kappa>0$ on the two
closed well intervals $[-1,-1+\eta_0]$ and $[1-\eta_0,1]$.
Recall that $\min_{\alpha\in I} G'(G^{-1}(\alpha))>0$.

We shall use the following comparison repeatedly. Suppose a bounded
smooth difference $w$ satisfies $(\partial_t-\Delta+\kappa)w\leq0$
on $\{w>0\}$ for all $t\le t_*$. Convex approximation of the
positive part shows that $w_+$ is a bounded distributional
subsolution of the same inequality. Comparison with the spatially
constant solution starting at $\sup w_+(\cdot,t_0)$ gives
\begin{equation*}
 \sup w_+(\cdot,t)\le \ess^{-\kappa(t-t_0)}
                         \sup w_+(\cdot,t_0),\qquad t_0<t\le t_*.
\end{equation*}
One can first compare on large balls by adding a positive multiple
of $1+|x|^2+2n(t-t_0)$ and then send that multiple to zero.
Letting $t_0\to-\infty$ gives $w\le0$. This holds also on a
half-space with zero boundary values. For two solutions, the
mean value theorem gives the required inequality wherever their
values lie in the same well interval. For a bounded linearized
solution it therefore suffices to verify the desired sign where
$u\in I$.

\subsubsection{The product}

For $B=0$ and $a>0$, \eqref{n:eq:neck-grad} gives
\begin{align*}
 \sqrt{-t}\,(\pm u_Z-a u_t)&=-\tfrac{aR}2G'(G^{-1}(u))+o(1)<0
       &&(u\in I,\ t\ll-1),\\
 (\partial_t-\Delta+W''(u))(\pm u_Z-a u_t)&=0
       &&\text{on }\R^n\times\R .
\end{align*}
By the preceding comparison and then forward comparison,
\begin{equation*}
 |u_Z|\le a u_t\quad(a>0)
 \quad\Longrightarrow\quad u_t\ge0,\qquad
 |u_Z|\le\lim_{a\downarrow0}a u_t=0 .
\end{equation*}
Strong comparison gives $u_t>0$ by \eqref{n:eq:neck-grad}.

For $\psi\in C_c^\infty(\R)$ with $\int_\R\psi(s)\dd s=1$ and
$\phi\in C_c^\infty(\R^k)$, the cylindrical convergence and
$u_Z=0$ yield, at each $t<0$,
\begin{align*}
 &\int_{\R^k}\phi(y')L\left(\tfrac12|\nabla_{x'}u|^2+W(u)\right)(Ly',0,L^2t)\dd y'\\
 &\qquad=\int_{\R^n}\phi(y')\psi(z)L
        \left(\tfrac12|\nabla_x u|^2+W(u)\right)(Ly',Lz,L^2t)\dd y'\dd z\\
 &\qquad\xrightarrow[L\to\infty]{}\sigma
          \int_{\Sph^{k-1}(R\sqrt{-t})}\phi(y')\dd\HH^{k-1}.
\end{align*}
Thus the transverse blow-down is the shrinking sphere with
multiplicity one.

For $|x'|\le A\sqrt{-t}$ use
Corollary~\ref{n:in:neck-local}(ii). Choose $A$ so large that
Lemma~\ref{n:lem:neck-central} gives $u>1-\eta_0$ throughout
$|y'-x'|<\sqrt{-t}$, $2t<\tau\le t$ whenever $|x'|\ge A\sqrt{-t}$.
By \eqref{n:eq:neck-absorb},
\begin{equation*}
 0\le(2W(u)-|\nabla u|^2)(x',Z,t)
 \le\begin{cases}
 C_A|t|^{-1},& |x'|\le A\sqrt{-t},\\
 C(1-u)^2\le C\ess^{-c\sqrt{-t}},& |x'|> A\sqrt{-t}.
 \end{cases}
\end{equation*}
We treat transverse symmetry and uniqueness for the product and
the translator together below.

\subsubsection{Monotonicity and translation}

Assume $B>0$ and set $c=R/(2B)$, so $S=Z/c-t$. We first prove
\begin{equation}\label{n:eq:neck-mon}
 u_Z<0 \quad\text{on space-time}.
\end{equation}
For $S=Z/c-t$ sufficiently large, \eqref{n:eq:neck-grad}
gives $u_Z<0$ on $\{u\in I\}$ along the whole forward axial ray.
For $a>0$,
\begin{align*}
 &\min\{1-\eta_0,\max\{-1+\eta_0,u(x',Z+a,t)\}\}\\
 &\qquad-\min\{1-\eta_0,\max\{-1+\eta_0,u(x',Z,t)\}\}\\
 &\quad=\int_0^a\one_{\{|u(x',Z+s,t)|<1-\eta_0\}}u_Z(x',Z+s,t)\dd s\le0.
\end{align*}
Thus a violation of $u(x',Z+a,t)\le u(x',Z,t)$ can occur here
only within a common well. For the remaining points take $S_0$
to be the threshold above. Lemma~\ref{n:lem:neck-central} gives
\begin{align*}
 \lim_{\substack{S\le S_0\\r+\sqrt{|S|}\to\infty}}u(x',Z,t)&=1,\\
 (Z+a)/c-t&=S+a/c,\\
 \lim_{a\to\infty}\ \sup_{r+|S|\le C}u(x',Z+a,t)&=-1\qquad(C<\infty).
\end{align*}
In the first region a violation puts both values in the upper
well, and on the remaining bounded $(r,S)$ region it puts both
in the lower well for large $a$. Hence on the set of violations,
\begin{align*}
 &(\partial_t-\Delta+\kappa)\big(u(x',Z+a,t)-u(x',Z,t)\big)\\
 &\qquad=\int_{u(x',Z,t)}^{u(x',Z+a,t)}(\kappa-W''(s))\dd s\le0 .
\end{align*}
The preceding comparison gives $u(x',Z+a,t)\le u(x',Z,t)$
everywhere for all sufficiently large $a$.
Let $a_0$ be the infimum of the $a\geq0$ for which the order holds
for every shift at least $a$. Suppose $a_0>0$. The order holds
at $a_0$ and fails along smaller shifts approaching $a_0$.
By the preceding comparison, we can choose points of failure
outside common wells, so their $r,S$ remain bounded.

Translate by $(Z,t)\mapsto(Z+ct_i,t+t_i)$ at the times $t_i$
of failure. At the translated points,
\begin{equation*}
 (Z+ct_i)/c-(t+t_i)=Z/c-t,\qquad t=0,\qquad Z=cS .
\end{equation*}
Interior compactness gives contact at shift $a_0$.
Denote the translated limit again by $u$. Strong comparison gives
for $t<0$ and $m\in\NN$
\begin{equation*}
 u(x',Z-ma_0,t)=u(x',Z,t)=u(x',Z+ma_0,t).
\end{equation*}
As $m\to\infty$ the two sides tend to $+1$ and $-1$,
respectively, by Lemma~\ref{n:lem:neck-central}. Therefore
\begin{equation*}
 a_0=0,\qquad
 u_Z=\lim_{a\downarrow0}\frac{u(x',Z+a,t)-u(x',Z,t)}a\le0,\qquad
 (\partial_t-\Delta+W''(u))u_Z=0
\end{equation*}
for the original solution. A zero of $u_Z$ would imply axial
constancy throughout the past by strong comparison, contradicting
the same two limits. This proves \eqref{n:eq:neck-mon}.
Applying this argument to translated limits also gives
\begin{equation*}
 \inf_{r+|S|\le C}(-u_Z)>0\qquad(C<\infty),
\end{equation*}
since any sequence with $u_Z\to0$ in this region would give an
interior zero at $t=0$ with bounded $r$ and $Z=cS$.

Since $c=R/(2B)$, on $\{u\in I\}$ as $S\to+\infty$,
\begin{align*}
 \sqrt S\,(u_t+c u_Z)&=(R/2-cB)G'(G^{-1}(u))+o(1)=o(1),\\
 -\sqrt S\,u_Z&=B G'(G^{-1}(u))+o(1)\ge\tfrac B2\min_{\alpha\in I}G'(G^{-1}(\alpha))>0 .
\end{align*}
The compactness argument above and comparison give
\begin{align*}
 C&=\sup_{\{u\in I\}}\frac{|u_t+c u_Z|}{-u_Z}<\infty,\\
 (\partial_t-\Delta+W''(u))\big(\pm(u_t+c u_Z)+C u_Z\big)&=0,\\
 \pm(u_t+c u_Z)+C u_Z&\le0\qquad\text{on }\R^n\times\R .
\end{align*}
If $C>0$, a sequence approaching the supremum has bounded
$r,S$. Translate to time zero as above. The uniform positive
lower bound on $-u_Z$ gives equality in one of the limiting
inequalities at an interior point. Strong comparison forces
$u_t+c u_Z=\pm C u_Z$ throughout the past of the translated
limit, again denoted by $u$. On each earlier slice the $G(0)$
level at fixed large $S$ persists by radial transversality.
Hence \eqref{n:eq:neck-grad} yields
\begin{equation*}
 C=\lim_{\substack{S\to\infty\\u=G(0)}}\frac{|u_t+c u_Z|}{-u_Z}
   =\frac{|R/2-cB|G'(0)}{B G'(0)}=0 ,
\end{equation*}
a contradiction. For the original solution,
\begin{equation*}
 u_t=-c u_Z>0,\qquad
 \frac{d}{d\tau}u(x',Z+c(\tau-t),\tau)=0,\qquad
 u(x',Z,t)=u(x',Z-ct,0).
\end{equation*}
Thus
\begin{equation}\label{n:eq:neck-tr}
 u(x',Z,t)=U(x',Z-ct),\qquad
 \Delta U+c U_Z-W'(U)=0,\qquad U_Z<0.
\end{equation}

\subsubsection{Transverse symmetry}

Fix a unit transverse direction and take it as the first
coordinate. Write $(x')^a=x'-2(x_1-a)e_1$. For both
branches we shall prove $u((x')^a,Z,t)\leq u(x',Z,t)$ on $x_1>a$
for all $a>0$. Given $a_0>0$, we show first that, uniformly for
$a\ge a_0$ and large $S$, the inequality can fail only if both
values are in the same well. Otherwise some level $\alpha\in I$
lies strictly between the two values. Its radial graph separates
the points. Writing $r^a,\theta^a$ for the reflected polar
coordinates, we have
\begin{equation*}
 r<\rho_\alpha(\theta),\qquad
 r^a>\rho_\alpha(\theta^a),\qquad
 r-r^a=\frac{4a(x_1-a)}{r+r^a}.
\end{equation*}
Since $r^a\le r$ and $r^a,r\asymp R\sqrt S$, \eqref{n:eq:neck-phys} gives
\begin{equation*}
 2a_0\frac{x_1-a}{r}\le r-r^a
 <\rho_\alpha(\theta)-\rho_\alpha(\theta^a)
 \le o(1)|\theta-\theta^a|\le o(1)\frac{x_1-a}r ,
\end{equation*}
a contradiction.

For the product $S=-t$. Ancient comparison at early times,
followed by forward comparison, gives
\begin{align*}
 u((x')^a,Z,t)&\le u(x',Z,t)
      &&(x_1>a,\ a>0,\ t\in\R),\\
 u((x')^0,Z,t)&=u(x',Z,t)
      &&\text{by taking }a\downarrow0\text{ in both orientations},\\
 u_{x_1}(x',Z,t)&=\lim_{b\downarrow0}
   \frac{u(x'+be_1,Z,t)-u(x'-be_1,Z,t)}{2b}\ge0
      &&(x_1>0).
\end{align*}
The direction was arbitrary. The strong maximum principle
and \eqref{n:eq:neck-grad} give $u_r>0$ for $r>0$.

For a translator, use \eqref{n:eq:neck-tr} to work at $t=0$.
For $S$ bounded above, violations outside common wells lie in a
bounded set of $(r,S)$ by Lemma~\ref{n:lem:neck-central}. Thus
for large $a$, half-space comparison for the corresponding
parabolic solutions gives the order. By \eqref{n:eq:neck-tr}, at $t=0$,
\begin{align*}
 &(\Delta+c\partial_Z)\big(u(x',Z,0)-u((x')^a,Z,0)\big)\\
 &\qquad=\big(u(x',Z,0)-u((x')^a,Z,0)\big)
     \int_0^1 W''\big(su(x',Z,0)+(1-s)u((x')^a,Z,0)\big)\dd s .
\end{align*}
Where the order holds, the difference is a nonnegative
supersolution for $\Delta+c\partial_Z-\|W''\|_{L^\infty([-1,1])}$.

Slide the plane towards the origin. At a positive stopping
value, the order holds by continuity and is strict in the interior
unless the plane is a plane of symmetry. To rule out symmetry,
consider the two intersections of a far central graph with the
transverse coordinate line in the reflection direction. Their
coordinates are $\rho_\alpha(e_1)$ and $-\rho_\alpha(-e_1)$. Their midpoint
is $o(1)$ by \eqref{n:eq:neck-phys}, whereas symmetry would fix
it at the positive stopping value.

For a sequence of smaller offsets $a_i$ tending to the stopping
value $a_*>0$, the order must fail outside common wells. Taking
$a_0=a_*/2$ confines the points of failure to a compact set.
An interior limit contradicts strict order. For a boundary limit $x_{1,i}\to a_*$, the Hopf lemma
at the limiting point gives the contradiction
\begin{align*}
 0&\ge\lim_i
 \frac{u(x_i',Z_i,0)-u((x_i')^{a_i},Z_i,0)}{x_{1,i}-a_i}\\
 &=\lim_i\int_{-1}^1
  u_{x_1}\big(x_i'+(s-1)(x_{1,i}-a_i)e_1,Z_i,0\big)\dd s
 =2u_{x_1}(x',Z,0)>0 .
\end{align*}
Thus the plane reaches
zero. Applying the result in both orientations and every transverse
direction gives radial symmetry about $x'=0$. For each $a>0$
the order remains strict in the interior by the same midpoint
argument. The Hopf lemma at $(a,0,\ldots,0,Z)$ therefore gives
$U_r(a,Z)>0$.

\subsubsection{The next radial term and uniqueness}

Put $d=2B/R$, so $S=dZ-t$. In either case the $G(0)$ radius
depends only on $S$ for large $S$. By \eqref{n:eq:neck-phys}
and \eqref{n:eq:neck-grad},
\begin{equation*}
 \varrho(S)=R\sqrt S+O(S^{-\delta/2}),\qquad
 \varrho'(S)=\frac R{2\sqrt S}+o(S^{-1/2}).
\end{equation*}
We use the velocity estimate at the centered level in
Theorem~\ref{s:th:single} to gain a positive power in the error.
Decrease the exponent $\delta$ in \eqref{n:eq:neck-phys} so that
$0<\delta<1$. In physical variables the motion law gives
\begin{equation}\label{n:eq:neck-ode}
 \varrho'=\frac{k-1}{\varrho}
       -\frac{d^2\varrho''}{1+d^2\varrho'^2}+O(S^{-1-\delta/2}).
\end{equation}
Indeed, for $S=dZ-t$ differentiating
$u(\varrho(S)\theta,Z,t)=G(0)$ gives
\begin{align*}
 \varrho'&=\frac{u_t}{u_r},\qquad
 d\varrho'=-\frac{u_Z}{u_r},\qquad
 d^2\varrho''=-\frac{u_{ZZ}+2d\varrho' u_{rZ}+d^2\varrho'^2u_{rr}}{u_r},\\
 \partial_t\varrho&=-\varrho',\qquad
 \partial_Z\varrho=d\varrho',\qquad \partial_{ZZ}\varrho=d^2\varrho'',\\
 \sqrt{1+d^2\varrho'^2}\,(V-H)
 &=-\varrho'+\frac{k-1}{\varrho}
             -\frac{d^2\varrho''}{1+d^2\varrho'^2}.
\end{align*}
Proposition~\ref{n:prop:neck-uniform} gives cylindrical convergence
on fixed interior boxes. At $G(0)$ the linear term in \eqref{s:eq:speed}
vanishes, so in physical variables
\begin{equation*}
 |V-H|\le C S^{-1/2}\eps^{1+\delta}=C S^{-1-\delta/2}.
\end{equation*}

For $d>0$ we deduce
\begin{equation*}
 \left(\frac{d}{dS}+d^{-2}+\varrho'^2\right)
 \left(\varrho'-\frac{k-1}{\varrho}\right)
 =\frac{(k-1)\varrho'}{\varrho^2}+O(S^{-1-\delta/2})
 =O(S^{-1-\delta/2}) .
\end{equation*}
Variation of constants from $S_0$ and $d^{-2}+\varrho'^2\ge d^{-2}$ give
\begin{align*}
 \left|\varrho'-\frac{k-1}{\varrho}\right|
 &\le C\ess^{-(S-S_0)/d^2}
   +C\int_{S_0}^S\ess^{-(S-s)/d^2}s^{-1-\delta/2}\dd s\\
 &\le C\ess^{-S/(2d^2)}+
 CS^{-1-\delta/2}\int_{S/2}^S\ess^{-(S-s)/d^2}\dd s=O(S^{-1-\delta/2}).
\end{align*}
For $d=0$ this follows directly from \eqref{n:eq:neck-ode}.
Using $\varrho=R\sqrt S+O(S^{-\delta/2})$ and $R^2=2(k-1)$ gives
\begin{equation}\label{n:eq:neck-rhop}
 \varrho'(S)=R/(2\sqrt S)+O(S^{-1-\delta/2}).
\end{equation}

To recover the constant term from the Gaussian mean, set
\begin{equation*}
 F(S)=\sqrt S\,(\varrho(S)-R\sqrt S)-\frac{\nu_2+2B^2}{2R}\log S .
\end{equation*}
By \eqref{n:eq:neck-rhop} and \eqref{n:eq:neck-phys},
\begin{equation*}
 F'(S)=\frac{\varrho-R\sqrt S}{2\sqrt S}
     +\sqrt S\left(\varrho'-\frac R{2\sqrt S}\right)
     -\frac{\nu_2+2B^2}{2RS}
     =O(S^{-(1+\delta)/2}),
 \qquad F(S)=O(S^{(1-\delta)/2}).
\end{equation*}
At the zero pole put $T=\eps^{-2}$ and $S_z=T+d\sqrt T z$,
where $z$ is the scaled axial coordinate. The rescaled graph
satisfies
\begin{align}
 h(z)&=\eps\varrho(S_z)-R\nonumber\\
  &=B\eps z+\eps^2\left(F(S_z)+\frac{\nu_2+2B^2}{2R}\log T-\frac{R d^2}{8}z^2\right)
    +O(\eps^{2+\delta}|z|+\eps^3|z|^3).\label{n:eq:neck-translate-exp}
\end{align}
This holds for $|z|\le\sqrt{A|\log\eps|}$ with $A$ fixed. Indeed,
$S_z/T=1+d\eps z$ and
\begin{equation*}
 \sqrt{S_z/T}=1+\tfrac12 d\eps z-\tfrac18 d^2\eps^2 z^2+
                  O(\eps^3|z|^3).
\end{equation*}
Both $\sqrt{T/S_z}-1$ and $\log(S_z/T)$ are $O(\eps|z|)$.
The correction to $\eps\varrho(S_z)$ from the prefactor
$\sqrt{T/S_z}$ multiplying
$\eps^2(F(S_z)+(\nu_2+2B^2)\log S_z/(2R))$ is bounded by
$C\eps^3|z|(\eps^{-1+\delta}+|\log\eps|)$, which has the
order stated in \eqref{n:eq:neck-translate-exp}. Throughout
this interval $|h|\le C\eps(1+|z|)$ and
$|\partial_z h|=|d\varrho'(S_z)|\le C\eps$.
Equations \eqref{n:eq:neck-rad2}--\eqref{n:eq:neck-rad3} apply
uniformly by Proposition~\ref{n:prop:neck-uniform}, using the
pole on \eqref{n:eq:neck-pole} at each physical axial position
and the comparable scale $S_z^{-1/2}$.

Outside the radial annulus the energy on this interval is
exponentially small. Indeed, $S_z/T=1+o(1)$ there and varies by
at most a fixed small amount on a sufficiently small backward
parabolic ball of fixed normalized radius. By global radial
confinement, the central graphs stay a fixed distance from any
point with $|r-R|\geq d_0$ throughout such a ball.
Apply \eqref{n:eq:neck-absorb}. The omitted axial tail is
$o(\eps^2)$ by \eqref{n:eq:neck-growth} for large fixed $A$,
since the tail of any fixed polynomial times the Gaussian is
bounded by $C\exp(-A|\log\eps|/8)$.

By \eqref{n:eq:neck-rad2}--\eqref{n:eq:neck-rad3} and
\eqref{n:eq:neck-translate-exp},
\begin{align*}
 M-\frac{J_0}{2R}
 &=\int_{|s|\le\sqrt{A|\log\eps|}}\left(
 h+\frac{h^2+\nu_2\eps^2}{2R}-\frac{h^2+\nu_2\eps^2}{2R}\right)\dd\gamma_1(s)
 +o(\eps^2)\\
 &=\eps^2\left[\int_{|s|\le\sqrt{A|\log\eps|}}F(T+d\sqrt T s)\dd\gamma_1(s)
     +\frac{\nu_2+2B^2}{2R}\log T-\frac{R d^2}4\right]+o(\eps^2).
\end{align*}
Here $\int s\dd\gamma_1(s)=0$ and $\int s^2\dd\gamma_1(s)=2$.
Substituting $\tau=-\log T$ into \eqref{n:eq:neck-Lambda} gives
\begin{equation}\label{n:eq:neck-avF}
 \lim_{T\to\infty}
 \int_{|s|\leq\sqrt{A|\log\eps|}} F(T+d\sqrt T s)\dd\gamma_1(s)
 =\Lambda_0+\frac{R d^2}{4}=\Lambda_0+\frac{B^2}{R}.
\end{equation}

Since $S_z/T=1+o(1)$ uniformly on this window,
\begin{align*}
 |F(T+d\sqrt T z)-F(T)|
 &\le d\sqrt T |z|\sup_{T/2\le S\le2T}|F'(S)|
 \le C_d T^{-\delta/2}|z|,\\
 \int_{|s|\le\sqrt{A|\log\eps|}}F(T+d\sqrt T s)\dd\gamma_1(s)
 &=F(T)\int_{|s|\le\sqrt{A|\log\eps|}}\dd\gamma_1(s)+O_d(T^{-\delta/2}).
\end{align*}
The mass tends to one. Thus \eqref{n:eq:neck-avF} gives
$F(T)\to\Lambda_0+B^2/R$, proving \eqref{n:eq:neck-sharp}.

Consider two solutions with the same $B$, transverse center and
orientation. Replacing $u(x,t)$ by $u(x,t-a)$ adds $Ra/2$
to $\Lambda_0$ by \eqref{n:eq:neck-Lambda-law} at the old pole
$(0,-a)$. This preserves the hypotheses and the expansion on the
fast branch. Translate one solution in time to equate the constants. Then
\eqref{n:eq:neck-sharp} gives
\begin{equation}\label{n:eq:neck-match}
 \varrho_1(S)-\varrho_2(S)=o(S^{-1/2}).
\end{equation}
The proof of Lemma~\ref{n:lem:neck-central} gives the central
radii as $\varrho_i(S)+G^{-1}(\alpha)+O(S^{-1})$, uniformly in
$\alpha\in I$. Given $a>0$, by \eqref{n:eq:neck-rhop} and \eqref{n:eq:neck-match},
\begin{align*}
 \varrho_2(S+a)-\varrho_1(S)+O(S^{-1})
 &=\int_S^{S+a}\varrho_2'(s)\dd s+o(S^{-1/2})\\
 &=\frac{Ra}{2\sqrt S}+o(S^{-1/2})>0\qquad(S\gg1).
\end{align*}
For the product $S=-t$. At early times a violation outside
common wells would give, for some $\alpha\in I$,
\begin{align*}
 u_1(x',Z,t)<\alpha
 &\ \Longrightarrow\ |x'|<\varrho_1(S)+G^{-1}(\alpha)+O(S^{-1}),\\
 u_2(x',Z,t-a)>\alpha
 &\ \Longrightarrow\ |x'|>\varrho_2(S+a)+G^{-1}(\alpha)+O(S^{-1}),\\
 \frac{Ra}{2\sqrt S}+o(S^{-1/2})
 &=\varrho_2(S+a)-\varrho_1(S)\le CS^{-1}.
\end{align*}
Thus comparison in the wells, forward comparison and
interchange of the solutions give
\begin{equation*}
 u_2(x',Z,t-a)\le u_1(x',Z,t)\le u_2(x',Z,t+a)
 \qquad(a>0,\ t\in\R).
\end{equation*}
Letting $a\downarrow0$ gives equality.

For the translator work at $t=0$, so $S=Z/c$. For $b\ge a>0$,
a violation outside common wells gives some $\alpha\in I$ with
\begin{align*}
 U_1(r,Z)<\alpha<U_2(r,Z+cb)&\le U_2(r,Z+ca).
\end{align*}
For $S$ sufficiently large depending on $a$, this would imply
\begin{equation*}
 \varrho_2(S+a)+G^{-1}(\alpha)+O(S^{-1})
 <r<\varrho_1(S)+G^{-1}(\alpha)+O(S^{-1}),
\end{equation*}
contrary to the strict ordering of the radii.
For $S$ bounded above, $U_1$ lies in the upper well off a compact
set of $(r,S)$ by Lemma~\ref{n:lem:neck-central}.
On the remaining compact set,
\begin{equation*}
 \lim_{b\to\infty}\sup U_2(r,Z+cb)=-1<\inf U_1(r,Z).
\end{equation*}
Ancient comparison applied to the traveling solutions gives
$U_2(r,Z+cb)\le U_1(r,Z)$ for all sufficiently large $b$.

If the infimum $b_*$ of shifts above which the order holds were
positive, repeat the localization with $a=b_*/2$. Failures at
shifts approaching $b_*$ from below yield contact on a fixed
compact set. Strong comparison forces equality at $b_*$, contrary
to strict separation of the far radii for this fixed shift. Thus
$U_2\le U_1$. The reversed comparison gives equality and completes
the proof of Theorem~\ref{n:th:neck-main}.
\section{The intermediate ellipsoid, tip limits and convexity}\label{n:sec:neck-oval}

Throughout this section, assume \eqref{eq:mainAC},
\eqref{eq:mainhyp} and case (a) of Proposition~\ref{n:prop:neck-mode},
with exterior phase $+1$. We have \eqref{n:eq:neck-neutral} and
the accompanying weighted estimates. At each distant axial location
we choose the time of the pole so that the constant moment vanishes
at a smaller scale. We use these poles first to find the intermediate
ellipsoidal profile and then to determine the geometry of both ends.
The resulting estimates imply strict increase in time and strict
convexity in the remote past.

\subsection{The intermediate profile and confinement}
\begin{theorem}[Intermediate profile and global confinement]\label{n:th:neck-oval}
Fix a compact interval $I\Subset(-1,1)$ of central values.
As $T\to\infty$ use the coordinates
\begin{equation*}
 x'=\sqrt T\,y',\qquad Z=\sqrt{T\log T}\,\zeta,\qquad t=-T.
\end{equation*}
In these coordinates the levels $\alpha\in I$ converge in
Hausdorff distance, uniformly in $\alpha$, to the ellipsoid
\begin{equation}\label{n:eq:neck-ellipsoid}
 \frac{|y'|^2}{R^2}+\frac{\zeta^2}{2}=1 .
\end{equation}
On compact subintervals of $|\zeta|<\sqrt2$, these levels are
single radial graphs over $(\theta,\zeta)$. Their scaled radii
converge in spatial $C^1$ to $R\sqrt{1-\zeta^2/2}$. On compact
subsets of the interior and exterior of the ellipsoid, the solutions
tend to $-1$ and $+1$, respectively. For every fixed $t_*$ the set
$\{u\in I,\ t\geq t_*\}$ is compact in space-time. In fact,
$u\to+1$ uniformly in space as $t\to+\infty$.
\end{theorem}

Here a radial graph assigns a single radius to each angle and
axial coordinate. The radius may still depend on the angle.

\subsubsection{A fixed frame over a long sequence of blocks}

At a physical axial location $Z$ with $|Z|$ large, put
\begin{equation*}
 \varsigma=\operatorname{sign}Z,\qquad
 d_0=\frac1{\log Z^2},\qquad \ell=|Z|d_0 .
\end{equation*}
We work at the poles
\begin{equation}\label{n:eq:neck-oval-poles}
 X=(Z,t_0),\qquad t_0=Z^2 d_0(-1/2+\kappa),\qquad
|\kappa|\leq4/R .
\end{equation}
Fix the limiting line of Proposition~\ref{n:prop:neck-q}. At any
length we rescale about $X$ by dividing displacements by that
length and elapsed times by its square. To pass from length $|Z|$
to length $K\ell$, with $K$ large and fixed, we sample similarity
time at equal intervals. Write
$\tau_0=-2\log|Z|$, $\tau_*=-2\log(K\ell)$ and set
\begin{equation}\label{n:eq:neck-dj}
 J_*=\lfloor\tau_*-\tau_0\rfloor,\quad
 \Delta=\frac{\tau_*-\tau_0}{J_*},\quad
 \tau_j=\tau_0+j\Delta,\quad d_j=d(\tau_j),\quad
 d(\tau)=\ell\exp(\tau/2).
\end{equation}
For large $|Z|$,
\begin{align*}
 1\le\Delta\le2,\qquad \tau_{J_*}&=\tau_*,&
 d_j&=d_0\ess^{j\Delta/2},\qquad d_{J_*}=1/K,\\
 \sup_{0\le j\le J_*}\eps(\tau_j)
 &=\sup_{0\le j\le J_*}\frac{d_j}{\ell}=\frac1{K\ell}\to0 .
\end{align*}
When estimating a forward block we continue
the mesh a fixed number of steps beyond $J_*$ if necessary.

Write $H_j=H_X(\tau_j)$ and sample the vectors
\begin{equation*}
 b^X=(M_z^X/2,k M_\theta^X),\qquad
 N^X=(M_Q^X/8,M_{z\theta}^X)
\end{equation*}
at $\tau_j$ to obtain $b_j,N_j$. The neutral vector $N_j$ now
includes the rotation moments because the frame is fixed.
At the initial slice,
\begin{align}
 H_0&\leq C_0 d_0,\nonumber\\
 d_0^{-1}h^X(\theta,z,\tau_0)
  &=-\tfrac R4 Q(z)-\tfrac R2\varsigma z-\tfrac R2\kappa+o(1)
       \quad\text{locally in spatial }C^1,\label{n:eq:neck-start}\\
 d_0^{-1}M^X(\tau_0)&=-\tfrac R2\kappa+o(1),\qquad
 d_0^{-1} b_0=(-\tfrac R2\varsigma,0)+o(1),\qquad |N_0|\leq C_0 d_0.\nonumber
\end{align}
The estimates are uniform over \eqref{n:eq:neck-oval-poles}.
At the zero pole, Propositions~\ref{n:prop:neck-mode} and
\ref{n:prop:neck-q} give $H(\tau)=O(|\tau|^{-1})$ in the
limiting frame, since a rotation by $\vartheta=o(|\tau|^{-1})$
changes $P$ by $O(\vartheta|y|^2)$. At $\tau_0$, equations
\eqref{n:eq:neck-shift} and \eqref{n:eq:neck-broad} with delay
one give, for the corresponding $a'>a_*$,
\begin{align*}
 \eps Z&=\varsigma,\qquad
 \beta=\big(1+d_0(1/2-\kappa)\big)^{1/2}
       =1+d_0(1/4-\kappa/2)+O(d_0^2),\\
 (\rho W_{a_*})(\beta\hat y-\varsigma e_z)
 &\le C(\rho W_{a'})(\hat y),\qquad
 P(y)^2\le C(P(\hat y)^2+d_0^2),\\
 H_0^2&\le C J_{a'}^0(\tau_0-2\log\beta)+Cd_0^2
 \le C H^2(\tau_0-2\log\beta-1)+Cd_0^2=O(d_0^2).
\end{align*}

Since $\tau_0=-1/d_0$ and $\varsigma^2=1$, the graph transforms as
\begin{align*}
 \frac{h^X(\theta,z,\tau_0)}{d_0}
 &=R\frac{\beta-1}{d_0}
   +\frac{\beta}{d_0}h\big(\theta,(z+\varsigma)/\beta,\tau_0-2\log\beta\big)\\
 &=R(1/4-\kappa/2)-\frac R4\big(z^2+2\varsigma z+\varsigma^2-2\big)+o(1)\\
 &=-\frac R4 Q(z)-\frac R2\varsigma z-\frac R2\kappa+o(1).
\end{align*}
By \eqref{n:eq:neck-rad1} on compact sets and Cauchy--Schwarz
in the tails, for $\varphi=1,z,\theta_i,Q,z\theta_i$,
\begin{align*}
 \frac{M_\varphi^X(\tau_0)}{d_0}
 &=-\frac R4\int\big(Q+2\varsigma z+2\kappa\big)\varphi\dd\gamma+o(1),\\
 \frac1{d_0}\big(M^X(\tau_0),b_0,N_0\big)
 &=\left(-\frac R2\kappa,\left(-\frac R2\varsigma,0\right),
                    \left(-\frac R4,0\right)\right)+o(1).
\end{align*}
The same bounded change of coordinates gives single-sheet
convergence on bounded time intervals about $\tau_0$.

\begin{lemma}[Uniform block estimates]\label{n:lem:neck-oval-block}
There exist an integer $L\geq1$, a small $\delta_0>0$ and
uniform constants such that, for all sufficiently large $|Z|$,
\begin{equation}\label{n:eq:neck-oval-small}
 \sum_{i=0}^j H_i^2\leq \delta_0^2,\qquad 0\leq j\leq J_*,
\end{equation}
implies
\begin{gather}
 |M^X(\tau_{j+1})-\ess^\Delta M^X(\tau_j)|+|b_{j+1}-\ess^{\Delta/2}b_j|+|N_{j+1}-N_j|
     \leq C H_j^2,\label{n:eq:neck-oval-err}\\
 H_{j+L}\leq\tfrac14 H_j+C_L
 \big(|M^X(\tau_j)|+|b_j|+|N_j|+\eps(\tau_j)\big).\label{n:eq:neck-oval-con}
\end{gather}
The constants are independent of $K\geq1$ provided
$\tau_*-\tau_0\geq2$. Estimate \eqref{n:eq:neck-oval-err} holds
also on any initial fraction of a step with $\Delta$ replaced
by the elapsed time. If $|Z|\to\infty$ and the sum in
\eqref{n:eq:neck-oval-small} tends to zero, the local limits
about $\tau_j$ on all fixed bounded time windows are the shrinking
cylinder with multiplicity one.
\end{lemma}

\begin{proof}
First consider a sequence on which the sum tends to zero.
Equation \eqref{n:eq:neck-coer} controls the height between
samples and on every fixed interval after the last sample.
For $\psi$ compactly supported off $C_{-1}$, use the phase
estimate of Lemma~\ref{n:lem:neck-growing}, \eqref{n:eq:neck-coer}
and the entropy identity to get
\begin{align*}
 \int_{\tau_0}^{\tau_j+2L+2}H_X(s)^2\dd s
 &\le\sum_{i<j}\int_{\tau_i}^{\tau_{i+1}}H_X(s)^2\dd s
     +\int_{\tau_j}^{\tau_j+2L+2}H_X(s)^2\dd s
 \le C_L\sum_{i=0}^j H_i^2,
\end{align*}
\begin{align*}
 &\int_{\tau_0}^{\tau_j+2L+2}
  \left|\frac{d}{ds}\int\psi(y)
  \Phi\big(u(y'/\eps(s),Z+z/\eps(s),t_0-\eps(s)^{-2})\big)\dd y\right|\dd s\\
 &\le C_\psi\int_{\tau_0}^{\tau_j+2L+2}\av{\cD^X}^{1/2} H_X(s)\dd s\\
 &\le C_{\psi,L}\left(\int_{\tau_0}^{\tau_j+2L+2}\av{\cD^X}\dd s\right)^{1/2}
 \left(\sum_{i=0}^j H_i^2\right)^{1/2}\\
 &\le C_{\psi,L}\left(\sum_{i=0}^j H_i^2\right)^{1/2}\to0 .
\end{align*}
For nonnegative $\psi$ supported on either side of the cylinder,
the initial convergence and the preceding bound give, uniformly
on this interval,
\begin{equation*}
 \int\psi\left|\Phi\big(u(y'/\eps,Z+z/\eps,t_0-\eps^{-2})\big)-\one_{\{P>0\}}\right|\dd y
 \le o(1)+C_{\psi,L}\left(\sum_{i=0}^jH_i^2\right)^{1/2}=o(1).
\end{equation*}
For bounded offsets preceding $\tau_0$ this follows directly
from the initial convergence. The argument of
Lemma~\ref{n:lem:neck-growing} now gives on each slice
\begin{equation*}
 \mu\ge\sigma\HH^k\lfloor C_{-1},\qquad
 \int\rho\dd\mu\le\sigma\lambda
 \quad\Longrightarrow\quad \mu=\sigma\HH^k\lfloor C_{-1}
\end{equation*}
for every limiting energy measure $\mu$. Integration in time
gives the space-time convergence on arbitrary fixed windows.

Apply Theorem~\ref{s:th:single} in ordinary coordinates on a
slightly larger window. The collar estimate and the lower bound
$H_j\geq c\eps(\tau_j)$ follow, the latter by
\eqref{n:eq:neck-rad2} and $\nu_2>0$. For $0\le t\le\Delta$ and each test in the definition of
$M^X,b^X,N^X$, with $\cL\varphi=\mu\varphi$ and
$\mu\in\{1,1/2,0\}$, we obtain
\begin{align*}
 |M_\varphi^X(\tau_j+t)-\ess^{\mu t}M_\varphi^X(\tau_j)|
 &\le\int_0^t\ess^{\mu(t-s)}
    |(M_\varphi^X)'-M_{\cL\varphi}^X|(\tau_j+s)\dd s
 \le CH_j^2
\end{align*}
by \eqref{n:eq:neck-block} and Lemma~\ref{n:lem:neck-mom}.
This proves \eqref{n:eq:neck-oval-err}. For
\eqref{n:eq:neck-oval-con} divide by $H_j$ as in the proof of
\eqref{n:eq:neck-con}. In the limiting expression
\eqref{n:eq:neck-linear-h}, the negative spectral part contributes
at most $1/8$ to the norm if $L$ is sufficiently large.
The nonnegative part, including all rotations, and the thickness
term are bounded by $C_L$ times the limiting ratio
\begin{equation*}
 \frac{|M^X(\tau_j)|+|b_j|+|N_j|+\eps(\tau_j)}{H_j}.
\end{equation*}
Here we may pass to a subsequence on which the ratios and the
lengths $L\Delta\in[L,2L]$ converge. The local compactness
after a delay and the tail bound from \eqref{n:eq:neck-broad}
give the terminal formula also at these variable lengths.

To check uniformity, suppose the estimates failed along a sequence
with thresholds tending to zero and $|Z|$ tending to infinity.
The preceding argument would apply to this sequence. Once we
absorb the exponentially small error from the reference annuli,
the moment constants depend only on the collar width, polynomial
tests and dimension. The strict gap between $1/8$ and $1/4$ in
the limiting semigroup estimate likewise gives a uniform
contraction. Hence one fixed $\delta_0>0$ works for all
sufficiently large $|Z|$.
\end{proof}

\subsubsection{Choosing the time at a distant axial pole}

The constant moment grows faster than the linear moments. We vary
the time of the pole until the constant moment vanishes on the
last slice of \eqref{n:eq:neck-dj}. Solving the recurrence backwards
from this slice will bound $|M^X(\tau_j)|/d_j^2$ by a constant
times the number of remaining steps.

\begin{proposition}[Centering the constant moment]\label{n:prop:neck-oval-time}
We can fix $K$ sufficiently large and choose $t_0=t_0(Z)$ in
\eqref{n:eq:neck-oval-poles} for every sufficiently large $|Z|$
so that $M^X(\tau_{J_*})=0$ and
\begin{align}
 H_j&\leq C d_j,&
 |M^X(\tau_j)|&\leq C(J_*-j)d_j^2,\label{n:eq:neck-oval-good}\\
 b_j&=(-R\varsigma/2,0)d_j+o(d_j)+O(d_j^2),&
 |N_j|&\leq C(d_0+d_j^2)\label{n:eq:neck-oval-coeff}
\end{align}
for $0\leq j\leq J_*$. The error $o(d_j)$ is uniform in $j$.
In particular,
\begin{equation}\label{n:eq:neck-oval-time}
 t_0(Z)=-\frac{Z^2}{2\log Z^2}(1+o(1)).
\end{equation}
No regular dependence on $Z$ is required.
\end{proposition}

\begin{proof}
We first choose a large constant $C_*$ and then $K$ sufficiently
large to ensure that
\begin{equation}\label{n:eq:neck-oval-bar}
 |M^X(\tau_i)|\leq d_i\text{ for }0\leq i<j
 \quad\Longrightarrow\quad
 H_i\leq C_* d_i\text{ for }0\leq i\leq j,\qquad j\leq J_*.
\end{equation}
For $j<L$ use \eqref{n:eq:neck-start} and
\eqref{n:eq:neck-coer}. For the induction, the preceding bounds
give
\begin{equation*}
 \sum_{i<j}H_i^2\leq C_*^2 d_j^2\sum_{m\ge1}\exp(-m\Delta)
 \le C C_*^2/K^2 .
\end{equation*}
Since $L$, $\delta_0$ and the constants in
Lemma~\ref{n:lem:neck-oval-block} have already been fixed, choosing
$K$ large after $C_*$ puts this sum below $\delta_0^2$.
For $p\le j$, telescoping \eqref{n:eq:neck-oval-err} gives
\begin{align*}
 |b_p-\ess^{p\Delta/2}b_0|+|N_p-N_0|
 &\le\sum_{i<p}\ess^{(p-1-i)\Delta/2}
    \big(|b_{i+1}-\ess^{\Delta/2}b_i|+|N_{i+1}-N_i|\big)\\
 &\le C C_*^2\sum_{i<p}\ess^{(p-i)\Delta/2}d_i^2
 = C C_*^2d_p^2\sum_{m=1}^p\ess^{-m\Delta/2}
 \le C' C_*^2d_p^2.
\end{align*}
At $p=j-L$ it follows that
\begin{equation*}
 |M^X(\tau_p)|+|b_p|+|N_p|+\eps(\tau_p)
 \leq (C_1+C_2 C_*^2/K)d_p
\end{equation*}
with $C_1,C_2$ independent of $C_*,K$. By
\eqref{n:eq:neck-oval-con},
\begin{equation*}
 H_j\leq\left[C_*/4+C_L(C_1+C_2C_*^2/K)\right]d_{j-L}.
\end{equation*}
Take $C_*$ large enough to cover the initial steps and to ensure
$C_L C_1<C_*/4$. Then choose $K$ so large that
$C_L C_2 C_*^2/K<C_*/4$. This proves \eqref{n:eq:neck-oval-bar}.

At the first $j<J_*$ with $|M^X(\tau_j)|\ge d_j$,
\eqref{n:eq:neck-oval-bar} and \eqref{n:eq:neck-oval-err} give,
after increasing $K$,
\begin{align*}
 \sum_{i\le j}H_i^2&\le C C_*^2/K^2\le\delta_0^2,\\
 \operatorname{sign}(M^X(\tau_j)) M^X(\tau_{j+1})
 &\ge \ess^\Delta |M^X(\tau_j)|-C C_*^2 d_j^2\\
 &\ge (\ess^\Delta-C C_*^2/K)d_j
 >\ess^{\Delta/2}d_j=d_{j+1}.
\end{align*}

Vary $\kappa$ over the closed interval in
\eqref{n:eq:neck-oval-poles}. Stop at the first $j<J_*$ with
$|M^X(\tau_j)|\geq d_j$, or at $J_*$ if there is no earlier exit.
Record the sign of the mean at that step. Unless the mean reaches
zero at the terminal step without an earlier exit, this sign is
locally constant. Indeed, for each fixed $Z$, all the moments
in the finite list depend continuously on $\kappa$ by smoothness
on bounded sets and uniform Gaussian tails from the area ratios.
Thus a strict first exit persists. At a first equality, nearby
parameters have the same sign if they exit at this step. Otherwise
they reach the next step, where the inequality is strict with the
same sign, even if that step is terminal. If there is no exit and
the terminal mean is nonzero, the preceding strict bounds and the
terminal sign both persist.

At $\kappa=\pm4/R$, \eqref{n:eq:neck-start} gives
$M^X(\tau_0)/d_0=\mp2+o(1)$, so the endpoint signs are opposite.
Connectedness gives a pole with $M^X(\tau_{J_*})=0$ and $|M^X(\tau_j)|<d_j$
for all $j<J_*$.

Apply \eqref{n:eq:neck-oval-bar} through the terminal index
and the preceding summations for $b_j,N_j$. Since $M^X(\tau_{J_*})=0$,
\begin{align*}
 M^X(\tau_j)
 &=\sum_{i=j}^{J_*-1}\ess^{(j-i-1)\Delta}
       \big(\ess^\Delta M^X(\tau_i)-M^X(\tau_{i+1})\big),\\
 |M^X(\tau_j)|&\le C\sum_{i=j}^{J_*-1}\ess^{(j-i-1)\Delta}d_i^2
   = C\ess^{-\Delta}(J_*-j)d_j^2,\\
 \frac R2|\kappa|
 &\le\frac{|M^X(\tau_0)|}{d_0}+o(1)
 \le C d_0(1+|\log d_0|)+o(1)=o(1).
\end{align*}
Substitution in \eqref{n:eq:neck-oval-poles} gives \eqref{n:eq:neck-oval-time}.
The constants in the
estimates were fixed before $K$, whereas the threshold for $|Z|$
may depend on $K$.
\end{proof}

For $K\ell\leq L'\leq |Z|$, take $\tau=-2\log L'$, so
$d(\tau)=\ell/L'$. The estimates on fractional steps and
\eqref{n:eq:neck-coer} give
\begin{align}
 H_X(\tau)&\leq C d(\tau),\qquad
 |M^X(\tau)|\leq C d(\tau)^2\left(1+\log\frac{L'}{K\ell}\right),\label{n:eq:neck-scale}\\
 b^X(\tau)&=(-R\varsigma/2,0)d(\tau)+o(d(\tau))+O(d(\tau)^2),\quad
 |N^X(\tau)|\leq C(d_0+d(\tau)^2).\label{n:eq:neck-scale2}
\end{align}
Here we used $J_*-j\leq 1+2\log(L'/(K\ell))$ when
$\tau_j\leq\tau\leq\tau_{j+1}$.

\subsubsection{The cylindrical region and exclusion of remote sheets}

\begin{lemma}\label{n:lem:neck-nearfar}
At the selected poles the following conclusions hold as
$|Z|\to\infty$.
\begin{enumerate}[label=(\roman*)]
\item Along any sequence of ordinary lengths $L'$ with
$L'/\ell\to\infty$, the normalized energy measures converge weakly
to the shrinking cylinder of multiplicity one on compact subsets
of negative space-time, with the local single-sheet convergence
of Corollary~\ref{n:in:neck-local}. If also $L'/|Z|\to0$, then
at similarity time $\tau=-2\log L'$ we have
\begin{equation}\label{n:eq:neck-firstfar}
 \frac{L'}{\ell} h^X(\theta,z,\tau)=-\frac R2\varsigma z+o(1)
 \quad\text{locally in spatial }C^1 .
\end{equation}
\item For a fixed central band and any point $(x',Z,t)$ in that
band, put $S=t_0(Z)-t$. Then
\begin{equation}\label{n:eq:neck-farbound}
 S\geq-C\ell^2,\qquad |x'|\leq C(\ell+\sqrt{|S|}).
\end{equation}
In particular, when $S/\ell^2\to\infty$, there is a single
radial family of central levels in the entire section at $(Z,t)$.
We have $|x'|/\sqrt S\to R$ on these levels, with the lower well
on the inner side and the upper well on the outer side.
\end{enumerate}
\end{lemma}

\begin{proof}
For $L'\geq|Z|$ the axial translation in scaled coordinates stays
bounded and $t_0(Z)/(L')^2\to0$, so convergence follows from that at
the zero pole. For $K\ell\leq L'\leq|Z|$ use
\eqref{n:eq:neck-oval-good} up to the last sample before $-2\log L'$.
The sum of the squared heights is at most $C(\ell/L')^2$, so
Lemma~\ref{n:lem:neck-oval-block} applies.

If $L'/|Z|\to0$, divide \eqref{n:eq:neck-scale}--\eqref{n:eq:neck-scale2}
by $d(\tau)=\ell/L'$ to get, along a subsequence of fixed sign,
\begin{align*}
 \frac{|M^X(\tau)|+|N^X(\tau)|}{d(\tau)}
 &\le C\left(\frac{\ell}{L'}\left(1+\log\frac{L'}{K\ell}\right)
                      +\frac{L'}{|Z|}\right)\to0,\\
 \frac{b^X(\tau)}{d(\tau)}
 &=(-R\varsigma/2,0)+o(1)+O(\ell/L')\to(-R\varsigma/2,0).
\end{align*}

To identify the full graph, start the compactness argument of
Lemma~\ref{n:lem:neck-linear} at $\tau-a$, for any fixed $a>0$,
with the same denominator $d(\tau)$. The earlier length
$\ess^{a/2}L'$ still lies between $K\ell$ and $|Z|$ for large
$|Z|$. Thus $H_X(\tau-a)\leq C \ess^{-a/2}d(\tau)$ and
$\eps/d(\tau)\leq1/\ell\to0$ on the block. After a delay, the
graphs are locally precompact in spatial $C^1$. The initial
$L^2(\gamma)$ norm after division is at most
$C\exp(-a/2)$. The moment argument of
Lemma~\ref{n:lem:neck-linear} applies with this denominator,
since the integrated errors are $O_a(d(\tau)^2)$ and the
initial normalized norms are bounded. If the negative spectral
gap is $\delta>0$, the final negative part is bounded in
$L^2(\gamma)$ by $C\exp(-(\delta+1/2)a)$. These bounds hold
for each fixed $a$ for any terminal limit, by taking further
subsequences. Letting $a\to\infty$ proves \eqref{n:eq:neck-firstfar}.

If $-S/\ell^2\to\infty$, take $L'=\max(|x'|,\sqrt{-S})$.
After extraction,
\begin{equation*}
 -S/(L')^2\longrightarrow \eta\ge0,\qquad
 |x'|/L'\longrightarrow r_*,\qquad\max(r_*,\sqrt{\eta})=1 .
\end{equation*}
For $|x'|/(\ell+\sqrt{|S|})\to\infty$, take $L'=|x'|$, giving
$(\eta,r_*)=(0,1)$. In both cases $L'/\ell\to\infty$. By (i), the
marked-point lower bound on the slice $-b$ gives
\begin{align*}
 0<c
 &\le |\Sph^{k-1}|\frac{(R\sqrt b)^{k-1}}{(4\pi(\eta+b))^{(k-1)/2}}
       \exp\left(-\frac{(r_*-R\sqrt b)^2}{4(\eta+b)}\right)\\
 &\le\begin{cases}
 C_\eta b^{(k-1)/2},&\eta>0,\\
 C\ess^{-1/(16b)},&\eta=0,\quad R\sqrt b\le1/2 .
 \end{cases}
\end{align*}
Letting $b\downarrow0$ proves \eqref{n:eq:neck-farbound}.

For $S/\ell^2\to\infty$ apply (i) at $L'=\sqrt S$. The radial
bound puts all marks in a single bounded normalized section.
The phase is fixed by Lemma~\ref{n:lem:neck-oval-block} or by
the convergence at the zero pole.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{n:th:neck-oval}]
We may enlarge $I$ to a wide central band with $G(0)$ in its
interior. If central points satisfy $|Z|\to\infty$, then
$t\leq t_0(Z)+C\ell^2\to-\infty$ by \eqref{n:eq:neck-oval-time}
and \eqref{n:eq:neck-farbound}. Suppose instead that $Z$ stays
bounded, $t\geq t_*$ and $|x'|+\sqrt{\max(t,0)}\to\infty$.
Rescale at the zero pole by $\max(|x'|,\sqrt{\max(t,0)})$.
The marked-point test in Lemma~\ref{n:lem:neck-nearfar} excludes
this sequence. Thus the central set is compact in space-time on
each forward half-line.

Choose a fixed time sufficiently far in the past, earlier than
$t_*$. At that time the exterior phase near $Z=0$ is high, and
no further central level can occur farther along the same radial
ray. Otherwise, along a sequence of such times tending to the
past, the single graph on each bounded cylinder would force the
additional radius divided by $\sqrt{-t}$ to tend to infinity.
At the scale of that radius the mark would have limiting time
zero and radius one, already excluded. Choose a ball containing
the spatial projection of the central set from the selected time
onwards. Its exterior times the forward time interval is connected,
so $u>\max I$ there. The compact central set has a last time.
At every later time the whole slice lies above $\max I$, by
connectedness and the phase at infinity. Taking the endpoints
of $I$ arbitrarily close to $\pm1$ gives uniform convergence
to $+1$.

Now let $T\to\infty$ and take any central point at time $-T$.
If $|Z|=O(\sqrt T)$, convergence at the zero pole and the same
radial exclusion give a single radial graph with
$|x'|/\sqrt T\to R$. Otherwise we can pass to a subsequence
with $|Z|/\sqrt T\to\infty$. By \eqref{n:eq:neck-oval-time} and
\eqref{n:eq:neck-farbound},
\begin{equation*}
 \frac{Z^2}{2\log Z^2}\leq(1+o(1))T .
\end{equation*}
Thus
\begin{align*}
 \log T\le\log Z^2
 &\le\log T+\log\log Z^2+O(1)\le 2\log T,\\
 \log Z^2 &=\log T+O(\log\log T),\\
 |Z|&\le (1+o(1))\sqrt{2T\log T},\qquad
 \ell^2=\frac{Z^2}{(\log Z^2)^2}=O(T/\log T).
\end{align*}
Along a subsequence with $Z/\sqrt{T\log T}\to\zeta$,
\begin{equation*}
 \frac{S}{T}=\frac{T+t_0(Z)}{T}\longrightarrow 1-\zeta^2/2 .
\end{equation*}
When $|\zeta|=\sqrt2$, \eqref{n:eq:neck-farbound} gives
$|x'|/\sqrt T\to0$. For $|\zeta|<\sqrt2$ the ratio $S/\ell^2$
tends to infinity in the distant region, so
Lemma~\ref{n:lem:neck-nearfar} yields a single radial graph with
$|x'|/\sqrt T\to R\sqrt{1-\zeta^2/2}$. For the reverse inclusion
in the Hausdorff limit, prescribe axial locations with limiting
$|\zeta|<\sqrt2$. For $|Z|/\sqrt T\to\infty$ the same logarithmic
estimate follows from $|Z|=O(\sqrt{T\log T})$ alone. Hence
$S/T\to 1-\zeta^2/2>0$ and $S/\ell^2\to\infty$. The selected
pole limit, or the zero-pole limit for bounded $|Z|/\sqrt T$,
gives the same graph conclusion without requiring a mark in
advance. Both tips are limits of the resulting interior sections.
Compactness of the ellipsoid gives Hausdorff convergence uniformly
in the level.

For the $C^1$ assertion, write the physical level radius as
$\rho_\alpha(\theta,Z,-T)$. Angular convergence after division
by $\sqrt T$ follows from local graph convergence at the
corresponding pole. For the axial derivative, if $|Z|=O(\sqrt T)$,
then \eqref{n:eq:neck-neutral} gives
$\partial_Z\rho_{G(0)}=O(1/\log T)$. Otherwise, for
$|\zeta|<\sqrt2$, use \eqref{n:eq:neck-firstfar} at $L'=\sqrt S$
to obtain
\begin{equation*}
 \partial_Z\rho_{G(0)}=-\frac{R\varsigma}{2}\frac{\ell}{\sqrt S}
                         +o\!\left(\frac{\ell}{\sqrt S}\right).
\end{equation*}
The derivative is taken with the pole fixed. At any central
level in this region, \eqref{n:eq:neck-profile} and the local
curvature bound give
\begin{align*}
 \partial_Z\rho_\alpha
 &=-\left.\frac{u_Z}{u_r}\right|_{r=\rho_\alpha}
 =-\left.\frac{\partial_z d}{\partial_r d}\right|_{r=\rho_\alpha/\sqrt S}
    +O(T^{-1})\\
 &=-\left.\frac{\partial_z d}{\partial_r d}\right|_{r=\rho_{G(0)}/\sqrt S}
    +O(T^{-1/2})
 =\partial_Z\rho_{G(0)}+O(T^{-1/2}).
\end{align*}
Here $d$ is signed distance in the normalized chart, with $S=T$
in the bounded case. We used $\partial_r d\ge c$,
$|\nabla^2 d|\le C$, $|\rho_\alpha-\rho_{G(0)}|\le C$ and $S\asymp T$.
For $|Z|/\sqrt T\to\infty$ we have
\begin{equation*}
 \sqrt{\log T}\,\frac{\ell}{\sqrt S}
 =\frac{|Z|}{\sqrt{T\log T}}\frac{\log T}{\log Z^2}
    \sqrt{\frac{T}{S}}\longrightarrow
   \frac{|\zeta|}{\sqrt{1-\zeta^2/2}} .
\end{equation*}
In both regions,
\begin{equation*}
 \partial_\zeta\frac{\rho_\alpha(\theta,\sqrt{T\log T}\,\zeta,-T)}{\sqrt T}
 =\sqrt{\log T}\,\partial_Z\rho_{G(0)}
  +O\!\left(\sqrt{\frac{\log T}{T}}\right)
 \longrightarrow-\frac{R\zeta}{2\sqrt{1-\zeta^2/2}}.
\end{equation*}
The argument applies along arbitrary
sequences in compact subintervals, proving uniformity.

Finally, each component of the complement of
\eqref{n:eq:neck-ellipsoid} is connected and meets the middle
section, where its limiting phase is known. The convergence of
the levels for all compact bands fixes the phases locally
uniformly on both components.
\end{proof}
\subsection{Limits at the tips and the arrival time}\label{n:sec:neck-tips}

At scales much larger than $\ell=|Z|/\log Z^2$,
Lemma~\ref{n:lem:neck-nearfar} gives a cylinder. At scale $\ell$
we shall identify the limit as a translating bowl. We first
show that a transition survives at this scale.

\begin{corollary}[Geometric compactness]\label{n:in:neck-brakke}
Let $u$ satisfy \eqref{eq:mainAC} with $\E(u)<\infty$.
Rescale about arbitrary space-time centers by lengths tending to
infinity. Along a subsequence the energy measures divided by
$\sigma$ converge locally in space-time and on every time slice
to a unit-regular integral Brakke flow defined for all time,
possibly with empty slices. Corollary~\ref{n:in:neck-local} applies
wherever the full support is a smooth embedded flow of multiplicity
one without interior boundary.
\end{corollary}

\begin{proof}
For $L_i\to\infty$, use \eqref{n:eq:neck-ordinary} with
$\eps_i=L_i^{-1}$ and $(x,{\hat t})=(x_i+L_i y,t_i+L_i^2t)$. Then
\begin{align*}
 (\partial_t-\Delta_y)u(x,{\hat t})
 &=L_i^2(u_t-\Delta_x u)(x,{\hat t})=-\eps_i^{-2}W'(u(x,{\hat t})),\\
 e_{\eps_i}\big(u(x_i+L_i\,\cdot,{\hat t})\big)(y)&=L_i e_1(u)(x,{\hat t}),\\
 \E\big((y,t)\mapsto u(x_i+L_i y,t_i+L_i^2t)\big)&=\E(u).
\end{align*}
Theorem~\ref{s:th:bridge}
gives convergence on every slice. The area bounds and dominated
convergence in time give the space-time convergence required by
Corollary~\ref{n:in:neck-local}.
\end{proof}

For the solutions studied here, Proposition~\ref{s:prop:tailfree}
gives $\E(u)=\lambda$. Compactness alone allows the empty flow.

\begin{lemma}[Nonvanishing at the selected scale]\label{n:lem:neck-nonempty}
In Proposition~\ref{n:prop:neck-oval-time} we can choose $K$
large enough, independently of $Z$, that every limit at the selected
poles and length $\ell$ has positive mass in the same bounded open
subset of space-time.
\end{lemma}

\begin{proof}
At $X=(Z,t_0(Z))$ choose two nonnegative smooth probability
densities $\psi_-,\psi_+$ supported in fixed balls strictly inside
and strictly outside $C_{-1}$, respectively. On their supports
$|P|$ is bounded below. At $\tau_0$, uniformly in the initial pole parameter,
\begin{equation*}
 \int\psi_\pm(y)\Phi\big(u(y'/\eps,Z+z/\eps,t_0(Z)-\eps^{-2})\big)\dd y
 \longrightarrow\frac{1\pm1}{2}.
\end{equation*}
We keep these evaluation points at each subsequent $\tau$,
with $\eps=\ess^{\tau/2}$. Up to and just beyond
$\tau_*=-2\log(K\ell)$, \eqref{n:eq:neck-oval-good} and
\eqref{n:eq:neck-coer} give
\begin{equation*}
 \int_{\tau_0}^{\tau_*+1/4} H_X(s)^2\dd s\leq C\sum_{j=0}^{J_*}d_j^2
 \leq C K^{-2}.
\end{equation*}
The constant is independent of $K$ above the threshold in
Proposition~\ref{n:prop:neck-oval-time}. As in
Lemma~\ref{n:lem:neck-oval-block}, each phase integral varies by
at most $C_{\psi_\pm}/K$, since $\int\av{\cD^X}\dd s\leq1$.
First fix $K$ large enough that the sum of these two variation
bounds is below $1/4$. Then take $|Z|$ so large that the initial
difference exceeds $3/4$. For every $\tau\in[\tau_*,\tau_*+1/4]$
it follows that
\begin{equation*}
 \tfrac12\leq\int (\psi_+-\psi_-)\Phi(u)\dd y
 \leq C\int_{B_A}|\nabla_y\Phi(u)|\dd y
 \leq C\sigma^{-1}\int_{B_A} e^X\dd y ,
\end{equation*}
where $B_A$ is a fixed ball containing the two supports. The middle
inequality follows from the $L^1$ Poincar\'e inequality after
subtracting the mean on $B_A$.

In ordinary variables at length $\ell$, for $0\le b=\tau-\tau_*\le1/4$,
\begin{align*}
 t&=-K^2\ess^{-b},\qquad \dd t=K^2\ess^{-b}\dd b,\\
 \frac1\sigma\int_{B_{KA}} \ell e_1(u)(\ell y^{\prime},Z+\ell z,t_0(Z)+\ell^2t)\dd y
 &\ge \frac{(K\ess^{-b/2})^k}{\sigma}\int_{B_A}e^X(y,\tau)\dd y
 \ge c K^k .
\end{align*}
For $\phi\ge0$ compactly supported and equal to one on
$\overline B_{KA}\times[-K^2\ess^{-1/16},-K^2\ess^{-3/16}]$,
\begin{equation*}
 \liminf_i\frac1\sigma\iint \phi(y,t)\,\ell e_1(u)(\ell y^{\prime},Z+\ell z,t_0(Z)+\ell^2t)\dd y\dd t
 \ge c K^{k+2}\int_{1/16}^{3/16}\ess^{-s}\dd s>0.
\end{equation*}
This argument uses no information on rescalings
of the limiting Brakke flow.
\end{proof}

We apply the classification of Bamler and
Lai~\cite[Definition~1.1 and Theorem~1.2]{BL}. Their dimension
parameters $(n,k)$ are $(k,1)$ here. We first verify smooth local
convergence of the backward dilations to the shrinking cylinder
with multiplicity one. The classification of Choi, Haslhofer,
Hershkovits and White~\cite{CHHW} gives the same list in
hypersurface dimension at least three. For surfaces in ambient
dimension three, the low-entropy classification of Choi,
Haslhofer and Hershkovits~\cite{CHH} also requires cyclicity.

\begin{proposition}[Moving tip limits]\label{n:prop:neck-bowl}
At each selected pole \eqref{n:eq:neck-oval-time}, rescale by
the ordinary length $\ell=|Z|/\log Z^2$ and write $(y',z,t)$ for
the new variables. Along any sequence with $|Z|\to\infty$ and
$\varsigma$ fixed, every limit in Corollary~\ref{n:in:neck-brakke}
is a unit-speed translating bowl
\begin{equation}\label{n:eq:neck-bowl}
 \varsigma z=b-t-f(|y'|),\qquad
 f(0)=f'(0)=0,\qquad \frac{f''}{1+f'^2}+\frac{(k-1)f'}{r}=1.
\end{equation}
With $K$ fixed as above, the offset $b$ stays bounded independently
of the sequence. The lower phase lies on the side
$\varsigma z+t+f(|y'|)<b$. In particular, each prescribed central
level crosses $(0,Z)$ within $O(\ell^2)$ of $t_0(Z)$ in physical
time.
\end{proposition}

\begin{proof}
Let $\mathcal M$ be a Brakke limit, nonempty by
Lemma~\ref{n:lem:neck-nonempty}. For each fixed $a>0$, rescaling
the diffuse solutions by length $a\ell$ gives in the limit the
parabolic rescaling of $\mathcal M$ by length $a$. We must prove
smooth convergence of these latter flows along \emph{every}
sequence $a\to\infty$ and retain the first correction at time $-1$.

Index the diffuse sequence by $i$ and fix any $a_j\to\infty$.
Work on a closed space-time patch inside a larger compact set
of negative times in the coordinates rescaled by $a_j$.
Choose $i_j\geq j$ so large that for all $i\geq i_j$,
\begin{equation*}
          a_j/\log Z_i^2\leq1/j .
\end{equation*}
For each fixed $j$, weak convergence at length $\ell_i$ implies
weak convergence at length $a_j\ell_i$ to the corresponding
rescaling of $\mathcal M$ as $i\to\infty$.

Along every diagonal choice $i=i(j)\geq i_j$ we have
$a_j\ell_i/|Z_i|\leq1/j$ and $a_j\ell_i/\ell_i=a_j\to\infty$.
Lemma~\ref{n:lem:neck-nearfar} therefore gives a cylindrical limit.
If the graphical estimates failed uniformly on smaller patches,
a diagonal sequence of failures would contradict
Corollary~\ref{n:in:neck-local}. Thus the graph deviations
converge to zero in $C^{2,1}$ uniformly for
$i\geq i_j$ as $j\to\infty$, with uniform parabolic H\"older bounds
on the second spatial derivatives and first time derivative. The
same sequential argument gives \eqref{n:eq:neck-firstfar} at
time $-1$ with this uniformity. Explicitly, if $h_{j,i}$ is
the $G(0)$ height at that time, then on each fixed compact patch
\begin{equation*}
 \sup_{i\ge i_j}
 \big\|a_j h_{j,i}+\tfrac R2\varsigma z\big\|_{C^1}
 \longrightarrow 0\qquad (j\to\infty).
\end{equation*}
Here $a_j$ is exactly the factor $L'/\ell_i$ in
\eqref{n:eq:neck-firstfar}. We have established this bound
before passing to the limit in $i$ for any fixed $j$.

Now fix $j$ sufficiently large and let $i\to\infty$ with
$i\ge i_j$. By the uniform H\"older bounds we can extract a graph
limit in $C^{2,1}$ on a smaller patch. On the approximating graphs
the difference between normal velocity and scalar mean curvature
is bounded by $C/(a_j\ell_i)$. It vanishes in the limit, giving a
classical mean curvature flow. In these coordinates, $\eps=(a_j\ell_i)^{-1}$ and
$d$ is the signed distance to the diffuse $G(0)$-graph.
By \eqref{n:eq:neck-profile}, Taylor expansion and the normal
Jacobian estimate,
\begin{align*}
 \tfrac12|\nabla_x u|^2+W(u)
 &=G'(d/\eps)^2+O\big(\eps^2\ess^{-c|d|/\eps}+\eps^4\big),\\
 \int_{-d_0}^{d_0}\left(\tfrac12|\nabla_x u|^2+W(u)\right)
            (1+O(|s|))\frac{\dd s}{\eps}
 &=\int_\R G'(s)^2\dd s+O(\eps)=\sigma+O(\eps).
\end{align*}
Here $d_0>0$ is a fixed tube radius. Inserting a smooth test
replaces it by its value on the graph with integrated error
$O(\eps)$. Off this tube \eqref{n:eq:neck-absorb} applies.
Thus the normalized space-time measure is the graph area measure
on the smaller patch.

The identification holds on \emph{every} interior slice.
For a smooth nonnegative spatial test $\phi$ supported in the
patch, approach the given time $t$ from above and below by times
$t_+,t_-$ at which the measures agree with graph area. The
intervening curvature integral in the integrated Brakke inequality
tends to zero since it agrees almost everywhere with the integral
on the smooth graph. Thus the rescaled slice measures satisfy
\begin{equation*}
\mu_{t_+}(\phi)-o(1)\le\mu_t(\phi)
 \le\mu_{t_-}(\phi)+o(1).
\end{equation*}
Both outer terms tend to the graph integral at $t$. This identifies
the rescaled flow for each sufficiently large $j$. As $j\to\infty$, interior
estimates for the graphical mean curvature equation give
local smooth convergence of the further rescalings of
$\mathcal M$. At time $-1$ their heights $h_a$ above $C_{-1}$
satisfy
\begin{equation}\label{n:eq:neck-bowlfirst}
 a h_a(\theta,z)=-\tfrac R2\varsigma z+o(1)
 \quad\text{locally in spatial }C^1,\qquad a\to\infty.
\end{equation}
For a closed patch disjoint from the cylinder, choose a slightly
larger compact patch still disjoint from it. Fix a central band
whose complement lies in the strictly convex well neighborhoods.
Every diagonal sequence as above avoids this band on the larger
patch for large $j$ by Theorem~\ref{s:th:single}. Hence the band
is absent uniformly for $i\ge i_j$ once $j$ is large. At fixed
$j$, absorption gives zero limiting measure on the smaller patch,
including on every interior slice by the same inequalities.
The phase convergence of Lemma~\ref{n:lem:neck-nearfar} likewise
persists uniformly for $i\ge i_j$. In particular, in these
coordinates the origin at time $-1$ lies in the low phase for
all sufficiently large $j$ and then all sufficiently large $i$.

Since the sequence $a_j\to\infty$ was arbitrary, $\mathcal M$ is smoothly
asymptotic under backward dilations to a round cylinder of
multiplicity one. It is a unit-regular integral Brakke flow on
$(-\infty,\infty)$. We may therefore apply the classification
of Bamler and Lai~\cite[Theorem~1.2]{BL} with hypersurface dimension $k$
and one axial direction. No cyclicity hypothesis is needed.
The family requiring at least two axial directions is excluded.
The remaining models, up to translation and restriction to the
given time interval, are a round shrinking cylinder, an ancient
oval and a translating bowl.

Both the cylinder and the oval admit an axial reflection.
For the oval, consider the $k+1$ mutually orthogonal planes of
reflection in the oval class of Bamler and
Lai~\cite[Theorem~1.3 and the preceding definition]{BL}. Under backward
dilations, the distances of these planes from the origin tend
to zero.
Thus the linear part of each reflection preserves the limiting
cylinder and its axial line. For each unit normal $N$ the invariance of the axis gives
\begin{equation*}
 e_z-2(N\cdot e_z)N=\pm e_z
 \quad\Longrightarrow\quad
 N\cdot e_z=0\quad\text{or}\quad N=\pm e_z .
\end{equation*}
At most $k$ mutually orthogonal normals can lie in $e_z^\perp$.
Thus one reflection reverses the axial direction.

An axial reflection about $\bar z$ would give, for fixed $z\ne0$,
\begin{equation*}
 -\frac R2\varsigma z
 =\lim_{a\to\infty}a h_a(\theta,z)
 =\lim_{a\to\infty}a h_a(\theta,2\bar z/a-z)
 =\frac R2\varsigma z
\end{equation*}
by \eqref{n:eq:neck-bowlfirst}. This leaves only the translating bowl.
Its axis is parallel to the fixed line. Indeed,
in the limit the rotations about the bowl axis preserve the
asymptotic cylinder, whose only axial direction is the fixed
line. If the transverse center were $p\ne0$, the sections
at physical time $-a^2$ and axial height zero would satisfy
\begin{equation*}
 2|p|
 =a\left(h_a\left(\frac p{|p|},0\right)
          -h_a\left(-\frac p{|p|},0\right)\right)
 \xrightarrow[a\to\infty]{}0
\end{equation*}
by \eqref{n:eq:neck-bowlfirst}. Hence the center is zero.

It remains to determine the speed and the direction of translation.
Write $z=b_0+\iota(ct+f_c(r))$, with $c>0$, $\iota=\pm1$ and
$f_c''/(1+f_c'^2)+(k-1)f_c'/r=c$. The convex radial solution
with $f_c(0)=0$ satisfies
\begin{equation}\label{n:eq:neck-fb}
 \frac{c}{k}\leq \frac{f_c'(r)}r\leq\frac{c}{k-1},\qquad
 \lim_{r\to\infty}\frac{f_c'(r)}r=\frac{c}{k-1} .
\end{equation}
By smoothness and the radial equation,
\begin{align*}
 \frac{f_c'(r)}r &=f_c''(0)+O(r^2)=\frac ck+O(r^2),\\
 r\left(\frac{f_c'}r\right)'
 &=(1+f_c'^2)\left(c-(k-1)\frac{f_c'}r\right)-\frac{f_c'}r\\
 &\begin{cases}
 >0 &\text{if }0\le f_c'/r<c/k,\\
 =-c/(k-1)&\text{if } f_c'/r=c/(k-1).
 \end{cases}
\end{align*}
The first-contact inequalities give the two bounds in \eqref{n:eq:neck-fb}.
For $\delta>0$ and large $r$,
\begin{equation*}
 \frac{f_c'}r\le\frac{c}{k-1}-\delta
 \quad\Longrightarrow\quad
 r\left(\frac{f_c'}r\right)'
 \ge (1+c^2 r^2/k^2)(k-1)\delta-\frac{c}{k-1}
 \ge c_\delta r^2.
\end{equation*}
Integration excludes persistence below the threshold, and the
positive derivative excludes a downward crossing.
On the section at time
$-a^2$ the slope in the further rescaled coordinates satisfies
\begin{equation*}
 a\partial_z h_a(\theta,0)
 =\frac{a\iota}{f_c'(a(R+h_a(\theta,0)))}
 \longrightarrow \frac{\iota R}{2c}.
\end{equation*}
By \eqref{n:eq:neck-bowlfirst},
\begin{equation*}
 \frac{\iota R}{2c}=-\frac R2\varsigma,\qquad
 c>0,\quad |\iota|=|\varsigma|=1
 \quad\Longrightarrow\quad c=1,\quad\iota=-\varsigma .
\end{equation*}

The offsets $b$ are bounded. Indeed, by \eqref{n:eq:neck-bowl}
a sequence with $|b|\to\infty$ would eventually miss the fixed
space-time support of the test in
Lemma~\ref{n:lem:neck-nonempty}, contradicting its positive
integral on every limit.

To determine the phase assignment, return to the diagonal
construction. At time $-a_j^2$ in the bowl coordinates the
spatial origin lies in the lower phase for every sufficiently
large $j$ and then all sufficiently large $i$ depending on $j$.
For such $j$ the origin satisfies $-a_j^2+f(0)<b$. The two
sides of the smooth bowl are connected, and a single sheet
separates opposite phases locally. Applying
Corollary~\ref{n:in:neck-local} on compact connecting sets fixes
the assignment throughout.

At the tip the limiting sheet crosses the spatial origin at normalized
time $b$ with nonzero normal velocity. On either side of that time
the values at the origin approach opposite wells. Local convergence
and continuity therefore give a crossing of every prescribed central
level at physical time $t_0(Z)+\ell^2(b+o(1))$ along this
subsequence. The bound $O(\ell^2)$ is uniform, since any
sequence violating it would admit such a subsequence with
bounded $b$. Theorem~\ref{n:th:neck-time} below gives global
uniqueness of this crossing.
\end{proof}

\subsubsection{Global orientation and pointed geometry}

At a regular central level, write $\mathsf H$ for its scalar
mean curvature with the convention of Section~\ref{s:sec:setup}.
Wherever $\mathsf H\ne0$ we use the length $\mathcal R=1/|\mathsf H|$.

\begin{theorem}[Curvature scales and the time function]\label{n:th:neck-time}
On the quadratic branch, fix any central band. For all sufficiently
large $T$, every level in the band at time $-T$ is regular, has
$\mathsf H<0$ and satisfies
\begin{equation}\label{n:eq:neck-Hscale}
c\sqrt{T/\log T}\leq\mathcal R\leq C\sqrt T .
\end{equation}
For any sequence of marked points on these levels as $T\to\infty$,
rescale parabolically about the marks by the length $\mathcal R$.
A subsequence converges to a shrinking cylinder or a translating
bowl with mean curvature of magnitude one at the mark. The energy
converges with multiplicity one and Corollary~\ref{n:in:neck-local}
applies near every smooth patch. For the cylinder the assertion
is restricted to times strictly before its limiting collapse.

Moreover, $u_t>0$ everywhere. The arrival time $A_0(x)$ of the
centered level, defined by $u(x,A_0(x))=G(0)$, is smooth, tends
to $-\infty$ at spatial infinity and satisfies
\begin{equation}\label{n:eq:neck-time}
 -A_0(x)=\left(\frac{|x'|^2}{R^2}
        +\frac{Z^2}{2\log(2+|x|^2)}\right)(1+o(1))
 \qquad (|x|\to\infty).
\end{equation}
For $T=-A_0(x)\to\infty$ and every fixed $c_0>0$,
\begin{equation}\label{n:eq:neck-az}
 \partial_Z A_0(x)=-\frac Z{\log T}(1+o(1))
 \quad\text{uniformly on } |Z|\geq c_0\sqrt T .
\end{equation}
\end{theorem}

\begin{proof}
Take $(x',Z,-T)$ with $u(x',Z,-T)$ in the prescribed band and
$T\to\infty$. Pass to subsequences as follows.

\emph{Central cylindrical points.}
For $|Z|=O(\sqrt T)$, apply Theorem~\ref{n:th:neck-oval} at the zero pole
and Corollary~\ref{n:in:neck-local} at time $-1$ to obtain
\begin{align*}
 \frac{|x'|}{\sqrt T}&\to R,\qquad
 \sqrt T\,\mathsf H\to-\frac{k-1}{R}=-\frac R2,\\
 \sqrt T\,(V-\mathsf H)&\to0,\qquad
 \frac{\mathcal R}{\sqrt T}=\frac1{\sqrt T\,|\mathsf H|}\to\frac2R .
\end{align*}

\emph{Distant cylindrical points.}
For $|Z|/\sqrt T\to\infty$ and $S=T+t_0(Z)$ with
$S/\ell^2\to\infty$, Lemma~\ref{n:lem:neck-nearfar} gives
\begin{align*}
 \frac{|x'|}{\sqrt S}&\to R,\qquad \sqrt S\,\mathsf H,\ \sqrt S\,V\to-R/2,
 \qquad \frac{\mathcal R}{\sqrt S}\to\frac2R,\\
 \frac ST\to0&\ \Longrightarrow\
 T\sim-t_0(Z)\sim\frac{Z^2}{2\log Z^2}
 \ \Longrightarrow\ \ell^2=\frac{Z^2}{(\log Z^2)^2}\sim\frac{2T}{\log T}.
\end{align*}
Thus $cT/\log T\le S\le T$ both for $S/T\to0$ and for $\liminf S/T>0$.

\emph{Bowl points.}
For $|Z|/\sqrt T\to\infty$ with $S/\ell^2$ bounded above,
\eqref{n:eq:neck-farbound} and \eqref{n:eq:neck-oval-time} give
\begin{align*}
 |S|&\le C\ell^2,\qquad |x'|\le C(\ell+\sqrt{|S|})\le C'\ell,\\
 T&=-t_0(Z)+O(\ell^2)\sim\frac{Z^2}{2\log Z^2},
 \qquad \ell^2\sim\frac{2T}{\log T}.
\end{align*}
The normalized marks stay in a compact set. By
Proposition~\ref{n:prop:neck-bowl} and the marked-point lower bound,
their limit lies on the bowl. At the limiting radius,
\begin{equation*}
 \ell\,\mathsf H,\ \ell V\ \longrightarrow\
 -\frac1{\sqrt{1+f'^2}}<0,\qquad
 \frac{\mathcal R}{\ell}\to\sqrt{1+f'^2}.
\end{equation*}
In all three cases rescaling at the mark gives
\begin{equation*}
 \mathcal R\,\mathsf H=-1,\qquad
 \mathcal R V\to-1,\qquad u_t=-V|\nabla u|>0
 \quad\text{for large }T .
\end{equation*}
Any failure of regularity, \eqref{n:eq:neck-Hscale} or positivity
in the early band would contradict one of these subsequential limits.

Choose a band with $W''\ge c>0$ outside it. Interior parabolic
estimates and differentiation of \eqref{eq:mainAC} give
\begin{align*}
 \|u_t\|_\infty&<\infty,\qquad
 (\partial_t-\Delta+W''(u))u_t=0,\\
 (\partial_t-\Delta+W''(u))
   \big(-\|u_t\|_\infty\ess^{-c(t-t_1)}\big)
 &=(c-W''(u))\|u_t\|_\infty\ess^{-c(t-t_1)}\le0
 \quad\text{in the wells}.
\end{align*}
For sufficiently early $t$, comparison as in
Subsection~\ref{n:sec:neck-fast} yields
\begin{equation*}
 u_t(x,t)\ge-\|u_t\|_\infty\ess^{-c(t-t_1)}
      \xrightarrow[t_1\to-\infty]{}0 .
\end{equation*}
Forward comparison and the strong maximum principle give $u_t>0$
everywhere, since the early central levels are nonempty.

By Theorem~\ref{n:th:neck-oval}, $u$ tends to $-1$ in the past
at each fixed point and to $+1$ uniformly in the future. The
arrival time $A_0$ therefore exists and is unique. It is smooth
by $u_t>0$ and the implicit function theorem. Its decay at
infinity follows from compactness of the forward central sets.
At $T=-A_0(x)$ the intermediate profile gives
\begin{equation*}
 \frac{|x'|^2}{R^2T}+\frac{Z^2}{2T\log T}=1+o(1).
\end{equation*}
In particular, $cT\leq |x|^2\leq C T\log T$. We may therefore
replace $\log T$ by $\log(2+|x|^2)$ with relative error $o(1)$.
This proves \eqref{n:eq:neck-time}.

For \eqref{n:eq:neck-az} in either cylindrical case, write
the physical radius as $\rho_{G(0)}(\theta,Z,t)$. At fixed
$x'$ differentiate $|x'|=\rho_{G(0)}(\theta,Z,A_0(x',Z))$.
Since the graph has nonzero radial speed, we get
\begin{equation*}
 \partial_Z A_0=-\frac{u_Z(x,A_0(x))}{u_t(x,A_0(x))}
 =-\frac{\partial_Z\rho_{G(0)}}{\partial_t\rho_{G(0)}} .
\end{equation*}
At fixed poles, \eqref{n:eq:neck-neutral} and \eqref{n:eq:neck-firstfar}
give, respectively, for $|Z|\ge c_0\sqrt T$,
\begin{align*}
 \partial_Z A_0
 &=-\frac{-R Z/(2\sqrt T\log T)+o(1/\log T)}
          {(-R/2+o(1))/\sqrt T}
   \sim-\frac{Z}{\log T},\\
 \partial_Z A_0
 &\sim-\frac{-R\varsigma\ell/(2\sqrt S)}{-R/(2\sqrt S)}
   =-\varsigma\ell=-\frac Z{\log Z^2}.
\end{align*}
In the bowl case the normalized arrival
functions
\begin{equation*}
 (y',z)\longmapsto
 \ell^{-2}\big(A_0(\ell y',Z+\ell z)-t_0(Z)\big)
\end{equation*}
converge near the mark in $C^1$ to $b-\varsigma z-f(|y'|)$
by graph convergence and nonvanishing normal velocity.
Differentiating at the fixed pole,
\begin{equation*}
 -\frac{u_Z(\ell y',Z+\ell z,A_0(\ell y',Z+\ell z))}
        {\ell u_t(\ell y',Z+\ell z,A_0(\ell y',Z+\ell z))}
 =\frac1\ell\partial_Z A_0(\ell y',Z+\ell z)
 \longrightarrow-\varsigma .
\end{equation*}
Since $\log Z^2/\log T\to1$ in both distant cases, this proves
\eqref{n:eq:neck-az}.
\end{proof}

\begin{corollary}\label{n:cor:neck-times}
For two solutions on the quadratic branch with aligned limiting
axes and any fixed spatial and temporal origins, their centered
arrival times satisfy $B_0-A_0=o(-A_0)$ uniformly at spatial
infinity. In the tip case of Theorem~\ref{n:th:neck-time} we have
$T/|Z|\sim\ell/2$ and the full arrival gradient divided by
$\ell$ converges to $(-f'(|y'|)\theta,-\varsigma)$ in the tip
coordinates, with the continuous extension at $y'=0$.
\end{corollary}
\begin{proof}
By \eqref{n:eq:neck-time}, also after bounded translations,
\begin{align*}
 \frac{B_0(x)}{A_0(x)}
 &=\frac{(1+o(1))\big(|x'|^2/R^2+Z^2/(2\log(2+|x|^2))\big)}
         {(1+o(1))\big(|x'|^2/R^2+Z^2/(2\log(2+|x|^2))\big)}\to1 .
\end{align*}
In the bowl case, $Z^2\sim 2T\log T$ and the local $C^1$ limit give
\begin{equation*}
 \frac{T}{|Z|\ell}=\frac{T\log Z^2}{Z^2}\to\frac12,\qquad
 \frac{\nabla A_0(\ell y',Z+\ell z)}{\ell}
 \to\nabla_{(y',z)}(b-\varsigma z-f(|y'|))
 =(-f'(|y'|)\theta,-\varsigma).
\end{equation*}
\end{proof}

\subsubsection{Estimates for comparing arrival times}

\begin{corollary}\label{n:cor:neck-comparison}
For the centered level at time $-T$, put ${\mathfrak t}=\log T$ and
$z=Z/\sqrt T$, with $Z$ the physical axial coordinate.
For every fixed $0<c_0<\sqrt2$ the normalized radius
$R+g_0(\theta,z,-{\mathfrak t})$ on $|z|\leq c_0\sqrt {\mathfrak t}$ satisfies
\begin{equation}\label{n:eq:neck-gbounds}
 |\partial_z g_0|\leq C(1+|z|)/{\mathfrak t},\qquad |g_0|\leq C(1+z^2)/{\mathfrak t},\qquad
 \mathcal R\asymp\sqrt T .
\end{equation}
Globally at the early central levels the geometric scale satisfies
\begin{equation}\label{n:eq:neck-Lcompare}
 \mathcal R\asymp L(x):=|x'|+\frac{|Z|}{\log(2+|x|^2)}
 \asymp |x'|+\sqrt{T/\log T}.
\end{equation}
Consider the ratio of $|x'|$ to the second summand of $L(x)$,
taking it to be infinite when $Z=0$. If the ratio tends to
infinity, the pointed limits at length $L(x)$ are cylindrical.
If the ratio stays bounded, the limits at length
$|Z|/\log(2+|x|^2)$ are bowls as in \eqref{n:eq:neck-bowl},
up to translation. These conclusions apply to all levels in
each compact band. Each such point lies within a uniformly
bounded physical distance of the centered level on the same slice.
\end{corollary}

\begin{proof}
In the indicated region any sequence of points admits a
subsequence with bounded $z$ or with $|z|\to\infty$ and
$z/\sqrt {\mathfrak t}\to\zeta$, $|\zeta|\leq c_0$. In the first case use
\eqref{n:eq:neck-neutral}. In the second use
\eqref{n:eq:neck-firstfar} with $S/T\to1-\zeta^2/2>0$. Thus
\begin{align*}
 |\partial_z g_0|
 &=|\partial_Z\rho_{G(0)}|
 \le C\ell/\sqrt S=C\frac{|z|}{\log Z^2}\sqrt{T/S}
 \le C'\frac{|z|}{{\mathfrak t}} \qquad (|z|\to\infty),\\
 |g_0(\theta,z,-{\mathfrak t})|&\le |g_0(\theta,0,-{\mathfrak t})|
       +\frac{C}{{\mathfrak t}}\int_0^{|z|}(1+s)\dd s
 \le C'\frac{1+z^2}{{\mathfrak t}}.
\end{align*}
The curvature
scale follows from the same two cylindrical limits.

In either cylindrical case in the proof of
Theorem~\ref{n:th:neck-time}, we have $\mathcal R\asymp|x'|$
and the axial summand of $L(x)$ is $o(|x'|)$. The second
comparison in \eqref{n:eq:neck-Lcompare} then follows from
\eqref{n:eq:neck-Hscale}. In the bowl case $|x'|=O(\ell)$ and
the axial summand is asymptotic to $\ell\sim \sqrt{2T/\log T}$,
while $\mathcal R/\ell$ tends to a positive finite value.
These sequential alternatives give both comparisons and separate
the two types of limits. Finally, \eqref{n:eq:neck-profile} places
every fixed central band within a bounded physical distance of the
centered graph on each of the normalized patches.
\end{proof}
\subsection{The axial second derivative and strict convexity}\label{n:sec:neck-convex}

We continue under the hypotheses of Theorem~\ref{n:th:neck-time}.
The cylindrical limit determines the signs of the transverse
curvatures. To determine the axial curvature we need the second
derivative of the height, including the quadratic contribution of
the axial slope. At distant cylindrical points we derive this
estimate from the bounds leading to Lemma~\ref{n:lem:neck-nearfar}.
The graph may still depend on the angular variables.

Let $\lambda_{\min}$ denote the smallest principal curvature,
with the sign chosen to be positive on an outward oriented sphere.
We evaluate $\mathcal R=1/|\mathsf H|$ at the same point.

\begin{theorem}[Uniform early strict convexity]\label{n:th:neck-convex}
On the quadratic branch, fix any compact band of levels. At all
sufficiently early times $-T$, uniformly in the point and the
level, we have
\begin{equation}\label{n:eq:neck-pinch}
 c\frac{T}{\mathcal R^3\log T}\leq\lambda_{\min}
 \leq C\frac{T}{\mathcal R^3\log T}.
\end{equation}
Each level is a single smooth closed strictly convex hypersurface
enclosing its lower phase. Along sequences with a cylindrical
pointed limit we have the sharper relation
\begin{equation}\label{n:eq:neck-pinchasym}
 \lambda_{\min}\,\mathcal R^3\,\frac{\log T}{T}\longrightarrow\frac{4}{R^2}.
\end{equation}
If the pointed limit is a bowl as in \eqref{n:eq:neck-bowl} and
the marked point has transverse radius $r_*$ in the limit, the
left side tends to $2f''(r_*)>0$.
\end{theorem}

\subsubsection{Local derivative estimates with a Gaussian bound}

Use the selected poles of Proposition~\ref{n:prop:neck-oval-time}
with the parameters of
\eqref{n:eq:neck-oval-poles}--\eqref{n:eq:neck-dj}. Consider a
sequence of poles and final lengths $L_f$ such that
\begin{equation}\label{n:eq:neck-fseq}
 |Z|\to\infty,\qquad \ell/L_f\to0,\qquad L_f/|Z|\to0 .
\end{equation}
Take $\tau_f=-2\log L_f$ and $d_f=d(\tau_f)=\ell/L_f$.
On $[\tau_0,\tau_f]$ we have
\begin{equation*}
 d_0\leq d(\tau)\leq d_f,\qquad
 \frac{d_0}{d_f}=\frac{L_f}{|Z|}\to0,\qquad
 \eps(\tau)=\frac{d(\tau)}{\ell}.
\end{equation*}
Uniformly on this interval the thickness is smaller than every
fixed power of $d_0$. Write $g(\theta,z,\tau)$ for the height
of the $G(0)$-graph at the selected pole.

\begin{lemma}\label{n:lem:neck-fbounds}
For any fixed $A>0$ and all sufficiently small $\delta>0$, the
graph exists on
\begin{equation*}
 |z|\leq A\sqrt{\log(1/d(\tau))},\qquad \tau_0\leq\tau\leq\tau_f .
\end{equation*}
On this set
\begin{equation}\label{n:eq:neck-fbounds}
 |g|+|\nabla g|+|\nabla^2g|\leq C_{A,\delta}\,d(\tau)\exp(\delta z^2).
\end{equation}
On each fixed compact set we also have the corresponding local
parabolic $C^{2+\gamma,1+\gamma/2}$ bound for some $\gamma>0$,
allowing a fixed enlargement in time. In particular, the local
$C^1$ limits in \eqref{n:eq:neck-start} and
\eqref{n:eq:neck-firstfar} hold in spatial $C^2$.
\end{lemma}

\begin{proof}
After a sufficiently long fixed delay we can make the Gaussian
weight decay as slowly as we wish. First note that for any
fixed $B>0$,
\begin{align}
 H_X(\nu)&\leq C_B d(\tau) &&(|\nu-\tau|\leq B),\nonumber\\
 \int_{-\infty}^{\tau+B} H_X(s)^2\dd s&\leq C_B(d_0+d(\tau)^2)
                   &&(\tau_0\leq\tau\leq\tau_f).\label{n:eq:neck-history}
\end{align}
On $[\tau_0,\tau_f]$ use \eqref{n:eq:neck-scale} and
$\int_{\tau_0}^{\tau}d(s)^2\dd s=d(\tau)^2-d_0^2$.
A bounded future extension uses \eqref{n:eq:neck-coer}.
For $\nu\leq\tau_0$ the change from the original zero pole
in \eqref{n:eq:neck-shift} gives
\begin{equation*}
 H_X(\nu)\leq C\big(|\nu|^{-1}+d_0\exp(\nu-\tau_0)\big).
\end{equation*}
Indeed, $|Z|\exp(\nu/2)\leq1$ and
$|t_0|\exp(\nu)\leq C d_0\exp(\nu-\tau_0)$. The broader weight
obtained by starting one unit of time earlier again permits the
shift and dilation. In particular,
\begin{equation*}
 \int_{-\infty}^{\tau_0}
 \big(|s|^{-2}+d_0^2\exp(2(s-\tau_0))\big)\dd s
 =d_0+d_0^2/2 .
\end{equation*}
This proves \eqref{n:eq:neck-history}, including on intervals
containing $\tau_0$ in their interior.

Fix $z_*$ in the growing region at time $\tau$ and use the pole
$X_*=(Z+z_*/\eps(\tau),t_0)$. At time $\nu\leq\tau+B$ the axial
displacement is $z_*\exp((\nu-\tau)/2)$ and $P$ is unchanged.
Given $\delta_1>0$, evolve the exponent by $b'=b-4b^2$ starting
at $b(\nu-b_1)=a_*$. Since $b$ increases to $1/4$, we can take
the fixed delay $b_1$ in \eqref{n:eq:neck-broad} so large that
$2(1/4-b(\nu))\ess^B<\delta_1$. On any fixed compact box
$\Omega$ in the new frame we then have
\begin{equation*}
 \int_\Omega P^2 e^{X_*}(\nu)\dd y
 \leq C_{\Omega,B,\delta_1}\exp(\delta_1 z_*^2)\,H_X(\nu-b_1)^2 .
\end{equation*}
Indeed, $|y|^2\leq 2\ess^B z_*^2+C_\Omega$ on the displaced box
in the old frame. Choose $\delta_1<\delta$ with
$\delta_1 A^2<1/2$. Integrating in time up to $\tau+B$ gives
an upper bound
$C d(\tau)^{-\delta_1 A^2}(d_0+d(\tau)^2)=o(1)$ by
\eqref{n:eq:neck-history}, since $d_0\le d(\tau)\le d_f\to0$.
Within any fixed time interval about $\tau$ the bound at each
time is $C\exp(\delta_1 z_*^2)d(\tau)^2$, by the first estimate
in \eqref{n:eq:neck-history} with $B+b_1$ in place of $B$.
Hold $X_*$ fixed during the integration in $\nu$. The phases
as $\nu\to-\infty$ are the original ones, since the scaled
displacement then tends to zero. For each fixed test supported
away from $P=0$, the total variation of its phase integral up to
$\tau+B$ is bounded by a constant times
\begin{equation*}
 \left(\int_{-\infty}^{\tau+B}\av{\cD^{X_*}}\dd s\right)^{1/2}
 \left(\int_{-\infty}^{\tau+B}\int_\Omega P^2 e^{X_*}\dd y\dd\nu\right)^{1/2}
 =o(1),
\end{equation*}
where $\Omega$ contains the support of the test. As in
Lemma~\ref{n:lem:neck-oval-block}, the limiting phase has a jump
across the cylinder. The resulting area lower bound saturates
the entropy bound. Thus the limit is the cylinder of multiplicity
one. Corollary~\ref{n:in:neck-local} applies uniformly on fixed
interior boxes, since any sequence violating its estimates
would have the same smooth limit.

Lemma~\ref{n:lem:neck-local} gives a local $C^1$ bound
$Cd(\tau)\exp(\delta_1z_*^2/2)$ for the translated graph on a
smaller box. Linearize the graph equation along the segment to the
zero graph as in that lemma. The unnormalized estimates give uniform
parabolic H\"older bounds of exponent $\alpha>0$ for its coefficients.

On fixed boxes the speed error $E$ in \eqref{n:eq:neck-cylpde}
below has bounded parabolic $C^\alpha$ norm by the unnormalized
graph estimates. By Corollary~\ref{n:in:neck-local}(ii) and
interpolation,
\begin{align*}
 \|E\|_{C^{\alpha/2}}
 &\le C\|E\|_\infty^{1/2}\|E\|_{C^\alpha}^{1/2}
 \le C\eps(\tau)^{1/2}=o(d_0^N)\qquad(N>0).
\end{align*}
For $0<\gamma\le\alpha/2$ the interior Schauder estimate gives,
on a smaller box in the translated frame,
\begin{align*}
 \|g\|_{C^{2+\gamma,1+\gamma/2}}
 &\le C\big(\|g\|_\infty+\|E\|_{C^{\alpha/2}}\big)
 \le C d(\tau)\exp(\delta_1z_*^2/2).
\end{align*}
Translating back at the given time proves \eqref{n:eq:neck-fbounds}.
Increasing the fixed constant
$B$ allows the stated enlargements of the boxes.
\end{proof}

\subsubsection{The quadratic contribution of the axial linear mode}

There are two sources of axial concavity. One is the quadratic term
already present at the initial cylinder. The other is generated as
the linear mode grows. Their relative sizes vary with the final length,
so we keep both in the following expansion.

\begin{proposition}[Second derivative at a distant cylinder]\label{n:prop:neck-axial}
Under \eqref{n:eq:neck-fseq}, at the final time $\tau_f$ there
are scalars $\alpha_f,b_f$ and a vector $v_f$ such that on every
bounded spatial patch
\begin{equation}\label{n:eq:neck-second}
 g(\theta,z,\tau_f)
 =\alpha_f+b_f z+v_f\cdot\theta
   -\left(\frac{R d_0}{4}+\frac{b_f^2}{2R}\right)(z^2-2)
   +o_{C^2}(d_0+d_f^2),
 \qquad b_f=-\tfrac R2\varsigma d_f+o(d_f).
\end{equation}
In particular
\begin{equation}\label{n:eq:neck-hess}
 \partial_{zz}g(\theta,z,\tau_f)
 =-\frac{R d_0}{2}-\frac{R d_f^2}{4}+o(d_0+d_f^2).
\end{equation}
The same expansion with the same coefficients holds for the
normalized graphs of all levels in any prescribed compact band.
\end{proposition}

\begin{proof}
On the growing region of Lemma~\ref{n:lem:neck-fbounds} we have
\begin{align}
 (\partial_\tau-\cL)g
 &=-\frac{g^2}{2R}-\frac{2g\Delta_\theta g+|\nabla_\theta g|^2}{R^3}
      +O\big((|g|+|\nabla g|+|\nabla^2g|)^3\big)+E.\label{n:eq:neck-cylpde}
\end{align}
Here $|E|\leq C\eps$ and the geometric remainder is smooth in the
height and its first two spatial derivatives, vanishing to third
order. Indeed, for $F=r-R-g$ and $N=\nabla F/|\nabla F|$,
the radial equation at $r=R+g$ is
\begin{equation*}
 g_\tau=-\Delta F+D^2F(N,N)+(r-zg_z)/2+E .
\end{equation*}
Here $\nabla F=(1,-r^{-1}\nabla_\theta g,-g_z)$ in the radial,
orthonormal angular and axial directions. With subscripts on
$g$ denoting covariant derivatives on the unit sphere or axial
derivatives, the nonzero blocks of the Hessian of $F$ are
\begin{align*}
 (D^2F)_{ri}&=r^{-2}g_i,&
 (D^2F)_{ij}&=r^{-1}\delta_{ij}-r^{-2}g_{ij},\\
 (D^2F)_{iz}&=-r^{-1}g_{iz},&
 (D^2F)_{zz}&=-g_{zz}.
\end{align*}
At $r=R+g$,
\begin{align*}
 |\nabla F|^2D^2F(N,N)
 &=-2r^{-3}|\nabla_\theta g|^2+r^{-3}|\nabla_\theta g|^2
   -r^{-4}g_{ij}g_i g_j-2r^{-2}g_{iz}g_i g_z-g_{zz}g_z^2,\\
 r^{-2}\Delta_\theta g
 &=R^{-2}\Delta_\theta g-2R^{-3}g\Delta_\theta g
   +O(g^2|\nabla_\theta^2g|),\\
 -\frac{k-1}{R+g}+\frac{R+g}{2}
 &=g-\frac{g^2}{2R}+O(|g|^3).
\end{align*}
The remaining drift is $-z g_z/2$. The error bound holds
throughout the window, since axial recentering preserves the
normal velocity error and the graph slopes are uniformly small.

Choose $A$ large and then $\delta>0$ so small that
$\delta A^2<1/100$. Set $w(\tau)=A\sqrt{\log(1/d(\tau))}$.
Multiply $g$ by a smooth cutoff in $z/w(\tau)$ equal to one for
$|z|\leq w/2$ and zero for $|z|\geq w$. Denote the resulting
graph by $g_c$ and let $F_c=(\partial_\tau-\cL)g_c$. Then
\begin{align}
 \|F_c(\tau)\|_{L^2(\gamma)}&\leq C d(\tau)^2
                &&(\tau_0\leq\tau\leq\tau_f),\label{n:eq:neck-Fest}\\
 F_c(\tau)/d(\tau)^2&\longrightarrow -R z^2/8
       &&\text{if }d(\tau)/d_0\to\infty .\label{n:eq:neck-Flim}
\end{align}
The second limit holds in $L^2(\gamma)$ and locally uniformly
in space. On fixed space-time boxes it also holds in a parabolic
H\"older norm of smaller exponent with the indicated time-dependent
denominator.

To see this, write the cutoff as $\chi=\chi_0(z/w)$. The
difference $F_c-\chi(\partial_\tau-\cL)g$ is
\begin{equation*}
 (\chi_\tau-\chi_{zz}+\tfrac z2\chi_z)g-2\chi_z g_z.
\end{equation*}
Since $w'=-A^2/(4w)$, the multipliers are uniformly bounded
on their support $w/2\le|z|\le w$. By
\eqref{n:eq:neck-fbounds} the $L^2(\gamma)$ norm of this
expression is at most $C d(\tau)\exp(-cw^2)$, with $c>0$
independent of small $\delta$. Take $A$ so large that
$cA^2>2$, giving $o(d(\tau)^3)$. The quadratic terms
are bounded by $C d(\tau)^2\exp(2\delta z^2)$, square integrable
against the Gaussian. The cubic terms are smaller since
$d(\tau)\exp(\delta w^2)=o(1)$, and the velocity error is smaller
than every fixed power of $d_0$.

By \eqref{n:eq:neck-firstfar} and Lemma~\ref{n:lem:neck-fbounds},
$g/d(\tau)\to-R\varsigma z/2$ locally through two derivatives in
this regime. The same limit holds at bounded time offsets with
the time-dependent denominator, since the scale ratios change by
bounded factors. We restrict these intervals to times at most $\tau_f$.
The H\"older bounds and interpolation in the preceding lemma give
local H\"older convergence of the nonlinear expression and
$E/d(\tau)^2\to0$ in the same norm. The only surviving quadratic term
is $-Rz^2/8$. This proves \eqref{n:eq:neck-Fest}--\eqref{n:eq:neck-Flim}.

At the selected pole $\kappa=o(1)$. Thus \eqref{n:eq:neck-start}
and \eqref{n:eq:neck-fbounds} give
\begin{align*}
 \frac18\int g_c(\tau_0)Q\dd\gamma
 &=-\frac{Rd_0}{32}\int(Q^2+2\varsigma zQ)\dd\gamma+o(d_0)
 =-\frac{Rd_0}{4}+o(d_0),\\
 \|\Pi_-g_c(\tau_0)\|_2+\|\Prj_{\{z\theta_i\}}g_c(\tau_0)\|_2
 &=o(d_0).
\end{align*}
Here $\Pi_-$ projects onto the negative spectrum of $\cL$.
The second projection is onto the span of all $z\theta_i$.
Projecting the equation and setting $b=\tau_f-\tau$ gives
\begin{equation*}
 \frac1{8d_f^2}\int(g_c(\tau_f)-g_c(\tau_0))Q\dd\gamma
 =\int_0^{\tau_f-\tau_0}\ess^{-s}\,
  \frac18\int Q\frac{F_c(\tau_f-s)}{d(\tau_f-s)^2}\dd\gamma\dd s
 \ \longrightarrow\ -\frac R8 .
\end{equation*}
Indeed, $d(\tau_f-b)^2/d_f^2=\ess^{-b}$ and
$\tau_f-\tau_0=2\log(d_f/d_0)\to\infty$. For every fixed $b$
we have $d(\tau_f-b)/d_0\to\infty$, so
\eqref{n:eq:neck-Flim} applies. The bound in
\eqref{n:eq:neck-Fest} gives an integrable majorant $C\ess^{-b}$.
Since $\int Qz^2\dd\gamma=12-2\cdot2=8$, this gives the stated
limit. The identical calculation for $z\theta_i$ gives zero
since the limiting forcing is purely axial.

For the negative part use
\begin{equation*}
 \Pi_-g_c(\tau_f)=\exp((\tau_f-\tau_0)\cL)\Pi_-g_c(\tau_0)
       +\int_{\tau_0}^{\tau_f}\exp((\tau_f-s)\cL)\Pi_-F_c(s)\dd s.
\end{equation*}
Since $\Pi_- z^2=0$ and the semigroup is contractive on the
negative subspace, \eqref{n:eq:neck-Fest}--\eqref{n:eq:neck-Flim}
and dominated convergence give
\begin{align*}
 \|\Pi_-g_c(\tau_f)\|_2
 &\le\|\Pi_-g_c(\tau_0)\|_2
 +d_f^2\int_0^{\tau_f-\tau_0}\ess^{-s}
  \left\|\frac{F_c(\tau_f-s)}{d(\tau_f-s)^2}+\frac{Rz^2}{8}\right\|_2\dd s\\
 &=o(d_0)+o(d_f^2).
\end{align*}
The estimate is uniform under bounded backward shifts of $\tau_f$.

To recover a spatial $C^2$ estimate, we must control the time
regularity of the projected forcing. The H\"older bound on $E$
is local, while the projection integrates up to the moving cutoff.
We therefore integrate the finite-dimensional part first. On
$[\tau_f-3,\tau_f]$ solve
\begin{equation*}
 (\partial_\tau-\cL)w_0=-(\Id-\Pi_-)(F_c+R d(\tau)^2 z^2/8),\qquad w_0(\tau_f-3)=0 .
\end{equation*}
By \eqref{n:eq:neck-Flim} and finite dimensionality, on this
interval and any fixed compact patch,
\begin{align*}
 \|w_0(\tau)\|_{C^2}
 &\le C\int_{\tau_f-3}^\tau \ess^{\tau-s}
       \|F_c(s)+R d(s)^2z^2/8\|_2\dd s=o(d_f^2).
\end{align*}
Since $\Pi_- z^2=0$,
\begin{align*}
 (\partial_\tau-\cL)(\Pi_-g_c-w_0)
 &=\Pi_- F_c+(\Id-\Pi_-)(F_c+R d(\tau)^2z^2/8)\\
 &=F_c+R d(\tau)^2z^2/8 .
\end{align*}
The right side is locally $o(d_f^2)$ in a parabolic H\"older norm. Starting with
$p=2$ as in Lemma~\ref{n:lem:neck-local}, apply interior
$W^{2,1}_p$ estimates and Sobolev embedding on nested smaller
boxes. The local $L^2$ bound for $\Pi_-g_c - w_0$ gives a supremum
bound of $o(d_0+d_f^2)$. Interior Schauder estimates for this
difference and the spatial estimates for $w_0$ then give
\begin{equation*}
 \Pi_-g_c(\tau_f)=o_{C^2}(d_0+d_f^2)
\end{equation*}
on every fixed compact patch. By \eqref{n:eq:neck-firstfar}
and the Gaussian domination in \eqref{n:eq:neck-fbounds}, the
coefficient of $z$ in $g_c$ is $b_f=-R\varsigma d_f/2+o(d_f)$.
Thus $b_f^2/(2R)=R d_f^2/8+o(d_f^2)$. Combining the projections
gives \eqref{n:eq:neck-second}.

For any central value $q$, evaluate the radii at
$(\theta,Z+L_fz,t_0-L_f^2)$. By \eqref{n:eq:neck-profile},
spatial interpolation and the uniform $C^{2+\alpha}$ estimates,
\begin{align*}
 \frac{\|\rho_q-\rho_{G(0)}\|_{C^0}}{L_f}
 &\le C\eps,\qquad
 \frac{\|\rho_q-\rho_{G(0)}\|_{C^{2+\alpha}}}{L_f}\le C,\\
 \frac{\|\rho_q-\rho_{G(0)}\|_{C^2}}{L_f}
 &\le C\left(\frac{\|\rho_q-\rho_{G(0)}\|_{C^0}}{L_f}\right)^{\alpha/(2+\alpha)}
 \le C\eps^{\alpha/(2+\alpha)}=o(d_0^N)\qquad(N>0).
\end{align*}
All norms are taken in $(\theta,z)$ on fixed patches, with
$\eps=L_f^{-1}$.
\end{proof}

\subsubsection{The principal curvatures and global convexity}

\begin{proof}[Proof of Theorem~\ref{n:th:neck-convex}]
We consider the three cases in Theorem~\ref{n:th:neck-time}.
In the central cylinder the local expansion
\eqref{n:eq:neck-neutral} holds in $C^2$ by the Schauder
argument of Lemma~\ref{n:lem:neck-fbounds}, now with size
$1/\log T$ and no translation. Indeed, \eqref{n:eq:neck-neutral}
holds uniformly on bounded intervals of similarity time far in
the past. The graph operator has uniform H\"older coefficients,
and interpolation bounds the forcing by $O(T^{-1/4})$.
Interpolation again transfers the estimate to the entire central
band. Thus in these normalized coordinates
\begin{equation*}
 -\partial_{zz} g\sim R/(2\log T).
\end{equation*}
In the distant cylinder take $L_f=\sqrt S$, $S=T+t_0(Z)$.
We have $S/\ell^2\to\infty$ and $S/Z^2\to0$.
Proposition~\ref{n:prop:neck-axial} gives
\begin{equation}\label{n:eq:neck-curvs}
 -\partial_{zz}g\sim\frac R2\left(d_0+\frac{\ell^2}{2S}\right)
              \sim \frac{R T}{2 S\log T}.
\end{equation}
In detail, since $\ell^2=Z^2d_0^2$ and
$T-S=-t_0(Z)\sim Z^2d_0/2$,
\begin{equation*}
 d_0+\frac{\ell^2}{2S}
 =\frac{d_0}{S}\big(S+(T-S)(1+o(1))\big)
 =\frac{T}{S\log T}(1+o(1)).
\end{equation*}
The relative error is uniform even when $S/T\to0$, since
$0<T-S<T$ and $\log Z^2\sim\log T$. We may also use the last
expression in \eqref{n:eq:neck-curvs} with $S=T$ in the central
case.

We verify that angular dependence leaves the leading axial
curvature unchanged. Write $r=R+g$ in normalized coordinates
and put $W_g=\sqrt{1+g_z^2+r^{-2}|\nabla_\theta g|^2}$.
Translate the spatial origin to the axial pole. Differentiating
$u(\sqrt S(r\theta,z),-T)=\alpha$ gives
\begin{align*}
 \frac{\nabla_x u}{|\nabla_x u|}
 &=\frac{(\theta-r^{-1}\nabla_\theta g,-g_z)}{W_g},\\
 \mathrm{II}_{ij}
 &=-\frac{\nabla_x u}{|\nabla_x u|}\cdot\partial_{ij}(r\theta,z)
   =\frac{\sqrt S}{|\nabla_x u|}D_x^2u\big(\partial_i(r\theta,z),\partial_j(r\theta,z)\big),\\
 \mathrm{I}_{ij}&=\partial_i(r\theta,z)\cdot\partial_j(r\theta,z).
\end{align*}
Here the two forms are in normalized coordinates. In an
orthonormal frame on the unit sphere, the angular and axial
blocks are
\begin{align*}
 \mathrm{II}_{zz}&=-g_{zz}/W_g,&
 \mathrm{II}_{zi}&=(-g_{zi}+g_z g_i/r)/W_g,&
 \mathrm{II}_{ij}&=(r\delta_{ij}-g_{ij}+2g_i g_j/r)/W_g,\\
 \mathrm{I}_{zz}&=1+g_z^2,&
 \mathrm{I}_{zi}&=g_z g_i,&
 \mathrm{I}_{ij}&=r^2\delta_{ij}+g_i g_j .
\end{align*}
The angular block of $\mathrm{II}$ tends to $R\Id$. The mixed
entries are $O(1/\log T)$ in the central cylinder and $o(d_f)$
in the distant cylinder by \eqref{n:eq:neck-firstfar} and local
two-derivative convergence. In either case their squares are
$o(-g_{zz})$. Let $\lambda'$ be the smallest generalized
eigenvalue in these normalized units. Then $\lambda'\to0$
by convergence of the two forms, and the angular block $D$
of $\mathrm{II}-\lambda'\mathrm{I}$ tends to $R\Id$. The
mixed column $m$ of the same matrix satisfies $|m|^2=o(-g_{zz})$
by the displayed formulas. Elimination of the angular components
in the eigenvalue equation gives
\begin{equation*}
 0=\frac{-g_{zz}}{W_g}-\lambda'(1+g_z^2)-m^\top D^{-1}m .
\end{equation*}
Consequently,
\begin{align*}
 0\le m^\top D^{-1}m &\le\|D^{-1}\||m|^2=o(-g_{zz}),\\
 \lambda_{\min}
 &=\frac{\lambda'}{\sqrt S}
 =\frac{-g_{zz}/W_g-m^\top D^{-1}m}{(1+g_z^2)\sqrt S}
 \sim\frac{-g_{zz}}{\sqrt S}\sim\frac{RT}{2S^{3/2}\log T}.
\end{align*}
Since $\mathcal R\sim2\sqrt S/R$,
\begin{equation*}
 \lambda_{\min}\mathcal R^3\frac{\log T}{T}
 \sim\frac{RT}{2S^{3/2}\log T}\frac{8S^{3/2}}{R^3}
      \frac{\log T}{T}=\frac{4}{R^2}.
\end{equation*}
On the unit-speed bowl, the meridional and angular curvatures
in the coordinates of \eqref{n:eq:neck-bowl} are
\begin{equation*}
 \frac{f''}{(1+f'^2)^{3/2}},\qquad \frac{f'}{r\sqrt{1+f'^2}}.
\end{equation*}
Both are positive at every finite radius. Indeed,
\eqref{n:eq:neck-fb} gives the lower bound for $f'/r$, and the
equation at a first contact excludes $f'/r=1/(k-1)$ at any finite
positive radius. By \eqref{n:eq:neck-fb}, including the limit at $r=0$,
\begin{align*}
 0<\frac{f''}{1+f'^2}&=1-(k-1)\frac{f'}r\le\frac{f'}r,\\
 \lambda_{\min}\mathcal R^3\frac{\log T}{T}
 &=(\ell\lambda_{\min})\left(\frac{\mathcal R}{\ell}\right)^3
   \frac{\ell^2\log T}{T}
 \longrightarrow\frac{f''(r_*)}{(1+f'(r_*)^2)^{3/2}}
   (1+f'(r_*)^2)^{3/2}\cdot2=2f''(r_*).
\end{align*}
Every sequence of marks has a subsequence of one of the three
types. The strictly positive finite limits therefore imply the
two uniform inequalities \eqref{n:eq:neck-pinch}.

It remains to prove connectedness. At each fixed spatial point,
$u$ increases strictly from $-1$ to $+1$ as $t$ runs from
$-\infty$ to $+\infty$. Since $u_t>0$, every level $\alpha$ in
the band has a smooth arrival time $A_0(x;\alpha)$.
In particular, $A_0(x;G(0))=A_0(x)$. These functions tend uniformly
to $-\infty$ at spatial infinity by compactness in
Theorem~\ref{n:th:neck-oval}. They have no critical points outside
a common large ball, since implicit differentiation gives
$\nabla A_0=-\nabla u/u_t$ at arrival and all these levels are
regular at early times. On the ball all arrival times exceed
$-T$ for large $T$ by local convergence to the low well.
Consequently
\begin{equation*}
 \Omega_\alpha=\{u(\cdot,-T)<\alpha\}=\{A_0(\cdot;\alpha)>-T\}
\end{equation*}
is bounded and connected. Indeed, the ball lies in one component.
On the closure of any other component $A_0(\cdot;\alpha)$ would
attain a maximum. Its boundary values are $-T$, so this maximum
would be interior and outside the ball, a contradiction.

On each connected component of the level, positive definiteness
makes the Gauss map a local diffeomorphism. By compactness it is
a covering of $\Sph^{n-1}$, and for $n\geq3$ the target is simply
connected. Thus the Gauss map is a diffeomorphism.

For a unit vector $b$ the restriction of $x\mapsto b\cdot x$
to the level has critical points precisely where
$\nabla u/|\nabla u|=\pm b$. Along any curve $x(\lambda)$ in that level
through such a point, with $x'(0)\ne0$,
\begin{align*}
 0&=\left.\frac{d^2}{d\lambda^2}u(x(\lambda),-T)\right|_{\lambda=0}
    =D^2u(x'(0),x'(0))+\nabla u\cdot x''(0),\\
 b\cdot x''(0)&=\mp\frac{D^2u(x'(0),x'(0))}{|\nabla u|},
 \qquad \frac{D^2u(x'(0),x'(0))}{|\nabla u|}
       \ge\lambda_{\min}|x'(0)|^2>0.
\end{align*}
Hence on each component the maximum is unique and has outward
normal $b$. The minimum has outward normal $-b$.
Every boundary point of the convex hull lies on a supporting
face. Each point of this face is a convex combination of points
of the component, all of which must maximize the same linear
height. Hence each face is a singleton. Conversely each point of
the component maximizes the height in its own normal direction
and is therefore on the hull boundary. The component is exactly
the boundary of its strictly convex hull, with the chosen normal
pointing outwards.

Since this normal points towards larger values of $u$, the
region immediately inside the boundary of the convex body lies
in $\Omega_\alpha$. Connectedness and disjointness from the
boundary keep all of $\Omega_\alpha$ inside the body. Regularity
places every component of the level in $\overline{\Omega_\alpha}$.
Thus the convex hull of each component contains all the others.
The hulls and hence their boundaries coincide. This proves
connectedness and strict convexity.
\end{proof}

\section{Comparison and uniqueness of compact solutions}\label{d:sec:relative}

On the quadratic branch the leading height $-RQ/(4{\mathfrak t})$ is
independent of the solution. We compare two heights at order
${\mathfrak t}^{-2}$ by estimating the difference of the arrival times
from the central region to the tips.

\subsection{The relative parameter and the comparison hypotheses}
We again write $j=n-2$ for the dimension of the sphere. Consider
two smooth solutions $u,v$ of \eqref{eq:mainAC} with finite entropy,
the same potential and exterior phase $+1$. We retain the centered
profile, the normal and curvature conventions and the second moment
$\nu_2$ of Section~\ref{n:sec:neck-setup}. At time $t=-T$, write
$Z$ for the physical axial coordinate and $z=Z/\sqrt T$ for the
rescaled one. Here ${\mathfrak t}=\log T$ increases into the past and $\tau=-{\mathfrak t}$.

\subsubsection*{Geometric hypotheses}
We state the hypotheses for $u$ and impose the same conditions on $v$.
\begin{enumerate}[label=\textup{(G\arabic*)},leftmargin=3.6em]
\item\label{d:G1}
We have $u_t>0$, every closed sublevel $\{u(\cdot,t)\le\alpha\}$
with $\alpha<1$ is compact, and $u$ tends locally to $-1$ in
the remote past. The arrival time $A_0$ of the centered level,
defined by $u(x,A_0(x))=G(0)$ as in Theorem~\ref{n:th:neck-time},
exists at least outside a fixed ball.
Uniformly as $|x|\to\infty$,
\begin{equation}\label{d:eq:ag}
  -A_0(x)=(1+o(1))\left(\frac{|x'|^2}{R^2}+
         \frac{Z^2}{2\log(2+|x|^2)}\right).
\end{equation}
We align the two limiting axial directions. The spatial and temporal
origins can be chosen independently for the two solutions and are
then held fixed.
\item\label{d:G2}
For some fixed $0<c<\sqrt 2$ and all sufficiently large $T$,
the $G(0)$-level in $|z|\le c\sqrt {\mathfrak t}$ is the radial graph
\begin{equation*}
 u\big(\sqrt T\,(R+g_0(\theta,z,\tau))\theta,\sqrt T\,z,-T\big)=G(0),
 \qquad\theta\in\Sph^j(1).
\end{equation*}
The scaled radii have positive upper and lower bounds. We assume
\begin{equation}\label{d:eq:start}
 g_0=-\frac{R}{4{\mathfrak t}}Q+o({\mathfrak t}^{-1})\quad\text{locally},\qquad
 |\partial_z g_0|\le C(1+|z|)/{\mathfrak t}\quad (|z|\le c\sqrt {\mathfrak t}).
\end{equation}
On the growing region,
\begin{equation*}
 |g_0(\theta,z,\tau)|\le |g_0(\theta,0,\tau)|
 +\int_0^{|z|}\frac{C(1+s)}{\mathfrak t}\dd s\le C'\frac{1+z^2}{\mathfrak t}.
\end{equation*}
The curvature lengths there are comparable to $\sqrt T$.
\item\label{d:G3}
For large $|x|$ use the length from \eqref{n:eq:neck-Lcompare},
\begin{equation}\label{d:eq:scale}
     L(x)=|x'|+\frac{|Z|}{\log(2+|x|^2)} .
\end{equation}
Consider any sequence of points on the $G(0)$-level with
$A_0(x)\to-\infty$. Use units of length $L$ and time $L^2$ in
small two-sided graph boxes about the marked points, with a fixed
interior margin. Along a subsequence we obtain a smooth limit
with multiplicity one and strictly negative scalar mean curvature.
The estimates of Theorem~\ref{s:th:single} and
Section~\ref{s:sec:bounded} apply uniformly at thickness
$\eps=1/L$, including the estimates for the profile of an
isolated graph and its first microscopic derivatives in a fixed
small tube.
There are two types of pointed limit.
\begin{itemize}[leftmargin=1.4em]
\item If the transverse term $|x'|$ in $L$ divided by the axial
term tends to infinity, the limit is a round cylinder parallel to
the axis, observed at a regular point. With $e_n$ the axial
direction, the limiting arrival time is
\begin{equation*}
   A_{\rm cyl}(y',y_n)=a-\frac{|y'-b|^2}{R^2}
\end{equation*}
for constants $a\in\R$, $b\in\R^k$. In particular its gradient
is transverse and $D^2A_{\rm cyl}\,e_n=0$.
\item If that ratio stays bounded, the axial term
$|Z|/\log(2+|x|^2)$ is comparable to $L$ and asymptotic to
$\ell=|Z|/\log Z^2$. Use $\ell$ as the unit of length when
specifying the speed in this case. For
$\varsigma=\operatorname{sign} Z$ the limit is a bowl moving
with speed one in direction $-\varsigma e_n$. Up to a
spatial translation and an additive constant its arrival time is
\begin{equation}\label{d:eq:bowl}
   -\varsigma y_n-f(|y'|),\qquad f'(0)=0,\qquad
   f''=(1+f'^2)(1-j f'/r).
\end{equation}
Here $r=|y'|$ and the marked transverse coordinate is bounded
in these units. In this case \eqref{d:eq:ag} gives
$T/|Z|\sim\ell/2$.
\end{itemize}
\end{enumerate}
In \ref{d:G3} we interpret the ratio as infinite if the denominator
vanishes. When necessary we first pass to a subsequence along
which the ratio has a limit. We compare local scales only within
sufficiently small fixed multiples of $L$.

The same limits hold at all levels in a fixed central band.
Indeed, for $|u(x,t)|\le\beta<1$ and $t\to-\infty$, \ref{d:G1}
and \eqref{d:eq:ag} give $|x|\to\infty$ and $A_0(x)\to-\infty$.
Use physical graph coordinates $(y,h_\alpha(y,t))$ for the
$\alpha$-level, with the last direction pointing outwards, and
choose $y$ so that $x=(y,h_{G(0)}(y,A_0(x)))$. By \ref{d:G3}
and \eqref{s:eq:tail}, uniformly for $|\alpha|\le\beta$,
\begin{align*}
 |h_\alpha(y,A_0(x))-h_{G(0)}(y,A_0(x))|&\le C_\beta,\\
 -\partial_t h_\alpha
   &=\frac{u_t}{|\nabla u|}\sqrt{1+|D_y h_\alpha|^2}
     =-V\sqrt{1+|D_y h_\alpha|^2}\ge c/L
     \quad (|t-A_0(x)|\le c' L^2).
\end{align*}
Taking $\alpha=u(x,t)$, integration and strict monotonicity give
\begin{equation*}
 |t-A_0(x)|\le C_\beta L/c=o(L^2),\qquad
 \dist(x,\{u(\cdot,t)=G(0)\})\le C'_\beta=o(L).
\end{equation*}

Using the cylindrical probability measure $\gamma$ of
Section~\ref{n:sec:neck-setup}, define the quadratic coefficient
of the actual centered level on the common region by
\begin{equation*}
 a_u(\tau)=\frac18\int_{|z|\le c\sqrt{{\mathfrak t}}}
          g_0(\theta,z,\tau)Q(z)\dd\gamma .
\end{equation*}
Recall that $Q=z^2-2$ has squared norm eight. Changing $c$ within
the admissible range affects $a_u$ by an exponentially small
quantity in ${\mathfrak t}$.

\subsubsection*{Verification on the quadratic branch}
For the quadratic branch of Theorem~\ref{n:th:neck-main},
Theorems~\ref{n:th:neck-oval} and~\ref{n:th:neck-time} give
\ref{d:G1}. Indeed, at any fixed time every closed band separated
from the wells is absent outside some ball, where the exterior
phase is high. Thus every closed sublevel below $1$ is compact.
Expansion \eqref{n:eq:neck-neutral} and
Corollary~\ref{n:cor:neck-comparison} give \ref{d:G2}. The same
corollary and Proposition~\ref{n:prop:neck-bowl} give the alternatives
in \ref{d:G3}, with the local estimates of Theorem~\ref{s:th:single}.

We shall change the origins several times. To justify this step,
we first prove radial transversality under \ref{d:G1}--\ref{d:G3}.
Given any sequence of crossings in \ref{d:G2}, pass to a subsequence
with $z/\sqrt {\mathfrak t}\to\zeta$. The radius bounds give $L\asymp\sqrt T$.
In the coordinates $(\sqrt T\,y',Z+\sqrt T\,y_n)$ on a small
neighborhood of the crossing, \eqref{d:eq:ag} gives
\begin{equation*}
 T^{-1}A_0(\sqrt T\,y',Z+\sqrt T\,y_n)
 \longrightarrow -|y'|^2/R^2-\zeta^2/2 .
\end{equation*}
Indeed, $c_1 T\le |x|^2\le C_1 T\log T$ there, so
$\log(2+|x|^2)/\log T\to1$ uniformly. The convergence is in
$C^1$ on smaller neighborhoods, since the graphs converge in
$C^{2,1}$ by \ref{d:G3} and their speeds stay away from zero in
these units, allowing inversion for time. At the crossing $x=(r\theta,Z)$,
\begin{align*}
 \frac{\partial_r A_0(x)}{\sqrt T}
   &=-\frac{u_r(x,-T)}{\sqrt T\,u_t(x,-T)}
    =-\frac{2r}{R^2\sqrt T}+o(1)\le -c_1<0,\\
 \partial_z g_0(\theta,z,\tau)
   &=-\frac{\partial_Z A_0}{\partial_r A_0}(x)
    =-\frac{u_Z}{u_r}(x,-T).
\end{align*}

A bounded transverse translation therefore preserves the graph
property and changes the normalized radius and angle by
$O(T^{-1/2})$. Indeed, the base point changes by $O(T^{-1/2})$
in the normalized chart, and the local graph slopes are uniformly
bounded. For a fixed transverse translation $b$,
\begin{align*}
 \left|\frac{x'-b}{|x'-b|}-\frac{x'}{|x'|}\right|
   &\le \frac{2|b|}{|x'|}=O_b(T^{-1/2}),\\
 \frac{x'-b}{|x'-b|}\cdot\nabla_{x'} A_0
   &=\partial_r A_0+O_b(T^{-1/2})|\nabla A_0|
    =\partial_r A_0+O_b(1)\le-c\sqrt T.
\end{align*}
Each ray therefore crosses exactly once, by separation of the
phases and the common crossing sign. The numerator $\partial_Z A_0$
in the slope formula is unchanged at a fixed point, and the two
radial derivatives are comparable. A fixed axial translation
shifts the normalized argument by $O(T^{-1/2})$, and a fixed
time translation changes the scale by
a factor $1+O(T^{-1})$. Thus \ref{d:G1}--\ref{d:G3} persist
after any fixed change of origins, reducing $c$ in \ref{d:G2}
if necessary.

\begin{theorem}[The relative parameter]\label{d:th:relative}
Let $u,v$ satisfy \ref{d:G1}--\ref{d:G3} for the same potential and
the same exterior phase. Then the limit
\begin{equation*}
        \mathfrak q(v,u)=
        \lim_{\tau\to-\infty}|\tau|^2(a_v(\tau)-a_u(\tau))
\end{equation*}
exists and is finite. It is invariant under separate time translations
and spatial isometries of the two solutions, with their axes realigned.
It vanishes if and only if the solutions agree after spatial and
temporal translations in the aligned frames. Each solution is
invariant under $\mathbf{O}(j+1)$ in the transverse variables and reflection
across a fixed plane perpendicular to the axis, in a single spatial
frame for all times.
\end{theorem}

The speed correction in Proposition~\ref{d:prop:smooth} gives
an error $o(1)$ in physical arrival time. Proposition~\ref{d:prop:ext}
bounds the difference of the corrected times by its central values.
We use this bound in the projection of the difference and then
compare time translates of $u$ and $v$.

\subsection{A smooth approximation with a curvature correction}\label{d:sec:smooth}
At the centered level, \eqref{s:eq:speed} gives
$V-H=O_\eta(\eps^{2-\eta})$ for each small $\eta>0$.
At physical length $\eps^{-1}$, a unit of rescaled time lasts
$\eps^{-2}$ units of physical time. To compare arrivals to within
$o(1)$ in physical time, we must identify the term of order
$\eps^2$ in the speed. Near a smooth limit of multiplicity one we
obtain this term by projecting onto the derivative of the
heteroclinic.

We fix the signs as follows. On a local patch we take the normal
towards increasing values of the field as the exterior normal.
If the reference surface moves by mean curvature with zero
tangential velocity, the first variation of $V-H$ under a
normal displacement $a$ is $(\partial_t-\Delta_M-|A_M|^2)a$.
We verify this formula below.

\begin{prop}\label{d:prop:smooth}
Assume the hypotheses of Theorem~\ref{s:th:single} and fix a
compact graph box of the smooth limit. Let $\eps$ denote the
thickness in this box. On an interior box there are smooth
hypersurfaces $M^\sharp_t$ whose local graphs have bounds of
every fixed order independent of $\eps$. For each sufficiently
small fixed $\eta>0$ we can choose them so that
\begin{align}
 \|\text{height of }M^\sharp_t-\text{height of }\{u=G(0)\}\|_\infty
    &\le C_\eta\eps^{3-\eta},\label{d:eq:prox}\\
 V^\sharp-H^\sharp
    &=-\eps^2\nu_2\tr((A^\sharp)^3)+O_{C^m,\eta}(\eps^{4-\eta})
           \qquad(m\ \text{fixed}).\label{d:eq:law}
\end{align}
Here $A^\sharp$ is the tangential derivative of the exterior
normal. All $C^m$ bounds refer to the coordinates of the fixed
graph box. Below we show that when we combine these local
approximations, we can make the additional loss in the exponent
arbitrarily small.
\end{prop}

\begin{proof}
Work on successively smaller fixed boxes and take
$0<\eta_0<\min(\eta/10,1/20)$. We first construct a smooth reference
flow, then correct its normal displacement by projection.

\subsubsection*{Comparison with a smooth local mean curvature flow}
Rotate so that the $G(0)$-level is a graph $h(y,t)$ with upward
exterior normal on a fixed cylinder. By Theorem~\ref{s:th:single}, its
$C^{2+\alpha,1+\alpha/2}$ norm is bounded for every $\alpha<1$.
The error in the graphical mean curvature equation satisfies
\begin{equation*}
 E=h_t-\left(\Id-\frac{Dh\otimes Dh}{1+|Dh|^2}\right):D^2h,
 \qquad \|E\|_\infty\le C\eps^{2-\eta_0}.
\end{equation*}
Here $D$ denotes spatial differentiation in the base variables.
On a smaller cylinder we shall construct a smooth mean curvature
graph $m$ with
\begin{equation}\label{d:eq:closeMCF}
 \|m-h\|_\infty+\|D(m-h)\|_\infty\le C\eps^{2-\eta_0}.
\end{equation}
On a cylinder with a ball as spatial base, choose a cutoff $\chi$
supported away from the parabolic boundary and equal to one on
the smaller box. Let $\mathscr G(h)$ denote the left-hand side
of the graphical mean curvature equation, so $\mathscr G(h)=E$.
We solve $\mathscr G(m)=(1-\chi)E$ with boundary data $h$.
For solvability, first note that interpolation gives
$\chi E\to0$ in parabolic $C^{\alpha'}$ for $0<\alpha'<\alpha$.
The linearization at $h$ is
\begin{align*}
 \mathscr L_h v
 &=v_t-\left(\Id-\frac{Dh\otimes Dh}{1+|Dh|^2}\right):D^2v\\
 &\quad+\frac{2D^2h(Dh,Dv)}{1+|Dh|^2}
   -\frac{2(Dh\cdot Dv)D^2h(Dh,Dh)}{(1+|Dh|^2)^2}.
\end{align*}
It is uniformly parabolic with uniformly H\"older continuous
coefficients. Writing $v=m-h$ locally, the equation becomes
\begin{equation*}
 \mathscr L_h v=-\chi E-\big(\mathscr G(h+v)-\mathscr G(h)
                                      -\mathscr L_h v\big)
\end{equation*}
with zero data on the parabolic boundary. The right side satisfies
the compatibility condition at the initial edge. Indeed, $\chi$
vanishes there and the remainder contains only spatial derivatives
of $v$, which vanish on the initial slice. The Dirichlet Schauder
theory gives a uniform inverse bound from $C^{\alpha',\alpha'/2}$
to $C^{2+\alpha',1+\alpha'/2}$ with these zero data.
On a ball of radius $r$ in the latter space, smooth dependence
of the coefficients on the gradient gives a Lipschitz constant
$Cr$ for the remainder. Choose $r$ small enough that the product
of this constant and the inverse bound is at most $1/2$. For
$\eps$ small the inverse applied to $\chi E$ has norm below $r/2$.
The resulting map is a contraction of the ball into itself.

For the exact difference equation, comparison and the interior
$W^{2,1}_p$ estimate with $p>k+2$ give, on nested cylinders,
\begin{align*}
 \int_0^1\mathscr L_{h+s v}v\dd s
 &=\mathscr G(m)-\mathscr G(h)=-\chi E,\\
 |v(y,t)|&\le(t-t_0)\|\chi E\|_\infty,\\
 \|Dv\|_{\infty,\mathrm{int}}
 &\le C\|v\|_{W^{2,1}_p(\mathrm{int})}
 \le C'(\|v\|_\infty+\|\chi E\|_\infty)
 \le C''\eps^{2-\eta_0}.
\end{align*}
Here $t_0$ is the initial time.
Where $\chi=1$, interior regularity for the
graphical mean curvature equation gives uniform bounds on $m$
of every fixed order.

\subsubsection*{Fermi coordinates and the actual normal displacement}
Use the normal parametrization $X_t=HN$ of the reference graph,
obtained by canceling the tangential velocity on a smaller box.
The smooth bounds on the graph control the change of coordinates
and its inverse to every fixed order. We retain $u$ for the
solution in the coordinates
\begin{equation*}
 x=X(y,t)+dN(y,t),\qquad d=\eps\xi,\quad |d|<d_0,\qquad
 A_M=D_MN,\quad H=-\tr A_M.
\end{equation*}
Write $g$ and $g_d$ for the metrics at distances $0$ and $d$.
In the following formulas $u_t$ is taken at fixed $(y,\xi)$.
Differentiating the coordinate map gives
\begin{align*}
 D_y x&=(\Id+d A_M)D_yX,\qquad \partial_\xi x=\eps N,\\
 \sqrt{\det g_d}&=\sqrt{\det g}\det(\Id+dA_M),\\
 \partial_d\log\sqrt{\det g_d}
   &=\tr\big(A_M(\Id+dA_M)^{-1}\big),\\
 \Delta_x u
   &=\Delta_{g_d}u+\eps^{-2}u_{\xi\xi}
    +\eps^{-1}\tr\big(A_M(\Id+dA_M)^{-1}\big)u_\xi,\\
 \left.\partial_t u\right|_x
   &=u_t-(HN+dN_t)\cdot\nabla_xu
    =u_t-\eps^{-1}H u_\xi+B_d\cdot D_yu,\qquad
     D_yx\,B_d=-d N_t .
\end{align*}
In particular $B_d=O_{C^m}(|d|)$ at fixed $d$. Since
\begin{align*}
 \frac{-H-\tr(A_M(\Id+dA_M)^{-1})}{\eps}
 &=\xi\tr\big(A_M^2(\Id+dA_M)^{-1}\big)\\
 &=\xi\tr A_M^2-\eps\xi^2\tr A_M^3+O(\eps^2|\xi|^3),
\end{align*}
the Allen--Cahn equation takes the form
\begin{align}
 0={}&u_t-\Delta_{g_d}u+B_d\cdot D_y u+
      \eps^{-2}(-u_{\xi\xi}+W'(u))\notag\\
   &+\big(\xi\tr A_M^2-\eps\xi^2\tr A_M^3+O(\eps^2|\xi|^3)\big)u_\xi .
     \label{d:eq:fermi}
\end{align}

Let $a(y,t)$ denote the actual normal displacement of the centered
level above $X$. The implicit change of graph coordinates and
\eqref{d:eq:closeMCF} give
$\|a\|_\infty+\|D_y a\|_\infty\le C\eps^{2-\eta_0}$. For the
signed distance $\tilde d$ to the actual level, evaluated at
$X(y,t)+dN(y,t)$, we have
\begin{align}
 \tilde d&=d-a+O(\eps^{4-2\eta_0}|d-a|),&
 \partial_d\tilde d&=1+O(\eps^{4-2\eta_0}),&
 |D_y\tilde d|&\le C\eps^{2-\eta_0}.
 \label{d:eq:foot}
\end{align}
To see this, follow the foot on the true graph as $d$ varies
along a reference normal starting at $d=a(y,t)$. Let $y(d)$
denote the base coordinate of the foot. In a smaller fixed tube
the derivative of nearest-point projection is uniformly bounded
by the curvature bound and annihilates the true normal at the
foot. By the change of graph coordinates, the true normal there
differs from $N(y(d),t)$ by $O(\|a\|_{C^1})$, and the reference
normal is Lipschitz. Thus
\begin{equation*}
 |y'(d)|\le C\big(\eps^{2-\eta_0}+|y(d)-y|\big),\qquad
 y(a)=y .
\end{equation*}
By Gronwall's inequality and the unit lengths of the two normals,
\begin{align*}
 |y(d)-y|&\le C|d-a|\eps^{2-\eta_0},\\
 |\nabla_x\tilde d-N(y,t)|&\le C(\eps^{2-\eta_0}+|y(d)-y|)
       \le C'\eps^{2-\eta_0},\\
 1-\partial_d\tilde d&=\tfrac12|\nabla_x\tilde d-N|^2
       \le C\eps^{4-2\eta_0},\\
 |\tilde d-(d-a)|&\le |d-a|\sup|1-\partial_d\tilde d|,\qquad
 D_y\tilde d=(\nabla_x\tilde d-N)\cdot D_yx .
\end{align*}
Combining \eqref{s:eq:tail} with \eqref{d:eq:foot}, we obtain
\begin{align*}
 \left|\frac{\tilde d}{\eps}-\left(\xi-\frac a\eps\right)\right|
    &\le C\eps^{3-2\eta_0}|d-a|,\\
 u_\xi&=\eps N\cdot\nabla_x u
   =G'(\tilde d/\eps)\partial_d\tilde d+O(\eps^2),\\
 D_yu&=\eps^{-1}G'(\tilde d/\eps)D_y\tilde d+O(\eps).
\end{align*}
In particular,
\begin{equation}\label{d:eq:up}
 |u-G(\xi-a/\eps)|+|u_\xi-G'(\xi-a/\eps)|\le C\eps^2,
       \qquad |D_y u|\le C\eps^{1-\eta_0}.
\end{equation}

\subsubsection*{Projection}
Use a smooth cutoff $\zeta(\eps\xi)$ supported on $|d|<d_0$,
equal to one for $|d|\le d_0/2$. In this proof brackets denote
integration in $\xi$ against this cutoff. Write $G_q(\xi)=G(\xi-q)$
and choose $q=q(y,t)$ by
\begin{align*}
 0&=[(u-G_q)G_q']\\
  &=\int_\R\zeta(\eps s)
 \big(u(X(y,t)+\eps s N(y,t),t)-G(s-q)\big)G'(s-q)\dd s .
\end{align*}
For $|q-a/\eps|$ sufficiently small, \eqref{d:eq:up} yields
\begin{align*}
 \left|[(u-G_q)G_q']\big|_{q=a/\eps}\right|
    &\le C\eps^2\|G'\|_{L^1(\R)},\\
 \mathcal B=\partial_q[(u-G_q)G_q']
    &=[(G_q')^2-(u-G_q)G_q'']
     =\sigma+O(\eps^2+|q-a/\eps|)\ge\sigma/2.
\end{align*}
The implicit function theorem gives a smooth root. For each time
or base derivative $\partial_i$,
\begin{align*}
 0&=\partial_i[(u-G_q)G_q']=[G_q'\partial_i u]+\mathcal B\,\partial_iq,\\
 D_y\mathcal B
    &=-[G_q''D_yu]+\big[(u-G_q)G_q'''-3G_q'G_q''\big]D_yq .
\end{align*}
Consequently,
\begin{align}
 q&=a/\eps+O(\eps^2),\qquad
 |u-G_q|+|u_\xi-G_q'|\le C\eps^2,\qquad
 \mathcal B=\sigma+O(\eps^2),\notag\\
 [G_q'\partial_i u]&=-\mathcal B\,\partial_iq,\qquad
 |D_yq|+|D_y\mathcal B|\le C\eps^{1-\eta_0}.
 \label{d:eq:orth}
\end{align}

Multiply \eqref{d:eq:fermi} by $G_q'$ and integrate in $\xi$.
Using $-G_q'''+W''(G_q)G_q'=0$ and exponential decay on the
support of the cutoff derivatives, we find
\begin{align*}
 \eps^{-2}[G_q'(-u_{\xi\xi}+W'(u))]
 &=\eps^{-2}[(u-G_q)(-G_q'''+W''(G_q)G_q')]\\
 &\quad+O\!\left(\eps^{-2}[|G_q'|(u-G_q)^2]+\ess^{-c/\eps}\right)
 =O(\eps^2),\\
 [\xi G_q' u_\xi]
 &=\int_{\R}(s+q)G'(s)^2\dd s+O(\eps^2)=\sigma q+O(\eps^2),\\
 [\xi^2G_q' u_\xi]
 &=\int_{\R}(s+q)^2G'(s)^2\dd s+O(\eps^2)
 =\sigma(\nu_2+q^2)+O(\eps^2).
\end{align*}
For the tangential terms, write $D$ for the spatial derivative
on the base. All metric contractions are at the current time.
With $C_d=g_d^{-1}-g^{-1}$ acting on covectors, we have
\begin{align*}
 [G_q'\Delta_g u]
   &=\diver_g[G_q' g^{-1}Du]+[G_q''Du]\cdot_g Dq\\
   &=-\mathcal B\Delta_g q-D\mathcal B\cdot_g Dq
                         +[G_q''Du]\cdot_g Dq,\\
 \Delta_{g_d}u-\Delta_g u
   &=\diver_g(C_d Du)+E_d\cdot Du,\qquad
 E_d=g_d^{-1}D\log\frac{\sqrt{\det g_d}}{\sqrt{\det g}},\\
 [G_q'\diver_g(C_d Du)]
   &=\diver_g[G_q' C_d Du]+[G_q''C_d Du]\cdot Dq .
\end{align*}
Since $|B_d|+|C_d|+|E_d|\le C\eps|\xi|$, \eqref{d:eq:up}
and \eqref{d:eq:orth} give
\begin{align*}
 |[G_q' C_d Du]|+|[G_q''C_d Du]|+|[G_q'(B_d-E_d)\cdot Du]|
 &\le C\eps^{2-\eta_0}[|\xi|(|G_q'|+|G_q''|)]\le C'\eps^{2-\eta_0},\\
 \big(|D\mathcal B|+|[G_q''Du]|\big)|Dq|&\le C\eps^{2-2\eta_0}.
\end{align*}
Substitution into \eqref{d:eq:fermi} yields
\begin{align*}
 0={}&-\mathcal B(q_t-\Delta_gq)-\diver_g[G_q' C_d Du]
     +\sigma q\tr A_M^2-\eps\sigma\nu_2\tr A_M^3
     +O(\eps^{2-2\eta_0}+\eps q^2),\\
 -\frac{\diver_g[G_q' C_d Du]}{\mathcal B}
 ={}&-\diver_g\!\left(\frac{[G_q' C_d Du]}{\mathcal B}\right)
       -\frac{[G_q' C_d Du]\cdot D\mathcal B}{\mathcal B^2}.
\end{align*}
As $\eps q^2=O(\eps^{3-2\eta_0})$ and $\sigma/\mathcal B=1+O(\eps^2)$,
we conclude, with $F_1=-[G_q' C_d Du]/\mathcal B$, that
\begin{equation}\label{d:eq:qeq}
 q_t-\Delta_g q-q\tr A_M^2=-\eps\nu_2\tr A_M^3+F_0+\diver_g F_1,\qquad
       \|F_0\|_\infty+\|F_1\|_\infty\le C\eps^{2-2\eta_0}.
\end{equation}

\subsubsection*{Removing the rough forcing}
On a slightly smaller fixed base cylinder, solve the same linear
equation for $b$ with right side $F_0+\diver_g F_1$ and zero
data on the parabolic boundary. Then
\begin{equation*}
              \|b\|_\infty\le C\eps^{2-2\eta_0}.
\end{equation*}
To prove this bound, divide $b,F_0,F_1$ by $\eps^{2-2\eta_0}$,
retaining the letter $b$ for the normalized unknown. The new
scalar and vector data are uniformly bounded. For $p\ge2$, using
$\partial_t\log\sqrt{\det g}=-H^2$ and the volume form of $g(t)$,
we obtain
\begin{align*}
 \frac1p\frac{d}{dt}\int |b|^p+(p-1)\int |b|^{p-2}|Db|_g^2
 &=\int\left(\tr A_M^2-\frac{H^2}p\right)|b|^p
    +\int F_0|b|^{p-2}b\\
 &\quad-(p-1)\int |b|^{p-2} F_1\cdot Db,\\
 (p-1)\left|\int |b|^{p-2} F_1\cdot Db\right|
 &\le\frac{p-1}2\int |b|^{p-2}|Db|_g^2
       +Cp\int |b|^{p-2}.
\end{align*}
Since $|D(|b|^{p/2})|^2=(p^2/4)|b|^{p-2}|Db|^2$ almost everywhere,
integration up to each time gives
\begin{equation*}
 \sup_t\int |b|^p+\iint|D(|b|^{p/2})|^2
       \le C p^2\big(1+\iint|b|^p\big)
\end{equation*}
for the normalized unknown. At $p=2$ the inequality up to time $t$ gives
$\|b(t)\|_2^2\le C+C\int_{t_0}^t\|b(s)\|_2^2\dd s$.
Gronwall's inequality therefore bounds the space-time norm.
For zero lateral data the parabolic Sobolev inequality gives
\begin{align*}
 \iint |b|^{p(1+2/k)}
 &\le C\left(\sup_t\int |b|^p\right)^{2/k}\iint |D(|b|^{p/2})|^2,\\
 \max(1,\|b\|_{p(1+2/k)})&\le(Cp^2)^{C/p}\max(1,\|b\|_p),\\
 \|b\|_\infty&\le\max(1,\|b\|_2)\prod_{l\ge0}(Cp_l^2)^{C/p_l}<\infty,
 \qquad p_l=2(1+2/k)^l.
\end{align*}
This proves the supremum bound after restoring the original
normalization. To justify the tests, first approximate the data
in $L^2$ by smooth data with the same uniform bounds vanishing
near the parabolic boundary. The $p=2$ energy estimate for the
differences gives a weak solution with zero boundary data, and
the supremum bound passes to this limit.

In the original normalization,
\begin{align*}
 (\partial_t-\Delta_g-\tr A_M^2)(q-b)&=-\eps\nu_2\tr A_M^3,\\
 \|\eps(q-b)-a\|_\infty
 &\le\eps\|q-a/\eps\|_\infty+\eps\|b\|_\infty
 \le C\eps^{3-2\eta_0}.
\end{align*}
Interior regularity gives $\|q-b\|_{C^m}\le C_m\eps^{1-\eta_0}$.
For the graph with normal displacement $\eps(q-b)$ this yields
\eqref{d:eq:prox} and
\begin{align*}
 V^\sharp-H^\sharp
 &=\eps(\partial_t-\Delta_g-\tr A_M^2)(q-b)+O_{C^m}(\eps^{4-2\eta_0})\\
 &=-\eps^2\nu_2\tr A_M^3+O_{C^m}(\eps^{4-2\eta_0}).
\end{align*}
Indeed, under the variation $X\mapsto X+\lambda aN$, with
$A_{ij}=\langle D_i N,D_jX\rangle$, differentiation at $\lambda=0$ gives
\begin{align*}
 \dot N&=-\nabla_g a,\qquad
 \dot V=\langle\partial_t(aN),N\rangle+\langle HN,\dot N\rangle=a_t,\\
 \dot g_{ij}&=2aA_{ij},\qquad
 \dot g^{ij}=-2aA^{ij},\qquad
 \dot A_{ij}=-\nabla^2_{ij}a+a(A_M^2)_{ij},\\
 \dot H&=-\dot g^{ij}A_{ij}-g^{ij}\dot A_{ij}
 =2a\tr A_M^2+\Delta_g a-a\tr A_M^2=\Delta_g a+a\tr A_M^2.
\end{align*}
For $a=\eps(q-b)$ all fixed derivatives are $O(\eps^{2-\eta_0})$, so smooth dependence
on these derivatives gives the stated quadratic remainder, even
after any fixed number of differentiations. Before multiplication
by $\eps^2$, replacing $\tr A_M^3$ by $\tr((A^\sharp)^3)$ costs
$O_{C^m}(\eps^{2-\eta_0})$. Since $2\eta_0<\eta$, this proves
\eqref{d:eq:law}.
\end{proof}

\subsubsection*{A global approximation to the exterior arrival time}

To pass from local surfaces to a single function, we express the
corrected speed law in terms of the gradient and Hessian of the
arrival time. For $p_0\ne0$ put
$\PP_{p_0}=\Id-\widehat p_0\otimes\widehat p_0$, where
$\widehat p_0=p_0/|p_0|$. For a symmetric matrix $B$ define
\begin{equation}\label{d:eq:F}
  \FF(p_0,B)=\PP_{p_0}:B+
   \frac{\nu_2}{|p_0|^2}\tr\big((\PP_{p_0} B\PP_{p_0})^3\big).
\end{equation}
For $\lambda>0$, homogeneity and monotonicity follow from
\begin{align*}
 \FF(\lambda p_0,\lambda B)&=\lambda\PP_{p_0}:B+
 \frac{\lambda^3\nu_2}{\lambda^2|p_0|^2}\tr((\PP_{p_0}B\PP_{p_0})^3)
 =\lambda\FF(p_0,B),\\
 D_B\FF(p_0,B)
   &=\PP_{p_0}+
   \frac{3\nu_2}{|p_0|^2}(\PP_{p_0} B\PP_{p_0})^2\ge0.
\end{align*}

\begin{cor}\label{d:cor:arrival}
Fix a solution satisfying \ref{d:G1}--\ref{d:G3}. For each
sufficiently small $\eta>0$ there is a smooth function $A$
outside a sufficiently large ball such that
\begin{align}
 |A-A_0|&\le C_\eta L^{-1+\eta},\qquad
 cL\le|\nabla A|\le C L,\qquad |D^m A|\le C_m L^{2-m}\quad (m\ge1),
 \label{d:eq:boundsA}\\
 \FF(\nabla A,D^2 A)&=-1+O_\eta(L^{-3+\eta}).\label{d:eq:newA}
\end{align}
The estimate for $A-A_0$ is in physical time. In
\eqref{d:eq:newA} the same error bound holds for scaled spatial
derivatives through any prescribed finite order, by choosing a
sufficiently small loss in the approximation and using interior
interpolation. After subtraction of the marked time and rescaling,
the smooth approximations converge smoothly in the charts of
\ref{d:G3} to the corresponding limiting arrival functions.
\end{cor}
\begin{proof}
The function $L$ of \eqref{d:eq:scale} has bounded Lipschitz
constant at large distance, since the derivative of its
logarithmic factor contributes at most $2/\log^2(2+|x|^2)$.
Thus on a sufficiently small fixed multiple of $L(x)$ the
lengths at different points are comparable. Rescale one such
box by $L$. By \ref{d:G3} the mean curvature and normal
speed are negative with magnitudes bounded above and away from
zero on a smaller patch. Failure of a uniform choice of patch and
constants would contradict \ref{d:G3} along a sequence. This also
holds for the corrected graphs. Their uniform bounds on
all fixed derivatives and \eqref{d:eq:prox} give smooth
convergence to the same limit by interpolation on smaller
patches. In graph coordinates the time derivative is the
normal speed times the area factor and is bounded away from
zero. Inverting the time variable on a smaller cylinder
therefore gives local arrival functions on spatial balls of
radius $cL$, with all derivatives bounded in scaled units.
Apply Proposition~\ref{d:prop:smooth} with an exponent loss
$\eta_0$ strictly between zero and $\eta$. By \eqref{d:eq:prox}
and the speed bound, the local arrival times differ from $A_0$
by $O(L^{-3+\eta_0})$ in units of $L^2$, or
$O(L^{-1+\eta_0})$ in physical time.

For the original $G(0)$-level,
\begin{equation*}
 u(x,A_0(x))=G(0),\qquad
 \nabla A_0(x)=-\frac{\nabla_xu}{u_t}(x,A_0(x)),\qquad
 \frac{\nabla_xu}{|\nabla_xu|}=-\frac{\nabla A_0}{|\nabla A_0|}.
\end{equation*}
For the corrected level $A(x)=t$, with $\PP=\PP_{\nabla A}$,
the corresponding identities in physical units are
\begin{align*}
 N&=-\frac{\nabla A}{|\nabla A|},&
 1&=V\nabla A\cdot N=-V|\nabla A|,\\
 \PP DN\PP&=-\frac{\PP D^2A\PP}{|\nabla A|},&
 H&=-\tr(\PP DN\PP)=\frac{\PP:D^2A}{|\nabla A|}.
\end{align*}
Since $\eps=L^{-1}$, \eqref{d:eq:law} gives
\begin{align*}
 V-H&=-L^{-1}\eps^2\nu_2\tr((L\PP DN\PP)^3)
               +O_\eta(L^{-5+\eta_0}),\\
 -1-\PP:D^2 A&=|\nabla A|(V-H)
   =\frac{\nu_2}{|\nabla A|^2}\tr((\PP D^2 A\PP)^3)
       +O_\eta(L^{-4+\eta_0}).
\end{align*}
Thus $\FF=-1+O(L^{-4+\eta_0})$ locally, also with any fixed
number of scaled derivatives. In particular, the cubic term in
\eqref{d:eq:F} has positive sign.

We now combine the local functions. Work first on a slightly larger
exterior region, leaving room for all enlarged balls used in the
estimates. Choose a covering by balls of radius $c'L(x)$ with bounded
overlap and with enlargements still contained in the preceding
patches. Such a covering follows from a maximal disjoint family of
smaller balls and scale comparability on intersections. Normalizing
fixed radial cutoffs gives a partition of unity with derivatives of
order $m$ bounded by $C_m L^{-m}$.

Index the local arrival times $A_i$ and cutoffs $\chi_i$ by
positive integers, reserving $A_0$ for the true arrival time.
On enlarged overlaps, for each required order $m$, take $N>m$
such that $(3-\eta_0)(1-m/N)>3-\eta$. Interpolation gives
\begin{align*}
 L^{-2}\|A_i-A_l\|_\infty
   &\le L^{-2}(\|A_i-A_0\|_\infty+\|A_l-A_0\|_\infty)
    \le C L^{-3+\eta_0},\\
 L^{m-2}\|D^m(A_i-A_l)\|_\infty
   &\le C_{m,N}(L^{-3+\eta_0})^{1-m/N}
               (1+L^{N-2}\|D^N(A_i-A_l)\|_\infty)^{m/N}
     \le C_m L^{-3+\eta}.
\end{align*}
For $A=\sum_i\chi_i A_i$, the product rule on the $l$th ball yields
\begin{align*}
 A-A_l&=\sum_i\chi_i(A_i-A_l),\\
 L^{m-2}|D^m(A-A_l)|
 &\le C_m\sum_{i}\sum_{a=0}^m L^a |D^a\chi_i|\,
    L^{m-a-2}|D^{m-a}(A_i-A_l)|\le C'_m L^{-3+\eta}.
\end{align*}
In scaled variables $|\nabla A|/L$ stays bounded away from zero,
the Hessian is unchanged and the cubic term in \eqref{d:eq:F}
has a factor $L^{-2}$. Applying the preceding bounds through
order $m+2$ gives
\begin{equation*}
 L^m|D^m(\FF(\nabla A,D^2A)+1)|
   \le C_m\big(L^{-4+\eta_0}+L^{-3+\eta}\big)
   \le C'_mL^{-3+\eta}.
\end{equation*}
The value bound in \eqref{d:eq:boundsA} follows by taking the
weighted average of the local bounds for $|A_i-A_0|$.
For convergence in higher fixed norms without a rate it suffices to
combine the uniform bounds of all orders with convergence in value
on smaller charts.
\end{proof}
\subsection{A comparison from a central section to the tips}\label{d:sec:propagate}
To bound the arrival time difference up to the tips, we construct
a barrier of polynomial growth in the axial variable. Its key
ingredient is a strict estimate on the orientation of the level
sets, valid even in the transition from a cylinder to a bowl.

Take the smooth approximations $A,B$ of the two arrival times
$A_0,B_0$ from Corollary~\ref{d:cor:arrival} with $0<\eta<1/20$.
Restrict both to the same closed exterior region contained in
their domains of smoothness. Thus $-A,-B$ are bounded on the
inner spatial boundary. For $T=-A(x)$,
\eqref{d:eq:ag} and \eqref{d:eq:boundsA} give
\begin{equation}\label{d:eq:comp}
   B-A=o(T),\qquad c\sqrt{T/\log T}\le L\le C\sqrt T,\qquad
       \frac{T}{|Z|L}\le C\quad\text{if } |Z|\ge\sqrt T .
\end{equation}
The same holds with $A,B$ interchanged. Indeed, by \eqref{d:eq:ag},
\begin{align*}
 T&\asymp |x'|^2+\frac{Z^2}{\log(2+|x|^2)},
 \qquad\log(2+|x|^2)\sim\log T,\\
 L^2&\asymp |x'|^2+\frac{Z^2}{\log^2(2+|x|^2)}
 \in[cT/\log T,CT],\\
 \frac{T}{|Z|L}&\le C\left(\frac{|x'|}{|Z|}+1\right)\le C'
 \qquad(|Z|\ge\sqrt T).
\end{align*}

\begin{lemma}[A strict orientation estimate]\label{d:lem:orient}
Write $p_0=\nabla A$ and $\PP=\PP_{p_0}$. There is a constant
$0<\kappa<1$ such that for all sufficiently large $T$ and
$|Z|\ge\sqrt T$,
\begin{equation*}
 \frac{4T}{|Z||p_0|}
   \big|D^2 A(\widehat p_0,\PP e_n)\big|\le\kappa .
\end{equation*}
\end{lemma}
\begin{proof}
Pass to a pointed limit as in Corollary~\ref{d:cor:arrival},
with scaled derivatives $p_0/L,D^2A$. On a cylinder,
\begin{equation*}
    D^2 A_{\rm cyl}=-\frac{2}{R^2}(\Id-e_n\otimes e_n),
    \qquad
    D^2 A_{\rm cyl}\,\nabla A_{\rm cyl}
        =-\frac{2}{R^2}\nabla A_{\rm cyl}.
\end{equation*}
The limiting gradient is nonzero and is an eigenvector of the
Hessian. The mixed term therefore tends to zero, and its prefactor
is bounded by \eqref{d:eq:comp} and $|p_0|\asymp L$.

At a point of transverse radius $r$ on a limiting bowl, use
the unit of length $\ell$ in \ref{d:G3}. We have
$|p_0|/\ell\to\sqrt{1+f'^2}$ and $T/(\ell |Z|)\to1/2$.
By \eqref{d:eq:bowl}, on the meridian plane the scaled
gradient, Hessian and projected axial direction satisfy
\begin{align*}
 \frac{p_0}{\ell}&\to(-f',-\varsigma),\qquad
 D^2A\big|_{\mathrm{meridian}}\to
 \begin{pmatrix}-f''&0\\0&0\end{pmatrix},\\
 \PP e_n&\to(0,1)-\frac{-\varsigma}{1+f'^2}(-f',-\varsigma)
        =\frac{(-\varsigma f',f'^2)}{1+f'^2},\\
 D^2 A(\widehat p_0,\PP e_n)
    &\to-\frac{\varsigma f'' f'^2}{(1+f'^2)^{3/2}},\qquad
 \frac{4T}{|Z||p_0|}\to\frac{2}{\sqrt{1+f'^2}} .
\end{align*}
Thus the quantity in the lemma tends to
\begin{equation}\label{d:eq:bowlmargin}
                 \frac{2f'' f'^2}{(1+f'^2)^2}.
\end{equation}
It vanishes at $r=0$. For $r>0$ use \eqref{n:eq:neck-fb}
with speed one. Since $f'/r\ge1/(j+1)$,
\begin{equation*}
 0<\frac{f''}{1+f'^2}=1-\frac{jf'}r\le\frac1{j+1} .
\end{equation*}
Hence \eqref{d:eq:bowlmargin} is at most
$2f'^2/((j+1)(1+f'^2))<1$.

The strict inequality at finite radius suffices even for $j=1$.
Indeed, a sequence witnessing failure of a uniform gap would have
a cylindrical subsequence if the transverse ratios in \ref{d:G3}
were unbounded. Otherwise a subsequence would approach a point of
finite radius on a bowl. In either case the limit is strictly
below one.
\end{proof}

\begin{prop}[Polynomial control of the time difference]\label{d:prop:ext}
There are fixed $p>6$ and $M>1$ with the following property.
For sufficiently large $T_0$ set
\begin{equation*}
 \Psi_0=\sup_{\substack{S=-A(x)\ge T_0\\ |Z|\le M\sqrt S}}
          \frac{|B(x)-A(x)|}{S^3}+T_0^{-3-1/4}.
\end{equation*}
Then, whenever $T=-A(x)\ge2T_0$ and $|Z|\ge M\sqrt T$,
\begin{equation}\label{d:eq:outer}
 B(x)-A(x)\le 2\Psi_0 T^3 \left(\frac{|Z|}{M\sqrt T}\right)^p .
\end{equation}
The same one-sided estimate holds with $A,B$ interchanged,
using the same $p,M$ and recomputing $\Psi_0$.
\end{prop}

\begin{proof}
Choose a common $\kappa$ in Lemma~\ref{d:lem:orient} for both
solutions. Take $p$ so large that $(1-\kappa)p/2-3>2$, which
in particular gives $p>10$. Then take $M$ sufficiently large
depending on $p$ and the fixed geometry.
For $a=-T<-T_0$ set
\begin{equation*}
   \Psi(Z,a)= \Psi_0 T^3
         \left(\frac{|Z|}{M\sqrt T}\right)^p
         (1-T_0/T)^{-1} .
\end{equation*}
This function increases in $a$, with
\begin{align}
 \Psi_a&=\left(\frac{p/2-3}{T}+\frac{T_0}{T(T-T_0)}\right)\Psi ,
  & |\Psi_{aa}|&\le C_p \Psi_a^2/\Psi ,\notag\\
 \Psi_Z&=p\Psi/Z,&
 |\Psi_{Za}|&=p\Psi_a/|Z|,\qquad
 |\Psi_{ZZ}|\le p^2\Psi/Z^2 .
 \label{d:eq:psi}
\end{align}
Since $p/2-4>1$,
\begin{align*}
 \frac{\Psi_a}{\Psi}&=\frac{p/2-4}T+\frac1{T-T_0},\\
 \frac{\Psi_{aa}}{\Psi}
 &=\left(\frac{\Psi_a}{\Psi}\right)^2+\frac{p/2-4}{T^2}
 +\frac1{(T-T_0)^2}\le2\left(\frac{\Psi_a}{\Psi}\right)^2 .
\end{align*}

Suppose $B-A-\Psi(Z,A)$ has positive supremum on $T>T_0$,
$|Z|\ge M\sqrt T$. This supremum is attained in the interior.
Indeed, $\Psi_0$ is finite by \eqref{d:eq:comp} and controls
the difference on the inner axial boundary. For large $T_0$ the
domain misses the spatial boundary of our fixed exterior region.
Also, $\Psi$ diverges as $T\downarrow T_0$. The sublevel sets
of $T$ in this exterior region are bounded by \eqref{d:eq:ag}.
At infinity the factor $T^3$ dominates $B-A=o(T)$ for fixed
$T_0$. At a positive maximum, $\Psi\le B-A=o(T)$ uniformly
as $T_0\to\infty$.

Write $p_1=\nabla B$, $\lambda=1+\Psi_a$ and $\PP_1=\PP_{p_1}$.
Keep $p_0=\nabla A$ and $\PP=\PP_{p_0}$. At the maximum,
\begin{equation}\label{d:eq:contact}
 p_1=\lambda p_0+\Psi_Z e_n,\qquad D^2 B\le\lambda D^2 A+E,
\end{equation}
where
\begin{equation*}
 E=\Psi_{ZZ} e_n\otimes e_n+
     \Psi_{Za}(e_n\otimes p_0+p_0\otimes e_n)
            +\Psi_{aa} p_0\otimes p_0 .
\end{equation*}
By \eqref{d:eq:comp}, $|\Psi_Z|/L\le C_p\Psi/T=o(1)$. The
gradient bounds for both solutions therefore imply
$1\le\lambda\le C$. Only the projections of the possibly large
terms from the time cutoff onto the tangent space enter
\eqref{d:eq:F}. Projecting the first identity in \eqref{d:eq:contact}
gives $\PP_1p_0=-(\Psi_Z/\lambda)\PP_1e_n$. Thus
\begin{align*}
 \PP_1 E\PP_1
 &=\left(\Psi_{ZZ}-2\frac{\Psi_{Za}\Psi_Z}{\lambda}
              +\frac{\Psi_{aa}\Psi_Z^2}{\lambda^2}\right)
     \PP_1e_n\otimes\PP_1e_n,\\
 |\PP_1 E\PP_1|
 &\le \frac{p^2\Psi}{Z^2}
     \left(1+2\frac{\Psi_a}{\lambda}
             +2\frac{\Psi_a^2}{\lambda^2}\right).
\end{align*}
Here we used \eqref{d:eq:psi}. Since $\Psi_a/\lambda\le1$, we have
\begin{equation}\label{d:eq:E}
                 |\PP_1 E\PP_1|\le C_p\Psi/Z^2 .
\end{equation}

By monotonicity of \eqref{d:eq:F} in its matrix variable,
\begin{align*}
 \FF(p_1,D^2B)
 &\le \FF(p_1,\lambda D^2 A+E)\\
 &\le \lambda\FF(p_0,D^2 A)+\lambda(\PP_1-\PP):D^2 A
       +C_p\Psi/Z^2+C_p L^{-2}(\Psi/T+\Psi/Z^2).
\end{align*}
Indeed, $|\PP_1-\PP|\le C|\Psi_Z|/(\lambda L)$ by the first
identity of \eqref{d:eq:contact}. Thus
\begin{equation*}
 |\PP_1(\lambda D^2 A+E)\PP_1-\lambda\PP D^2 A\PP|
 \le C_p(\Psi/T+\Psi/Z^2)
\end{equation*}
by \eqref{d:eq:E} and the bound on $D^2 A$. Both projected
matrices are bounded. After we factor out $L^{-2}$, the cubic
term depends smoothly on the projected Hessian and the scaled
gradient $p_1/L$, which lies in a compact annulus. Since
$|p_1-\lambda p_0|/L\le C_p\Psi/T$, comparison with
$(\lambda p_0,\lambda D^2 A)$ and positive homogeneity give
the stated estimate without any bound on the unprojected $E$.
For the linear term use
\begin{equation*}
 D\PP_{p_0}[e_n]=-|p_0|^{-1}
 \big(\widehat p_0\otimes\PP e_n+\PP e_n\otimes\widehat p_0\big).
\end{equation*}
Taylor expansion at $\lambda p_0$ gives
\begin{equation*}
 \lambda(\PP_1-\PP):D^2 A
    =-\frac{2\Psi_Z}{|p_0|}D^2 A(\widehat p_0,\PP e_n)
           +O\left(\frac{\Psi_Z^2}{\lambda L^2}\right)
    \le \frac{\kappa p}2\,\frac{\Psi}{T}+o(\Psi/T)
\end{equation*}
by Lemma~\ref{d:lem:orient}. At a positive maximum,
\begin{align*}
 \frac{\Psi_Z^2}{\lambda L^2}
   &\le C_p\left(\frac{T}{|Z| L}\right)^2\frac{\Psi^2}{T^2}
      =o(\Psi/T),\\
 \frac{\Psi}{T}&\ge T^2T_0^{-3-1/4}\ge T^{-5/4},\\
 \frac{L^{-3+\eta}}{\Psi/T}
   &\le C T^{-1/4+\eta/2}(\log T)^{(3-\eta)/2}=o(1).
\end{align*}
Substitute \eqref{d:eq:newA} into the inequality for $\FF$.
Using $\lambda-1=\Psi_a$ and $Z^2\ge M^2T$ gives
\begin{equation*}
 \left(\frac p2-3\right)\frac{\Psi}{T}\le \Psi_a
  \le\left(\frac{\kappa p}2+\frac{C_p}{M^2}+o(1)\right)\frac{\Psi}{T}.
\end{equation*}
Taking $C_p/M^2<1$ and then $T_0$ sufficiently large contradicts
$(1-\kappa)p/2-3>2$.
The factor $(1-T_0/T)^{-1}$ costs at most two
when $T\ge2T_0$. Interchanging the arrival times gives the second
one-sided estimate.
\end{proof}

\begin{remark}
The correction in \eqref{d:eq:newA} enables comparison for time
displacements tending to zero. An uncontrolled error of order
$L^{-2}$ in each equation could dominate $\Psi/T$ at the lower
end of the allowed range. We can retain the cubic term because it
is common to both solutions and respects positive homogeneity.
\end{remark}
\subsection{Equations on the expanding central region}\label{d:sec:central}
Fix $b>0$ with $4b<c$ in \ref{d:G2}. In the common exterior
region of the approximations, we shall write the level $A=-T$ as
\begin{equation*}
 x'=\sqrt T\,(R+g(\theta,z,\tau))\theta,\qquad |z|\le 3b\sqrt {\mathfrak t} ,
\end{equation*}
and similarly use $\tilde g$ for $B=-T$. We first justify the
representation for all sufficiently negative $\tau$.

\subsubsection*{Radial transversality}
Take a sequence with $T\to\infty$ and $z/\sqrt {\mathfrak t}\to\zeta$ in
the indicated region. At any crossing, \eqref{d:eq:ag} and
\eqref{d:eq:boundsA} imply that
\begin{equation*}
  \frac{|x|^2}{C\log(2+|x|^2)}\le T\le C|x|^2 .
\end{equation*}
Thus $\log(2+|x|^2)\sim\log T$ and substituting in the same
estimates gives $|x'|/\sqrt T\to R\sqrt{1-\zeta^2/2}>0$.
More generally, for
$y'$ in any compact annulus and bounded $w$,
\begin{equation*}
 T^{-1} A(\sqrt T\,y',Z+\sqrt T\,w)
       =-\frac{|y'|^2}{R^2}-\frac{\zeta^2}{2}+o(1)
\end{equation*}
uniformly, since $\log(2+T|y'|^2+(Z+\sqrt T\,w)^2)\sim\log T$.
The derivative bounds in \eqref{d:eq:boundsA} upgrade this
convergence to $C^1$ on smaller annuli.

Thus $\partial_r A$ is negative with magnitude comparable to
$\sqrt T$ at every crossing. On each ray choose two fixed
scaled radii that straddle all the limiting radii in this region.
The opposite signs of $A+T$ at these radii give existence. All
crossings lie in this annulus for large $T$, so the derivative
sign gives uniqueness. For the true crossing
$A_0=-T$ the same asymptotic radius follows from \eqref{d:eq:ag}.
The radial derivative of $A$ has the stated bound throughout
the joining segment. The physical time error in
\eqref{d:eq:boundsA} is $O(T^{-1/2+\eta/2})$, so division
by the derivative bound and then by $\sqrt T$ gives
\begin{equation}\label{d:eq:gtrue}
      |g-g_0|\le C T^{-3/2+\eta/2}.
\end{equation}
At each crossing rescale a small spatial chart by $\sqrt T$
and the time interval by $T$. All derivatives of the rescaled
arrival function are bounded there, and its radial derivative
stays away from zero. Implicit differentiation gives uniform
bounds of every fixed order for both approximate graphs.

The linearization is the cylindrical operator $\cL$ of
Subsection~\ref{n:sec:neck-mom}. Write $J=(g,Dg,D^2g)$ in the
product metric on the cylinder. The equation takes the form
\begin{equation}\label{d:eq:g}
 \partial_\tau g=\cL g+\mathcal N_2(g)+\mathcal N_{\ge3}(J)
                 +\ess^\tau\mathcal B(J)+E_g ,
\end{equation}
where the quadratic expression and the remaining bounds are
\begin{align}
 \mathcal N_2(g)&=-\frac{g^2}{2R}
           -\frac{2g\Delta_\theta g+|D_\theta g|^2}{R^3},
 \label{d:eq:Nquad}\\
 |\mathcal N_{\ge3}(J)|&\le C|J|^3,\qquad
 |D_J\mathcal N_{\ge3}(J)|\le C|J|^2,\qquad
 E_g=O_{C^m}(\exp(7\tau/5)).
 \label{d:eq:Eg}
\end{align}
The bounds are uniform for bounded $J$ and radius bounded away
from zero. The same smooth function $\mathcal B$ occurs for both
solutions. We take the derivatives in \eqref{d:eq:Eg} in physical
parabolic charts scaled by $\sqrt T$ or, equivalently, after
removing the axial drift on bounded intervals of similarity time.
In this way we avoid powers of $z$ from time differentiation at
a fixed rescaled point. Eight derivatives suffice below.

To derive the equation, write the physical radius as
$\rho=\sqrt T\,(R+g(\theta,Z/\sqrt T,-\log T))$.
Differentiating in $t=-T$ at fixed $Z$ gives
\begin{equation*}
 \sqrt T\,\rho_t=g_\tau+\tfrac z2 g_z-\tfrac{R+g}{2}.
\end{equation*}
For $F=r-R-g$ we multiply the normal velocity by $|\nabla F|$
to obtain the radial velocity. Let $A_{\rm geom}$ be the shape operator
in rescaled coordinates and $N=\nabla F/|\nabla F|$. Then
\eqref{d:eq:newA} and $|\nabla A|\asymp\sqrt T$ give
\begin{align*}
 \sqrt T\,\rho_t
 &=-\Delta F+D^2 F(N,N)
   -\sqrt T\,\nu_2|\nabla F|\tr\!\left((T^{-1/2}A_{\rm geom})^3\right)
   +O_{C^m,\eta}\big(T^{-(3-\eta)/2}\big),\\
 \ess^\tau\mathcal B(J)
 &=-T^{-1}\nu_2|\nabla F|\tr(A_{\rm geom}^3),\qquad
 T^{-(3-\eta)/2}=o(\ess^{7\tau/5}).
\end{align*}
Expanding the first two terms as in \eqref{n:eq:neck-cylpde}
gives \eqref{d:eq:g}--\eqref{d:eq:Eg}.

Let $\kappa_*=\min(1/j,1/2)$, the spectral gap on the negative
subspace. Put $w=\tilde g-g$ and use the constant $M$ of
Proposition~\ref{d:prop:ext}, chosen larger than ten. For fixed
$\tau_*$ sufficiently negative that $5M<2b\sqrt{-\tau_*}$, define
\begin{equation}\label{d:eq:env}
 m(\tau)=\sup_{\theta,\,|z|\le5M}|w(\theta,z,\tau)|,\qquad
 \Theta(\tau)=\ess^{\beta\tau}+
 \sup_{\nu\le\tau_*}\ess^{-(\kappa_*/2)(\tau-\nu)_+-2(\nu-\tau)_+}m(\nu),
 \quad\beta=6/5.
\end{equation}
The first term controls errors that decay faster than the
contribution of a time translation. The two exponential weights
allow for different rates in the two time directions. We have
$\Theta=o(1)$ as $\tau\to-\infty$, since $m(\nu)\to0$ there
and the weighted contribution from each fixed terminal interval
is $O(\ess^{2\tau})$. The triangle inequality for the positive
part and $\beta<2$ give
\begin{equation*}
 \Theta(\nu)\le\Theta(\tau)
 \begin{cases}
  \ess^{(\kappa_*/2)(\tau-\nu)}, &\nu\le\tau,\\
  \ess^{2(\nu-\tau)}, &\tau\le\nu\le\tau_* .
 \end{cases}
\end{equation*}

\begin{lemma}\label{d:lem:pol}
On $|z|\le 2b\sqrt {\mathfrak t}$ and for all sufficiently negative $\tau$,
\begin{align}
 |D^m g|+|D^m\tilde g|&\le C_m(1+|z|)^2/{\mathfrak t},&
 |D^m w|&\le C_m(1+|z|)^p\Theta(\tau)
     \quad(0\le m\le4).
 \label{d:eq:pol}
\end{align}
\end{lemma}
\begin{proof}
For $m=0$ the first bound follows from \eqref{d:eq:start}
and \eqref{d:eq:gtrue}. To estimate derivatives near $z_*$ at
time $\tau$, put $z=\xi+\ess^{(\nu-\tau)/2}z_*$ at time $\nu$
on a short fixed backward interval. In these coordinates,
$\partial_\nu|_\xi=\partial_\nu|_z+\tfrac12(z-\xi)\partial_z$,
so the axial drift becomes $-\xi\partial_\xi/2$. Fixed interior
boxes about $\xi=0$ remain in $|z|\le3b\sqrt{|\nu|}$ for
$|z_*|\le2b\sqrt {\mathfrak t}$ and large ${\mathfrak t}$. Throughout such a box
$(1+|z|)^2/|\nu|\le C(1+|z_*|)^2/{\mathfrak t}$.

Write the graph equation in uniformly parabolic form, keeping
its principal mean curvature coefficients at the given graph
and linearizing lower-order terms relative to the zero graph.
All coefficients have uniform local derivative bounds by the
implicit graph estimates. The correction and residual in
\eqref{d:eq:g} are exponentially small in every required norm.
Interior Schauder estimates, followed by differentiation on
smaller boxes, give the first bound of \eqref{d:eq:pol}
through order four for $g$ and $\tilde g$.

By \eqref{d:eq:ag}, for fixed $\theta,Z$ the two rescaled crossing
radii differ by $o(1)$ uniformly in the region. The segment between
them has physical length $o(\sqrt T)$, so the Hessian bound
limits the variation of the radial derivative of $B$ to
$o(\sqrt T)$. This derivative remains negative with magnitude
comparable to $\sqrt T$. At the $A=-T$ crossing the mean value
theorem gives
\begin{align*}
 (B-A)(x)&=B(\sqrt T(R+g)\theta,Z)
            -B(\sqrt T(R+\tilde g)\theta,Z)\\
  &=-\sqrt T\,w\int_0^1\partial_rB\big(\sqrt T(R+g+s w)\theta,Z\big)
      \dd s .
\end{align*}
Consequently,
\begin{equation}\label{d:eq:lag}
        cT |w(\theta,z,\tau)|\le |B-A|\le C T |w(\theta,z,\tau)|.
\end{equation}
The same argument applies at the crossing $B=-S$ with $A$ and
$B$ interchanged. We now estimate the arrival time difference
at \emph{every} exterior point $x$ with $T=-A(x)$ large, even
where the central graphs are unavailable.

Set $S_x=-B(x)=(1+o(1))T$ by \eqref{d:eq:comp}. Use
$T_0=T/4$ in both orders of Proposition~\ref{d:prop:ext}.
In either definition of $\Psi_0$, if $S\ge T/4$ then
$M<2b\sqrt{\log S}$ for large $T$. Each point with
$|Z|\le M\sqrt S$ in the supremum therefore lies on the
unique crossing of the corresponding solution at $-S$.
By \eqref{d:eq:lag} its time difference is bounded by
$CSm(-\log S)$. Thus the two separately computed values of
$\Psi_0$ both satisfy
\begin{equation*}
 \Psi_0\le C\left(T^{-3-1/4}+
        \sup_{S\ge T/4} S^{-2}m(-\log S)\right).
\end{equation*}
If $B(x)-A(x)\ge0$, take $A$ first and use $T$ at the point.
Otherwise take $B$ first and use $S_x$. Both numbers exceed
$2T_0$ and are comparable. In the chosen order apply
\eqref{d:eq:outer} outside the central region and
\eqref{d:eq:lag} directly at the crossing inside it. We obtain
the global estimate
\begin{equation}\label{d:eq:globlag}
    \frac{|B(x)-A(x)|}{T}
      \le C(1+|Z|/\sqrt T)^p
        \left(T^{-5/4}+
              \sup_{S\ge T/4}\frac{T^2}{S^2}m(-\log S)\right)
      \le C(1+|Z|/\sqrt T)^p\Theta(\tau).
\end{equation}
Indeed, for $\nu=-\log S$, \eqref{d:eq:env} gives
\begin{equation*}
 \frac{T^2}{S^2}m(-\log S)\le\Theta(\tau)
 \begin{cases}
   (T/S)^{2-\kappa_*/2}\le1,& S\ge T,\\
   (T/S)^4\le4^4,&T/4\le S\le T,
 \end{cases}
 \qquad T^{-5/4}\le T^{-\beta}.
\end{equation*}

In the graph region the lower bound in \eqref{d:eq:lag} and
\eqref{d:eq:globlag} give $|w|\le C(1+|z|)^p\Theta(\tau)$
up to $|z|=3b\sqrt {\mathfrak t}$. To obtain a linear equation for $w$,
average the derivatives of the smooth functions of $J$ along
the segment joining the two spatial jets in \eqref{d:eq:g}.
Both radii are bounded away from zero, the slopes are bounded
and the derivatives of $\ess^\tau\mathcal B$ with respect to
$J$ are small. Hence the principal matrices along the segment
and their average are uniformly parabolic. The forcing is
$O_{C^m}(\exp(7\tau/5))=o(\Theta(\tau))$ since $\beta<7/5$.
Repeating the recentering and interior estimates gives
\eqref{d:eq:pol}, since $\Theta$ is comparable at times a
bounded distance apart.
\end{proof}

\subsubsection*{Projection of a single height}
Multiply $g,\tilde g,w$ by the same smooth cutoff $\chi$,
a fixed function of $z/\sqrt {\mathfrak t}$ equal to one for $|z|\le b\sqrt {\mathfrak t}$ and zero for
$|z|\ge 3b\sqrt {\mathfrak t}/2$. Write $g_c,\tilde g_c,w_c$ for the
extensions by zero. We use $L^2(\gamma)$ norms and orthogonal
projections. By \eqref{n:eq:neck-spectrum} the nonnegative
spectral subspace is
\begin{equation}\label{d:eq:subsp}
        \mathcal V=\operatorname{span}\{1,z,\theta_i,Q,z\theta_i\},
 \qquad 1\le i\le j+1 .
\end{equation}
On its orthogonal complement the spectrum is at most $-\kappa_*$.
Let $\Pi$ be orthogonal projection onto $\mathcal V$.

We first prove
\begin{equation}\label{d:eq:shape2}
  \left\|g_c+\frac{R}{4{\mathfrak t}}Q\right\|_2\le C \frac{\log {\mathfrak t}}{{\mathfrak t}^2}.
\end{equation}
Since $\chi$ depends only on $z/\sqrt{{\mathfrak t}}$,
\begin{align*}
 \chi_\tau&=\frac{z}{2{\mathfrak t}}\chi_z,\qquad
 |\chi_z|\le C{\mathfrak t}^{-1/2},\quad |\chi_{zz}|+|\chi_\tau|\le C/{\mathfrak t},\\
 (\partial_\tau-\cL)g_c
 &=\chi(\partial_\tau-\cL)g+
  \left(\chi_\tau-\chi_{zz}+\tfrac z2\chi_z\right)g-2\chi_zg_z .
\end{align*}
By \eqref{d:eq:g}, \eqref{d:eq:pol} and the support of $D\chi$,
\begin{align*}
 \|(\partial_\tau-\cL)g_c\|_2
 &\le \frac{C}{{\mathfrak t}^2}\|(1+|z|)^6\|_2
    +C\|\one_{\{|z|\ge b\sqrt {\mathfrak t}\}}(1+|z|)^2\|_2+C\ess^\tau\\
 &\le C'{\mathfrak t}^{-2}+C\ess^{-c_b {\mathfrak t}}\le C''{\mathfrak t}^{-2}.
\end{align*}
Duhamel's formula on the negative subspace, with bounded data
as $\tau\to-\infty$, gives
\begin{equation*}
 \|(\Id-\Pi)g_c(\tau)\|_2
 \le C\int_0^\infty \ess^{-\kappa_* s}({\mathfrak t}+s)^{-2}\dd s
 \le\frac{C}{\kappa_* {\mathfrak t}^2}.
\end{equation*}
For each $\psi\in\{1,z,\theta_i\}$, integrating backwards from
$\tau_*$ instead gives
\begin{align*}
 \left|\int g_c(\tau)\psi\dd\gamma\right|
 &\le C\ess^{-({\mathfrak t}+\tau_*)/2}
   +C\int_0^{{\mathfrak t}+\tau_*}\frac{\ess^{-s/2}}{({\mathfrak t}-s)^2}\dd s\\
 &\le C_{\tau_*}\ess^{-{\mathfrak t}/4}
   +\frac{4C}{{\mathfrak t}^2}\int_0^{{\mathfrak t}/2}\ess^{-s/2}\dd s=O({\mathfrak t}^{-2}).
\end{align*}
The neutral projection therefore gives the decomposition
\begin{equation*}
        g_c=a Q+z\,b_0\cdot\theta+v,\qquad
        a\sim-\frac{R}{4{\mathfrak t}},\quad b_0=o({\mathfrak t}^{-1}),\quad\|v\|_2=O({\mathfrak t}^{-2}).
\end{equation*}
Here $v$ denotes the part orthogonal to the neutral modes.
The asymptotics of $a$ and $b_0$ follow from
\eqref{d:eq:start}, \eqref{d:eq:gtrue} and dominated convergence
using \eqref{d:eq:pol}. The cutoff error satisfies
\begin{equation*}
 \|\chi\mathcal N_2(g)-\mathcal N_2(g_c)\|_2
    =\|(\chi-\chi^2)\mathcal N_2(g)\|_2\le C\ess^{-c_b {\mathfrak t}}.
\end{equation*}
For $\psi$ in the basis \eqref{d:eq:subsp} and $h=g_c-v/2$,
integration by parts on the sphere yields
\begin{align*}
 &\int\psi\big(\mathcal N_2(g_c)-\mathcal N_2(g_c-v)\big)\dd\gamma
   =\int\psi\,D\mathcal N_2(h)[v]\dd\gamma\\
 &\quad=-\int\psi\left(\frac{hv}{R}+
      \frac{2}{R^3}(v\Delta_\theta h+\diver_\theta(hD_\theta v))\right)\dd\gamma\\
 &\quad=-\int v\left(\frac{\psi h}{R}+
      \frac{2}{R^3}(\psi\Delta_\theta h+\diver_\theta(hD_\theta\psi))\right)\dd\gamma .
\end{align*}
By \eqref{d:eq:pol} and the Gaussian moment bounds,
\begin{align*}
 \left|\int \psi\,D\mathcal N_2(h)[v]\dd\gamma\right|
    &\le C {\mathfrak t}^{-1}\|v\|_2\|(1+|z|)^4\|_2\le C{\mathfrak t}^{-3},\\
 \|\chi\mathcal N_{\ge3}(J)\|_2&\le C{\mathfrak t}^{-3}\|(1+|z|)^6\|_2.
\end{align*}

Since $\Delta_\theta\theta_i=-j\theta_i$, the cross term vanishes,
\begin{align*}
 &\mathcal N_2(aQ+zb_0\cdot\theta)-\mathcal N_2(aQ)-\mathcal N_2(zb_0\cdot\theta)\\
 &\qquad=\left(-\frac1R+\frac{2j}{R^3}\right)aQz\,b_0\cdot\theta=0.
\end{align*}
The square of the tilt term is even in $\theta$. Since
$\int\theta_i\theta_l\dd\gamma=\delta_{il}/(j+1)$, the two neutral
projections give, in order,
\begin{align*}
 b_0'&=\frac{j+1}2\int z\theta\,(\partial_\tau-\cL)g_c\dd\gamma
      =O({\mathfrak t}^{-3}),\qquad
 |b_0|\le C\int_{-\infty}^\tau|s|^{-3}\dd s=\frac{C}{2{\mathfrak t}^2},\\
 a'&=-\frac{a^2}{2R}\frac{\int Q^3\dd\gamma}{\int Q^2\dd\gamma}
       +O(|b_0|^2+{\mathfrak t}^{-3})=-\frac4R a^2+O({\mathfrak t}^{-3}),\\
 (1/a)'&=-a'/a^2=\frac4R+O({\mathfrak t}^{-1}).
\end{align*}
Here and in subsequent finite-dimensional equations primes
denote differentiation in $\tau$. Integration to a fixed terminal
time gives $1/a=-4{\mathfrak t}/R+O(\log {\mathfrak t})$, hence
$a=-R/(4{\mathfrak t})+O(\log({\mathfrak t})/{\mathfrak t}^2)$. Together with the bounds on $b_0$
and $v$ this proves \eqref{d:eq:shape2}.

\subsubsection*{Projection of the difference}

In the difference equation even the truncation errors must
reflect the size of $w$. This is where we need the polynomial
bound of Proposition~\ref{d:prop:ext}. Let $X=\Pi w_c$ and
$w_-=(\Id-\Pi)w_c$. Subtracting the two equations
\eqref{d:eq:g} and using \eqref{d:eq:pol}, we obtain
\begin{equation}\label{d:eq:wr}
   \|(\partial_\tau-\cL)w_c\|_2
       \le C\Theta(\tau)/{\mathfrak t}+C \ess^{7\tau/5}.
\end{equation}
In fact, on $|z|\le2b\sqrt {\mathfrak t}$, \eqref{d:eq:pol} gives
\begin{align*}
 |\mathcal N_2(\tilde g)-\mathcal N_2(g)|
   &\le C(1+|z|)^{p+2}\Theta/{\mathfrak t},\\
 |\mathcal N_{\ge3}(\tilde g,D\tilde g,D^2\tilde g)-\mathcal N_{\ge3}(J)|
   &\le C(1+|z|)^{p+4}\Theta/{\mathfrak t}^2,\\
 \ess^\tau|\mathcal B(\tilde g,D\tilde g,D^2\tilde g)-\mathcal B(J)|
   &\le C\ess^\tau(1+|z|)^p\Theta .
\end{align*}
The localization errors satisfy the bounds
\begin{align*}
 \left\|\left(\chi_\tau-\chi_{zz}+\tfrac z2\chi_z\right)w
          -2\chi_z w_z\right\|_2
 &\le C\Theta\|\one_{\{|z|\ge b\sqrt {\mathfrak t}\}}(1+|z|)^p\|_2
    \le C\ess^{-c_b {\mathfrak t}}\Theta,\\
 \|(\chi-\chi^2)(\mathcal N_2(\tilde g)-\mathcal N_2(g))\|_2
 &\le C\ess^{-c_b {\mathfrak t}}\Theta .
\end{align*}

The past weight in $\Theta$ uses only half of the spectral gap.
Thus stable evolution from $-\infty$ gives
\begin{equation*}
 \|w_-\|_2\le C\int_{-\infty}^\tau \ess^{-\kappa_*(\tau-s)}
 \left(\frac{\Theta(s)}{|s|}+\ess^{7s/5}\right)\dd s
 \le C\Theta(\tau)/{\mathfrak t}+C \ess^{7\tau/5}.
\end{equation*}
On $|z|\le 5M+1$, \eqref{d:eq:pol} and finite dimensionality imply
\begin{equation*}
 \|X\|_2\le\|w_c\|_2\le C\Theta,\qquad
 \|w_-\|_{C^1}\le\|w_c\|_{C^1}+\|X\|_{C^1}\le C_M\Theta .
\end{equation*}
Since $\beta<7/5$, we have $\|w_-\|_2=o(\Theta)$. Interpolation
on the $k$-dimensional cylinder gives
\begin{equation*}
 \sup_{|z|\le5M}|w_-|
 \le C_M\|w_-\|_2^{2/(k+2)}\|w_-\|_{C^1}^{k/(k+2)}=o(\Theta),
\end{equation*}
and hence, for $\chi=1$ on $|z|\le5M$,
\begin{equation}\label{d:eq:mc}
                 m(\tau)\le C |X(\tau)|+o(1)\Theta(\tau).
\end{equation}

We claim
\begin{equation}\label{d:eq:det}
           \Theta(\tau)\le C\big(|X(\tau)|+\ess^{\beta\tau}\big).
\end{equation}
Put $D_0=\cL|_{\mathcal V}$. By \eqref{d:eq:wr} and $\Theta\ge\ess^{\beta\tau}$,
\begin{align*}
 |X'-D_0X|(r)&\le C\big(|r|^{-1}+\ess^{(7/5-\beta)r}\big)\Theta(r),\\
 X(\nu)&=\ess^{(\nu-\tau)D_0}X(\tau)
    +\int_\tau^\nu\ess^{(\nu-s)D_0}(X'-D_0X)(s)\dd s.
\end{align*}
The spectrum of $D_0$ lies in $[0,1]$. For $\nu\le\tau$,
\begin{align*}
 \ess^{-(\kappa_*/2)(\tau-\nu)}|X(\nu)|
 &\le |X(\tau)|+C\Theta(\tau)
  \int_\nu^\tau\ess^{-(\kappa_*/2)(s-\nu)}
       \big(|s|^{-1}+\ess^{(7/5-\beta)s}\big)\dd s\\
 &\le |X(\tau)|+o(1)\Theta(\tau).
\end{align*}
For $\tau\le\nu\le\tau_1$ with $\tau_1$ sufficiently negative,
\begin{align*}
 \ess^{-2(\nu-\tau)}|X(\nu)|
 &\le |X(\tau)|+ C\Theta(\tau)
   \int_\tau^\nu\ess^{-(\nu-s)}\big(|s|^{-1}+\ess^{(7/5-\beta)s}\big)\dd s\\
 &\le |X(\tau)|+ C\Theta(\tau)
       \big(|\tau_1|^{-1}+\ess^{(7/5-\beta)\tau_1}\big).
\end{align*}
The contribution of $\nu>\tau_1$ to \eqref{d:eq:env} is
$O_{\tau_1}(\ess^{2\tau})$. Multiply \eqref{d:eq:mc} by the
corresponding weights and take the supremum in $\nu$. For
$\nu\le\tau_1$, the term $o(1)\Theta(\nu)$ in \eqref{d:eq:mc}
contributes at most $o_{\tau_1\to-\infty}(1)\Theta(\tau)$ by the
same weight inequalities. Choose $\tau_1$ so negative that
the total coefficient of $\Theta(\tau)$ on the right is less
than $1/2$. Since $\ess^{2\tau}\le\ess^{\beta\tau}$, absorption
gives \eqref{d:eq:det}.

\begin{prop}\label{d:prop:coeff}
The projection $X$ of the difference satisfies
\begin{equation}\label{d:eq:cl}
 X'=(D_0+{\mathfrak t}^{-1}\mathcal T)X+E_X,\qquad
 |E_X|\le C\frac{\log {\mathfrak t}}{{\mathfrak t}^2}|X|+C \ess^{\beta\tau},
\end{equation}
where
\begin{equation}\label{d:eq:Tlin}
 \mathcal T\psi=\Pi\!\left(\frac Q4(1+j^{-1}\Delta_\theta)\psi\right).
\end{equation}
\end{prop}
\begin{proof}
Set $h=(g_c+\tilde g_c)/2$. By polarization and integration
by parts as in the proof of \eqref{d:eq:shape2},
\begin{align*}
 \mathcal N_2(\tilde g_c)-\mathcal N_2(g_c)
   &=D\mathcal N_2(h)[w_c]=D\mathcal N_2(w_c)[h],\\
 \left|\int\psi\,D\mathcal N_2(w_c)
                \left[h+\frac{R}{4{\mathfrak t}}Q\right]\dd\gamma\right|
   &\le C\Theta\|(1+|z|)^{p+2}\|_2
         \left\|h+\frac{R}{4{\mathfrak t}}Q\right\|_2
    \le C\frac{\log {\mathfrak t}}{{\mathfrak t}^2}\Theta
\end{align*}
for every basis element $\psi$ of \eqref{d:eq:subsp}. Since $R^2=2j$,
\begin{align*}
 D\mathcal N_2\left(-\frac{R}{4{\mathfrak t}}Q\right)[w_c]
 &=\frac{Q}{4{\mathfrak t}}\left(w_c+\frac{1}{j}\Delta_\theta w_c\right),\\
 \frac1{4{\mathfrak t}}\left|\int Q\psi(1+j^{-1}\Delta_\theta)w_-\dd\gamma\right|
 &\le\frac{\|Q(1+j^{-1}\Delta_\theta)\psi\|_2}{4{\mathfrak t}}\|w_-\|_2
    \le C\left(\frac{\Theta}{{\mathfrak t}^2}+\frac{\ess^{7\tau/5}}{\mathfrak t}\right).
\end{align*}
This leaves ${\mathfrak t}^{-1}\mathcal T X$ in the projection.

The difference of cubic remainders is $O(\Theta/{\mathfrak t}^2)$ after
projection by \eqref{d:eq:pol}. The two $\mathcal B$ terms cost
$O(\ess^\tau\Theta)$ because the same smooth function occurs in
both equations. For the residual and cutoff terms use the bounds
in the proof of \eqref{d:eq:wr}. Applying \eqref{d:eq:det}
completes the proof.
\end{proof}

To compute $\mathcal T$ on the basis \eqref{d:eq:subsp}, use
$\Delta_\theta\theta_i=-j\theta_i$,
$\int z^2Q\dd\gamma=8$ and
$\int Q^3\dd\gamma=64$. Thus $\Pi(Qz)=4z$ and
$\Pi(Q^2)=8+8Q$. Substitution in \eqref{d:eq:Tlin} gives
\begin{equation}\label{d:eq:Tfields}
   1\longmapsto Q/4,\qquad z\longmapsto z,\qquad
   Q\longmapsto 2Q+2,\qquad
   \theta_i,\ z\theta_i\longmapsto 0 .
\end{equation}
Thus the transverse translation and tilt modes receive no
logarithmic correction from $\mathcal T$.
\Needspace*{14\baselineskip}
\subsection{Separating the finite-dimensional modes}\label{d:sec:ode}

The transverse and axial translation modes have the same
exponential weight. The coefficient of ${\mathfrak t}^{-1}$ in
\eqref{d:eq:cl} distinguishes their rates and also determines
the decay of the neutral mode $Q$.
\begin{lemma}\label{d:lem:selection}
Let $X=o(1)$ satisfy \eqref{d:eq:cl}. As ${\mathfrak t}\to\infty$, exactly
one of the following alternatives holds, listed in decreasing
order of size. In the first four cases the displayed leading
coefficient is nonzero.
\begin{alignat*}{2}
  &X={\mathfrak t}^{-2}(aQ+o(1)),& \qquad &a\in\R,\\
  &X=\ess^{-{\mathfrak t}/2}(b\cdot\theta+o(1)),&& b\in\R^{j+1},\\
  &X=\ess^{-{\mathfrak t}/2}{\mathfrak t}^{-1}(d z+o(1)),&& d\in\R,\\
  &X=\ess^{-{\mathfrak t}}(c+o(1)),&& c\in\R,\\
  &X=O(\ess^{-\beta' {\mathfrak t}}),&& \beta'=11/10 .
\end{alignat*}
\end{lemma}
\begin{proof}
Switch to ${\mathfrak t}=-\tau$. Write $-E_X(-{\mathfrak t})$ as $B({\mathfrak t})X+f({\mathfrak t})$,
where $B,f$ are measurable and
$\|B({\mathfrak t})\|\le C\log({\mathfrak t})/{\mathfrak t}^2$, $|f|\le C\ess^{-\beta {\mathfrak t}}$.
Indeed, for $E_X(-{\mathfrak t})\ne0$ and $X\ne0$ take
\begin{align*}
 f({\mathfrak t})&=-\min\left\{1,\frac{C\ess^{-\beta {\mathfrak t}}}{|E_X(-{\mathfrak t})|}\right\}E_X(-{\mathfrak t}),\\
 B({\mathfrak t})&=-\frac{(E_X(-{\mathfrak t})+f({\mathfrak t}))\otimes X}{|X|^2},\qquad
 \|B({\mathfrak t})\|=\frac{(|E_X(-{\mathfrak t})|-C\ess^{-\beta {\mathfrak t}})_+}{|X|}
        \le C\frac{\log {\mathfrak t}}{{\mathfrak t}^2}.
\end{align*}
If either vector vanishes, take $B=0$ and $f=-E_X(-{\mathfrak t})$.
Adjoin
$\ess^{-\beta'{\mathfrak t}}$ to $X$ to form $Y$. The new column
$\ess^{\beta'{\mathfrak t}} f({\mathfrak t})$ is integrable since $\beta'<\beta$.
For the given solution the matrix $B({\mathfrak t})$ and the added column
are now fixed measurable coefficients. Thus
\begin{equation*}
       Y_{\mathfrak t}=(-D-\mathcal T_0/{\mathfrak t}+E)Y,\qquad \int^{\infty}\|E(s)\|\dd s<\infty,
\end{equation*}
where $D$ extends $D_0$ by the entry $\beta'$ and $\mathcal T_0$
extends $\mathcal T$ by zero. In the basis \eqref{d:eq:Tfields}
the off-diagonal entries of $\mathcal T_0$ couple only distinct
eigenvalues of $D$. Set $Y=(\Id+K/{\mathfrak t})\tilde Y$, with
$K_{ab}=(\mathcal T_0)_{ab}/(D_{bb}-D_{aa})$ if $D_{bb}\ne D_{aa}$
and $K_{ab}=0$ otherwise. Thus
\begin{align*}
 (\Id+K/{\mathfrak t})\tilde Y_{\mathfrak t}
 &=\big((-D-\mathcal T_0/{\mathfrak t}+E)(\Id+K/{\mathfrak t})+K/{\mathfrak t}^2\big)\tilde Y,\\
 \tilde Y_{\mathfrak t}
 &=\big(-D+{\mathfrak t}^{-1}(-\mathcal T_0+KD-DK)+E_1\big)\tilde Y,\\
 (-\mathcal T_0+KD-DK)_{ab}
 &=-(\mathcal T_0)_{ab}+(D_{bb}-D_{aa})K_{ab}
 =-\delta_{ab}(\mathcal T_0)_{aa},\\
 \|E_1\|&\le C({\mathfrak t}^{-2}+\|E\|)\in L^1 .
\end{align*}

For each $i$, put $\psi_i({\mathfrak t})=\ess^{-D_{ii}{\mathfrak t}}{\mathfrak t}^{-(\mathcal T_0)_{ii}}$
and seek a solution $\tilde Y=\psi_i v$ with $v\to e_i$.
Each ratio $r_l=\psi_l/\psi_i$ is eventually either nondecreasing
or strictly decreasing to zero. Choose the direction of integration
so that all kernels are bounded by one. If the ratio is
nondecreasing, solve
\begin{equation*}
  v_l({\mathfrak t})=(e_i)_l-\int_{\mathfrak t}^\infty\frac{r_l({\mathfrak t})}{r_l(s)}(E_1 v)_l(s)\dd s .
\end{equation*}
If the ratio decreases to zero, use
\begin{equation*}
       v_l({\mathfrak t})=\int_{{\mathfrak t}_0}^{\mathfrak t}\frac{r_l({\mathfrak t})}{r_l(s)}(E_1 v)_l(s)\dd s .
\end{equation*}
Indeed, both formulas give the scalar differential equation
$v_l'=(r_l'/r_l)v_l+(E_1v)_l$ almost everywhere. For $l=i$
the ratio is one. For $l\ne i$ the constant $(e_i)_l$ vanishes,
even when the rates coincide. Since all kernels are bounded by
one, the integral system is a contraction on bounded functions on
$[{\mathfrak t}_0,\infty)$ as soon as $C\int_{{\mathfrak t}_0}^\infty\|E_1(s)\|\dd s<1$.
The first integral tends to zero since $E_1$ is integrable.
The second tends to zero by dominated convergence, since
$r_l({\mathfrak t})\to0$ in each component in which it occurs.
The fixed points are locally absolutely continuous and give
solutions of the differential system.

After division by their respective $\psi_i$, the resulting
columns form a matrix tending to the identity. Hence they are
linearly independent for large ${\mathfrak t}$ and form a fundamental
system by uniqueness for linear equations with locally
integrable coefficients. Returning to $Y$ preserves their
leading terms. In any nonzero linear combination, group the columns
with the largest surviving asymptotic size. Their limiting coordinate
vectors are independent, so the combined leading coefficient cannot
vanish. The condition $X=o(1)$ excludes a constant tilt. The
diagonal entries of
$\mathcal T_0$ on $Q,\theta_i,z,1$ are $2,0,1,0$, respectively,
by \eqref{d:eq:Tfields}. Their exponential rates are determined
by $D$ with entries $0,1/2,1/2,1$. These give the first four
alternatives. If only the appended rate survives we obtain
the last bound.
\end{proof}

To return to the actual levels, use \eqref{d:eq:gtrue} and
$\Pi Q=Q$. With the common cutoff,
\begin{align*}
 \left|a_v-a_u-\frac18\int XQ\dd\gamma\right|
 &\le C T^{-3/2+\eta/2}\int |Q|\dd\gamma
       +C\int_{|z|\ge b\sqrt {\mathfrak t}}|Q|\dd\gamma=o({\mathfrak t}^{-2}),\\
 \mathfrak q(v,u)
 &=\lim_{{\mathfrak t}\to\infty}\frac{{\mathfrak t}^2}8\int XQ\dd\gamma
   =\begin{cases}
      a,&\text{in the first case of Lemma~\ref{d:lem:selection}},\\
      0,&\text{otherwise}.
    \end{cases}
\end{align*}
Thus the relative parameter exists and is additive on triples in a
common frame. The individual logarithmic terms of order ${\mathfrak t}^{-2}\log {\mathfrak t}$
do not enter the calculation.
\subsection{Alignment and comparison of the two solutions}\label{d:sec:match}

\begin{proof}[Proof of Theorem~\ref{d:th:relative}]
We identify the terms in Lemma~\ref{d:lem:selection} that
arise from changes of origin. We may translate a smooth
approximation to the arrival time together with the solution. By
\eqref{d:eq:gtrue}, any other admissible approximation changes
the central graph by $O(T^{-3/2+\eta/2})$, smaller than each
of the translation effects below.

\subsubsection*{Effect of the three translations}
Use the convention $v(x',Z,t)\mapsto v(x'-b,Z-d,t-c)$.
Take the transverse, axial and temporal translations separately.
In Gaussian $L^2$ with the common cutoff, the respective height
increments are
\begin{align}
 &T^{-1/2}(b\cdot\theta+o(1)),\label{d:eq:trans}\\
 &T^{-1/2}{\mathfrak t}^{-1}\left(\frac{R}{2}d z+o(1)\right),\label{d:eq:axis}\\
 &T^{-1}\left(\frac{R}{2}c+o(1)\right).\label{d:eq:time}
\end{align}
For \eqref{d:eq:trans}, let $g$ be the old height and $\tilde r$
the new rescaled radius. On the support of the common cutoff,
\begin{align*}
 \left|\tilde r\theta-\frac b{\sqrt T}\right|
    &=\tilde r-\frac{b\cdot\theta}{\sqrt T}+O_b(T^{-1}),\\
 \frac{\tilde r\theta-b/\sqrt T}{|\tilde r\theta-b/\sqrt T|}
    &=\theta+O_b(T^{-1/2}),\\
 \left|\tilde r\theta-\frac b{\sqrt T}\right|
    &=R+g\left(\frac{\tilde r\theta-b/\sqrt T}{|\tilde r\theta-b/\sqrt T|},
              z,\tau\right)\\
    &=R+g(\theta,z,\tau)+O_b\left(\frac{(1+|z|)^2}{{\mathfrak t}\sqrt T}\right).
\end{align*}
Here the radius is bounded below and $D_\theta g$ satisfies
\eqref{d:eq:pol}. For \eqref{d:eq:axis} we translate only in $Z$.
The increment is
\begin{equation*}
 g(\theta,z-d/\sqrt T,\tau)-g(\theta,z,\tau)
 =-\frac{d}{\sqrt T}\int_0^1 g_z(\theta,z-s d/\sqrt T,\tau)
 \dd s .
\end{equation*}
By \eqref{d:eq:start} and \eqref{d:eq:gtrue}, ${\mathfrak t}g\to-RQ/4$
locally. The derivative bounds in \eqref{d:eq:pol} give compactness
in $C^1$ on compact spatial sets, hence ${\mathfrak t} g_z\to-Rz/2$ there.
The polynomial bounds also permit dominated convergence in
Gaussian $L^2$ with this common cutoff. For \eqref{d:eq:time}
the new scaled radius is
\begin{equation*}
   \sqrt{1+c/T}\,\Big(R+
   g\big(\theta,z/\sqrt{1+c/T},-\log(T+c)\big)\Big).
\end{equation*}
By \eqref{d:eq:g} and \eqref{d:eq:pol}, on the enlarged region
\begin{align*}
 |g|+|g_z|+|g_\tau|&\le C(1+|z|)^N/{\mathfrak t},\\
 \left|\frac z{\sqrt{1+c/T}}-z\right|+
 \big|\log(T+c)-\log T\big|&\le C_c(1+|z|)/T,\\
 \left\|\sqrt{1+c/T}\,
 g\left(\theta,\frac z{\sqrt{1+c/T}},-\log(T+c)\right)
      -g(\theta,z,\tau)\right\|_{L^2(\gamma)}
 &\le\frac{C_c}{T{\mathfrak t}}\|(1+|z|)^{N+1}\|_{L^2(\gamma)},\\
 R\big(\sqrt{1+c/T}-1\big)&=\frac{Rc}{2T}+O_c(T^{-2}).
\end{align*}
The norms use the common cutoff. Each increment is $o({\mathfrak t}^{-2})$.
Transverse orthogonal
transformations and axial reflection preserve the projection of
the true level on $Q$ exactly. Together they generate all the
orthogonal transformations remaining after we align the axes.
In particular, solutions agreeing up to the stated translations
have zero relative coefficient.

To apply the lemma repeatedly, we check the graph hypotheses
after these transformations. We may shrink the growing central
region slightly. The ratios of old to new space and time scales
tend to one. Both \eqref{d:eq:ag} and the pointed limits persist
under bounded shifts on these scales. The three translation
formulas and the corresponding local estimates preserve the
leading term on compact sets.
The slope estimate in \eqref{d:eq:start} persists as well.
Near a centered level the rescaled graph has bounded second
spatial derivatives and its slope is parabolically Lipschitz
by Section~\ref{s:sec:bounded}. The coordinate changes have
parabolic size $O(T^{-1/2}(1+|z|))$. By radial transversality,
the return to radial coordinates has uniformly bounded derivatives
and introduces an error of the same order. This proves the
claimed invariance of $\mathfrak q$ and permits repeated alignment.

\subsubsection*{Elimination of the leading differences}
Use a single cutoff, choosing the width in
Subsection~\ref{d:sec:central} small enough that the enlarged
windows lie strictly inside both graph regions. Each of the finitely
many fixed shifts below changes $z$ and ${\mathfrak t}$ by $o(1)$ there, so
both projections use the same truncation sufficiently far in the past.

Suppose $\mathfrak q(v,u)=0$, so the first alternative of
Lemma~\ref{d:lem:selection} is excluded. For $\psi\in\mathcal V$,
\begin{equation*}
 \|\Pi(\chi\psi)-\psi\|_2\le\|(\chi-1)\psi\|_2=o(1).
\end{equation*}
Apply the lemma after each translation, using $X$ for the current
projection. Equations \eqref{d:eq:trans}--\eqref{d:eq:time}
give the successive cancellations
\begin{align*}
 X=T^{-1/2}(b\cdot\theta+o(1))
   &\ \xrightarrow{\ x'\mapsto x'+b\ }\quad
 T^{-1/2}(b\cdot\theta-b\cdot\theta+o(1))=o(T^{-1/2}),\\
 X=T^{-1/2}{\mathfrak t}^{-1}(d z+o(1))
   &\ \xrightarrow{\ Z\mapsto Z+2d/R\ }\quad
 T^{-1/2}{\mathfrak t}^{-1}(dz-dz+o(1))=o(T^{-1/2}{\mathfrak t}^{-1}),\\
 X=T^{-1}(c+o(1))
   &\ \xrightarrow{\ t\mapsto t+2c/R\ }\quad
 T^{-1}(c-c+o(1))=o(T^{-1}).
\end{align*}
The substitutions act on the arguments of $v$. If a leading
coefficient is absent, use the zero shift. Since
$T^{-1}=o(T^{-1/2}{\mathfrak t}^{-1})$ and ${\mathfrak t}^{-1}\to0$, no later shift
alters an earlier cancellation. Only the final alternative remains.
In the common aligned frame we have
\begin{equation*}
            |X|\le C \ess^{-\beta' {\mathfrak t}},\qquad
            \Theta\le C \ess^{-\beta' {\mathfrak t}}
\end{equation*}
by \eqref{d:eq:det}. In particular,
$m(-\log S)=O(S^{-11/10})$, so each of the two central suprema
with $T_0=T/4$ in the proof of \eqref{d:eq:globlag} gives
$\Psi_0=O(T^{-3-1/4}+T^{-2-11/10})$. At every exterior point
with $-A(x)=T$ we have $|Z|/\sqrt T\le C\sqrt{\log T}$ by
\eqref{d:eq:ag}. Consequently \eqref{d:eq:globlag} gives
\begin{equation*}
      |B(x)-A(x)|\le C(1+\log T)^{p/2}T^{1-\beta'}
                    \longrightarrow0 .
\end{equation*}
The two errors in \eqref{d:eq:boundsA} are $O(L^{-1+\eta})=o(1)$.
In physical time the true arrival functions therefore satisfy
\begin{equation}\label{d:eq:timeo}
             |B_0(x)-A_0(x)|=o(1)
                         \quad (|x|\to\infty).
\end{equation}
Here $\beta'>1$ absorbs the polynomial loss in $z$ from
\eqref{d:eq:globlag}, even at the tips.

\subsubsection*{Comparison by time translation}
Bamler and Lai~\cite{BL} compare time translates of geometric
flows by strong avoidance. For the diffuse equation we compare
time translates by the scalar maximum principle on all of $\R^n$.

Fix $a>0$. By \eqref{d:eq:timeo}, at every sufficiently negative
$t$ we have
\begin{equation}\label{d:eq:sets}
 \{u(\cdot,t+a/2)\le G(0)\}\subset\{v(\cdot,t)\le G(0)\}
            \subset\{u(\cdot,t-a/2)\le G(0)\}.
\end{equation}
For $|x|$ large, $|A_0(x)-B_0(x)|<a/2$ and
\begin{align*}
 u(x,t+a/2)\le G(0)&\iff t+a/2\le A_0(x)\\
 &\implies t\le B_0(x)\iff v(x,t)\le G(0)\\
 &\implies t-a/2\le A_0(x)\iff u(x,t-a/2)\le G(0) .
\end{align*}
On the remaining
compact set use local convergence to $-1$ in the past.
Let $d_{u,t}$ and $d_{v,t}$ denote the signed distances to the
corresponding levels, positive on the exterior. For a closed
sublevel $E$ the signed distance is
$\dist(x,E)-\dist(x,E^c)$. The first inclusion therefore gives
$d_{u,t+a/2}\ge d_{v,t}$ everywhere.

Choose a central band $[-\beta_0,\beta_0]$ containing $G(0)$
in its interior, with $W''$ strictly positive on the closures
of the two complementary intervals. We claim
that for all sufficiently early $t$,
$v(x,t)\le u(x,t+a)$ whenever at least one of these two values lies
in the band. Such a point is at bounded physical distance from the
corresponding $G(0)$-sheet by \ref{d:G3} and the single-sheet estimates.

To compare the two profiles, choose a nearest point $y$ on
the sheet known to be nearby. As $t\to-\infty$, both $x$ and
$y$ escape to infinity by \ref{d:G1}. Since either $A_0(y)=t+a$
or $B_0(y)=t$, \eqref{d:eq:timeo} implies
\begin{equation*}
 |x-y|\le C_{\beta_0},\qquad
 \max_{t\le r\le t+a}\max\{|r-A_0(y)|,|r-B_0(y)|\}\le a+o(1).
\end{equation*}
Follow the two levels by normal velocity from $y$ at their
respective arrival times. By \ref{d:G3},
\begin{align*}
 \sup_{t\le r\le t+a}\big(|d_{u,r}(y)|+|d_{v,r}(y)|\big)
   &\le C(a+1)/L(y),\\
 \sup_{t\le r\le t+a}\big(|d_{u,r}(x)|+|d_{v,r}(x)|\big)
   &\le 2|x-y|+C(a+1)/L(y)\le C'_{\beta_0,a}.
\end{align*}
All nearest points thus lie in the same local charts and
$L(x)\asymp L(y)\to\infty$.

Consequently, by the profile estimate and \eqref{d:eq:sets},
\begin{equation*}
    v(x,t)\le G(d_{v,t}(x))+C L(x)^{-2}
          \le u(x,t+a/2)+2C L(x)^{-2}.
\end{equation*}
On $[t+a/2,t+a]$ the same bound keeps $u$ in a fixed
wider band. The profile estimate and \ref{d:G3} give
\begin{equation*}
 u_t(x,r)=-V|\nabla u|(x,r)
 \ge\frac c{L(x)}\left(G'(d_{u,r}(x))-CL(x)^{-2}\right)
 \ge\frac{c'}{L(x)}.
\end{equation*}
Hence
\begin{align*}
 v(x,t)-u(x,t+a)
 &\le2C L(x)^{-2}-\int_{t+a/2}^{t+a}u_t(x,s)\dd s\\
 &\le 2C L(x)^{-2}-c'a/(2L(x))<0
\end{align*}
for all sufficiently early times.

If both values lie outside the band in different wells, a
violation would imply $u(x,t+a)<G(0)<v(x,t)$, contradicting
the first inclusion of \eqref{d:eq:sets} and monotonicity.
Thus on $\{v(x,t)>u(x,t+a)\}$ at early times the two values
belong to the same strictly convex well. For some $\kappa>0$,
\begin{align*}
 (\partial_t-\Delta)(v(x,t)-u(x,t+a))
 &=-W'(v(x,t))+W'(u(x,t+a))\\
 &=-\int_{u(x,t+a)}^{v(x,t)}W''(s)\dd s
 \le-\kappa(v(x,t)-u(x,t+a)).
\end{align*}
Comparison with a spatially constant supersolution, justified by
the vanishing quadratic penalty of Theorem~\ref{s:th:onerigid}, gives
\begin{equation*}
 \sup_x(v(x,t)-u(x,t+a))_+
 \le\ess^{-\kappa(t-t_0)}\sup_x(v(x,t_0)-u(x,t_0+a))_+
 \le 2\ess^{-\kappa(t-t_0)}\xrightarrow[t_0\to-\infty]{}0.
\end{equation*}
Forward comparison and interchange of the solutions yield
\begin{equation*}
 u(x,t-a)\le v(x,t)\le u(x,t+a)
 \qquad(x\in\R^n,\ t\in\R,\ a>0).
\end{equation*}
Letting $a\downarrow0$ proves $v=u$.

\subsubsection*{Symmetry}
An orthogonal transformation preserving the unoriented axial line
preserves the parameter. The transformed solution therefore agrees
with a space-time translate of the original one. At sufficiently
early times the $G(0)$-sublevel is compact, with nonempty
interior and regular boundary. Its volume satisfies
\begin{equation*}
 \frac{d}{dt}|\{u(\cdot,t)\le G(0)\}|
 =\int_{\{u(\cdot,t)=G(0)\}}V\dsig
 =-\int_{\{u(\cdot,t)=G(0)\}}\frac{u_t}{|\nabla u|}\dsig<0.
\end{equation*}
Spatial isometries preserve this volume, so the time shift is zero.
Place the origin at the barycenter of one such sublevel. For any
orthogonal map preserving the unoriented axis the transformed
sublevel has the same barycenter. A translation by $b$ changes it by
\begin{equation*}
 \frac{\displaystyle\int_{\{u(\cdot,t)\le G(0)\}}(x+b)\dd x}
      {|\{u(\cdot,t)\le G(0)\}|}
 -
 \frac{\displaystyle\int_{\{u(\cdot,t)\le G(0)\}}x\dd x}
      {|\{u(\cdot,t)\le G(0)\}|}=b .
\end{equation*}
Hence $b=0$, and all the stated symmetries hold for every time
in this frame.
\end{proof}
\subsection{Angular order of the compact solutions}\label{d:sec:signs}

The symmetries in Theorem~\ref{d:th:relative} identify a fixed
center and axis. We next compare values on each sphere about
that center. In addition to \ref{d:G1}--\ref{d:G3}, we use the
axial slope estimate \eqref{n:eq:neck-az} of
Theorem~\ref{n:th:neck-time},
\begin{equation}\label{d:eq:slope}
  \partial_Z A_0(x)=-\frac{Z}{\log T}(1+o(1))
     \qquad (|Z|\ge c_0\sqrt T,\ T=-A_0(x)\to\infty)
\end{equation}
for every $c_0>0$. We also use the fact that, after rescaling
by $\ell$ about the limiting axis, the bowl has transverse
center zero. Both statements persist after the fixed
change of origin in Theorem~\ref{d:th:relative}. Indeed, the shift
is negligible on scale $\ell$. For \eqref{d:eq:slope} apply the
original estimate with a smaller $c_0$. The spatial shift translates
the argument of $A_0$, and the time shift adds a constant.

\Needspace*{9\baselineskip}
\begin{cor}\label{d:cor:order}
Under these additional conclusions at moving poles, in the
frame of Theorem~\ref{d:th:relative} we have
\begin{equation*}
      u_r>0\quad(r>0),\qquad u_Z>0\quad(Z>0),\qquad
      Z u_r-r u_Z>0\quad(r,Z>0).
\end{equation*}
Thus every solution on the quadratic branch has the order used
in the construction of Section~\ref{p:sec:pro}.
\end{cor}
\begin{proof}
Fix a compact band of levels whose complement lies in the two
strictly convex wells. We first prove all three inequalities on
the band at sufficiently early times. On bounded intervals of
the rescaled axial coordinate, the graph of the centered level
satisfies, in spatial $C^2$,
\begin{equation*}
   {\mathfrak t} g_0\longrightarrow -R Q/4 .
\end{equation*}
For the smooth approximation this follows from \eqref{d:eq:pol}
and the leading expansion of the values. It passes to $g_0$ by
\eqref{d:eq:gtrue} and interpolation with the uniform
$C^{2+\beta}$ estimates, $0<\beta<1$. The same argument applies
at every level $\alpha$ in the band, since the rescaled distance
to the centered graph is $O(T^{-1/2})$ and the radial direction
is uniformly transverse. In fact, interpolation on slightly
smaller sets bounds the $C^2$ difference between the two graphs
by $O(T^{-\beta/(2(2+\beta))})=o({\mathfrak t}^{-1})$.
At $r=\rho_\alpha(Z,t)$, the unique transverse crossing toward
the high exterior phase gives $u_r>0$. By evenness and the
level identity, for $0<Z\le C\sqrt T$,
\begin{align*}
 \partial_Z\rho_\alpha(0,t)&=0,\qquad
 -\partial_{ZZ}\rho_\alpha=\frac{R/2+o(1)}{\sqrt T\log T},\\
 0&=\partial_Z[u(\rho_\alpha(Z,t),Z,t)]
     =u_r\partial_Z\rho_\alpha+u_Z,\\
 \frac{u_Z}{u_r}&=-\int_0^Z\partial_{ZZ}\rho_\alpha(s,t)\dd s
      =\left(\frac R2+o(1)\right)\frac Z{\sqrt T\log T},\\
 0<\frac{r u_Z}{Z u_r}&=\frac{R^2/2+o(1)}{\log T}<1 .
\end{align*}

Next consider any sequence with $Z/\sqrt T\to\infty$ in the
cylindrical case of \ref{d:G3}. Here $r\asymp L$. By symmetry
the normal lies in the radial-axial plane, and its axial component
tends to zero. In any unit direction orthogonal to both the
axis and the radial vector $e_r$, the scaled normal curvature is
$L(N\cdot e_r)/r$. This follows by differentiating the
rotationally symmetric normal along the transverse sphere.
These directions lie in the curved subspace of the limiting
cylinder, where the curvature with respect to the outward normal
is strictly positive. The negative scalar mean curvature fixes
the outward orientation. Thus $N\cdot e_r\to1$.
By \eqref{d:eq:slope},
\begin{align*}
 -\partial_t\rho_{G(0)}
 &=-\frac{V}{N\cdot e_r}\asymp L^{-1},\\
 -\partial_Z\rho_{G(0)}
 &=(\partial_t\rho_{G(0)})(\partial_Z A_0)
 =(-\partial_t\rho_{G(0)})\frac Z{\log T}(1+o(1))
 \asymp\frac{Z}{L\log T}.
\end{align*}
Passing to any central level in the same chart
changes the slope by $O(1/L)$. Indeed, follow the normalized
spatial gradient between the levels. By the profile and normal
estimates in Section~\ref{s:sec:bounded}, the path has bounded
physical length and the normal varies by $O(1/L)$ along it.
Returning to the same axial coordinate in the graph patch
introduces an error of the same order. Since $Z/\log T\to\infty$ and $r\asymp L$,
\begin{align*}
 \frac{u_Z}{u_r}&=-\partial_Z\rho_{G(0)}+O(1/L)
 \asymp \frac{Z}{L\log T},\\
 0<\frac{r u_Z}{Z u_r}&\le\frac{Cr}{L\log T}\to0 .
\end{align*}

Near the positive tip write $Z=h_\alpha(r,t)$, with $u_Z>0$.
For $0\le r\le C\ell$, convergence in spatial $C^2$ to the
centered bowl and \eqref{n:eq:neck-fb} give
\begin{align*}
 \partial_r h_\alpha(0,t)&=0,\qquad
 -\ell\partial_{rr} h_\alpha(r,t)=f''(r/\ell)+o(1),\\
 \frac{u_r}{u_Z}&=-\partial_r h_\alpha(r,t)
 =\frac1\ell\int_0^r(f''(s/\ell)+o(1))\dd s
 = f'(r/\ell)+o(r/\ell)\\
 &\ge \left(\frac1{k}+o(1)\right)\frac r\ell
 >\frac rZ\qquad (r>0),
\end{align*}
since $Z/\ell\to\infty$. At $r=0$ only $u_Z>0$ is needed.
The alternatives in \ref{d:G3} and reflection in $Z=0$ exhaust
the band.

The spatial symmetries give zero lateral data for $u_{x_i}$ on
$x_i>0$, $u_Z$ on $Z>0$ and $Zu_{x_i}-x_i u_Z$ on $x_i,Z>0$.
Differentiation of \eqref{eq:mainAC} gives
\begin{align*}
 (\partial_t-\Delta+W''(u))u_{x_i}
   &=(\partial_t-\Delta+W''(u))u_Z=0,\\
 (\partial_t-\Delta+W''(u))(Zu_{x_i}-x_i u_Z)
   &=-2u_{Zx_i}+2u_{x_iZ}=0,\\
 Zu_{x_i}-x_i u_Z&=\frac{x_i}{r}(Zu_r-r u_Z).
\end{align*}
Write $w$ for any one of these derivatives.
At early times the negative parts are supported in the wells,
where $W''\ge\kappa>0$. They grow at most linearly in space
uniformly in time by the entire gradient bound. The whole-space
heat evolution of $C(1+|x|)$ from $t_0$, multiplied by
$\ess^{-\kappa(t-t_0)}$, bounds each negative part from above
by comparison. This comparison is valid for linear growth by
adding the quadratic penalty used in Theorem~\ref{s:th:onerigid}.
For each of these fields the heat kernel formula gives
\begin{align*}
 \max(-w(x,t),0)
 &\le C\ess^{-\kappa(t-t_0)}\int_{\R^n}
 \frac{\exp(-|x-y|^2/(4(t-t_0)))}{(4\pi(t-t_0))^{n/2}}(1+|y|)\dd y\\
 &\le C'\ess^{-\kappa(t-t_0)}(1+|x|+\sqrt{t-t_0})
 \xrightarrow[t_0\to-\infty]{}0 .
\end{align*}
Forward comparison
and the strong maximum principle give strict positivity in
the interiors for all times, since the fields are already
positive at earlier points in the band. Taking $x_i=r>0$ recovers
the stated radial and angular inequalities.
\end{proof}

\section{Construction of entire solutions and their backward limits}\label{p:sec:pro}

We evolve ellipsoidal initial data and prescribe two intercepts
of a level set. The inequalities preserved by this evolution
determine the shape and multiplicity of each backward limit.
We treat traveling waves separately.

\subsection{The ordered family and two prescribed intercepts}\label{p:sub:ordered}
Use coordinates $x=(x',Z)$, $r=|x'|$ in $\R^n$ with
$n=j+2\ge3$ and $k=n-1$. Recall that the potential is smooth
near $[-1,1]$ and satisfies
\begin{equation}\label{p:eq:w}
 W(\pm1)=W'(\pm1)=0,\qquad W''(\pm1)>0,\qquad W>0\ \text{in }(-1,1).
\end{equation}
To include limits at either well, we allow equality in the
bounds on $u$ and write
\begin{equation}\label{p:eq:ac}
  -1\le u\le1,\qquad u_t=\Delta u-W'(u)
   \quad\text{on }\R^n\times\R .
\end{equation}
As in Sections~\ref{sec:main} and~\ref{s:sec:setup}, we use the
dilations $u_\eps$, the measures $\mu_t^\eps$, the entropy $\E(u)$
at thickness one and the shrinking cylinder
$C_t=\Sph^j(R\sqrt{-t})\times\R$ for $t<0$.
\begin{definition}\label{p:def:pro}
A nonconstant entire solution of \eqref{p:eq:ac} with finite
entropy is \emph{prolate} if it is invariant under $\mathbf{O}(k)$ in $x'$
and reflection in $Z=0$, and satisfies
\begin{equation}\label{p:eq:sign}
 u_t\ge0,\qquad u_r\ge0,\qquad u_Z\ge0,\qquad
 Z u_r-r u_Z\ge0\qquad (r,Z>0).
\end{equation}
This order on spheres allows both full radial symmetry and axial
independence. We make no convexity assumption.
\end{definition}

\begin{theorem}[A trichotomy under order and symmetry]\label{p:th:tri}
Every prolate solution satisfies $u_t>0$ everywhere and $u_r>0$
for $r>0$. It tends locally to $-1$ as $t\to-\infty$ and to
$1$ as $t\to+\infty$. Exactly one of the following cases occurs.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.5em]
\item The solution is radial in all spatial variables. Its
blow-down is the shrinking $k$-sphere of radius $\sqrt{-2kt}$
with multiplicity one.
 \item The solution is independent of $Z$. Its blow-down is
$C_t$ with multiplicity one.
 \item The solution has $u_Z>0$ for $Z>0$,
$Z u_r-r u_Z>0$ for $r,Z>0$, and
$\lim_{|x|\to\infty}u(x,t)=1$ at every time. Its blow-down is
$C_t$ with multiplicity one.
\end{enumerate}
As $\eps\downarrow0$, the measures $\mu_t^\eps$ converge to
$\HH^k$ on the indicated hypersurfaces, locally uniformly for $t<0$
against compactly supported continuous tests. The corresponding
central levels converge locally in $C^{2+\alpha,1+\alpha/2}$,
$0<\alpha<1$, with the $+1$ phase outside. The entropy equals the
normalized Gaussian area of the limiting hypersurface at time $-1$.
\end{theorem}

\begin{theorem}[Prescribed unequal intercepts]\label{p:th:make}
For any $\theta\in(-1,1)$ and $0<b<a<\infty$, there is a
solution in case \textup{(iii)} of Theorem~\ref{p:th:tri} satisfying
\begin{equation}\label{p:eq:pin}
          u(b,0,0)=u(0,a,0)=\theta .
\end{equation}
For fixed $b,\theta$, distinct values of $a$ give inequivalent
solutions up to spatial isometries and time translation. Thus
for fixed $W$ there are uncountably many such solutions.
\end{theorem}

In case \textup{(iii)}, every level $\theta\in(-1,1)$ above the
minimum is a smooth compact connected hypersurface, star-shaped
about the origin. For $x\ne0$ and $\ell>0$,
\begin{align*}
 \ell\,\partial_\ell u(\ell x,t)
    &=(r u_r+Z u_Z)(\ell x,t)>0,\\
 u(0,t)<\theta<\lim_{\ell\to\infty}u(\ell x,t)=1
    &\ \Longrightarrow\ \#\{\ell>0:u(\ell x,t)=\theta\}=1.
\end{align*}
At the minimum the sublevel consists of the origin alone. For levels in a fixed
compact band, Theorem~\ref{n:th:neck-convex} gives strict convexity sufficiently
far in the past.

Taniguchi~\cite{Tan} prescribes the intercepts on
all coordinate axes at a fixed level near the upper well. In
Theorem~\ref{p:th:make} the two distinct radii may
be prescribed at any interior level. We also need finite entropy,
rotational symmetry in the transverse variables and the angular
inequality in \eqref{p:eq:sign}. The construction below preserves
these properties as we vary the aspect ratio of the initial
ellipsoid. The resulting paths will be used again in
Subsection~\ref{r:sec:family} to realize every value of
$\mathscr O$. We prove uniqueness for a given value of $\mathscr O$.
For a pair of intercepts we assert only existence.

\subsection{Static limits and evolution from ellipsoids}\label{p:sec:ellipsoids}

To determine the limits of time translates we first classify
the ordered static solutions. Bounded entire solutions are
smoothly precompact under space-time translations by interior
estimates. The Gaussian bound passes to local limits by
nonnegativity and exhaustion, and the maximum principle applies
to the limiting equation.

\begin{lemma}\label{p:lem:eq}
A static solution of finite entropy with the spatial symmetries
and inequalities of Definition~\ref{p:def:pro} is a constant well.
The same holds for a radial, nondecreasing static solution in
$\R^k$ extended constantly in $Z$.
\end{lemma}
\begin{proof}
First suppose $u_Z=0$. Since $u_r\ge0$, the limit at infinity
exists. If it lies in $(-1,1)$, then for some $R_0>0$,
\begin{equation*}
 \inf_{r\ge R_0} W(u)>0
 \ \Longrightarrow\
 c \ell^{k+1}\le\int_{B_\ell\cap\{r\ge R_0\}}W(u)\dd x
 \le\int_{B_\ell}e_1(u)\dd x\le C\ell^k\qquad(\ell\gg R_0),
\end{equation*}
a contradiction. By the interior derivative estimates and radial symmetry,
\begin{align*}
 &\int_0^\infty u_r(s)\dd s\le2,\qquad
   \|u_{rr}\|_\infty<\infty
   \quad\Longrightarrow\quad \lim_{r\to\infty}u_r=0,\\
 &\frac{d}{dr}\left(\tfrac12 u_r^2-W(u)\right)
   =u_r(u_{rr}-W'(u))=-\frac{j}{r}u_r^2,\\
 &0\le W(u(0))=-j\int_0^\infty\frac{u_r(s)^2}{s}\dd s\le0
   \quad\Longrightarrow\quad u_r\equiv0,\quad u\equiv\pm1 .
\end{align*}

For a general static solution and any bounded axial offset $Z$,
monotonicity and interior compactness give
\begin{equation*}
 \lim_{h\to\infty}u(r,Z+h)=\lim_{h\to\infty}u(r,h)
 \quad\text{in }C^2_{\loc}.
\end{equation*}
The limit has finite entropy by exhaustion and is independent of $Z$.
By the preceding case it equals a constant well. If it is $-1$,
then $-1\le u(r,Z)\le\lim_{h\to\infty}u(r,|Z|+h)=-1$.
If the limit is $1$, then for $0\le\varphi\le\pi/2$,
\begin{equation*}
 \partial_\varphi u(\ell\cos\varphi,\ell\sin\varphi,t)
   =(r u_Z-Zu_r)(\ell\cos\varphi,\ell\sin\varphi,t)\le0 .
\end{equation*}
Integration and reflection across $Z=0$ give
\begin{equation}\label{p:eq:angle}
  u(0,\sqrt{r^2+Z^2},t)\le u(r,Z,t)\le u(\sqrt{r^2+Z^2},0,t).
\end{equation}
In particular, $u(x)\to1$ uniformly as $|x|\to\infty$.
Unless $u\equiv1$, strong comparison gives $u<1$. In the exterior,
\begin{align*}
 \frac{\Delta(1-u)}{1-u}&=\frac{-W'(u)}{1-u}\longrightarrow W''(1)>0,\\
 \frac{\Delta\ess^{-c|x|}}{\ess^{-c|x|}}
   &=c^2-\frac{(n-1)c}{|x|}<\frac{-W'(u)}{1-u}
      \qquad(0<c^2<W''(1),\ |x|\gg1).
\end{align*}
Comparison at the inner boundary and at infinity, followed by
interior estimates, gives $1-u+|\nabla u|\le C\ess^{-c|x|}$.
For $\chi\in C_c^\infty(B_2)$ equal to one on $B_1$,
\begin{align*}
 \diver(e_1(u)\Id-\nabla u\otimes\nabla u)
    &=(W'(u)-\Delta u)\nabla u=0,\\
 \int \chi(x/\ell)\left(\tfrac{n-2}{2}|\nabla u|^2+nW(u)\right)\dd x
    &=-\int(e_1(u)\Id-\nabla u\otimes\nabla u):
        \frac{x\otimes\nabla\chi(x/\ell)}\ell\dd x,\\
 \left|\int(e_1(u)\Id-\nabla u\otimes\nabla u):
        \frac{x\otimes\nabla\chi(x/\ell)}\ell\dd x\right|
    &\le C\int_{B_{2\ell}\setminus B_\ell} e_1(u)\dd x\longrightarrow0 .
\end{align*}
Thus $\int_{\R^n}((n-2)|\nabla u|^2/2+nW(u))\dd x=0$, so $u\equiv1$.
\end{proof}

For a prolate solution, compactness, monotonicity and
Lemma~\ref{p:lem:eq} give
\begin{align*}
 \lim_{\tau\to\pm\infty}u(x,t+\tau)&=\lim_{\tau\to\pm\infty}u(x,\tau)
       \in\{-1,1\},\\
 \lim_{\tau\to-\infty}u(x,\tau)&=-1<u(x,t)<1=\lim_{\tau\to+\infty}u(x,\tau)
\end{align*}
by nonconstancy, strong comparison and forward uniqueness.
For $r>0$ the differentiated equations are
\begin{equation*}
 (\partial_t-\Delta+W''(u))
 \begin{pmatrix}u_t\\u_{x_i}\\u_Z\\Zu_{x_i}-x_i u_Z\end{pmatrix}=0,
 \qquad u_{x_i}=\frac{x_i}{r}u_r,\quad
 Zu_{x_i}-x_i u_Z=\frac{x_i}{r}(Zu_r-r u_Z).
\end{equation*}
Strong comparison on the respective domains of nonnegativity
forces any component with an interior zero to vanish throughout
the past. Rotation, reflection and forward uniqueness extend
the corresponding symmetry to all times. In particular,
\begin{align*}
 u_t\equiv0&\ \Longrightarrow\ u\equiv\pm1,\\
 u_r\equiv0&\ \Longrightarrow\ 0\le r u_Z\le Z u_r=0\ (r,Z>0)
       \ \Longrightarrow\ \E(u)=\infty .
\end{align*}
Thus $u_t>0$ and $u_r>0$ for $r>0$. The two remaining equality
cases are axial independence and full radial symmetry, respectively.

\subsubsection*{Initial data and preservation of order}
Take $R_0>b$ and $R_0\le L_0\le\infty$. Let $d$ denote signed
distance, positive on the exterior, to the boundary of
\begin{equation*}
  K=\{r^2/R_0^2+Z^2/L_0^2\le1\}.
\end{equation*}
For $L_0=\infty$ omit the second term. We solve \eqref{p:eq:ac}
forward from $u^0=G(d+G^{-1}(\theta))$, keeping the same centered
profile $G$. Thus the initial $\theta$-level is $\partial K$.

For $L_0<\infty$, the support formula and Cauchy--Schwarz give
\begin{align*}
 \sup_{y\in K}y\cdot\nu
    &=\sup_{|y|\le1}(R_0y'\cdot\nu'+L_0 y_n\nu_n)
      =\sqrt{R_0^2|\nu'|^2+L_0^2\nu_n^2},\\
 d(x)&=\sup_{|\nu|=1}
   \left(x\cdot\nu-\sqrt{R_0^2|\nu'|^2+L_0^2\nu_n^2}\right).
\end{align*}
For $L_0=\infty$ only $\nu_n=0$ gives finite support. Inside $K$ the largest
inscribed ball centered at $x$ has radius equal to the least
supporting-plane distance. Outside $K$ take the supporting
plane through the nearest point, perpendicular to the segment
from that point to $x$. Thus $d$ is convex and $1$-Lipschitz.
At each differentiability point its gradient equals the slope
of any affine function attaining the supremum there. Hence
$|\nabla d|=1$ almost everywhere. In the sense of distributions,
\begin{equation}\label{p:eq:sub}
 \Delta u^0-W'(u^0)=S(u^0)\Delta d\ge0 .
\end{equation}
To justify the chain rule, mollify the convex distance. For a
mollification $d_i$ and $u_i^0=G(d_i+G^{-1}(\theta))$,
\begin{equation*}
 \Delta u_i^0-W'(u_i^0)
 = S(u_i^0)\Delta d_i+W'(u_i^0)(|\nabla d_i|^2-1).
\end{equation*}
Since $d_i\to d$ locally uniformly and $|\nabla d_i|\le1$,
\begin{align*}
 \Delta d_i\rightharpoonup\Delta d\ge0
   &\ \Longrightarrow\ S(u_i^0)\Delta d_i\rightharpoonup S(u^0)\Delta d,\\
 |\nabla d_i|\to1\ \text{a.e.}
   &\ \Longrightarrow\ W'(u_i^0)(|\nabla d_i|^2-1)\to0
           \quad\text{in }L^1_{\loc}.
\end{align*}

For the heat semigroup $P_t$ and $c\ge\max_{[-1,1]}|W''|$,
\eqref{p:eq:sub} gives
\begin{align*}
 \partial_\tau(\ess^{-c\tau}P_\tau u^0)
   &=\ess^{-c\tau}P_\tau(\Delta u^0-cu^0)
      \ge-\ess^{-c\tau}P_\tau(cu^0-W'(u^0)),\\
 u^0&\le\ess^{-ct}P_tu^0+
     \int_0^t\ess^{-c(t-s)}P_{t-s}(cu^0-W'(u^0))\dd s,\\
 u(\cdot,t)&=\ess^{-ct}P_tu^0+
     \int_0^t\ess^{-c(t-s)}P_{t-s}
       (cu(\cdot,s)-W'(u(\cdot,s)))\dd s .
\end{align*}
Since $0\le c-W''\le2c$, iteration starting at $u^0$ increases
to the unique mild solution bounded above by $1$. At each $x$ choose
a supporting direction $\nu$ attaining the supremum in $d(x)$.
For all $y$,
\begin{align*}
 d(y)&\ge d(x)+(y-x)\cdot\nu,\\
 u^0(y)&\ge G(d(x)+(y-x)\cdot\nu+G^{-1}(\theta)),\\
 \Delta_y G(d(x)+(y-x)\cdot\nu+G^{-1}(\theta))
 &=W'\big(G(d(x)+(y-x)\cdot\nu+G^{-1}(\theta))\big).
\end{align*}
The initial inequality is strict on an open set since $K$ is not
a half-space. Strong comparison at $y=x$ and comparison of time
translates give
\begin{equation*}
 u(x,h)>u^0(x)\quad(h>0)
 \quad\Longrightarrow\quad u(x,t+h)\ge u(x,t)\quad(t\ge0)
 \quad\Longrightarrow\quad u_t\ge0.
\end{equation*}

The symmetries persist. At time zero the radial and axial
inequalities follow by reflecting the support directions into the
positive quadrant. For the angular inequality at finite $L_0$,
write $(r,Z)=\ell(\cos\varphi,\sin\varphi)$. Maximizing over directions
in $x'$ reduces the formula for $d$ to the maximum over
$\psi\in[0,\pi/2]$ of
\begin{equation*}
 \ell\cos(\psi-\varphi)
       -\sqrt{R_0^2\cos^2\psi+L_0^2\sin^2\psi}.
\end{equation*}
For $\ell>0$ and $\psi>\varphi$,
\begin{equation*}
 \ell\cos(\psi-\varphi)<\ell,\qquad
 R_0^2+(L_0^2-R_0^2)\sin^2\psi
 \ge R_0^2+(L_0^2-R_0^2)\sin^2\varphi .
\end{equation*}
Thus each maximizer satisfies $\psi\le\varphi$. At differentiability points,
\begin{align*}
 \partial_\varphi d&=\ell\sin(\psi-\varphi)\le0,\\
 Z u_r^0-r u_Z^0&=-\partial_\varphi u^0=-S(u^0)\partial_\varphi d\ge0.
\end{align*}
For $L_0=\infty$ we have $d=r-R_0$.

For $w=u_{x_i},u_Z,Zu_{x_i}-x_i u_Z$, take respectively
$x_i>0$, $Z>0$, $x_i,Z>0$. The initial derivatives exist almost
everywhere, have at most linear growth and are odd across the
corresponding boundary hyperplanes. Since translations and
rotations leave the heat kernel invariant, differentiation of
the mild equation in distributions gives
\begin{align*}
 (\partial_t-\Delta+c)w&=(c-W''(u))w,\qquad
 w=0\ \text{on the lateral boundary},\\
 w(\cdot,t)&=\ess^{-ct}P_t w(\cdot,0)
   +\int_0^t\ess^{-c(t-s)}P_{t-s}
       \big((c-W''(u(\cdot,s)))w(\cdot,s)\big)\dd s .
\end{align*}
Here $P_t$ acts on the odd extensions. In each reflected coordinate
the Dirichlet kernel has the factor
\begin{equation*}
 (4\pi t)^{-1/2}\left(\ess^{-(x_i-y_i)^2/(4t)}
             -\ess^{-(x_i+y_i)^2/(4t)}\right)\ge0
       \qquad (x_i,y_i>0).
\end{equation*}
Thus $c-W''(u)\ge0$ and $w(\cdot,0)\ge0$ imply $w\ge0$ by iteration.
The iteration converges on bounded time intervals
even for data of linear growth. Indeed,
\begin{align*}
 P_t(1+|x|)&\le1+|x|+C\sqrt t,\\
 (2c)^m P_t(1+|x|)
 \int_{0<s_1<\cdots<s_m<t}\dd s_1\cdots\dd s_m
   &\le C_T^{m+1}(1+|x|)\frac{t^m}{m!}\qquad (0\le t\le T).
\end{align*}

\subsubsection*{Uniform entropy and passage to an entire solution}
The gradient bound $|\nabla u|\le S(u)$ holds from time zero.
Approximate the initial value $d+G^{-1}(\theta)$ of $\xi=G^{-1}(u)$
locally by smooth bounded $1$-Lipschitz functions using truncation
and convolution. For each approximant, comparison with spatially
constant solutions starting at the extreme phase values keeps
$\xi$ bounded on finite time intervals, because an ODE solution
starting strictly between the wells cannot reach a well in finite
time by uniqueness. Its derivatives are bounded there by
regularity for smooth initial data. From \eqref{s:eq:Boeq} and
the maximum principle,
\begin{align*}
 \big(\partial_t-\Delta-2b(\xi)\nabla \xi\cdot\nabla-2b'(\xi)|\nabla \xi|^2\big)
 (1-|\nabla \xi|^2)&=2|D^2\xi|^2\ge0,\\
 1-|\nabla \xi(\cdot,0)|^2\ge0
 &\ \Longrightarrow\ |\nabla u|=S(u)|\nabla \xi|\le S(u).
\end{align*}
This passes to the local smooth limit at positive times.

At time zero $e_1(u^0)=G'(d+G^{-1}(\theta))^2$ almost everywhere
since
\begin{align*}
 |\nabla u^0|^2&=G'(d+G^{-1}(\theta))^2|\nabla d|^2
     =2W(u^0),\\
 e_1(u^0)&=\tfrac12|\nabla u^0|^2+W(u^0)=2W(u^0).
\end{align*}
By coarea, on every ball $B_\ell(y)$
we have, uniformly in $R_0,L_0$,
\begin{equation*}
 \int_{B_\ell(y)} e_1(u^0)=\int_{\R} G'(s+G^{-1}(\theta))^2\,
    \HH^k(\{d=s\}\cap B_\ell(y))\dd s
 \le C_n\sigma \ell^k .
\end{equation*}
Indeed, almost every distance level is the boundary of a convex set.
Partition its regular points by a normal component with absolute
value at least $n^{-1/2}$. The corresponding coordinate projection
has Jacobian at least $n^{-1/2}$. A line with nonzero projection
Jacobian at an intersection crosses the convex boundary there,
so there are at most two such intersections on each line.
Consequently, for almost every $\xi$,
\begin{align*}
 \HH^k(\{d=\xi\}\cap B_\ell(y))&\le2n\sqrt n\,|B_1^k|\ell^k,\\
 \frac1\sigma\int\Gamma_{y,\ell^2}(x,0)e_1(u^0)\dd x
   &\le C\sum_{m=0}^\infty (m+1)^k\ess^{-m^2/4}\le C .
\end{align*}
For the initial trace in Lemma~\ref{s:lem:convex},
\begin{align*}
 \|P_tu^0-u^0\|_{H^1_{\loc}}&\longrightarrow0,\\
 \|\nabla(u(\cdot,t)-P_tu^0)\|_\infty
   &\le C\int_0^t(t-s)^{-1/2}\dd s=2C\sqrt t .
\end{align*}
The uniform gradient bound controls the Gaussian tails.
Lemma~\ref{s:lem:convex} therefore propagates the entropy bound.

For each $R_0,L_0$ the increasing solution tends locally to $1$
by compactness and Lemma~\ref{p:lem:eq}. It satisfies $u_t>0$
at positive times. Otherwise the strong maximum principle applied
to $u_t$ would force $u_t\equiv0$ at all earlier positive times,
contrary to the same lemma.
Since $u^0(b,0)<\theta$, there is a unique $t_0>0$ with
$u(b,0,t_0)=\theta$. For $L_0\ge R_0$, the support formula and
heat comparison give, with $C=\max_{[-1,1]}|W''|$,
\begin{align*}
 d(x)&\le |x|-R_0,\\
 0<u(x,t)+1&\le\ess^{Ct}P_t(u^0+1)(x)\\
 &\le\ess^{Ct}P_t\big(G(|\cdot|-R_0+G^{-1}(\theta))+1\big)(x)
       \longrightarrow0
\end{align*}
locally uniformly on bounded time intervals as $R_0\to\infty$.
Thus $\inf_{L_0\ge R_0}t_0\to\infty$.

For fixed $R_0$ the support formula is continuous in finite $L_0$.
As $L_0\to\infty$, the competitor $\psi=0$ and any maximizer
$\psi$ in the first quadrant give
\begin{align*}
 r-R_0\le d(x)
  &=r\cos\psi+|Z|\sin\psi-\sqrt{R_0^2\cos^2\psi+L_0^2\sin^2\psi}\\
  &\le\min\{r+|Z|-L_0\sin\psi,\ r+|Z|\sin\psi-R_0\},\\
 \sin\psi&\le\frac{R_0+|Z|}{L_0},\qquad
 0\le d(x)-(r-R_0)\le\frac{|Z|(R_0+|Z|)}{L_0}.
\end{align*}
The data converge locally uniformly. For any two corresponding
solutions $u,v$, heat comparison gives
\begin{equation*}
 |u(x,t)-v(x,t)|
   \le\ess^{Ct}P_t|u(\cdot,0)-v(\cdot,0)|(x),
 \qquad C=\max_{[-1,1]}|W''|.
\end{equation*}
Hence the dependence on $L_0$ remains continuous at positive times.
By strict increase, the values at $t_0-\delta$ and $t_0+\delta$
bracket $\theta$ strictly for small $\delta>0$. They continue
to do so for nearby data, proving continuity of $t_0$ up to
both endpoints.

By strong comparison, $u_r>0$ for $r,t>0$. At the two endpoints,
\begin{align*}
 L_0=R_0:\quad &u(0,a,t_0)=u(a,0,t_0)>u(b,0,t_0)=\theta,\\
 L_0=\infty:\quad &u(0,a,t_0)=u(0,0,t_0)<u(b,0,t_0)=\theta .
\end{align*}
By continuity, $u(0,a,t_0)=\theta$ for some $R_0<L_0<\infty$.
Translate $t_0$ to time zero and let $R_0\to\infty$.
Writing $u_i$ for the corresponding sequence, interior regularity
on expanding boxes and a diagonal subsequence give
\begin{align*}
 u_i(x,t+t_{0,i})&\longrightarrow u(x,t)
     \quad\text{in }C^\infty_{\loc}(\R^n\times\R),\\
 u(b,0,0)&=\theta=u(0,a,0),\qquad \E(u)\le C,\\
 u(\cdot,t)\equiv\theta
  &\ \Longrightarrow\ W(\theta)|B_\ell|
      \le\int_{B_\ell} e_1(u(\cdot,t))\dd x\le C\ell^k
      \quad(\ell>0).
\end{align*}
Here the entropy estimate follows by exhaustion. Since $n=k+1$
and $W(\theta)>0$, the last implication excludes constant slices
at height $\theta$. The limit satisfies \eqref{p:eq:ac},
\eqref{p:eq:sign} and both symmetries.
Strict transverse increase and
\eqref{p:eq:pin} exclude both full radial symmetry and axial
independence. This proves existence in Theorem~\ref{p:th:make}
once we establish Theorem~\ref{p:th:tri}.

\subsection{Multiplicity and shape of the backward limit}\label{p:sec:propast}

The order of a prolate solution restricts the support of a backward
limit to a monotone graph of revolution. We use this structure first
to count the sheets and then to analyze the shrinker equation.
\begin{prop}\label{p:prop:past}
All backward dilations of a given prolate solution converge to the
same limit, either the shrinking round sphere or $C_t$, in each case
with multiplicity one.
\end{prop}

\begin{proof}
Fix any sequence of scales tending to infinity and use the
similarity variables of Subsection~\ref{s:sec:plane}. At time
zero the origin lies in a fixed central band since $-1<u(0,0)<1$.
The compactness argument for translations in similarity time
in Subsection~\ref{s:sec:gcompact} gives a subsequence along
which the normalized measures and phases at time $-1$ converge
to $\mu$ and $\one_E$. At every negative time the limits are
the corresponding homothetic copies of this pair, with convergence
locally uniform in time. We work at normalized scale, write $y=(y',z)$
and use $r=|y'|$. In the $i$th translated unit interval choose a
slice where the Gaussian losses are bounded by their integral,
as in the derivation of \eqref{s:eq:stat}. Uniform convergence
gives the same limiting pair on these slices. At the selected
thicknesses $\eps\downarrow0$ all terms below are evaluated at $t=-1$.
By \eqref{s:eq:stat},
\begin{align}
 u_\eps(y,-1)&=u(\eps^{-1}y,-\eps^{-2}),\qquad
 \dd\mu_{-1}^\eps=\frac1\sigma
 \left(\frac{\eps}2|\nabla u_\eps|^2+\frac{W(u_\eps)}{\eps}\right)\dd y,
       \notag\\
 \eps^{-1} S(u_\eps)^2-\eps|\nabla u_\eps|^2
   &\longrightarrow0\quad\text{in }L^1_{\loc},\notag\\
 \Id\,\mu_{-1}^\eps-\frac\eps\sigma\nabla u_\eps\otimes\nabla u_\eps\dd y
   &\rightharpoonup A\mu,\qquad 0\le A\le\Id,\quad\tr A=k,\notag\\
 \int\rho A:\nabla X\dd\mu
   &=\int\rho\,\tfrac y2\cdot X\dd\mu .
 \label{p:eq:st}
\end{align}
Here $\rho=(4\pi)^{-k/2}\ess^{-|y|^2/4}$,
$\int\rho\dd\mu=\E(u)>0$ and $\mu(B_\ell)\le C \ell^k$.
Moreover, $\Phi(u_\eps)\to\one_E$ in $L^1_{\loc}$ and $|D\one_E|\le\mu$.

\subsubsection*{Support and slope}
For bounded axial segments the area bound gives
\begin{equation*}
 \mu(\{r=0,\ |z|\le M\})\le C(1+M/\ell)\ell^k\longrightarrow0
 \qquad(\ell\downarrow0,\ k\ge2).
\end{equation*}
On $r>0$, \eqref{p:eq:sign}, reflection and the gradient bound give
\begin{align*}
 |\partial_z u_\eps|&\le\frac{|z|}r \partial_r u_\eps,\qquad
 |\nabla\Phi(u_\eps)|\le\sqrt{1+z^2/r^2}\,\partial_r\Phi(u_\eps),\\
 0\le e_\eps(u_\eps)-\sigma|\nabla\Phi(u_\eps)|
  &=\frac{(S(u_\eps)-\eps|\nabla u_\eps|)^2}{2\eps}\\
  &\le\frac{S(u_\eps)^2-\eps^2|\nabla u_\eps|^2}{2\eps}
     \longrightarrow0\quad\text{in }L^1_{\loc}.
\end{align*}
For $\chi\ge0$ smooth and compactly supported in $\{r>0\}$, this gives
\begin{align*}
 \int\chi\dd\mu
 &=\lim_{\eps\downarrow0}\frac1\sigma
    \int\chi S(u_\eps)|\nabla u_\eps|\dd y\\
 &\le\lim_{\eps\downarrow0}\frac1\sigma
    \int\chi\sqrt{1+z^2/r^2}\,S(u_\eps)\partial_r u_\eps\dd y\\
 &=-\int_E\diver\!\left(\chi\sqrt{1+z^2/r^2}\,e_r\right)\dd y .
\end{align*}
Together with lower semicontinuity of total variation this yields
\begin{equation}\label{p:eq:dom}
  |D\one_E|\le\mu\le (1+z^2/r^2)^{1/2}\,\partial_r\one_E
       \qquad (r>0).
\end{equation}
Here $\partial_r$ denotes the distributional spatial gradient
paired with the smooth radial unit vector. Since $\mu$ is
nonzero and gives no mass to the axis, the phase is nonconstant.

Let $h_i(z)$ be the radius of $\{u_\eps(\cdot,z,-1)\le0\}$ in
$y'$ on the $i$th selected slice, with radius zero for the empty set.
It is finite. Otherwise, by \eqref{p:eq:angle} and transverse order,
\begin{equation*}
 -1<u(0,0,t)\le u(r,Z,t)\le\lim_{\ell\to\infty}u(\ell,0,t)<1
 \ \Longrightarrow\ c\ell^{k+1}\le\int_{B_\ell}W(u)\dd x\le C\ell^k,
\end{equation*}
a contradiction. For $0\le z_1\le z_2$ we claim
\begin{equation}\label{p:eq:pro}
 0\le h_i(z_1)^2-h_i(z_2)^2\le z_2^2-z_1^2 .
\end{equation}
By axial order $h_i(z_2)\le h_i(z_1)$. If
$h_i(z_1)^2+z_1^2>z_2^2$, the angular order gives
\begin{align*}
 u_\eps\big(\sqrt{h_i(z_1)^2+z_1^2-z_2^2},z_2,-1\big)
   &\le u_\eps(h_i(z_1),z_1,-1)=0,\\
 h_i(z_2)^2&\ge h_i(z_1)^2+z_1^2-z_2^2 .
\end{align*}
Otherwise the latter bound is automatic. By evenness and \eqref{p:eq:pro},
\begin{align*}
 (h_i(0)^2-z^2)_+\le h_i(z)^2&\le h_i(0)^2,\qquad
 |h_i(z_1)^2-h_i(z_2)^2|\le |z_1^2-z_2^2|,\\
 h_i(0)\to0&\ \Longrightarrow\ \one_E=1\ \text{a.e.},\\
 h_i(0)\to\infty&\ \Longrightarrow\ \one_E=0\ \text{a.e.}
\end{align*}
since $0<\Phi(0)<1$ and the limiting phase is binary.
Both alternatives contradict \eqref{p:eq:dom}. After extraction,
\begin{align*}
 h_i^2\to h^2\quad\text{locally uniformly},\qquad
 0<h(0)<\infty,\qquad E&=\{r>h(z)\}\quad\text{a.e.},\\
 |h(z_1)-h(z_2)|&\le\frac{|z_1^2-z_2^2|}{h(z_1)+h(z_2)}
                  \quad(h(z_1)+h(z_2)>0).
\end{align*}

\subsubsection*{Orientation and density}
On each compact patch in $r>0$, the measure bounds
\eqref{p:eq:dom} show that $\mu$ is equivalent to area on this
graph with locally bounded density. The normal pointing into $E$ and the radial derivative of
the limiting phase are
\begin{equation*}
 \nu=\frac{e_r-h'e_n}{\sqrt{1+h'^2}},\qquad
 \nu_r=\frac{1}{\sqrt{1+h'^2}}>0,\qquad
 \partial_r\one_E=\nu_r\,\HH^k\lfloor\{r=h(z)\}.
\end{equation*} At almost every point the graph
has a tangent plane, the density has a Lebesgue value and $A$
has a $\mu$-Lebesgue value. At such a point $y_0$,
\eqref{p:eq:st} gives
\begin{align*}
 &\lambda^{-k}\int\rho A:\nabla X((y-y_0)/\lambda)\dd\mu\\
 &\qquad=\lambda^{1-k}\int\rho\,\tfrac y2\cdot X((y-y_0)/\lambda)\dd\mu
        =O(\lambda).
\end{align*}
On the tangent plane $P_*$ through the translated origin,
the limiting density and Gaussian weight are positive constants.
Thus, for $X(y)=(y\cdot\nu)\psi(y)b$ with $\int_{P_*}\psi\dsig\ne0$,
\begin{align*}
 0&=\int_{P_*}A(y_0):\nabla X\dsig
   =b\cdot A(y_0)\nu\int_{P_*}\psi\dsig\qquad(b\in\R^n),\\
 A\nu=0,\quad 0\le A\le\Id,\quad\tr A=k
   &\ \Longrightarrow\ A=\Id-\nu\otimes\nu .
\end{align*}

Approximate the bounded graph slope in $L^2(\mu)$ by continuous
functions truncated to the same bound. The corresponding unit
normals $b$ satisfy $b_r\ge c>0$ uniformly and $b\to\nu$ in
$L^2(\mu)$ on the patch. For $\chi\ge0$ compactly supported there,
\eqref{p:eq:st} gives
\begin{equation*}
 \lim_{\eps\downarrow0}\left(\int\chi\dd\mu_{-1}^\eps
     -\int\chi\frac{\eps}{\sigma}(b\cdot\nabla u_\eps)^2\dd y\right)
  =\int\chi\big(1-(b\cdot\nu)^2\big)\dd\mu .
\end{equation*}
Since $\partial_r u_\eps\ge0$ and $|\nabla u_\eps|\le\eps^{-1}S(u_\eps)$,
\begin{align*}
 -\sqrt{1-c^2}&\le\frac{\eps\, b\cdot\nabla u_\eps}{S(u_\eps)}\le1,\\
 \frac{|\eps\nabla u_\eps-S(u_\eps)b|^2}{\eps}
 &\le 2S(u_\eps)(\eps^{-1}S(u_\eps)-b\cdot\nabla u_\eps)\\
 &\le\frac4{c^2}\left(\eps^{-1}S(u_\eps)^2
                -\eps(b\cdot\nabla u_\eps)^2\right).
\end{align*}
Using \eqref{p:eq:st} again and Cauchy--Schwarz,
\begin{align*}
 \limsup_{\eps\downarrow0}\int\chi\frac{|\eps\nabla u_\eps-S(u_\eps)b|^2}
                              {\sigma\eps}\dd y
 &\le\frac4{c^2}\int\chi|\nu-b|^2\dd\mu,\\
 \left|\int\chi\,\partial_r\one_E-\int\chi b_r\dd\mu\right|
 &=\lim_{\eps\downarrow0}
   \left|\int\chi\frac{S(u_\eps)}\sigma
          (\partial_r u_\eps-\eps^{-1}S(u_\eps)b_r)\dd y\right|\\
 &\le\frac2c\left(\int\chi\dd\mu\int\chi|\nu-b|^2\dd\mu\right)^{1/2}
        \longrightarrow0 .
\end{align*}
Consequently,
\begin{equation*}
 \nu_r\mu=\partial_r\one_E=\nu_r\,\HH^k\lfloor\{r=h(z)\}
 \quad(r>0),\qquad
 \mu=\HH^k\lfloor\{r=h(z)\}
\end{equation*}
since $\nu_r>0$ and the axis has zero mass.

\subsubsection*{The shrinker equation}
Where $h$ stays positive, take in \eqref{p:eq:st} the field
$X=\xi(z)e_r$ with a compact radial cutoff equal to one
near the graph over $\spt\xi$. Its tangential divergence on
the graph and the weak equation are
\begin{align*}
 (\Id-\nu\otimes\nu):\nabla X
 &=\frac{j\xi}{h}+\frac{(h'e_r+e_n)\cdot\nabla X(h'e_r+e_n)}{1+h'^2}
   =\frac{j\xi}{h}+\frac{h'\xi'}{1+h'^2},\\
 0&=\int\ess^{-(s^2+h^2)/4}h^j
    \left[\left(\frac jh-\frac h2\right)\xi\sqrt{1+h'^2}
                 +\frac{h'\xi'}{\sqrt{1+h'^2}}\right]\dd s,\\
 \left(\ess^{-(z^2+h^2)/4}h^j\frac{h'}{\sqrt{1+h'^2}}\right)'
   &=\ess^{-(z^2+h^2)/4}h^j\sqrt{1+h'^2}\left(\frac jh-\frac h2\right).
\end{align*}
On compact subintervals of $\{h>0\}$ the weight is Lipschitz
and bounded below. Thus
\begin{equation*}
 h\in W^{1,\infty}_{\loc}
 \ \Longrightarrow\ \frac{h'}{\sqrt{1+h'^2}}\in W^{1,\infty}_{\loc}
 \ \Longrightarrow\ h\in C^{1,1}_{\loc}
 \ \Longrightarrow\ h\in C^\infty .
\end{equation*}
Dividing by $\ess^{-(z^2+h^2)/4}h^j/\sqrt{1+h'^2}$ gives
\begin{equation*}
 \frac{h''}{1+h'^2}
    +h'\left(\frac{jh'}h-\frac{z+hh'}2\right)
   =(1+h'^2)\left(\frac jh-\frac h2\right).
\end{equation*}
After cancellation and differentiation we obtain
\begin{equation}\label{p:eq:ode}
  \frac{h''}{1+h'^2}=F=\frac{j}{h}-\frac h2+\frac{zh'}2,\qquad
  F'=-\frac{j h'}{h^2}+\frac{zh''}{2}.
\end{equation}
By evenness and axial order,
\begin{equation*}
 h'(0)=0,\qquad 0\ge h''(0)=\frac j{h(0)}-\frac{h(0)}2
 \quad\Longrightarrow\quad h(0)\ge\sqrt{2j}.
\end{equation*}
Equality gives $h\equiv\sqrt{2j}$ by uniqueness. Otherwise
$F(0)<0$. At a first positive zero of $F$ with $h>0$,
\begin{equation*}
 h'<0,\qquad F'=-jh'/h^2>0,\qquad
 F>0,\ h'\le0\ \Longrightarrow\
 F'=-\frac{jh'}{h^2}+\frac{z(1+h'^2)}2 F>0 .
\end{equation*}
Choose $z_1$ just beyond this zero with $F(z_1)>0$. As long
as $h>0$ and $z\ge z_1$,
\begin{equation*}
 h''(z)\ge F(z_1)>0,\qquad
 h'(z_1)+(z-z_1)F(z_1)\le h'(z)\le0 .
\end{equation*}
Thus the positive graph ends at a finite $z_*$ with bounded slope.
Since $h(z_*)=0$,
\begin{align*}
 h(z)\le C(z_*-z)&\ \Longrightarrow\
 h''(z)\ge \frac{c}{z_*-z}\quad (z\uparrow z_*),\\
 h'(z)-h'(z_1)&\ge c\log\frac{z_*-z_1}{z_*-z}\longrightarrow\infty ,
\end{align*}
a contradiction. Hence $F<0$ throughout. For $0<z_1<z$,
\begin{align*}
 h(z)&\le h(z_1)+(z-z_1)h'(z_1),\qquad h'(z_1)<0,\\
 z_*&\le z_1-h(z_1)/h'(z_1)<\infty,\qquad h(z_*)=0,\\
 \lim_{z\uparrow z_*}h'(z)>-\infty
   &\ \Longrightarrow\ F(z)\to+\infty .
\end{align*}
Thus $h'(z)\to-\infty$ at $z_*$.

At the positive tip write $z=\varphi(r)$ for the inverse
of $r=h(z)$ and set $\varphi(0)=z_*$. For $r>0$,
$\varphi'=1/h'$ and $\varphi''=-h''/h'^3$, so
$\varphi'(r)\to0$ as $r\downarrow0$. Equation \eqref{p:eq:ode}
becomes
\begin{equation*}
 \left(\frac{r^j\varphi'}{\sqrt{1+\varphi'^2}}\right)'
   =r^j\frac{-\varphi+r\varphi'}{2\sqrt{1+\varphi'^2}} .
\end{equation*}
Integrating the flux at the origin gives
\begin{align*}
 \frac{\varphi'(r)}{\sqrt{1+\varphi'(r)^2}}
    &=\frac1{r^j}\int_0^r
       \frac{s^j(-\varphi(s)+s\varphi'(s))}{2\sqrt{1+\varphi'(s)^2}}\dd s
      =-\frac{z_*r}{2(j+1)}+o(r),\\
 \frac{\varphi''}{1+\varphi'^2}
    &=\frac{-\varphi+r\varphi'}2-j\frac{\varphi'}r
       \longrightarrow-\frac{z_*}{2(j+1)}.
\end{align*}
In particular,
\begin{equation*}
 D^2\varphi
   =\varphi'' e_r\otimes e_r+\frac{\varphi'}r(\Id-e_r\otimes e_r)
   \longrightarrow-\frac{z_*}{2(j+1)}\Id .
\end{equation*}
The radial extension is $C^2$ across zero and satisfies
\begin{equation*}
 \left(\Id-\frac{D\varphi\otimes D\varphi}{1+|D\varphi|^2}\right):D^2\varphi
       =\frac{-\varphi+y'\cdot D\varphi}{2}.
\end{equation*}
The coefficients are Lipschitz and uniformly elliptic near zero.
Interior estimates and Schauder bootstrapping give smoothness.
The negative tip is its reflection.

For the resulting closed smooth embedded shrinker,
\begin{equation*}
 y\cdot\nu=\frac{h-zh'}{\sqrt{1+h'^2}}>0,\qquad
 \lim_{z\to\pm z_*} y\cdot\nu=z_*>0 .
\end{equation*}
In the convention of Colding and Minicozzi~\cite{CM}, the scalar
mean curvature equals $y\cdot\nu/2$. The shrinker is complete without
boundary and has polynomial area growth by compactness. Their
classification leaves only round cylinders, planes and spheres.
Compactness forces the
round $k$-sphere, of radius $\sqrt{2k}$ at time $-1$.

Thus every sequence of lengths tending to infinity has a
subsequence with one of the two limiting measures at time $-1$.
Choose a nonnegative compactly supported smooth $\varphi$
vanishing on the sphere and normalized by $\int_{C_{-1}}\varphi\dsig=1$.
Continuity in $\eps$ gives
\begin{equation*}
 \bigcap_{M>0}\overline{\left\{\int\varphi\dd\mu_{-1}^\eps:0<\eps\le M\right\}}
 \quad\text{connected and contained in }\{0,1\}.
\end{equation*}
Thus the limit at $-1$ is unique. Compactness on bounded intervals of
similarity time then gives locally uniform convergence at all
negative times. The Gaussian tails preserve equality between the
limiting Gaussian area and $\E(u)$. The threshold representation
fixes the phase assignment. Theorem~\ref{s:th:single} gives
convergence of the graphs and their velocities and excludes
intermediate levels off the support. Phase convergence thus gives
locally uniform convergence to the respective wells there.
\end{proof}
\subsection{Realization of the three classes}\label{sec:realization}
We have identified the possible backward limits of prolate
solutions. We now distinguish the solutions with these limits
and verify the cylindrical blow-down of the traveling waves.
\subsubsection{The two endpoints and the prolate alternatives}
We begin with a consequence of the product case in
Sections~\ref{n:sec:neck-setup}--\ref{n:sec:neck-bootstrap}.
The key observation is that independence of an added axial
variable rules out the quadratic and linear axial terms.

\begin{corollary}[Classification for a spherical blow-down]\label{p:cor:spherical}
Let $N\ge2$. Suppose $W$ is $C^4$ near $[-1,1]$ and satisfies
\eqref{p:eq:w}. Let $u$ solve \eqref{p:eq:ac} with $n$ replaced
by $N$. Assume that for some sequence $\eps_i\downarrow0$ the
normalized measures of Section~\ref{sec:main} in dimension $N$ satisfy
\begin{equation*}
 \mu_{-1}^{\eps_i}\ \rightharpoonup\
 \HH^{N-1}\lfloor \Sph^{N-1}(\sqrt{2(N-1)})
 \qquad\text{locally in }\R^N .
\end{equation*}
Then all backward dilations converge at negative times to the
shrinking sphere of radius $\sqrt{-2(N-1)t}$ with multiplicity
one. The phases on the two sides are opposite and fixed.
For each choice of exterior phase there is exactly one such
solution up to spatial and temporal translations. It is radial
about a fixed point and tends to the exterior well at spatial
infinity at each time. For exterior phase $+1$, its time
derivative is strictly positive everywhere and its radial
derivative is strictly positive away from the center. Both signs
reverse for exterior phase $-1$.
\end{corollary}
\begin{proof}
A constant solution has either zero energy or a positive constant
energy density at physical scale. Neither gives the stated limit.
Thus $-1<u<1$ by strong comparison and forward uniqueness.

We first verify that the regularity of $W$ suffices for the
arguments of Sections~\ref{s:sec:setup}--\ref{n:sec:neck-bootstrap}.
Near either well $a$ we have
\begin{equation*}
 W(a+h)=h^2\int_0^1(1-s)W''(a+s h)\dd s .
\end{equation*}
Thus $S=\sqrt{2W}$ is $C^2$ up to each endpoint from within
$[-1,1]$, with $S(a+h)=\sqrt{W''(a)}|h|+O(h^2)$. This gives
the profile and its exponential tails. On the profile interval
corresponding to a compact band enlarged slightly within
$(-1,1)$, $b=S'\circ G$ is $C^3$. Since $W'$ is locally
$C^{2,\alpha}$ for $0<\alpha<1$,
interior parabolic estimates give uniform microscopic
$C^{4+\alpha,2+\alpha/2}$ bounds for $u$ and hence for $\xi=G^{-1}(u)$
on such bands.

For \eqref{s:eq:micro} the required estimates on smaller
microscopic cylinders are, in parabolic norms,
\begin{align*}
 \Pp(\xi-l)&=b(\xi)(\nabla \xi+\nabla l)\cdot\nabla(\xi-l),\\
 \|\xi-l\|_{C^{4+\alpha}}&\le C\|\xi-l\|_{L^2}\le C'\delta,\\
 \|q\|_{C^{3+\alpha}}
   &\le C\left(\|q\|_\infty+\||D^2\xi|^2\|_{C^{1+\alpha}}\right)
     \le C'\left(\delta^2+\|\xi-l\|_{C^{3+\alpha}}^2\right)\le C''\delta^2 .
\end{align*}
The first bound follows by the interior $L^2$ to $L^\infty$
estimate and Schauder estimates, since the drift is bounded in
$C^{2+\alpha}$. The coefficients of \eqref{s:eq:Boeq} are bounded
in $C^{1+\alpha}$, giving the second bound. This controls
$\partial_\tau\nabla_X q$ and the first microscopic derivatives of
$(V-H)/\delta$ in \eqref{s:eq:geom}.
For \eqref{s:eq:tail} we also need Lipschitz continuity of
$W''$. The identity \eqref{s:eq:exactD} involves at most
three spatial derivatives.
The cylindrical argument then uses the resulting profile and
speed estimates, weak identities, graph estimates through two
spatial derivatives and comparison. Local $C^{2,1}$ compactness
suffices for translates of solutions.

Extend $u$ constantly in $Z$. In dimension $N+1$,
\begin{align*}
 u_\eps(y,Z,t)&=u(\eps^{-1}y,\eps^{-2}t),\qquad \partial_Z u_\eps=0,\\
 \frac1\sigma\left(\frac{\eps}2|\nabla_{y,Z}u_\eps|^2
    +\frac{W(u_\eps)}{\eps}\right)\dd y\dd Z
 &=\frac1{\sigma\eps}\left(\tfrac12|\nabla u|^2+W(u)\right)
                      (\eps^{-1}y,\eps^{-2}t)\dd y\dd Z
 =\dd\mu_t^\eps(y)\dd Z .
\end{align*}
For $\varphi\in C_c(\R^{N+1})$, Fubini's theorem gives
\begin{align*}
 \int_{\R^{N+1}}\varphi(y,Z)\dd\mu_{-1}^{\eps_i}(y)\dd Z
   &=\int_{\R^N}\left(\int_\R\varphi(y,s)\dd s\right)
                    \dd\mu_{-1}^{\eps_i}(y)\\
   &\longrightarrow\int_{\Sph^{N-1}(\sqrt{2(N-1)})\times\R}
                       \varphi\dd\HH^N,\\
 \int_\R (4\pi r^2)^{-1/2}\exp(-|s-Z_0|^2/(4r^2))\dd s&=1 .
\end{align*}
Thus \eqref{eq:mainhyp} holds for $n=N+1$, $j=N-1$, and the
lift preserves every Gaussian integral.

Proposition~\ref{s:prop:tailfree} and
Corollary~\ref{n:cor:neck-unique} give the entropy and convergence
to the cylinder along all scales, with the added direction as
the unique axis. Test with an axial factor of compact support and
integral one to obtain the claimed spherical convergence, locally
uniformly for negative times. The local graph conclusions descend
as well. At time $-1$ the origin stays away from every fixed
central band in the rescaled solutions for all large lengths.
By continuity in the length, its limiting well is fixed.
Connectedness on each side and the single transverse crossing
give the two opposite phase limits. By reflection of $u$ and
$W$ we may take the exterior phase to be $+1$.

The height of the lift is independent of $z$ even after a
transverse translation. By \eqref{n:eq:neck-neutral} and
\eqref{n:eq:neck-plus},
\begin{equation*}
 0=h(\theta,1,\tau)-h(\theta,0,\tau)=
 \begin{cases}
   R/(4\tau)+o(|\tau|^{-1})&\text{on the quadratic branch},\\
   B\eps+o(\eps)&\text{on the fast branch}.
 \end{cases}
\end{equation*}
Multiplication by $\tau$ in the first case and by $\eps^{-1}$
in the second gives
\begin{equation*}
 0=R/4+o(1)\quad\text{or}\quad 0=B+o(1).
\end{equation*}
Since $R>0$, the fast branch holds with $B=0$. By
Subsection~\ref{n:sec:neck-fast} the solution is unique up to
Euclidean motions and time translation. In the centered frame,
\begin{equation*}
 u(x',Z,t)=u(|x'|,0,t),\qquad u_t>0,\qquad u_r>0\quad(r>0).
\end{equation*}
At each fixed time, the area bound excludes an interior radial limit,
\begin{align*}
 -1<u(0,t)\le\lim_{r\to\infty}u(r,t)<1
 &\ \Longrightarrow\
 c \ell^N\le\int_{B_\ell}W(u)\dd x\le C\ell^{N-1}\quad(\ell\gg1).
\end{align*}
Thus for each $t_0$,
\begin{equation*}
 \sup_{t\ge t_0}|1-u(r,t)|=1-u(r,t_0)\longrightarrow0
                  \qquad(r\to\infty).
\end{equation*}

Any isometry identifying two lifts must preserve the added
direction up to sign, by uniqueness of the limiting axis. It
therefore descends to a transverse isometry. Once the centers
are aligned the remaining rotation or reflection leaves the
radial solution unchanged.

For existence in dimension $N$ with smooth $W$, take $L_0=\infty$
in the construction of Subsection~\ref{p:sec:ellipsoids} in
dimension $N+1$. The same normalization at $(b,0)$ and passage to
$R_0\to\infty$ give a nonconstant prolate solution independent
of $Z$. Its limit in Proposition~\ref{p:prop:past} must be the
cylinder, since its measures are invariant under all translations
in $Z$ and a sphere has no such invariance. The exterior phase
is $+1$ by the order. As above, testing with an axial function
of integral one gives the required solution in $\R^N$.

For $W\in C^4$, the expansion at the wells above shows that
$W(q)/(1-q^2)^2$ extends to a positive $C^2$ function on a
neighborhood of $[-1,1]$. By convolution, approximate this
quotient in $C^2([-1,1])$ by smooth positive
functions $H_i$ and set $W_i(q)=(1-q^2)^2H_i(q)$. Each $W_i$
satisfies \eqref{p:eq:w}. Use the smooth construction with exterior
phase $+1$, center zero and the same normalization
$u_i(b,0)=\theta$ in radial coordinates, with $b>0$ and
$\theta\in(-1,1)$ fixed. By Proposition~\ref{s:prop:tailfree}
all these solutions have the same entropy, the normalized Gaussian
area of the sphere. Since the $W_i'$ are uniformly bounded and
uniformly Lipschitz on $[-1,1]$, interior parabolic estimates
give uniform local H\"older bounds and then uniform local
$C^{2+\alpha,1+\alpha/2}$ bounds for some $\alpha>0$.
A subsequence converges locally in $C^{2,1}$ to an entire
solution for $W$, radial and nondecreasing in radius, with
the same normalization. At any fixed Gaussian pole and earlier slice, Fatou's lemma gives
\begin{align*}
 \int_{-1}^1\sqrt{2W_i(s)}\dd s&\longrightarrow\sigma,\\
 \frac1\sigma\int\Gamma_{y,t_0}(x,t)
          \left(\tfrac12|\nabla u|^2+W(u)\right)\dd x
 &\le\liminf_i\frac1\sigma\int\Gamma_{y,t_0}(x,t)
       \left(\tfrac12|\nabla u_i|^2+W_i(u_i)\right)\dd x\\
 &\le (4\pi)^{-(N-1)/2}\int_{\Sph^{N-1}(\sqrt{2(N-1)})}
                                      \ess^{-|x|^2/4}\dd\HH^{N-1}.
\end{align*}
Thus $0<\E(u)<\infty$, with positivity from $u(b,0)=\theta$.
A constant interior phase has infinite entropy, so the limit
is nonconstant and lies strictly between the wells.

We verify the spherical hypothesis directly for the limiting
solution. Apply the compactness argument for the remote past
in Subsection~\ref{s:sec:gcompact} in dimension $N$, choosing
a band containing the value at $(0,0)$. On the selected slices
in \eqref{s:eq:stat}, at $t=-1$ and $r=|y|>0$,
\begin{align*}
 \nabla u_\eps&=\partial_r u_\eps e_r,\qquad \partial_r u_\eps\ge0,\\
 0\le e_\eps(u_\eps)-\sigma\partial_r\Phi(u_\eps)
   &=\frac{(S(u_\eps)-\eps\partial_r u_\eps)^2}{2\eps}
    \le\frac{S(u_\eps)^2-\eps^2|\nabla u_\eps|^2}{2\eps}
       \longrightarrow0\quad\text{in }L^1_{\loc}.
\end{align*}
By radial order and the area bound,
\begin{align*}
 \mu(\{0\})&\le\lim_{\ell\downarrow0}C\ell^{N-1}=0,\qquad
      \int\rho\dd\mu>0,\\
 \one_E&=\one_{\{r>r_*\}},\qquad
 \mu=\partial_r\one_E=\HH^{N-1}\lfloor\Sph^{N-1}(r_*),
      \qquad 0<r_*<\infty .
\end{align*}
Since $A=\Id-e_r\otimes e_r$, testing \eqref{s:eq:stat} with
$X=y$ near the sphere gives
\begin{equation*}
 0=\int\rho(\tr A-|y|^2/2)\dd\mu
   =\big(N-1-r_*^2/2\big)\int\rho\dd\mu
 \quad\Longrightarrow\quad r_*=\sqrt{2(N-1)}.
\end{equation*}
The exterior phase is $+1$. Negating the solution for
$W(-\,\cdot\,)$ gives the opposite phase.
\end{proof}

We now complete the proofs of Theorems~\ref{p:th:tri}
and~\ref{p:th:make}. Subsection~\ref{p:sec:ellipsoids} gives
strict transverse increase. For a spherical limit apply
Corollary~\ref{p:cor:spherical}. By strict radial increase, the
center is the unique spatial minimum. Central inversion preserves
this minimum, so the center is zero.

In the cylindrical case, Proposition~\ref{p:prop:past} identifies
the axis with that of the prolate coordinates. On the fast branch,
reflection in $Z=0$ and \eqref{n:eq:neck-plus} give
\begin{equation*}
 0=h(\theta,1,\tau)-h(\theta,-1,\tau)
   =2B\eps+o(\eps)\quad\Longrightarrow\quad B=0.
\end{equation*}
Hence the solution is a product.

It remains to consider the quadratic case of Theorem~\ref{n:th:neck-main}.
Theorem~\ref{n:th:neck-oval} gives spatial compactness on forward
half-lines and identifies the outer well. The derivatives $u_Z$
and $Zu_{x_i}-x_i u_Z$ are nonnegative on their respective
half-spaces and quadrants. An interior zero forces equality
throughout the past. Either axial independence or radial symmetry
would then contradict the quadratic asymptotic. The transverse
and reflection symmetries give the claimed strict signs and
complete the trichotomy.

For $a>b$,
\begin{align*}
 \text{full radial symmetry}\quad&\Longrightarrow\quad
   u(0,a,0)=u(a,0,0)>u(b,0,0),\\
 \text{axial independence}\quad&\Longrightarrow\quad
   u(0,a,0)=u(0,0,0)<u(b,0,0).
\end{align*}
Hence \eqref{p:eq:pin} forces case \textup{(iii)}, proving existence
in Theorem~\ref{p:th:make}. Any equivalence between two such
solutions must match their unique spatial minima, by strict
transverse and axial order, and their unoriented axes, by the
unique cylindrical limits. It therefore preserves the equatorial
radius and the absolute axial coordinate about the minima.
For two such solutions
$u,v$ with the same $b,\theta$, the only remaining freedom is
$v(r,Z,t)=u(r,Z,t-c)$. If the axial intercepts are $a$ and $\tilde a$,
then
\begin{align*}
 u(b,0,0)=\theta=v(b,0,0)=u(b,0,-c),\quad u_t>0
    &\ \Longrightarrow\ c=0,\\
 u(0,a,0)=\theta=v(0,\tilde a,0)=u(0,\tilde a,0),\quad u_Z>0
    &\ \Longrightarrow\ a=\tilde a .
\end{align*}
This proves inequivalence for distinct axial intercepts.

The product just constructed is unique after fixing the center
and the normalization at $(b,0)$. To obtain the spherical
endpoint in the same ambient space, use $L_0=R_0$ and the same
normalization. The nonconstant entire limit retains full radial
symmetry, so Theorem~\ref{p:th:tri} gives its spherical blow-down.
Corollary~\ref{p:cor:spherical} and strict increase in time then
give uniqueness of this normalized endpoint as well.

\subsubsection{Traveling waves at a prescribed speed}
Fix $c>0$. We apply the construction of Chen, Guo, Hamel,
Ninomiya and Roquejoffre~\cite[Theorem~1]{CGHNR} in transverse
dimension $k=j+1\ge2$ to $F(q)=W(-q)$. Near the wells,
\begin{equation*}
 F(\pm1+h)=\tfrac12 W''(\mp1)h^2+O(|h|^3)>0
       \qquad(0<|h|\ll1).
\end{equation*}
A smooth cutoff to a positive constant outside $[-1,1]$ therefore
gives a global extension satisfying hypothesis~(A) of~\cite{CGHNR},
\begin{equation*}
 F'\in C^2(\R),\qquad F''(\pm1)>0,\qquad
 F(\pm1)=0<F(q)\quad(q\ne\pm1).
\end{equation*}
For the two reference levels in that construction, choose
$\delta>0$ so that $F''>0$ within $\delta$ of each well, and
a common value strictly between $0$ and
$\min_{[-1+\delta,1-\delta]}F$. The two inner points at this value
lie in the strictly convex intervals and $F$ is larger between them.

\Needspace*{5\baselineskip}
The front takes values in $(-1,1)$. Write it as $-U_c(r,\xi)$
with $\xi=Z-ct$ and set $u(x,t)=U_c(r,Z-ct)$. Since
$F'(-U_c)=-W'(U_c)$,
\begin{align*}
 \Delta u-u_t&=(U_c)_{rr}+\frac jr(U_c)_r+(U_c)_{\xi\xi}
       +c(U_c)_\xi=W'(u),\\
 u_r&=(U_c)_r>0\quad(r>0),\qquad
 u_Z=(U_c)_\xi<0,\qquad u_t=-c\,u_Z>0 .
\end{align*}
By \cite[Theorem~2(i)]{CGHNR}, the radius of the zero level satisfies
$\rho_0(\xi)\sim\sqrt{2j\xi/c}$ as $\xi\to+\infty$.

For the reference level $\alpha$ of $-U_c$ near the upper
well, \cite[Lemma~4.1]{CGHNR} gives
\begin{align*}
 r_\alpha(\xi)&\to\infty,\qquad r_\alpha'(\xi)\to0,\\
 |r_\alpha(\xi+w)-r_\alpha(\xi)|
   &\le |w|\sup_{|\zeta-\xi|\le |w|}|r_\alpha'(\zeta)|\to0,\\
 U_c(r_\alpha(\xi)+d,\xi+w)&\to G(d+G^{-1}(-\alpha))
                \qquad\text{locally uniformly in }(d,w).
\end{align*}
The translated equation has principal part
$\partial_{dd}+\partial_{ww}$ and drift
$c\partial_w+j(r_\alpha(\xi)+d)^{-1}\partial_d$.
Interior elliptic estimates upgrade the convergence to $C^1_{\loc}$.

By strict radial order and $G'>0$,
\begin{align*}
 \rho_{G(0)}(\xi)&=r_\alpha(\xi)-G^{-1}(-\alpha)+o(1),\\
 \rho_0(\xi)&=r_\alpha(\xi)+G^{-1}(0)-G^{-1}(-\alpha)+o(1),\\
 \rho_{G(0)}(\xi)&=\rho_0(\xi)-G^{-1}(0)+o(1)\sim\sqrt{2j\xi/c}.
\end{align*}
Since $|\rho_{G(0)}(\xi)-r_\alpha(\xi)|\le C$ for large $\xi$,
the profile limit and \cite[Lemma~4.2]{CGHNR} yield
\begin{align*}
       U_c(\rho_{G(0)}(\xi)+d,\xi+w)&\longrightarrow G(d)
                \quad\text{locally in }C^1\text{ in }(d,w),\\
     1-|U_c|+|\nabla U_c|&\le C\exp(-a|r-\rho_{G(0)}(\xi)|)
                       \quad(\xi\text{ large})
\end{align*}
for some $a>0$. In particular, since $W(\pm1)=W'(\pm1)=0$,
\begin{align*}
 0\le W(U_c)&\le C(1-|U_c|)^2\le C(1-U_c^2)^2,\\
 \tfrac12|\nabla U_c|^2+W(U_c)
    &\le C\exp(-2a|r-\rho_{G(0)}(\xi)|).
\end{align*}

At time $-1$ set $\xi=c\eps^{-2}+\eps^{-1}z$ and
$r=\rho_{G(0)}(\xi)+d$. Uniformly on compact $z$-intervals,
\begin{align*}
 \eps\rho_{G(0)}(\xi)
    &\sim\sqrt{2j(1+\eps z/c)}\longrightarrow R,\\
 e_\eps(u_\eps)\dd(\eps r)
    &=\eps^{-1}e_1(U_c)(r,\xi)\,\eps\dd d
      =e_1(U_c)(r,\xi)\dd d,\\
 e_1(U_c)(r,\xi)&\longrightarrow\tfrac12G'(d)^2+W(G(d))=G'(d)^2,\\
 (\eps r)^j e_1(U_c)(r,\xi)&\le C(1+|d|)^j\exp(-2a|d|)
       \qquad(d>-\rho_{G(0)}(\xi)).
\end{align*}
For $\varphi\in C_c(\R^n)$, dominated convergence gives
\begin{align*}
 \int\varphi\dd\mu_{-1}^\eps
 &=\frac1\sigma\int_{d>-\rho_{G(0)}(\xi)}
   \varphi\left(\eps r\theta,z\right)
       (\eps r)^j e_1(U_c)(r,\xi)\dd d\dd\theta\dd z\\
 &\longrightarrow\frac{R^j}\sigma\int_{\R}G'(s)^2\dd s
       \int_{\R}\int_{\Sph^j(1)}\varphi(R\theta,z)\dd\theta\dd z
   =\int_{C_{-1}}\varphi\dsig .
\end{align*}

Strict axial monotonicity excludes the product. Since
$\lim_{Z\to+\infty}u(r,Z,t)=-1$ for every fixed $r,t$, each
$G(0)$-sublevel contains an axial ray. This excludes the quadratic
branch. With the axis oriented by $u_Z<0$, the fast branch gives
\begin{equation*}
 -c\,u_Z=u_t=-\frac{R}{2B}u_Z,\qquad
 u_Z<0\quad\Longrightarrow\quad B=\frac{R}{2c}.
\end{equation*}
Uniqueness at this speed follows from Subsection~\ref{n:sec:neck-fast}.

\section{The parameter space and the proof of classification}\label{r:sec:range}

Theorem~\ref{d:th:relative} identifies an oval by comparison
with a reference solution. To obtain an intrinsic parameter we
compare the centered levels at times when their middle radii
agree. The cubic term in the evolution of the quadratic projection
then determines the logarithmic correction in \eqref{eq:mainco}.

\subsection{The normalized family and the range theorem}
Fix the time origin for prolate solutions by imposing
\begin{equation}\label{r:eq:pin}
 u(b,0,0)=\theta,\qquad b>0,\quad -1<\theta<1 .
\end{equation}
We give this family the topology of smooth convergence on compact
subsets of space-time. By Theorem~\ref{p:th:tri}, it consists of
the spherical solution, the product and the prolate ovals. In
Subsection~\ref{sec:realization} we saw that case \textup{(iii)}
of the trichotomy is precisely the quadratic branch within
this class. All members have
$u_t>0$ everywhere and $u_r>0$ off the axis. The ovals and the
product have a cylindrical blow-down of multiplicity one, so
their entropy is $\lambda$.

Write ${\mathfrak t}_0=\log T$ and reserve ${\mathfrak t}$ for the logarithm of the
squared length determined by the middle radius. In the original
time variable,
\begin{equation}\label{r:eq:individual}
 q_u({\mathfrak t}_0)=\frac18\int_\R Q(s)
 \left(\frac{\rho_u(\sqrt T s,-T)}{\sqrt T}-R\right)\dd\gamma_1(s),
 \qquad Q(z)=z^2-2 .
\end{equation}
For each oval and each fixed $c_0>0$, axial monotonicity and
\eqref{n:eq:neck-neutral} give
\begin{align*}
 0\le\frac{\rho_u(\sqrt T z,-T)}{\sqrt T}
 &\le\frac{\rho_u(0,-T)}{\sqrt T}=R+O({\mathfrak t}_0^{-1}),\\
 \int_{|s|>c_0\sqrt{{\mathfrak t}_0}}\!
 |Q(s)|\left|\frac{\rho_u(\sqrt T s,-T)}{\sqrt T}-R\right|\dd\gamma_1(s)
 &\le C(1+\sqrt{{\mathfrak t}_0})\ess^{-c_0^2 {\mathfrak t}_0/4}.
\end{align*}

\begin{theorem}[Expansion and range]\label{r:th:range}
There is a continuous function $\mathscr O$ from the normalized
prolate class to the extended real line. It takes the value
$-\infty$ precisely at the spherical solution and $+\infty$
precisely at the product. For each oval,
\begin{equation}\label{r:eq:ordinary}
 q_u({\mathfrak t}_0)=
  -\frac{R}{4{\mathfrak t}_0}
  -\frac{R(j-5)}4\,\frac{\log {\mathfrak t}_0}{{\mathfrak t}_0^2}
  +\frac R4\,\frac{\mathscr O(u)+1/2}{{\mathfrak t}_0^2}
  +o({\mathfrak t}_0^{-2}).
\end{equation}
The expansion holds for each fixed oval. The uniform estimate
\eqref{r:eq:uniform} holds across the family at every scale
satisfying \eqref{r:eq:invariant}. The restriction
of $\mathscr O$ to normalized ovals is a proper surjection onto
$\R$. In particular, for any reference oval $u$ the relative
coefficient
\begin{equation}\label{r:eq:relative}
 \mathfrak q(v,u)=\lim_{{\mathfrak t}_0\to\infty}
    {\mathfrak t}_0^2\left(q_v({\mathfrak t}_0)-q_u({\mathfrak t}_0)\right)
    =\frac R4\big(\mathscr O(v)-\mathscr O(u)\big)
\end{equation}
takes every real value as $v$ varies over the ovals. A single
Hausdorff limit of the paths obtained by varying the initial
ellipsoid and normalizing by \eqref{r:eq:pin} provides a
connected set realizing all these values.
\end{theorem}

\subsection{Calibration at a physical radius}\label{r:sec:cal}
For $L=\ess^{{\mathfrak t}/2}$ and $\eps=L^{-1}$, let $t_u({\mathfrak t})$ be the unique
time given by
\begin{equation}\label{r:eq:cal}
 u(RL,0,t_u({\mathfrak t}))=G(0) .
\end{equation}
By Theorem~\ref{p:th:tri},
\begin{align*}
 \lim_{t\to\pm\infty}u(RL,0,t)&=\pm1,\qquad u_t(RL,0,t)>0,\\
 t_u'({\mathfrak t})&=-\frac{RL}{2}\frac{u_r}{u_t}(RL,0,t_u({\mathfrak t}))<0 .
\end{align*}
For every member of the normalized family, including the sphere
and the product, set
\begin{align*}
 R+g(z,-{\mathfrak t})&=\frac{\rho_u(Lz,t_u({\mathfrak t}))}{L}
       =\int_0^\infty\one_{\{u(Ls,Lz,t_u({\mathfrak t}))<G(0)\}}\dd s,\\
 q({\mathfrak t})&=\tfrac18\int_\R Q(s)g(s,-{\mathfrak t})\dd\gamma_1(s),\qquad
 a({\mathfrak t})=-4q({\mathfrak t})/R .
\end{align*}
Thus $\tau=-{\mathfrak t}$ increases with physical time. On the interval
where $R+g>0$, evaluate $u$ and its derivatives at
$(L(R+g),Lz,t_u({\mathfrak t}))$. For $z>0$, \eqref{p:eq:sign} yields
\begin{align*}
 u=G(0) &\quad\Longrightarrow\quad u_r g_z+u_Z=0,\qquad
 0\le -g_z=\frac{u_Z}{u_r}\le\frac{z}{R+g},\\
 -2z&\le\partial_z(R+g)^2=-2(R+g)\frac{u_Z}{u_r}\le0 .
\end{align*}
Integration up to the first zero and extension of the radius
by zero give
\begin{align}
 &-R\le g\le0,\qquad g(0,-{\mathfrak t})=0,\qquad
          g(-z,-{\mathfrak t})=g(z,-{\mathfrak t}),\quad g_z\le0\quad(z>0),\label{r:eq:order}\\
 &0\le (R+g(z_1,-{\mathfrak t}))^2-(R+g(z_2,-{\mathfrak t}))^2\le z_2^2-z_1^2
                                  \quad(0\le z_1\le z_2).
                                  \label{r:eq:holder}
\end{align}
Here $g_z\le0$ on the whole half-line in the distributional sense.

For $(u_i,{\mathfrak t}_i)\to(u,{\mathfrak t})$ and $\eta>0$, strict increase in time gives
\begin{align*}
 u(RL,0,t_u({\mathfrak t})-\eta)<G(0)&<u(RL,0,t_u({\mathfrak t})+\eta),\\
 u_i(R\ess^{{\mathfrak t}_i/2},0,t_u({\mathfrak t})-\eta)<G(0)&<u_i(R\ess^{{\mathfrak t}_i/2},0,t_u({\mathfrak t})+\eta)
       \qquad(i\gg1),\\
 |t_{u_i}({\mathfrak t}_i)-t_u({\mathfrak t})|&<\eta\qquad(i\gg1).
\end{align*}
Where $\rho_u>0$ the implicit function theorem applies since
$u_r>0$. At a zero of the radius, for every $\eta>0$,
\begin{align*}
 \rho_u(Lz,t_u({\mathfrak t}))=0
 &\ \Longrightarrow\ u(\eta,Lz,t_u({\mathfrak t}))>G(0)\\
 &\ \Longrightarrow\ 0\le\rho_{u_i}(\ess^{{\mathfrak t}_i/2}z,t_{u_i}({\mathfrak t}_i))<\eta
                   \qquad(i\gg1).
\end{align*}
Thus $g$ is continuous in the solution and scale at each fixed
$z$. The bound $|Qg|\le R|Q|$ gives joint continuity of $a$.

By evenness, monotonicity and $\int s^2\dd\gamma_1(s)=2$,
\begin{align}
 -4R a({\mathfrak t})&=2\int Qg\dd\gamma_1(s)
       =2\int s^2g\dd\gamma_1(s)-4\int g\dd\gamma_1(s)\notag\\
   &=\iint(z^2-y^2)(g(z)-g(y))\dd\gamma_1(z)\dd\gamma_1(y)\le0 .
   \label{r:eq:cov}
\end{align}
Thus $a({\mathfrak t})\ge0$. By continuity and calibration,
\begin{align*}
 a({\mathfrak t})=0&\ \Longleftrightarrow\
 g(\cdot,-{\mathfrak t})\equiv g(0,-{\mathfrak t})=0
 \ \Longleftrightarrow\ u(RL,Z,t_u({\mathfrak t}))=G(0)\quad\forall Z\\
 &\ \Longleftrightarrow\ u\ \text{is the product}
\end{align*}
since $u_Z>0$ for $Z>0$ in the other two cases. On the sphere,
\begin{equation*}
 g(z,-{\mathfrak t})=\sqrt{(R^2-z^2)_+}-R,\qquad
 a({\mathfrak t})=a_{\rm sph}=-\frac1{2R}\int Q(s)\sqrt{(R^2-s^2)_+}\dd\gamma_1(s)>0 .
\end{equation*}
For each oval, compactness of fixed-time sublevels, cylindrical
convergence and dominated convergence give
\begin{align*}
 L\to\infty\ &\Longrightarrow\ t_u({\mathfrak t})\to-\infty,\qquad
 \frac{RL}{\sqrt{-t_u({\mathfrak t})}}=\frac{\rho_u(0,t_u({\mathfrak t}))}{\sqrt{-t_u({\mathfrak t})}}\to R,\\
 g(z,-{\mathfrak t})&=\frac{\rho_u(Lz,t_u({\mathfrak t}))}{L}-R\longrightarrow0
 \quad\Longrightarrow\quad a({\mathfrak t})\longrightarrow0 .
\end{align*}

\subsection{Uniform control on the calibrated branch}\label{r:sec:height}
We work uniformly over sequences of normalized solutions with
\begin{equation}\label{r:eq:small}
      \eps\to0,\qquad a({\mathfrak t})\to0 .
\end{equation}
Hold the pole $(0,p_0)$ fixed, where $p_0=t_u({\mathfrak t})+L^2$.
As in Subsection~\ref{s:sec:gcompact}, evaluate $u$ at
$(x,t)=(\ell y,p_0-\ell^2)$, with
$\xi=-\log(\ell^2/L^2)$ and $\delta=\ell^{-1}=\eps\ess^{\xi/2}$.
At corresponding points we have
\begin{align*}
 \nabla_yu&=\ell\nabla_xu,\qquad
 u_\xi=\ell^2u_t-\tfrac{\ell}{2}y\cdot\nabla_xu,\\
 e=e_\delta(u)&=\ell\left(\tfrac12|\nabla_xu|^2+W(u)\right),\qquad
 D_\delta(u)=\ell^2\left(2W(u)-|\nabla_xu|^2\right).
\end{align*}
The calibrated slice is $\xi=0$. Earlier scales correspond to
$\xi\le0$.

\subsubsection{Cylindrical limits at all earlier scales}
By \eqref{r:eq:order}--\eqref{r:eq:holder}, the calibrated radii
are locally equicontinuous. By \eqref{r:eq:cov}, any locally
uniform limit of $g$ has zero covariance. It is therefore
constant and vanishes at zero. Thus $g\to0$ locally uniformly.

At calibration, for $0<\beta<1$ and fixed $M$,
\begin{align*}
 \min_{[-\beta,\beta]}W\,|B_M\cap\{|u(L\,\cdot\,,t_u({\mathfrak t}))|\le\beta\}|
 &\le\int_{B_M}W(u(Ly,t_u({\mathfrak t})))\dd y\\
 &\le\eps\int_{B_M}e_\eps(u)\dd y\le C_M\eps .
\end{align*}
By the order about the $G(0)$-level and $g\to0$ locally uniformly,
$\Phi(u(L\,\cdot\,,t_u({\mathfrak t})))\to\one_{\{r>R\}}$ in $L^1_{\loc}$.
Since $a({\mathfrak t})\to0$ excludes the sphere, $\E(u)=\lambda$ eventually.
For every subsequential limit $\sigma^{-1}e_\eps(u)\dd y\rightharpoonup\mu$,
\begin{align*}
 \mu&\ge |D\one_{\{r>R\}}|=\HH^k\lfloor C_{-1},\\
 \lambda=\int_{C_{-1}}\rho\dsig&\le\int\rho\dd\mu
   \le\liminf\frac1\sigma\int\rho e_\eps(u)\dd y\le\lambda .
\end{align*}
Since $\rho>0$, $\mu=\HH^k\lfloor C_{-1}$. At the same pole,
\eqref{s:eq:genergy} gives
\begin{equation*}
 0\le\frac1\sigma\int_{-\infty}^0\int\rho\delta
 \left(u_\xi^2+\frac14D_\delta(u)\right)\dd y\dd\xi
 \le\lambda-\left.\frac1\sigma\int\rho e_\eps(u)\dd y\right|_{\xi=0}
 \longrightarrow0 .
\end{equation*}
For any unit interval $I\subset(-\infty,0]$, compact $K$ and
$\phi\in C_c^1(K)$, \eqref{s:eq:genergy} gives, uniformly in $I$,
\begin{align*}
 \int_I\!\int_K\big(\delta|u_\xi||\nabla_yu|
              +\sigma|\partial_\xi\Phi(u)|\big)\dd y\dd\xi
 &\le C_K\left(\int_I\!\int\rho\delta u_\xi^2\dd y\dd\xi\right)^{1/2}
           \left(\int_I\!\int_K e\dd y\dd\xi\right)^{1/2}=o(1),\\
 \sup_{\xi_1,\xi_2\in I}
 \left|\left[\int\phi\rho e\dd y\right]_{\xi_1}^{\xi_2}\right|
 &\le C_\phi\int_I\!\int_K\delta\big(|u_\xi||\nabla_yu|
                     +u_\xi^2+D_\delta(u)\big)\dd y\dd\xi=o(1),\\
 \inf_{\xi\in I}\int\rho\delta\big(u_\xi^2+D_\delta(u)\big)\dd y
 &\le\int_I\!\int\rho\delta\big(u_\xi^2+D_\delta(u)\big)\dd y\dd\xi=o(1).
\end{align*}
For any sequence of earlier scales take $I$ ending at the
selected scale. The last estimate provides a slice on which
\eqref{p:eq:st} holds in the limit. The first two estimates
give the same limiting measure and phase at the endpoint.
The order \eqref{p:eq:sign} and the Gaussian mass $\lambda>0$
persist. The proof of Proposition~\ref{p:prop:past} from
\eqref{p:eq:st} onward gives only two possible limits,
\begin{equation*}
 \HH^k\lfloor C_{-1},\qquad
 \HH^k\lfloor\Sph^k(\sqrt{2k}).
\end{equation*}
Choose $0\le\phi\in C_c^\infty$ supported off the sphere with
$\int_{C_{-1}}\phi\dsig=1$. If the second limit occurred along
$\xi_i\le0$, continuity would give
\begin{equation*}
 \left.\frac1\sigma\int\phi e\dd y\right|_{\xi=\xi_i}\to0,\qquad
 \left.\frac1\sigma\int\phi e\dd y\right|_{\xi=0}\to1,\qquad
 \left.\frac1\sigma\int\phi e\dd y\right|_{\xi=\xi_i'}=\tfrac12
 \quad(\xi_i<\xi_i'<0).
\end{equation*}
Neither limit is possible at $\xi_i'$. This proves cylindrical
convergence at all earlier scales.

\subsubsection{Quantitative control by a maximum over earlier scales}
Keep the pole $(0,p_0)$ fixed. Use the height
$H=J_{1/32}^{1/2}$ and $P=(r^2-R^2)/2$ from
Subsection~\ref{n:sec:neck-mom}, with
\begin{equation*}
 J_d=R^{-2}\av{\ess^{d|y|^2}P^2 e}
    =\frac1{\sigma\lambda R^2}\int \ess^{d|y|^2}P^2\rho e\dd y .
\end{equation*}
With
$d(0)=1/32$, $d'=d-4d^2$, Lemma~\ref{n:lem:neck-wide} gives
for each fixed $B>0$
\begin{equation}\label{r:eq:broaden}
H(\xi+h)\le C_B H(\xi),\qquad
 J_{d(h)}(\xi+h)\le C_B H(\xi)^2\quad(0\le h\le B),
\end{equation}
where $d(h)=(4+28\ess^{-h})^{-1}\uparrow1/4$.
In fact, radial symmetry and \eqref{n:eq:neck-wid} give
\begin{align*}
 e-\delta|\nabla_{y'}u|^2
 &=e-\ell u_r^2
   =\ell\left(W(u)-\tfrac12|\nabla_{x'}u|^2+\tfrac12 u_Z^2\right)
       \in[0,e],\\
 (-2P-2r^2)(e-\delta|\nabla_{y'}u|^2)
  &=(R^2-3r^2)(e-\delta|\nabla_{y'}u|^2)\\
  &\le R^2 e\one_{\{3r^2<R^2\}}\le9P^2 e/R^2,\\
 R^2\frac d{dh}J_{d(h)}(\xi+h)
  &\le\left(2nd(h)+2+9/R^2\right)R^2 J_{d(h)}(\xi+h)
\end{align*}
since $0\le\tr\TT\le ne$ and $D_\delta(u)\ge0$.

The area bound, convergence at all earlier scales and
\eqref{r:eq:broaden} imply
\begin{equation*}
 \sup_{-1\le\xi\le B}H(\xi)
 \le (1+C_B)\sup_{-1\le\xi\le0}H(\xi)=o(1).
\end{equation*}
Suppose $|u(\ell y,p_0-\ell^2)|\le\beta<1$ for some
$0\le\xi\le B$ and $y$ in a fixed compact set disjoint from
$C_{-1}$. At the earlier slice $\xi-h$, $0<h<1$, the
marked-point estimate of Subsection~\ref{n:sub:neck-elem}
has center $\ess^{-h/2}y$ and squared length
$1-\ess^{-h}+\delta(\xi-h)^2$. For fixed small $h$ this length
is comparable to $\sqrt h$ for all sufficiently large indices.
By \eqref{n:eq:neck-growth}, first choosing $M$ large and then
$h$ small, we get
\begin{align*}
 c_\beta&\le Ch^{-k/2}
       \int_{B_{M\sqrt h}(\ess^{-h/2}y)}e(w,\xi-h)\dd w
                   +C\ess^{-cM^2},\\
 \inf_{B_{M\sqrt h}(\ess^{-h/2}y)}|P|&\ge c>0,\qquad
 c_\beta/2\le C h^{-k/2}H(\xi-h)^2=o(1).
\end{align*}
This excludes every fixed central band away from the cylinder.
Continuity from $\xi=0$ fixes the phases on both sides. As on
the calibrated slice, the perimeter lower bound and Gaussian
upper bound give multiplicity one. The area ratios then give
space-time convergence across $\xi=0$.

We claim that at the calibrated scale, uniformly under
\eqref{r:eq:small},
\begin{equation}\label{r:eq:aq}
  \max_{\xi\le0}\ess^{\xi/2}H(\xi)\le C(a({\mathfrak t})+\eps).
\end{equation}
The maximum exists since the height is bounded on the whole
negative half-line and $\ess^{\xi/2}H(\xi)\to0$ as $\xi\to-\infty$.
If the estimate fails, take a sequence for which the ratio of
this maximum to $a({\mathfrak t}_i)+\eps_i$ diverges. At a maximizing time
$\xi_i$ let $d_i=H(\xi_i)>0$. The uniform earlier convergence
and the area ratios give $d_i\to0$. Since the maximum is
$\ess^{\xi_i/2}d_i\le d_i$, we have
\begin{equation}\label{r:eq:record}
 \frac{H(\xi_i+h)}{d_i}\le \ess^{-h/2}
                \quad(h\le-\xi_i),\qquad
 \frac{\eps_i}{d_i}\longrightarrow0 .
\end{equation}
Pass to a subsequence with $-\xi_i\to b\in[0,\infty]$.
On every bounded interval of $h\le b$ the limit is the cylinder
of multiplicity one. If $b<\infty$ the convergence holds on
two-sided neighborhoods of $b$, and \eqref{r:eq:broaden} extends
the bound in \eqref{r:eq:record} there up to a fixed factor.

Let $f_i(z,h)$ be the rescaled $G(0)$ radius minus $R$ at
$\xi_i+h$. Along a subsequence, $f_i/d_i$ converges in
$C^{2,1}_{\rm loc}$ to an even function $f$ solving
\begin{equation*}
 f_h=\cL f,\qquad \cL f=f_{zz}-(z/2)f_z+f .
\end{equation*}
Here $\cL$ is the restriction of the cylindrical operator to
functions independent of the angle. To prove compactness, note
that on each radial line a microscopic interval of width
comparable to $\delta_i$ near the centered level carries a fixed
amount of energy by \eqref{n:eq:neck-profile}. Thus
$f_i^2\le C\int P^2 e\dd s+C\delta_i^2$ locally.
The graph equation in similarity variables is
\begin{equation*}
 (f_i)_h=\tfrac12(R+f_i-z(f_i)_z)
       +\frac{(f_i)_{zz}}{1+(f_i)_z^2}
       -\frac{j}{R+f_i}+E_i .
\end{equation*}
By \eqref{s:eq:speed}, Theorem~\ref{s:th:single} and interpolation,
for some $\alpha>0$,
\begin{align*}
 \|E_i\|_{C^{\alpha/3,\alpha/6}}&\le C\|E_i\|_\infty^{2/3}
       \|E_i\|_{C^{\alpha,\alpha/2}}^{1/3}\le C\delta_i,\\
 \frac{\delta_i}{d_i}&=\frac{\eps_i}{d_i}\ess^{(\xi_i+h)/2}\longrightarrow0,\\
 \left(\partial_h-\frac{\partial_{zz}}{1+(f_i)_z^2}
                    +\frac z2\partial_z\right)\frac{f_i}{d_i}
     &=\left(\frac12+\frac{j}{R(R+f_i)}\right)\frac{f_i}{d_i}
            +\frac{E_i}{d_i}.
\end{align*}
After division by $d_i$ this is a linear equation with uniformly
H\"older coefficients on compact boxes and forcing tending to
zero in a fixed positive H\"older norm. The local $L^2$ bounds
follow from the radial estimate and \eqref{r:eq:record},
with \eqref{r:eq:broaden} for a finite terminal extension.
Iterate the interior $W^{2,1}_p$ estimates and Sobolev embedding
on nested boxes to obtain a supremum bound as in
Lemma~\ref{n:lem:neck-local}. Schauder estimates then give
the asserted compactness. In the limit the coefficient of
$f$ is $1/2+j/R^2=1$.

For each fixed $h\le b$ we have
\begin{equation}\label{r:eq:hl}
 \int \ess^{(R^2+s^2)/32} f(s,h)^2\dd\gamma_1(s)
      =\lim_i\frac{H(\xi_i+h)^2}{d_i^2}.
\end{equation}
At a finite endpoint we may also take $h_i=-\xi_i$ in the limit.
On a fixed annulus about $R$ and on compact axial intervals,
\eqref{n:eq:neck-profile} gives, with all radial integrals over this annulus,
\begin{align*}
 \int e\dd s&=\sigma+o(1),\qquad
 \delta_i e\le C\big(\ess^{-c|r-R-f_i|/\delta_i}+\delta_i^4\big),\\
 \int (s-R-f_i)^2 e\dd s
   &\le C\delta_i^2\int_\R s^2\ess^{-c|s|}\dd s+C\delta_i^3
       =O(\delta_i^2),\\
 \int P^2 e\dd s
   &=\left(Rf_i+\frac12 f_i^2\right)^2\int e\dd s
       +O(d_i\delta_i+\delta_i^2)
      =\sigma R^2 f_i^2+o(d_i^2),\\
 \lambda^{-1}\int_{\Sph^j(1)}R^j\rho(R\theta,z)\dd\theta
   &=(4\pi)^{-1/2}\ess^{-z^2/4}.
\end{align*}
On the same annulus $|P|\le C|r-R|$ and $f_i=O(d_i)$, so
\begin{align*}
 &\int\left|s^j\rho(s\theta,z)\ess^{(s^2+z^2)/32}
          -R^j\rho(R\theta,z)\ess^{(R^2+z^2)/32}\right|P^2e\dd s\\
 &\qquad\le C\int |s-R|^3 e\dd s
 \le C\int\big(|f_i|^3+|s-R-f_i|^2\big)e\dd s
 \le C(d_i^3+\delta_i^2)=o(d_i^2).
\end{align*}

On any fixed compact set outside this annulus, use the ordinary
rescaling of length $\delta_i^{-1}$ at the slice in question.
Each point has a backward box of fixed positive radius in a well
interval, uniformly for large $i$, by two-sided convergence on a
larger neighborhood separated from the cylinder. Since $W$ vanishes
quadratically at the well, \eqref{n:eq:neck-absorb} gives
\begin{equation*}
 \frac{e}{d_i^2}\le\frac{C}{d_i^2\delta_i}\ess^{-c/\delta_i}
       \le C\delta_i^{-3}\ess^{-c/\delta_i}\longrightarrow0 .
\end{equation*}
For the tails in \eqref{r:eq:hl}, \eqref{r:eq:broaden} and
\eqref{r:eq:record} give, at $\xi_i+h$,
\begin{align*}
 \frac1{R^2d_i^2}\av{\one_{\{|y|\ge M\}}\ess^{|y|^2/32}P^2e}
 &\le\ess^{-(d(1)-1/32)M^2}\frac{J_{d(1)}(\xi_i+h)}{d_i^2}\\
 &\le C\ess^{-(d(1)-1/32)M^2}\frac{H(\xi_i+h-1)^2}{d_i^2}\\
 &\le C_h\ess^{-(d(1)-1/32)M^2}\longrightarrow0
        \quad(M\to\infty).
\end{align*}
This proves \eqref{r:eq:hl}.

For a Hermite polynomial $\varphi$ of degree $l$,
\eqref{n:eq:neck-spectrum} and \eqref{r:eq:hl} give
\begin{align*}
 \frac d{dh}\int f\varphi\dd\gamma_1(s)
 &=\int f\cL\varphi\dd\gamma_1(s)
   =(1-l/2)\int f\varphi\dd\gamma_1(s),\\
 \left|\int f(s,0)\varphi(s)\dd\gamma_1(s)\right|
 &\le \ess^{(l/2-1)h}\|f(\cdot,h)\|_2\|\varphi\|_2
 \le \ess^{(l-3)h/2}\|\varphi\|_2\longrightarrow0
 \quad(l\ge4,\ h\to-\infty).
\end{align*}
The first identity holds distributionally by moving the
derivatives onto a compactly supported test in time and a
truncation of $\varphi$ in space. By \eqref{r:eq:hl} the
cutoff errors are $O_\varphi(\ess^{-cM^2})$ on compact time
intervals for a cutoff at $|z|=M$. Evenness and completeness
now give
\begin{equation*}
 f(z,h)=A\ess^h+B_1 Q(z),\qquad
 A^2\ess^{2h}+8B_1^2=\|f(\cdot,h)\|_2^2\le\ess^{-h}.
\end{equation*}
If $b=\infty$, letting $h\to\infty$ gives $A=B_1=0$,
contrary to \eqref{r:eq:hl} at zero. Otherwise
\begin{equation*}
 f(0,b)=A\ess^b-2B_1=0,\qquad
 f_z(z,b)=2B_1z\le0\quad(z>0)
 \quad\Longrightarrow\quad f(z,b)=B_1z^2,\quad B_1<0 .
\end{equation*}
At $h_i=-\xi_i$,
\begin{align*}
 \frac{g(z,-{\mathfrak t}_i)}{d_i}=\frac{f_i(z,h_i)}{d_i}
   &\longrightarrow B_1 z^2\qquad\text{locally uniformly},\\
 \liminf_i\frac{a({\mathfrak t}_i)}{d_i}
   &\ge-\frac{B_1}{4R}\int_1^2\int_3^4
         (z^2-y^2)^2\dd\gamma_1(z)\dd\gamma_1(y)>0
\end{align*}
by \eqref{r:eq:cov}. This contradicts
$\ess^{\xi_i/2}d_i/(a({\mathfrak t}_i)+\eps_i)\to\infty$ and proves \eqref{r:eq:aq}.

\subsubsection{A growing segment and the calibrated evolution}
Let $m\to0$ with $a({\mathfrak t})+\eps\le C m$. Given $A>0$ and $\eta>0$
sufficiently small relative to $A$, we claim that on
$|z|\le A\sqrt{\log(1/m)}$ and each fixed bounded interval of
calibrated time about $-{\mathfrak t}$, the true graph satisfies
\begin{equation}\label{r:eq:gsmall}
 \|g\|_{C^{2+\alpha,1+\alpha/2}}\le C_{A,\eta}m^{1-\eta},
 \qquad
 \|E\|_{C^{\alpha,\alpha/2}}\le C_{A,\eta}\eps
\end{equation}
for some $\alpha>0$. Here $E$ denotes the additive error in the
normalized radial velocity before multiplication by the
calibration factor. The norms are uniform over the bounded
overlapping $z$-intervals covering this growing segment.

Given a fixed bounded interval of similarity time about zero,
choose a delay $B$ larger than its right endpoint. For $\xi$
in the interval, \eqref{r:eq:aq} gives $H(\xi-B)\le C_Bm$.
By \eqref{r:eq:broaden} we have $J_{d(B)}\le C_Bm^2$ throughout
the interval. Increasing $B$ makes $1/4-d(B)$ arbitrarily small.
Return to ordinary coordinates at scale $L$ with times measured
from $p_0$. On any compact time interval in $(-\infty,0)$,
consider boxes of fixed radius centered on the axis at
$|z_i|\le A'\sqrt{\log(1/m)}$. We obtain
\begin{equation}\label{r:eq:polylocal}
 \int_{\rm box}
    (r^2+2jt)^2 e_{\eps}\big(u(L\,\cdot\,,p_0+L^2 t)\big)(y)\dd y
       \le C m^{2-\eta'}
\end{equation}
on every slice for arbitrary $\eta'>0$, provided $B$ is large
enough in terms of the time interval, $A'$ and $\eta'$.
For $\ell=L\sqrt{|t|}$ and $\xi=-\log|t|$,
\begin{align*}
 P(y/\sqrt{|t|})&=\frac{r^2+2jt}{2|t|},\\
 e_\eps\big(u(L\,\cdot\,,p_0+L^2t)\big)(y)
   &=|t|^{-1/2}e(y/\sqrt{|t|},\xi),\\
 \sup_{\rm box}\exp\left((1/4-d(B))|y|^2/|t|\right)
   &\le\exp\left(C(1/4-d(B))(1+|z_i|)^2\right)\le Cm^{-\eta'} .
\end{align*}
Here we choose $A'>A$ to allow for bounded dilations, then
$B$ large enough that $2C(1/4-d(B))(A')^2<\eta'$. We use a
slightly larger time window containing both $-1$ and all
the times needed below, with a fixed earlier margin.

Every sequence of these axially translated boxes has the
unshifted cylinder as its local limit. To see this, repeat the
marked-point test after \eqref{r:eq:broaden}. At any fixed positive
distance from the cylinder, it excludes each compact band of levels
containing $G(0)$. Indeed,
the polynomial in \eqref{r:eq:polylocal} stays bounded away from
zero in a small ball about such a point at a sufficiently small
fixed backward gap. Positive mass in this ball would contradict
\eqref{r:eq:polylocal}. The exclusion holds at all axial centers
between zero and $z_i$, with fixed margins, on a larger time
interval. In particular, it holds on
connected collars about $r=\sqrt{-2jt}\pm c_0$ for small fixed
$c_0>0$. Their signs at $z=0,t=-1$ follow from
\eqref{r:eq:cal} and transverse order. Hence continuity fixes
both signs on the entire collars, including at the translated
center. By allowing all fixed compact bands and all smaller
$c_0$ we get the prescribed phase limit off the cylinder,
even for slices varying with the index.

For each translated sequence and any sequence of such slices
converging to a time $t<0$, use the area ratios to extract a
measure limit on all compact subsets of the translated space.
The argument on the collars applies on each of them, since
\eqref{r:eq:polylocal} holds for every fixed box size.
The variation lower bound gives at least the cylinder area at
time $t$. A Gaussian centered on the translated axis with pole
time zero already reaches the entropy bound $\lambda$ on that
cylinder. Hence the limiting measure equals the full cylinder
area. This proves unit weight with no additional mass. The
uniform area ratios give space-time convergence by integration.

Theorem~\ref{s:th:single} therefore gives uniform estimates in
these boxes, as we see by applying the theorem to any sequence
of counterexamples. Write the radius as $\sqrt{-2jt}+f$.
Combining the profile lower bound on a microscopic interval about
the actual level with \eqref{r:eq:polylocal} gives
\begin{equation*}
   \|f\|_{L^2_{\rm loc}}\le C(m^{1-\eta'/2}+\eps).
\end{equation*}
Indeed, on the microscopic interval about the graph, the
radial energy is bounded below and
$r^2+2jt=2\sqrt{-2jt}\,f+f^2+O(\eps)$.
By \eqref{s:eq:speed} with $\gamma=1/2$,
\begin{align*}
 \left(\partial_t-\frac{\partial_{zz}}{1+f_z^2}\right)f
    &= -\frac j{\sqrt{-2jt}+f}+\frac j{\sqrt{-2jt}}+O(\eps^{3/2})\\
    &=\frac{jf}{\sqrt{-2jt}\,(\sqrt{-2jt}+f)}+O(\eps^{3/2}).
\end{align*}
The graph estimates bound the error in a fixed parabolic
H\"older norm. Interpolating at one sixth of its exponent and
applying interior estimates on smaller boxes gives
\begin{equation*}
 \|f\|_{C^{2+\alpha,1+\alpha/2}}\le C\big(\|f\|_{L^2}+(\eps^{3/2})^{5/6}\big)
      \le C(m^{1-\eta'/2}+\eps)
\end{equation*}
for some $\alpha>0$.

For $\tau$ in a fixed interval about $-{\mathfrak t}$ set
$l(\tau)=\ess^{-(\tau+{\mathfrak t})/2}$ and
$\omega(\tau)=(t_u(-\tau)-p_0)/L^2$. For fixed small $h>0$,
the middle radius in ordinary rescaled coordinates satisfies
\begin{equation*}
 \sqrt{2j(l^2\pm h)}+f(0,-l^2\mp h)
   =Rl\pm\frac{j}{Rl}h+O(h^2)+o(1).
\end{equation*}
Since $u_t,u_r>0$ at the crossing, $-l^2-h<\omega<-l^2+h$.
Thus the crossing lies in the fixed time window above, and
$u(RLl,0,p_0+L^2\omega)=G(0)$ gives
\begin{align*}
 \sqrt{-2j\omega}+f(0,\omega)&=Rl,\qquad
 \omega+l^2=\frac{2Rl f(0,\omega)-f(0,\omega)^2}{2j},\\
 \omega'&=\frac{Rl'}{-j/\sqrt{-2j\omega}+f_t(0,\omega)},\qquad
 \|\omega+l^2\|_{C^{1+\alpha/2}}\le C(m^{1-\eta'/2}+\eps).
\end{align*}
The denominator stays bounded away from zero on the fixed
interval. At $(lz,\omega)$ the chain rule gives
\begin{align*}
 g(z,\tau)&=\frac{f(lz,\omega)-f(0,\omega)}{l},\qquad
 g_z=f_z(lz,\omega),\qquad g_{zz}=l f_{zz}(lz,\omega),\\
 g_\tau&=-\frac{l'}l g+\frac{l'z}{l}f_z(lz,\omega)
        +\frac{\omega'}{l}\big(f_t(lz,\omega)-f_t(0,\omega)\big).
\end{align*}
The velocity error $E$ is $l$ times the ordinary error at
$(lz,\omega)$. On each unit spatial interval about $z_i$,
the change of variables satisfies
\begin{align*}
 |l(\tau)z-l(\tau')z'|+|\omega(\tau)-\omega(\tau')|^{1/2}
  &\le C(1+|z_i|)\big(|z-z'|+|\tau-\tau'|^{1/2}\big),\\
 \|g\|_{C^{2+\alpha,1+\alpha/2}}
  &\le C(1+|z_i|)^3(m^{1-\eta'/2}+\eps),\\
 \|E\|_{C^{\alpha,\alpha/2}}&\le C(1+|z_i|)^3\eps^{5/4}.
\end{align*}
For $|z_i|\le A\sqrt{\log(1/m)}$, $\eta'<\eta$ and
$\eps\le Cm$, these bounds imply \eqref{r:eq:gsmall}.

Set $\beta(\tau)=\ess^\tau\partial_\tau t_u(-\tau)$.
On the graph, evaluate derivatives of $u$ at
$(\ess^{-\tau/2}(R+g),\ess^{-\tau/2}z,t_u(-\tau))$.
Differentiating $u=G(0)$ and using \eqref{eq:mainAC} gives
\begin{align*}
 g_z&=-\frac{u_Z}{u_r},\qquad
 g_{zz}=-\ess^{-\tau/2}
 \frac{u_{ZZ}+2g_z u_{rZ}+g_z^2u_{rr}}{u_r},\\
 g_\tau&=\tfrac12(R+g-zg_z)-\beta\ess^{-\tau/2}\frac{u_t}{u_r},\\
 -\ess^{-\tau/2}\frac{u_t}{u_r}
 &= -\ess^{-\tau/2}\frac{u_{rr}+u_{ZZ}-W'(u)}{u_r}-\frac j{R+g}
  =\frac{g_{zz}}{1+g_z^2}-\frac j{R+g}+E,\\
 E&=\frac{\ess^{-\tau/2}}{u_r}
 \left(W'(u)-\frac{u_{rr}-2g_z u_{rZ}+g_z^2u_{ZZ}}{1+g_z^2}\right),\\
 0=g_\tau(0,\tau)&=\tfrac R2+\beta\big(g_{zz}(0,\tau)-R/2+E(0,\tau)\big).
\end{align*}
Hence
\begin{align}
 g_\tau&=\tfrac12(R+g-zg_z)
       +\beta\left(\frac{g_{zz}}{1+g_z^2}-\frac j{R+g}+E\right),
       \label{r:eq:calpde}\\
 \beta&=\left(1-\frac2R(g_{zz}(0,\tau)+E(0,\tau))\right)^{-1}.
       \label{r:eq:calbeta}
\end{align}
Here $g(0,\tau)=g_z(0,\tau)=0$ and $j/R=R/2$.
By \eqref{r:eq:gsmall}, $\|\beta-1\|_{C^{\alpha/2}_\tau}\le Cm^{1-\eta}$.

\subsection{The cubic recurrence at calibrated slices}\label{r:sec:cubic}

The coefficient of the logarithm in \eqref{r:eq:ordinary} comes from
the cubic term in the recurrence for $a({\mathfrak t})$. We derive this recurrence
for the actual centered level. A cutoff allows us to differentiate
away from the tips, where the radius ceases to be a regular function
of the axial coordinate.

\begin{prop}\label{r:prop:cubic}
There exists $m_0>0$ such that for every normalized solution
and every ${\mathfrak t}$ with $m=a({\mathfrak t})+\ess^{-{\mathfrak t}/16}\le m_0$, we have
the uniform estimate
\begin{equation}\label{r:eq:step}
 a({\mathfrak t}+h)=a({\mathfrak t})-h a({\mathfrak t})^2+
          \big((j-5)h+h^2\big)a({\mathfrak t})^3+O(m^{13/4}),
              \qquad 0\le h\le1 .
\end{equation}
\end{prop}
\begin{proof}
Fix $\eta=1/100$ and $D=20\sqrt{\log(1/m)}$. Choose a smooth
cutoff $\chi_D$ by dilating a fixed even function so that $\chi_D=1$
on $|z|\le D$ and $\chi_D=0$ for $|z|\ge2D$. Set $\wt g=\chi_D g$
and $q_D(\tau)=\frac18\int Q(s)\wt g(s,\tau)\dd\gamma_1(s)$.
By \eqref{r:eq:order},
$|q_D(\tau)-q(-\tau)|\le Cm^{20}$ at every time. Indeed,
$\ess^{-D^2/4}=m^{100}$, so even the $L^2(\gamma_1)$ norm of
any fixed polynomial on $|z|\ge D$ is $O(m^{20})$. Since
$\eps=\ess^{-{\mathfrak t}/2}\le m^8$, \eqref{r:eq:gsmall} with $A=40$
gives the required estimates on $|z|\le2D$ at $\tau=-{\mathfrak t}$.
We may apply that estimate with a smaller loss than $\eta$.
We keep the cutoff fixed throughout the logarithmic time interval
\begin{equation}\label{r:eq:long}
 -{\mathfrak t}-16\log(1/m)\le\tau\le-{\mathfrak t} .
\end{equation}
We first prove that $a(-\tau)\le2m$ throughout \eqref{r:eq:long}.
As long as this bound holds, we can apply \eqref{r:eq:gsmall} with
the same $m$, since $\ess^{\tau/2}\le\eps\le m^8$. Multiply
\eqref{r:eq:calpde} by $\chi_D$ and project onto $Q$. By
self-adjointness and the Gaussian tail bound,
\begin{align*}
 \int Q\cL\wt g\dd\gamma_1(s)&=\int(\cL Q)\wt g\dd\gamma_1(s)=0,\\
 \cL(\chi_Dg)-\chi_D\cL g&=2\chi_D'g_z+(\chi_D''-z\chi_D'/2)g,\\
 \big\|\cL(\chi_Dg)-\chi_D\cL g\big\|_{L^2(\gamma_1)}
       +\left|\int Q\chi_D\dd\gamma_1(s)\right|&\le Cm^{20}.
\end{align*}
Using the expansion below and $\beta-1=O(m^{1-\eta})$,
\begin{align*}
 |\partial_\tau q_D|&\le C(m^{2-2\eta}+m^8+m^{20}),\\
 |a(-\tau)-a({\mathfrak t})|&\le\frac4R\int_\tau^{-{\mathfrak t}}|q_D'(s)|\dd s
     +Cm^{20}\le Cm^{2-2\eta}\log(1/m)=o(m).
\end{align*}
Thus $a(-\tau)\le m+o(m)<2m$, excluding a first exit. Only
the localized projection has been differentiated.

Use $\Pi_-$ for the orthogonal projection in $L^2(\gamma_1)$ onto
the even Hermite modes of degrees at least four.
The equation after the cutoff reads
\begin{align}
 (\partial_\tau-\cL)\wt g&=-\tfrac R2(\beta-1)+N+E_D,\label{r:eq:exp}\\
 N&=(\beta-1)(\wt g''+\wt g/2)-\frac{\beta}{2R}\wt g^2
       +\frac{\beta}{2R^2}\wt g^3-\beta(\wt g')^2\wt g'' .
         \notag
\end{align}
Primes on functions of $z$ denote spatial derivatives. On unit
time intervals the error $E_D$ is $O(m^{4-4\eta})$ in
$C^{\alpha/2}_\tau L^2(\gamma_1)$ and in
$C^{\alpha,\alpha/2}$ on each fixed compact $z$-interval.
For $N$ the corresponding bounds are $O(m^{2-2\eta})$.

On $\spt\chi_D$ the radius is bounded away from zero. The exact
remainders are
\begin{align*}
 -\frac j{R+g}+\frac R2-\frac g2+\frac{g^2}{2R}-\frac{g^3}{2R^2}
   &=-\frac{g^4}{2R^2(R+g)},\\
 \frac{g''}{1+(g')^2}-g''+(g')^2g''
   &=\frac{(g')^4g''}{1+(g')^2}.
\end{align*}
For example, on unit time intervals \eqref{r:eq:gsmall} gives
\begin{align*}
 \|\chi_D g^l-(\chi_Dg)^l\|_{C^{\alpha/2}_\tau L^2(\gamma_1)}
 &\le Cm^{l(1-\eta)}\|\one_{\{|z|\ge D\}}\|_2
     \le Cm^{20}\qquad(l=2,3),\\
 \|E_D\|_{C^{\alpha/2}_\tau L^2(\gamma_1)}
 &\le C\big(m^{4-4\eta}+m^{5-5\eta}+m^8+m^{20}\big).
\end{align*}
All terms with derivatives of $\chi_D$ or with $1-\chi_D$
have the same Gaussian tail bound and vanish on fixed compact
intervals for small $m$.

Let $g_-=\Pi_-\wt g$. Since $Q(0)=-2$ and $\wt g(0)=0$, the
constant component equals $2q_D-g_-(0)$. Thus
\begin{equation}\label{r:eq:decomp}
 \wt g=q_D z^2+g_- - g_-(0).
\end{equation}
On the even stable modes $\cL$ has spectral bound
$-1$, and its semigroup maps $L^2(\gamma_1)$ to $H^1(\gamma_1)$
with norm at most $C(1+t^{-1/2})\ess^{-t}$ at time $t>0$.
In fact the even Hermite modes of degree $l\ge4$ have
eigenvalue $1-l/2$ and
$\int|f'|^2\dd\gamma_1(s)=\int f(1-\cL)f\dd\gamma_1(s)$.
Thus the required multiplier bound is
\begin{equation*}
 \sup_{l\ge4}(1+l/2)^{1/2}\exp(-(l/2-1)t)
 \le C(1+t^{-1/2})\ess^{-t},\qquad t>0,
\end{equation*}
by maximizing $\sqrt y\exp(-ty)$ for $y\ge0$.
At the left endpoint of \eqref{r:eq:long} we have
$\|g_-\|_2\le C m^{1-\eta}$. Since $\Pi_-$ annihilates the constant
in \eqref{r:eq:exp}, Duhamel's formula gives, after time $t$,
\begin{equation*}
 \|g_-\|_{H^1(\gamma_1)}
 \le C(1+t^{-1/2})\ess^{-t}m^{1-\eta}
       +C m^{2-2\eta}.
\end{equation*}
The second term uses the integrability of the same kernel over
$(0,\infty)$. We obtain
\begin{equation}\label{r:eq:p}
 \|g_-\|_{H^1(\gamma_1)}+\|g_-\|_{C^{2+\alpha,1+\alpha/2}_{\rm loc}}
       \le C m^{2-2\eta}
\end{equation}
after an initial delay of $4\log(1/m)$.
For the local estimate first use the $L^2$ bound on slightly
larger fixed intervals. The forcing $\Pi_-(N+E_D)$ is locally
H\"older with norm $O(m^{2-2\eta})$, since subtracting the
constant and $Q$ projections preserves this bound by the
global $C_\tau^{\alpha/2}L^2(\gamma_1)$ estimate. Local
$W^{2,1}_p$ estimates, Sobolev embedding and Schauder estimates
give the second term in \eqref{r:eq:p}. The semigroup estimate
already gives $O(m^{2-2\eta})$ after $3\log(1/m)$, leaving a full
unit interval for the interior estimates. By
\eqref{r:eq:decomp} the second derivative at zero is
$2q_D+O(m^{2-2\eta})$. Substitution in \eqref{r:eq:calbeta}
gives
\begin{equation*}
 \beta-1=4q_D/R+O(m^{2-2\eta}).
\end{equation*}

For $\wt g=q_Dz^2$ the quadratic terms of $N$ equal
\begin{equation*}
 q_D^2\left[\frac4R(2+z^2/2)-\frac{z^4}{2R}\right].
\end{equation*}
Projecting onto the even modes of degree at least four and
adjusting the value at zero yields
\begin{align*}
 \Pi_-\left[\frac4R(2+z^2/2)-\frac{z^4}{2R}\right]
    &=-\frac{z^4-12z^2+12}{2R}=\Pi_-g_2,\\
 g_2&=-\frac{z^4-12z^2}{2R},\qquad
 \cL\Pi_-g_2=-\Pi_-g_2 .
\end{align*}
For $r_2=g_- - q_D^2\Pi_-g_2$ we then have
\begin{equation}\label{r:eq:r}
 (\partial_\tau-\cL)r_2
     =\Pi_-\!\left(N+E_D-q_D^2\left[\frac4R(2+z^2/2)-\frac{z^4}{2R}\right]\right)
       -2q_D\,\partial_\tau q_D\,\Pi_-g_2 .
\end{equation}
We claim that the right side is $O(m^{3-4\eta})$ in
$H^{-1}(\gamma_1)$, the dual of $H^1(\gamma_1)$. For the
term $(\beta-1)g_-''$ and smooth compactly supported tests,
\begin{equation*}
 \left|\int g_-''\phi\dd\gamma_1(s)\right|
 \le\|g_-'\|_2\big(\|\phi'\|_2+\tfrac12\|z\phi\|_2\big),
 \qquad \|z\phi\|_2\le C\|\phi\|_{H^1(\gamma_1)} .
\end{equation*}
Indeed,
\begin{align*}
 \tfrac12\|z\phi\|_2^2&=\int(\phi^2+2s\phi\phi')\dd\gamma_1(s)
    \le\|\phi\|_2^2+\tfrac14\|z\phi\|_2^2+4\|\phi'\|_2^2,\\
 \|(\beta-1)g_-''\|_{H^{-1}(\gamma_1)}
   &\le C|\beta-1|\|g_-'\|_2\le Cm^{3-3\eta},\\
 \|(\beta-1-4q_D/R)q_D(2+z^2/2)\|_2&\le Cm^{3-2\eta}.
\end{align*}
By \eqref{r:eq:decomp} and \eqref{r:eq:p},
\begin{align*}
 \|\wt g-q_Dz^2\|_2
 &\le\|g_-\|_2+|g_-(0)|\le Cm^{2-2\eta},\\
 |\beta-1|\|\wt g-q_Dz^2\|_2
 &\le Cm^{3-3\eta},\\
 \|\wt g^2-q_D^2 z^4\|_2
 &\le(\|\wt g\|_\infty+4D^2|q_D|)\|\wt g-q_Dz^2\|_2
          +q_D^2\|z^4\one_{\{|z|\ge2D\}}\|_2\\
 &\le C(m^{1-\eta}+m\log(1/m))m^{2-2\eta}+Cm^{20}
    \le Cm^{3-3\eta},\\
 \|\wt g^3\|_2+\|(\wt g')^2\wt g''\|_2
       +|q_D\partial_\tau q_D|&\le C(m^{3-3\eta}+m^{3-2\eta}).
\end{align*}
Together these bounds give the claimed estimate for \eqref{r:eq:r}.

On even functions $\Pi_-$ removes only the constant and $Q$
components. These polynomials lie in $H^1(\gamma_1)$, so the
projection is bounded also on $H^{-1}(\gamma_1)$. By duality
the stable semigroup has norm at most
$C(1+t^{-1/2})\ess^{-t}$ from $H^{-1}(\gamma_1)$ to
$L^2(\gamma_1)$. We start \eqref{r:eq:r} at time $4\log(1/m)$
from the left endpoint, when $\|r_2\|_2\le C m^{2-2\eta}$.
After a further time $t>0$ we have
\begin{equation*}
 \|r_2\|_2\le C\ess^{-t}m^{2-2\eta}
 + C m^{3-4\eta}\int_0^t(1+s^{-1/2})\ess^{-s}\dd s .
\end{equation*}
Taking $t\ge4\log(1/m)$ gives the first bound below.
\begin{equation}\label{r:eq:r2}
 \|r_2\|_{L^2(\gamma_1)}\le C m^{3-4\eta},
 \qquad \|r_2\|_{C^2_{\rm loc}}\le C m^{5/2}.
\end{equation}
For the local bound, the unprojected terms of \eqref{r:eq:r}
have supremum norm $O(m^{3-4\eta})$ on each fixed compact
interval by \eqref{r:eq:p}. The low polynomial
coefficients removed by $\Pi_-$ have the same size by the
$H^{-1}$ bound on the corresponding unprojected forcing.
For their time regularity, observe that
\begin{equation*}
 \partial_\tau q_D
    =\tfrac18\int Q(N+E_D)\dd\gamma_1(s) .
\end{equation*}
Both this function and the constant projection of $N+E_D$
have $C^{\alpha/2}_\tau$ norm $O(m^{2-2\eta})$ on unit
intervals by the weighted bound following \eqref{r:eq:exp}.
In particular $q_D$ has $C^{1+\alpha/2}_\tau$ norm $O(m)$.
This also controls the terms with $q_D^2[4(2+z^2/2)/R-z^4/(2R)]$ and
$q_D\partial_\tau q_D\,\Pi_-g_2$. With the local bounds for $N$ and $E_D$, the
full forcing therefore has local $C^{\alpha,\alpha/2}$ norm
at most $C m^{2-2\eta}$. Interpolation at exponent $\alpha/4$
gives $O(m^{5/2})$ since
$\tfrac34(3-4\eta)+\tfrac14(2-2\eta)>5/2$.
Interior parabolic estimates from the $L^2$ bound, followed
by Schauder estimates on smaller cylinders, give the second
bound of \eqref{r:eq:r2} on the final two unit intervals
of \eqref{r:eq:long}. The two delays total $8\log(1/m)$,
leaving $8\log(1/m)$ for the interior estimates. In particular,
\begin{equation}\label{r:eq:beta2}
\beta=1+\frac{4q_D}R+\frac{40q_D^2}{R^2}+O(m^{5/2}).
\end{equation}
Indeed,
\begin{align*}
 \wt g&=q_D z^2+q_D^2g_2+r_2-r_2(0),\\
 g''(0)&=2q_D+q_D^2g_2''(0)+O(m^{5/2})
       =2q_D+12q_D^2/R+O(m^{5/2}),\\
 \beta&=\big(1-4q_D/R-24q_D^2/R^2+O(m^{5/2})\big)^{-1}\\
      &=1+4q_D/R+(24+16)q_D^2/R^2+O(m^{5/2}).
\end{align*}
It remains to control the errors in the $Q$ projection. By
\eqref{r:eq:r2} and two integrations by parts,
\begin{align*}
 \|\wt g-q_Dz^2-q_D^2 g_2\|_2
 &\le\|r_2\|_2+|r_2(0)|\le Cm^{5/2},\\
 \int Q r_2''\dd\gamma_1(s)
 &=\int\big(Q''-sQ'+(s^2/4-1/2)Q\big)r_2\dd\gamma_1(s),\\
 |\beta-1|\left|\int Q\big(r_2''+(r_2-r_2(0))/2\big)\dd\gamma_1(s)\right|
 &\le Cm^{1-\eta}m^{5/2}.
\end{align*}
For $l=2,3$, factor the difference of powers on $|z|\le2D$
and use the Gaussian tail outside. Then
\begin{align*}
 \left|\int Q\big(\wt g^l-(q_Ds^2+q_D^2g_2)^l\big)\dd\gamma_1(s)\right|
 &\le C m^{(l-1)(1-\eta)}\|r_2-r_2(0)\|_2+Cm^{20}\\
 &\le Cm^{7/2-\eta}.
\end{align*}
For the derivative term, \eqref{r:eq:p} gives
\begin{align*}
 \|\wt g'-2q_Dz\|_2&=\|g_-'\|_2\le Cm^{2-2\eta},\\
 \int Q\big((\wt g')^2\wt g''-8q_D^3s^2\big)\dd\gamma_1(s)
 &=-\tfrac13\int(Q'-sQ/2)\big((\wt g')^3-(2q_Ds)^3\big)\dd\gamma_1(s)\\
 &=O\big(m^{2-2\eta}\|\wt g'-2q_Dz\|_2+m^{20}\big)
   =O(m^{4-4\eta}).
\end{align*}
Both $7/2-\eta$ and $4-4\eta$ exceed $13/4$.

For $l\ge1$, integration by parts gives
\begin{align*}
 \int s^{2l}\dd\gamma_1(s)&=2(2l-1)\int s^{2l-2}\dd\gamma_1(s)=(2l)!/l!,\\
 \tfrac18\int Q s^{2l}\dd\gamma_1(s)
   &=\tfrac18\left(\frac{(2l+2)!}{(l+1)!}-2\frac{(2l)!}{l!}\right)
    =\frac{l(2l)!}{2\,(l!)}.
\end{align*}
The moments for $l=1,2,3$ are $1,12,180$. In particular,
\begin{align*}
 \frac18\int Q\left[-\frac{s^2g_2}{R}+\frac{s^6}{2R^2}\right]\dd\gamma_1(s)
 &=\frac{180-6\cdot12}{R^2}=\frac{108}{R^2},\\
 \frac18\int Q\,\frac4R\left(g_2''+\frac{g_2}{2}-\frac{s^4}{2R}\right)
                       \dd\gamma_1(s)
 &=\frac4{R^2}(-6+0-6)=-\frac{48}{R^2},\\
 \frac18\int Q\,\frac{40}{R^2}\left(2+\frac{s^2}2\right)\dd\gamma_1(s)
 &=\frac{20}{R^2}.
\end{align*}
Substitution of \eqref{r:eq:beta2} in \eqref{r:eq:exp} yields
\begin{align*}
 \partial_\tau q_D
 &=\tfrac18\int Q(N+E_D)\dd\gamma_1(s)\\
 &=\frac{2-6}{R}q_D^2+
    \left(\frac{108-48+20}{R^2}-8\right)q_D^3+O(m^{13/4})\\
 &=-\frac4R q_D^2+\left(\frac{80}{R^2}-8\right)q_D^3+O(m^{13/4}).
\end{align*}
Since $a_D({\mathfrak t})=-4q_D(-{\mathfrak t})/R$ and $R^2=2j$,
\begin{align*}
 \partial_{\mathfrak t} a_D&=\frac4R(\partial_\tau q_D)(-{\mathfrak t})
   =-a_D^2-\frac{R^2}{16}(80/R^2-8)a_D^3+O(m^{13/4})\\
   &=-a_D^2+(j-5)a_D^3+O(m^{13/4}).
\end{align*}
For $0\le h\le1$, successive integration gives
\begin{align*}
 a_D({\mathfrak t}+h)&=a_D({\mathfrak t})+O(m^2)=a_D({\mathfrak t})-h a_D({\mathfrak t})^2+O(m^3),\\
 a_D({\mathfrak t}+h)^2&=a_D({\mathfrak t})^2-2h a_D({\mathfrak t})^3+O(m^4),\\
 a_D({\mathfrak t}+h)^3&=a_D({\mathfrak t})^3+O(m^4),\\
 a({\mathfrak t}+h)-a({\mathfrak t})
   &=\int_0^h\big[-a({\mathfrak t})^2+(j-5+2s)a({\mathfrak t})^3\big]\dd s
          +O(m^{13/4})\\
   &=-h a({\mathfrak t})^2+\big((j-5)h+h^2\big)a({\mathfrak t})^3+O(m^{13/4}),
\end{align*}
using $|a_D-a|\le Cm^{20}$ at the endpoints.
\end{proof}

\subsection{Continuity and the two ends of the parameter line}\label{r:sec:continuity}
The quadratic term in the recurrence suggests taking the
reciprocal of $a$. To cancel the nonsummable contribution of
the cubic term, we add a logarithmic correction and set
\begin{equation*}
 B(x)=x^{-1}-(j-5)\log x\quad (x>0).
\end{equation*}
Choose $0<a_0<\min\{a_{\rm sph}/2,m_0/2\}$ sufficiently small
that $1-2a_0>\ess^{-1/16}$ and the estimates below hold. The region
\begin{equation}\label{r:eq:invariant}
    \ess^{-{\mathfrak t}/16}\le a({\mathfrak t})\le a_0
\end{equation}
is preserved by increasing ${\mathfrak t}$ in unit steps. Indeed, in this region
$m\le2a({\mathfrak t})$, and Proposition~\ref{r:prop:cubic} gives
\begin{equation}\label{r:eq:discrete}
 a({\mathfrak t}+1)=a({\mathfrak t})-a({\mathfrak t})^2+(j-4)a({\mathfrak t})^3+O(a({\mathfrak t})^{13/4}).
\end{equation}
For $a_0$ small the cubic term and remainder have absolute sum
at most $a({\mathfrak t})^2/2$. Thus
\begin{equation*}
 \ess^{-({\mathfrak t}+1)/16}<a({\mathfrak t})(1-2a({\mathfrak t}))\le a({\mathfrak t}+1)
   \le a({\mathfrak t})(1-a({\mathfrak t})/2)<a_0 .
\end{equation*}
For $0\le h\le1$ divide \eqref{r:eq:step} by $a=a({\mathfrak t})$ to get
\begin{equation*}
 \frac{a({\mathfrak t}+h)}{a}=1-ha+((j-5)h+h^2)a^2+O(a^{9/4}) .
\end{equation*}
Inverting cancels the term $h^2a^2$, so
\begin{equation*}
 \frac1{a({\mathfrak t}+h)}-\frac1a=h-(j-5)ha+O(a^{5/4}),\qquad
 \log\frac{a({\mathfrak t}+h)}a=-ha+O(a^2).
\end{equation*}
The terms linear in $a$ cancel in the increment of $B$.
In particular
\begin{equation}\label{r:eq:B}
 B(a({\mathfrak t}+1))-B(a({\mathfrak t}))=1+O(a({\mathfrak t})^{5/4}).
\end{equation}
By decreasing $a_0$ we have $1/a({\mathfrak t}+1)-1/a({\mathfrak t})\ge1/2$. Iteration
gives $a({\mathfrak t}+i)\le(a({\mathfrak t})^{-1}+i/2)^{-1}$ at nonnegative integers $i$.
For $a=a({\mathfrak t})$ the integral test yields
\begin{equation*}
 \sum_{i\ge0}(a^{-1}+i/2)^{-5/4}
 \le a^{5/4}+\int_0^\infty (a^{-1}+s/2)^{-5/4}\dd s
 = a^{5/4}+8a^{1/4}.
\end{equation*}
Thus the errors in \eqref{r:eq:B} are absolutely summable, with
sum at most $Ca^{1/4}$. The uniform estimate
$B(a({\mathfrak t}+h))-B(a({\mathfrak t}))=h+O(a^{5/4})$ shows that the same limit holds
between consecutive integer steps. Hence
\begin{equation}\label{r:eq:invariant2}
 \mathscr O(u)=\lim_{{\mathfrak t}\to\infty}\big(B(a({\mathfrak t}))-{\mathfrak t}\big)
\end{equation}
exists whenever \eqref{r:eq:invariant} holds once, with
\begin{equation}\label{r:eq:uniform}
 \left|\mathscr O(u)-\big(B(a({\mathfrak t}))-{\mathfrak t}\big)\right|
        \le C a({\mathfrak t})^{1/4}
          \quad\text{at every scale satisfying \eqref{r:eq:invariant}} .
\end{equation}
All constants in \eqref{r:eq:uniform} are independent of the solution.
To see that every oval enters this range, we prove
$a({\mathfrak t})\sim1/{\mathfrak t}$ for each fixed oval. At $Z=0$, the expansion
\eqref{n:eq:neck-neutral} gives
\begin{equation*}
 L=\sqrt T\big(1+1/(2{\mathfrak t}_0)+o(1/{\mathfrak t}_0)\big),
 \qquad {\mathfrak t}_0=\log T,\qquad T=-t_u({\mathfrak t}).
\end{equation*}
For fixed $0<c_0<\sqrt2$, \eqref{n:eq:neck-neutral} and \eqref{n:eq:neck-gbounds} give
\begin{align*}
 {\mathfrak t}&={\mathfrak t}_0+2\log(L/\sqrt T)={\mathfrak t}_0+O(1/{\mathfrak t}_0),\\
 {\mathfrak t}g(z,-{\mathfrak t})&={\mathfrak t}\left[\frac{\rho_u(Lz,-T)}L-R\right]
   \longrightarrow -\frac R2-\frac R4 Q(z)=-\frac R4z^2,\\
 {\mathfrak t}|g(z,-{\mathfrak t})|&\le C(1+z^2)\qquad (|z|\le c_0\sqrt {\mathfrak t}),\\
 {\mathfrak t}\int_{|s|>c_0\sqrt {\mathfrak t}}|Qg|\dd\gamma_1(s)
   &\le R{\mathfrak t}\int_{|s|>c_0\sqrt {\mathfrak t}}|Q|\dd\gamma_1(s)=o(1),\\
 {\mathfrak t}a({\mathfrak t})&=-\frac4R {\mathfrak t}q({\mathfrak t})\longrightarrow
     \frac18\int s^2Q\dd\gamma_1(s)=1 .
\end{align*}
Consequently each oval satisfies
\eqref{r:eq:invariant} strictly at arbitrarily large ${\mathfrak t}$, with
an entry scale that may depend on the oval.

For ovals $u_i\to u$ fix a large ${\mathfrak t}$ with strict inequalities
in \eqref{r:eq:invariant}. They persist for large $i$ by
continuity of the calibrated moment. By \eqref{r:eq:uniform},
\begin{align*}
 |\mathscr O(u_i)-\mathscr O(u)|
 &\le |B(a_i({\mathfrak t}))-B(a({\mathfrak t}))|+C(a_i({\mathfrak t})^{1/4}+a({\mathfrak t})^{1/4}),\\
 \limsup_i|\mathscr O(u_i)-\mathscr O(u)|
 &\le2Ca({\mathfrak t})^{1/4}\longrightarrow0\qquad ({\mathfrak t}\to\infty).
\end{align*}

For a sequence of ovals converging to either endpoint we choose
${\mathfrak t}_i\to\infty$ by a diagonal argument, using convergence of the
moments at each positive integer.
\begin{itemize}
\item At the product, $a_i({\mathfrak t})\to0$ for each fixed ${\mathfrak t}$. Choose
${\mathfrak t}_i$ so that $a_i({\mathfrak t}_i)<\ess^{-{\mathfrak t}_i/16}$. Since
$\lim_{{\mathfrak t}\to\infty}{\mathfrak t}a_i({\mathfrak t})=1$, continuity and \eqref{r:eq:uniform}
give
\begin{align*}
 &\exists\,{\mathfrak t}_i'\ge {\mathfrak t}_i,\qquad a_i({\mathfrak t}_i')=\ess^{-{\mathfrak t}_i'/16}<a_0,\\
 &\mathscr O(u_i)=\ess^{{\mathfrak t}_i'/16}+(j-5){\mathfrak t}_i'/16-{\mathfrak t}_i'
           +O(\ess^{-{\mathfrak t}_i'/64})\longrightarrow+\infty .
\end{align*}
\item At the spherical solution,
$a_i({\mathfrak t})\to a_{\rm sph}>2a_0$ for each fixed ${\mathfrak t}$.
Choose ${\mathfrak t}_i$ so that $a_i({\mathfrak t}_i)>a_0$. Now $a_i({\mathfrak t})\to0$ for
each fixed $i$, so
\begin{align*}
 &\exists\,{\mathfrak t}_i'\ge {\mathfrak t}_i,\qquad a_i({\mathfrak t}_i')=a_0>\ess^{-{\mathfrak t}_i'/16},\\
 &\mathscr O(u_i)=B(a_0)-{\mathfrak t}_i'+O(a_0^{1/4})\longrightarrow-\infty .
\end{align*}
\end{itemize}
At each fixed scale the two endpoint solutions have distinct
calibrated moments, so neither can be a limit of the other.
Extending $\mathscr O$ by $+\infty$ at the product and by
$-\infty$ at the sphere therefore gives a continuous map from
the full class to the extended real line.

\subsubsection{Relation with the usual similarity variable}
For a fixed oval, \eqref{r:eq:invariant2} and ${\mathfrak t}a({\mathfrak t})\to1$ give
\begin{equation*}
  1/a({\mathfrak t})={\mathfrak t}+(j-5)\log a({\mathfrak t})+\mathscr O(u)+o(1)
       ={\mathfrak t}-(j-5)\log {\mathfrak t}+\mathscr O(u)+o(1).
\end{equation*}
Since $(\log {\mathfrak t})^2/{\mathfrak t}^3=o({\mathfrak t}^{-2})$, inversion yields
\begin{equation*}
 a({\mathfrak t})=\frac1{\mathfrak t}+\frac{(j-5)\log {\mathfrak t}-\mathscr O(u)}{{\mathfrak t}^2}+o({\mathfrak t}^{-2}).
\end{equation*}
We calculate the universal shift between the two normalizations.
Set $T=-t_u({\mathfrak t})$ and $\kappa=\sqrt T/L$. By
\eqref{r:eq:calbeta}, \eqref{r:eq:beta2} and ${\mathfrak t}a({\mathfrak t})\to1$,
\begin{align*}
 \frac{dT}{d{\mathfrak t}}&=\ess^{\mathfrak t}\beta(-{\mathfrak t})
   =\ess^{\mathfrak t}\big(1-a({\mathfrak t})+O(a({\mathfrak t})^2)\big),\\
 \int_{{\mathfrak t}_*}^{\mathfrak t} \frac{\ess^s}{s}\dd s
   &=\frac{\ess^{\mathfrak t}}{{\mathfrak t}}-\frac{\ess^{{\mathfrak t}_*}}{{\mathfrak t}_*}
       +\int_{{\mathfrak t}_*}^{\mathfrak t}\frac{\ess^s}{s^2}\dd s
     =\frac{\ess^{\mathfrak t}}{{\mathfrak t}}\big(1+O({\mathfrak t}^{-1})\big)\quad({\mathfrak t}_*>0),\\
 \frac T{L^2}&=1-\frac1{\mathfrak t}+o({\mathfrak t}^{-1}),\qquad
 \kappa=1-\frac1{2{\mathfrak t}}+o({\mathfrak t}^{-1}),\qquad
 {\mathfrak t}_0={\mathfrak t}+2\log\kappa={\mathfrak t}-\frac1{\mathfrak t}+o({\mathfrak t}^{-1}).
\end{align*}
At the same physical time we have
\begin{equation*}
 \frac{\rho_u(\sqrt T z,-T)}{\sqrt T}-R=\kappa^{-1}\big(R+g(\kappa z,-{\mathfrak t})\big)-R
\end{equation*}
even on empty slices. We claim
\begin{equation}\label{r:eq:gauge}
 q_u({\mathfrak t}_0)=\kappa q({\mathfrak t})+o({\mathfrak t}^{-2}).
\end{equation}
Indeed \eqref{r:eq:decomp} and \eqref{r:eq:p}, with the cutoff
tails of order $O(m^{20})$ restored, give
\begin{equation*}
 g(z,-{\mathfrak t})=q({\mathfrak t})z^2+O_{L^2(\gamma_1)}({\mathfrak t}^{-2+2\eta}).
\end{equation*}
By orthogonality and $y=\kappa z$,
\begin{align*}
 8(q_u({\mathfrak t}_0)-\kappa q({\mathfrak t}))
   &=\int\left[\kappa^{-2}Q(s/\kappa)\ess^{(1-\kappa^{-2})s^2/4}-Q(s)\right]
           \left[g(s,-{\mathfrak t})-q({\mathfrak t})s^2\right]\dd\gamma_1(s).
\end{align*}
For $|1-\kappa^{-2}|\le1/4$,
\begin{align*}
 \left|\partial_\kappa\big(\kappa^{-2}Q(y/\kappa)
     \ess^{(1-\kappa^{-2})y^2/4}\big)\right|
   &\le C(1+y^4)\ess^{y^2/16}\in L^2(\gamma_1),\\
 |q_u({\mathfrak t}_0)-\kappa q({\mathfrak t})|
   &\le C|\kappa-1|\|g(\cdot,-{\mathfrak t})-q({\mathfrak t})z^2\|_{L^2(\gamma_1)}
      =O({\mathfrak t}^{-3+2\eta}).
\end{align*}
This proves \eqref{r:eq:gauge}. Substitution yields
\begin{align*}
 q_u({\mathfrak t}_0)
  &=-\frac R4\left(1-\frac1{2{\mathfrak t}}\right)
    \left(\frac1{\mathfrak t}+\frac{(j-5)\log {\mathfrak t}-\mathscr O(u)}{{\mathfrak t}^2}\right)
       +o({\mathfrak t}^{-2})\\
  &=-\frac R{4{\mathfrak t}_0}+\frac R{4{\mathfrak t}_0^2}
    \big(\mathscr O(u)+1/2-(j-5)\log {\mathfrak t}_0\big)+o({\mathfrak t}_0^{-2}),\\
 \frac{\rho_u(\sqrt T z,-T)}{\sqrt T}-R&=-R Q(z)/(4{\mathfrak t}_0)+o(1/{\mathfrak t}_0)\qquad\text{locally in }z .
\end{align*}

For a fixed time translation $v(x,t)=u(x,t+d)$ put
$\kappa=\sqrt{(T-d)/T}$. The same change of variables gives
\begin{align*}
 8 q_v(\log T)
 &=\int\kappa Q(\kappa s)\ess^{(1-\kappa^2)s^2/4}
   \left(\kappa\frac{\rho_u(\sqrt{T-d}\,s,-(T-d))}{\sqrt{T-d}}-R\right)
     \dd\gamma_1(s),\\
 |q_v(\log T)-q_u(\log(T-d))|
 &\le C|\kappa-1|=O_d(T^{-1})=o({\mathfrak t}_0^{-2}).
\end{align*}
Here the height is uniformly bounded by the estimate following
\eqref{r:eq:individual}. Since $\log(T-d)={\mathfrak t}_0+O_d(T^{-1})$,
$\mathscr O(v)=\mathscr O(u)$. For any two normalized ovals
the same tail estimate gives
\begin{align*}
 a_u(-{\mathfrak t}_0)&=q_u({\mathfrak t}_0)+o({\mathfrak t}_0^{-2}),\\
 \mathfrak q(v,u)&=\lim_{{\mathfrak t}_0\to\infty}{\mathfrak t}_0^2
                \big(q_v({\mathfrak t}_0)-q_u({\mathfrak t}_0)\big)
                =\tfrac R4\big(\mathscr O(v)-\mathscr O(u)\big),
\end{align*}
as asserted in \eqref{r:eq:relative}.

\subsection{Connectedness and surjectivity}\label{r:sec:family}

We vary the eccentricity of the initial ellipsoid through its full
range and take a limit of the resulting compact connected sets of
solutions. The two endpoint values of $\mathscr O$ then force every
intermediate value to occur.

We first prove compactness of the full normalized prolate family.
By Theorem~\ref{p:th:tri}, every member has entropy at most the
larger of the spherical and cylindrical Gaussian areas. Interior
estimates and the bound $|u|\le1$ give smooth subsequential
convergence on compact sets. The symmetries, inequalities
\eqref{p:eq:sign} and normalization pass to the limit, as does
the entropy bound by nonnegativity and exhaustion at each
Gaussian center and scale. A constant limit would satisfy
\begin{equation*}
 u\equiv\theta\quad\Longrightarrow\quad
 \E(u)\ge\frac{W(\theta)}\sigma\int\Gamma_{0,\ell^2}(x,0)\dd x
   =\frac{\sqrt{4\pi}\,\ell W(\theta)}\sigma\longrightarrow\infty ,
\end{equation*}
a contradiction. This proves compactness. By continuity the inverse image
of any compact subset of $\R$ under the extended map is closed
in this compact family and contains neither endpoint. This proves
properness on the oval class.

For surjectivity take initial transverse radii $R_0=R_i\to\infty$
as in Subsection~\ref{p:sec:ellipsoids}. At fixed $R_i$ vary
$L_0$ over the compact interval $[R_i,\infty]$ and translate
time to satisfy \eqref{r:eq:pin}. The path joins a radial solution
to a product. The uniform lower bound on the time needed to reach
\eqref{r:eq:pin} shows that the common time intervals extend
arbitrarily far into the past as $i\to\infty$.

To view the paths in a common metric space, extend each solution
constantly in time before its initial slice. We equip the space of
continuous functions on space-time with the metric
\begin{equation*}
 d(u,v)=\sum_{m=1}^\infty 2^{-m}
     \min\{1,\|u-v\|_{C^0(\overline B_m\times[-m,m])}\}.
\end{equation*}
For fixed $i$, let the initial lengths converge in $[R_i,\infty]$.
For the corresponding unshifted solutions $v\to u$ and crossing
times $t_0(v)\to t_0(u)$ from Subsection~\ref{p:sec:ellipsoids},
\begin{align*}
 |v(x,t)-u(x,t)|&\le\ess^{Ct}P_t|v^0-u^0|(x)\longrightarrow0
        \quad\text{locally uniformly for }t\ge0,\\
 |(t+t_0(v))_+-(t+t_0(u))_+|&\le |t_0(v)-t_0(u)|\longrightarrow0 .
\end{align*}
Hence, including both endpoints,
\begin{equation*}
 d\big(v(\cdot,(\cdot+t_0(v))_+),u(\cdot,(\cdot+t_0(u))_+)\big)
 \longrightarrow0 .
\end{equation*}
On each compact set,
the common past intervals eventually allow us to apply interior
estimates uniformly, yielding equicontinuity for all large $i$.
The finitely many remaining paths have compact images.
The Arzel\`a--Ascoli theorem and a diagonal argument show that
the union of the images has compact closure.

By compactness of the space of nonempty compact subsets of
this closure in the Hausdorff metric, a subsequence of the
images converges to a nonempty compact set $K$. This limit is
connected. Otherwise two disjoint open neighborhoods of its two
nonempty compact parts would cover each sufficiently late path
and both would meet it, contradicting connectedness.

Every member of $K$ is a limit of points on the paths. Interior
estimates on expanding time intervals upgrade this convergence
to smooth local convergence, since each smooth subsequential
limit agrees with the local uniform limit. The uniform entropy
bound from Subsection~\ref{p:sec:ellipsoids} and the order and
normalization show as above that $K$ consists of normalized
prolate solutions. The induced topology agrees with local smooth
convergence by the same interior estimates. After passing to
a further subsequence, both endpoints of the paths converge
to members of $K$. The limits retain full radial symmetry and
axial independence, respectively.

The two endpoint limits and continuity therefore give
\begin{equation*}
 \{-\infty,+\infty\}\subset\mathscr O(K)\subset[-\infty,+\infty],
 \qquad \mathscr O(K)\text{ connected}
 \quad\Longrightarrow\quad\mathscr O(K)=[-\infty,+\infty].
\end{equation*}
This proves Theorem~\ref{r:th:range}.

\begin{cor}[The normalized family]\label{r:cor:homeo}
Under the normalization \eqref{r:eq:pin}, $\mathscr O$ maps the
ovals homeomorphically onto $\R$. Each parameter determines a
unique positive axial intercept at level $\theta$ and time zero.
\end{cor}
\begin{proof}
By \eqref{r:eq:relative} and Theorem~\ref{d:th:relative},
equal parameters identify two ovals up to a spatial isometry
and a time translation. The isometry matches the unique
minima and the cylindrical axes. Transverse rotations and axial
reflection preserve both solutions. Hence
\begin{align*}
 \mathscr O(v)=\mathscr O(u)&\ \Longrightarrow\
 v(r,Z,t)=u(r,Z,t+d)\quad\text{for some }d\in\R,\\
 0=v(b,0,0)-u(b,0,0)&=\int_0^d u_t(b,0,s)\dd s
   \ \Longrightarrow\ d=0 .
\end{align*}
Thus the continuous proper surjection of Theorem~\ref{r:th:range}
is injective, hence a homeomorphism. At time zero,
\begin{align*}
 u(0,b,0)-\theta
   &=\int_0^{\pi/2}(r u_Z-Zu_r)(b\cos s,b\sin s,0)
           \dd s<0,\\
 u_Z(0,Z,0)>0\quad(Z>0),\qquad
 \lim_{Z\to\infty}u(0,Z,0)&=1
   \ \Longrightarrow\ \exists!\,a>b:\ u(0,a,0)=\theta .
\end{align*}
\end{proof}

The extended parameter map is a continuous bijection from the
compact normalized family onto $[-\infty,+\infty]$, hence also
a homeomorphism. Write $a_i$ for the second intercept of $u_i$.
If $u_i\to u$ and $u$ is an oval or the spherical solution,
take $a$ to be its intercept ($a=b$ for the sphere). For
$0<\eta<a$,
\begin{align*}
 u(0,a-\eta,0)<\theta<u(0,a+\eta,0)
 &\ \Longrightarrow\
 u_i(0,a-\eta,0)<\theta<u_i(0,a+\eta,0)\\
 &\ \Longrightarrow\quad |a_i-a|<\eta\qquad(i\gg1).
\end{align*}
If the limit is the product, for every $M>0$,
\begin{equation*}
 u_i(0,M,0)\longrightarrow u(0,0,0)<u(b,0,0)=\theta
 \quad\Longrightarrow\quad a_i>M\qquad(i\gg1).
\end{equation*}
Thus $a$ depends continuously on $\mathscr O(u)$ and tends to
$b$ and $+\infty$ at the two ends, respectively.

\subsection{Proof of the classification theorem}\label{sec:synthesis}

\begin{proof}[Proof of Theorem~\ref{th:main}]
By Proposition~\ref{s:prop:tailfree} and Subsection~\ref{s:sec:plane},
\begin{align*}
 \mu_{-1}^{\eps_i}\rightharpoonup\HH^k\lfloor C_{-1}
 &\ \Longrightarrow\ \E(u)=\int_{C_{-1}}\rho\dsig=\lambda,\\
 |\nabla u|^2\le 2W(u)
 &\ \Longrightarrow\ |\nabla u_\eps|^2\le2\eps^{-2}W(u_\eps).
\end{align*}
For $t<0$ and $\phi\in C_c(\R^n)$, dilation gives
\begin{align*}
 \int\phi\dd\mu_t^\eps
 &=|t|^{k/2}\int\phi(\sqrt{|t|}\,y)\dd\mu_{-1}^{\eps/\sqrt{|t|}}(y),\\
 \int_{C_t}\phi\dsig
 &=|t|^{k/2}\int_{C_{-1}}\phi(\sqrt{|t|}\,y)\dsig(y).
\end{align*}
On any compact interval $I\subset(-\infty,0)$ the rescaled
tests form a compact family in the uniform norm. The area
bound, Proposition~\ref{n:prop:neck-one} and
Corollary~\ref{n:cor:neck-unique} therefore give
\begin{equation*}
 \lim_{\eps\downarrow0}\sup_{t\in I}
 \left|\int\phi\dd\mu_t^\eps-\int_{C_t}\phi\dsig\right|=0 .
\end{equation*}
Theorem~\ref{s:th:single} gives local graphical convergence.

By Theorem~\ref{s:th:single}, for compact $K$ disjoint from
the shrinking cylinder in $\R^n\times(-\infty,0)$,
\begin{equation*}
 \sup_{(y,t)\in K}\big(1-|u_\eps(y,t)|\big)\to0,\qquad
 |u(0,-T)|\to1 .
\end{equation*}
Continuity fixes the sign at the origin for all large $T$.
Both complementary regions are connected since $j+1\ge2$.
A transverse segment through the single regular zero graph
has opposite signs at its ends. Applying the preceding estimate
along compact paths on the two sides gives the asserted phase
limits along the full family.

Choose the orientation with exterior phase $+1$. In the fast case of
Theorem~\ref{n:th:neck-main}, Subsection~\ref{n:sec:neck-fast} gives
the product for $B=0$ and a wave of speed $R/(2B)$ for $B>0$,
after reversal of the axis if necessary. The same argument gives
strict increase in time and uniqueness at fixed $B$. Existence
follows from Subsection~\ref{sec:realization}. In coordinates
along the oriented axis the wave satisfies
\begin{equation*}
 u_t+c u_Z=0,\qquad u_Z\ne0
 \quad\Longrightarrow\quad |c|=\left|\frac{u_t}{u_Z}\right|
     =\frac R{2|B|}.
\end{equation*}
This magnitude is invariant under translations and orthogonal
changes of coordinates.

In the quadratic case, Theorem~\ref{n:th:neck-oval} gives the
ellipsoidal limit and confinement on forward time intervals.
Theorem~\ref{s:th:bridge}
provides the unit-regular integral Brakke limits used in
Subsection~\ref{n:sec:neck-tips}. Proposition~\ref{n:prop:neck-bowl}
and Theorem~\ref{n:th:neck-time} give the bowl limits, strict
time monotonicity and the arrival estimates.
Theorem~\ref{n:th:neck-convex} gives strict convexity on each
fixed central band sufficiently far in the past.

At the two extrema of $Z$ on a level in the fixed band, strict
convexity, the ellipsoidal limit and transversality give
\begin{align*}
 \frac{Z}{\sqrt{T\log T}}&\to\pm\sqrt2,\qquad
 \nabla_{x'}u=0,\qquad \frac{\nabla u}{|\nabla u|}=\pm e_n,\\
 \frac{|Z|/\log Z^2}{\sqrt{2T/\log T}}
 &=\frac{|Z|}{\sqrt{2T\log T}}\,
   \frac{\log T}{\log T+\log(2\log T)+o(1)}\longrightarrow1 .
\end{align*}
The axial normal excludes the cylindrical limits of
Theorem~\ref{n:th:neck-time}. In the coordinates of
Proposition~\ref{n:prop:neck-bowl} the marks stay bounded,
and every subsequential limit satisfies
\begin{equation*}
 \varsigma z=b-t-f(|y'|),\qquad f'(|y'|)=0
 \quad\Longrightarrow\quad y'=0,\qquad \varsigma z=b-t .
\end{equation*}
Here $f(0)=0$ and $f'(r)>0$ for $r>0$. Centering at the mark
gives $\varsigma z=-t-f(|y'|)$, independently of the sequence
and the levels. This proves the asserted uniform tip convergence.

As shown in Section~\ref{d:sec:relative},
Theorem~\ref{n:th:neck-time} and Corollary~\ref{n:cor:neck-comparison}
give \ref{d:G1}--\ref{d:G3} and \eqref{d:eq:slope}, with the
bowls centered as above. Applying Theorem~\ref{d:th:relative}
to a solution and its spatial transforms gives the symmetries
in a fixed frame. Corollary~\ref{d:cor:order} supplies the strict
inequalities in that frame. Thus the solution is prolate, with
spatial minimum at the origin for every time.
By Theorem~\ref{p:th:tri},
\begin{align*}
 \sup_x|1-u(x,t)|&=1-u(0,t)\longrightarrow0\quad(t\to+\infty),\\
 \lim_{t\to-\infty}u(b,0,t)=-1<\theta<1
   &=\lim_{t\to+\infty}u(b,0,t),\qquad u_t(b,0,t)>0 .
\end{align*}
This determines the unique time origin in \eqref{r:eq:pin}.

By Theorem~\ref{r:th:range} and Corollary~\ref{r:cor:homeo},
\begin{align*}
 \mathfrak q(v,u)&=\tfrac R4\big(\mathscr O(v)-\mathscr O(u)\big),\\
 \mathscr O(v)=\mathscr O(u)
 &\ \Longleftrightarrow\ v=u
       \qquad\text{in the normalized frame},\\
 \{\mathscr O(u):u\text{ is a normalized oval}\}&=\R .
\end{align*}
Equation \eqref{r:eq:ordinary} is \eqref{eq:mainco}.
Theorem~\ref{p:th:make} also realizes every second intercept
$a>b$. The fully radial endpoint has a spherical blow-down
and hence lies outside \eqref{eq:mainhyp}.

Any equivalence preserves the limiting axial direction up to sign.
Along this direction the three classes are distinguished by
\begin{equation*}
 \begin{array}{ll}
 \text{\textup{(A)}} & u_Z\equiv0,\\
 \text{\textup{(B)}} & u_Z<0 \quad\text{after orienting the axis},\\
 \text{\textup{(C)}} & Z u_Z>0\quad(Z\ne0)\quad\text{in the symmetry frame}.
 \end{array}
\end{equation*}

For exterior phase $-1$, put $\widetilde W(q)=W(-q)$. Then
\begin{align*}
 (\partial_t-\Delta)(-u)&=W'(u)=-\widetilde W'(-u),\\
 \frac{\eps}2|\nabla(-u_\eps)|^2+\frac{\widetilde W(-u_\eps)}{\eps}
    &=\frac{\eps}2|\nabla u_\eps|^2+\frac{W(u_\eps)}{\eps},\\
 \int_{-1}^1\sqrt{2\widetilde W(s)}\dd s&=\sigma .
\end{align*}
Thus $-u$ has the same normalized energy measures and exterior
phase $+1$. Negation gives the classification for exterior phase $-1$.
\end{proof}

\appendix
\section{Energy balance below density two}\label{s:sec:nodrop}

Proposition~\ref{s:prop:twosides} rules out the disappearance of
a sheet at a point of density one. We now prove that at points of
density below two the diffuse dissipation cannot concentrate on
the singular set. Its limit is exactly the integral of the squared
mean curvature against the flow. We adapt White's dimension reduction
argument~\cite{BW} and give the covering proof in this setting. See
Payne~\cite{Payne} for the relation between mass drop and multiplicity.
The proof of Theorem~\ref{th:main} is independent of this appendix.

Return to the setting of Theorem~\ref{s:th:bridge}, with
$n=k+1\ge2$. Along the subsequence in its proof,
\begin{align*}
 \frac1\sigma\left(\frac{\eps_i}2|\nabla u_i|^2
        +\frac{W(u_i)}{\eps_i}\right)\dd x\dd t
   &=\dd\mu_t^i\dd t\rightharpoonup\dd\mu_t\dd t=\dd\mu,\\
 -\frac{\eps_i}\sigma u_{i,t}\nabla u_i\dd x\dd t
   &\rightharpoonup\vec H\,\dd\mu,\qquad
 \frac{\eps_i}\sigma u_{i,t}^2\dd x\dd t
   \rightharpoonup\dd\nu\ge|\vec H|^2\dd\mu .
\end{align*}
Let $\mathscr S$ consist of the singular points of the
space-time support. Write $\dim_{\rm par}$ for Hausdorff dimension
in the metric $\max\{|x-y|,\sqrt{|t-\tau|}\}$, whose open balls are
the boxes $Q_r$. Set
\begin{equation*}
         \mathcal U=\{(x,t):\Theta(x,t)<2\}.
\end{equation*}
The entropy of the sequence need not be less than two.

\begin{theorem}[A local density criterion]\label{s:th:nodrop}
The set $\mathcal U$ is open and
\begin{equation}\label{s:eq:nodrop}
   \dim_{\rm par}(\mathscr S\cap\mathcal U)\le k-1,\qquad
   \left.(\nu-|\vec H|^2\mu)\right\lfloor\mathcal U=0 .
\end{equation}
In particular, the integrated Brakke inequality is an equality on
$\mathcal U$. For every $\phi\in C_c^\infty(\mathcal U)$ and
every $a<b$,
\begin{equation}\label{s:eq:balance}
 [\mu_t(\phi(\cdot,t))]_a^b
   =\int_a^b\!\int\big(\phi_t+\nabla\phi\cdot\vec H
                   -\phi|\vec H|^2\big)\dd\mu_t\dd t .
\end{equation}
At every time the slice measure on this open set agrees with the
perimeter measure of $E_t$. If the entropy bound is strictly below
two, these conclusions hold globally, including at times when the
surface is empty.
\end{theorem}

\subsection{Reduction to a strict bound for blow-ups}
Fix $P=(x,t)$ with $\Theta(P)<2$. By monotonicity,
\begin{equation*}
 \lim_{\tau\uparrow t}\int\Gamma_{x,t}(\cdot,\tau)\dd\mu_\tau=\Theta(P)<2 .
\end{equation*}
Fix $\tau<t$ with integral strictly below two. Uniform Gaussian
tails and continuity in the pole give $b>0$ and a relatively
compact open neighborhood $U$ of $P$ with
\begin{equation*}
 \overline U\subset\R^n\times(\tau,\infty),\qquad
 \sup_{(y,v)\in\overline U}\Theta(y,v)
 \le\sup_{(y,v)\in\overline U}\int\Gamma_{y,v}(\cdot,\tau)\dd\mu_\tau
 \le2-2b .
\end{equation*}
Thus $\mathcal U$ is open. On each ball the kernels form a
compact family in the uniform norm. By the area ratios and
slice convergence, first on a finite net and then by exhaustion,
\begin{align*}
 \sup_{(y,v)\in\overline U}
   \left|\int\Gamma_{y,v}(\cdot,\tau)\dd(\mu_\tau^i-\mu_\tau)\right|
   &\longrightarrow0,\\
 \sup_{(y,v)\in\overline U}
   \int\Gamma_{y,v}(\cdot,\tau)\dd\mu_\tau^i&\le2-b\qquad(i\gg1).
\end{align*}

For $(x_i,t_i)$ in a compact subset of $U$, $r_i\to0$,
$\eps_i/r_i\to0$ and fixed $w<v$, the pole
$(x_i+r_i y,t_i+r_i^2v)$ lies in $U$ and $t_i+r_i^2w>\tau$ for large $i$.
By scaling and \eqref{s:eq:convex},
\begin{align*}
 &\frac1{r_i^k}\int
  \Gamma_{y,v}\left(\frac{x-x_i}{r_i},w\right)\dd\mu^i_{t_i+r_i^2w}(x)\\
 &\qquad=\int\Gamma_{x_i+r_i y,t_i+r_i^2v}(x,t_i+r_i^2w)
                  \dd\mu^i_{t_i+r_i^2w}(x)\\
 &\qquad\le\int\Gamma_{x_i+r_i y,t_i+r_i^2v}(x,\tau)\dd\mu_\tau^i(x)\le2-b .
\end{align*}
Thus every limiting flow has Gaussian supremum at most $2-b$.
For further blow-ups, the two successive changes of variables
compose as
\begin{align*}
 x_i+r_i(y+r z)&=(x_i+r_i y)+r_i r z,\\
 t_i+r_i^2(v+r^2 w)&=(t_i+r_i^2v)+(r_i r)^2 w,\qquad
 \frac{\eps_i/r_i}{r}=\frac{\eps_i}{r_i r}.
\end{align*}
For each fixed $y,v,r$ in the second dilation we can choose the
diffuse index so that the new pole stays in a fixed compact
subset of $U$ and both $r_i r$ and $\eps_i/(r_i r)$ tend to zero.
This gives the same bound for diagonal limits.

At a support point, the proof of \eqref{s:eq:volpar} yields
$\Theta>0$. With $\eta$ from Proposition~\ref{s:prop:twosides},
\begin{align*}
 0<\Theta(x,t)\le1
 &\ \Longrightarrow\ \Theta(x,t;r)<1+\eta/2
        \quad\text{for some }r>0\\
 &\ \Longrightarrow\ \int\Gamma_{x,t}(\cdot,t-r^2)\dd\mu_{t-r^2}^i<1+\eta
        \quad(i\gg1).
\end{align*}
The continuation in \eqref{s:eq:continue} gives a graph through
$(x,t)$ as in Theorem~\ref{s:th:bridge}. Each such graph contributes
at least one to the density. Thus
\begin{equation*}
 1\le\#\{\text{graphs through }(x,t)\}\le\Theta(x,t)\le1
 \quad\Longrightarrow\quad (x,t)\notin\mathscr S .
\end{equation*}
In particular $1<\Theta\le2-2b$ on $\mathscr S\cap U$.

\subsection{A low-dimensional stationary cone}
Consider a nonzero stationary integral $k$-cone in $\R^{k+1}$
of entropy strictly below two. Suppose that on an open time
interval $I$ one of the limiting flows above is the static flow
associated with this cone. At a typical time in $I$,
Theorem~\ref{s:th:bridge} identifies the weight measure of the
cone with the perimeter measure of a phase. We prove that if
the cone is invariant along at least $\max(0,k-2)$ independent
spatial directions, then it is a unit plane.

Let $V$ be a space of translation invariance of dimension
at least $\max(0,k-2)$. In coordinates $V\oplus V^\perp$,
the measure is Lebesgue measure on $V$ times a measure on
$V^\perp$. Indeed, for each bounded Borel set in the second
factor the resulting measure on the first is translation
invariant, hence is a constant multiple of Lebesgue measure.
This factorization persists on tangents, so $V$ lies in the
approximate tangent planes almost everywhere. Conversely,
if a fixed vector $v$ is tangent almost everywhere, the first
variation of the stationary varifold gives, for $\phi\in C_c^1$,
\begin{align*}
 \frac d{dh}\int\phi(x+hv)\dd\mu_t(x)
   &=\int\partial_v\phi(x+hv)\dd\mu_t(x)\\
   &=\delta V_t(\phi(\cdot+hv)v)=0 .
\end{align*}
For $v\in V$, $|D\one_{E_t}|=\mu_t$ and tangency of $V$
almost everywhere give
\begin{equation*}
 v\cdot D\one_{E_t}=0
 \quad\Longrightarrow\quad \one_{E_t}(\cdot+hv)=\one_{E_t}
       \quad\text{in }L^1_{\loc}\quad(h\in\R)
\end{equation*}
by mollification.

The factor in $V^\perp$ is therefore a unit-weight perimeter
measure. Its dimension is $k-\dim V\le2$. Testing the first
variation with a field in $V^\perp$ multiplied by a cutoff of
integral one on $V$ gives stationarity of this factor. Its
Gaussian supremum is unchanged, since for $a\in V$,
\begin{equation*}
 \int_V(4\pi r^2)^{-\dim V/2}
     \ess^{-|y-a|^2/(4r^2)}\dd\HH^{\dim V}(y)=1 .
\end{equation*}
For a zero-dimensional factor, homogeneity makes the masses of
$\{2^{-i-1}\le |y|<2^{-i}\}$ independent of $i$. Local finiteness
forces all these masses to vanish. The nonzero perimeter measure
is then a unit atom at the origin.

In dimension one, equality in the monotonicity formula for stationary varifolds
shows that the radial vector is tangent almost everywhere off
the vertex. By coarea, almost every circle meets the rectifiable
set in finitely many points, each of weight one. Dilation
invariance gives the corresponding finite union of unit rays.
The phase is constant in each sector and jumps across each ray.
For $m$ rays of unit directions $v_1,\ldots,v_m$, the phase
jumps and the entropy bound give
\begin{align*}
 m\in2\NN,\qquad
 \frac m2&=m\int_0^\infty(4\pi)^{-1/2}\ess^{-s^2/4}\dd s<2
      \quad\Longrightarrow\quad m=2,\\
 0&=\sum_{i=1}^2\int_0^\infty\frac d{ds}
             (X(sv_i)\cdot v_i)\dd s=-X(0)\cdot(v_1+v_2).
\end{align*}
Thus $v_1=-v_2$ and the cone is a unit line.

For a two-dimensional factor choose any nonvertex support
point $p\in V^\perp$. Take a tangent of the original stationary
product varifold at $(0,p)$ along lengths $r_i\downarrow0$.
By the monotonicity formula for stationary varifolds, for $0<r<R$,
\begin{align*}
 R^{-k}\mu_t(B_R(p))-r^{-k}\mu_t(B_r(p))
 &=\int_{B_R(p)\setminus B_r(p)}
       \frac{|\Pi^\perp(x-p)|^2}{|x-p|^{k+2}}\dd\mu_t(x),\\
 0<c\le\lim_{r\downarrow0}r^{-k}\mu_t(B_r(p))&\le C .
\end{align*}
Here $\Pi^\perp$ denotes normal projection. The lower bound
follows from \eqref{s:eq:volpar} on $I$.
The area bound gives varifold compactness. The first variation
vanishes in the limit, and the difference of area ratios at
$r_iR$ and $r_i r$ tends to zero. Thus the radial direction
belongs to the tangent plane almost everywhere in the limit.
For the tangent measure
$\lambda_0$, the first variation with $X(y)=\phi(y/r)y$ gives
\begin{equation*}
 \frac d{dr}\left(r^{-k}\int\phi(y/r)\dd\lambda_0(y)\right)
  =-r^{-k-1}\int\left(k\phi(y/r)+\frac yr\cdot\nabla\phi(y/r)\right)
                  \dd\lambda_0(y)=0 .
\end{equation*}

To recover the phase of this tangent, fix a time in $I$ as the
time of dilation. In the new
coordinates choose a countable dense set of times and a countable
determining family of smooth squared spatial cutoffs on exhausting
balls. For the $i$th dilation choose a diffuse approximant with
rescaled thickness below $1/i$ whose pairings for the first $i$
cutoffs and times agree with those of the dilated flow to within
$1/i$. This uses slice convergence for finitely many
tests at fixed $i$. For each fixed new time the corresponding
old time eventually lies in $I$. Thus in
the new diffuse limit the measures at the dense times all
equal the tangent measure $\lambda_0$.

In fact, this holds at every time. For a square $\chi^2$ the
upper slope bound of Theorem~\ref{s:th:bridge} uses only the
area ratios in the new coordinates. Fix $t$ and choose $a<t<b$
from the dense set. For the new flow $\mu'$ we obtain
\begin{equation*}
 \lambda_0(\chi^2)-C_\chi(b-t)
 \le\mu'_t(\chi^2)
 \le\lambda_0(\chi^2)+C_\chi(t-a).
\end{equation*}
Let $a\uparrow t$ and $b\downarrow t$ and then use the
determining family. The entropy is still at most $2-b_0$
for some $b_0>0$ by the compact margin argument above.
Theorem~\ref{s:th:bridge} at a typical time now gives integrality
and a perimeter phase for the tangent measure. In particular, its
$k$-dimensional density is positive almost everywhere. The limiting
stationary varifold is therefore rectifiable by Allard's
criterion~\cite{Allard}. Its planes agree almost everywhere with the
approximate tangent planes of this measure.

The tangent is invariant along $V$ and also along
$p\notin V$, identified with $(0,p)$. Indeed, writing
$y=(x-p)/r_i$, for fixed $h\in\R$ and $\phi\in C_c^1$,
\begin{align*}
 \frac{(1+hr_i)x-p}{r_i}&=y+hp+hr_i y,\\
 \int\phi(y+hp)\dd\lambda_0(y)
   &=\lim_i r_i^{-k}\int
      \phi\left(\frac{(1+hr_i)x-p}{r_i}\right)\dd\mu_t(x)\\
   &=\lim_i(1+hr_i)^{-k}r_i^{-k}
      \int\phi\left(\frac{x-p}{r_i}\right)\dd\mu_t(x)
    =\int\phi\dd\lambda_0 .
\end{align*}
In the first limit the change in the test is $O_{\phi,h}(r_i)$
on a common compact set. The second equality uses homogeneity.
The one-dimensional case now gives a unit plane.

Consequently the static flow associated with the product cone
has backward density one at $(0,p)$ at every time in $I$, by
convergence to the plane
along the tangent lengths and uniform Gaussian tails. Unit
regularity in Theorem~\ref{s:th:bridge} gives smoothness there.
The factor in $V^\perp$ is smooth off the vertex. Parametrize
a component of its link in the unit two-sphere by arc length,
using $X$ for the position vector. For the cone $rX(\lambda)$,
\begin{align*}
 |X|=|X'|=1,\quad X\cdot X'&=0,\qquad
 \Delta_{\rm cone}(rX(\lambda))
 =\frac1r\partial_r(r\partial_r(rX))+\frac1{r^2}\partial_{\lambda\lambda}(rX)
 =\frac{X+X''}{r}=0,\\
 X(\lambda)&=X(0)\cos \lambda+X'(0)\sin \lambda .
\end{align*}
Each component of the compact embedded link is a great circle.
Two distinct great circles intersect, so there is only one.
This proves that the original cone is a unit plane.

\subsection{Quantitative restriction on clusters of centers}
Fix $d>0$, a compact subset of $U$ and $0<\delta<1/10$.
Given $\omega>0$, for each $l=1,2,\ldots$ let $F_l$ consist
of the points $P$ in the compact set with $\Theta(P)\ge1+d$ and
\begin{equation*}
      0\le\Theta(P;a)-\Theta(P)\le\omega
                       \qquad(0<a\le1/l).
\end{equation*}
For every $\omega>0$ these sets exhaust the points of the chosen
compact set at which $\Theta\ge1+d$. We claim that one can choose
$\omega$ in terms of $\delta,d$ and the neighborhood alone so
that the following alternative holds for each $l$ at all sufficiently
small $r$. Center coordinates $(y,\tau)$ at $P\in F_l$ and
rescale by $r$. The image of $F_l\cap Q_r(P)$ lies in one of
the following sets.
\begin{enumerate}[label=\textup{(\roman*)}]
\item a spatial $\delta$-neighborhood of a linear $(k-1)$-plane, with $|\tau|\le\delta^2$,
\item a spatial $\delta$-neighborhood of a linear $(k-3)$-plane, with $|\tau|\le1$. This option is omitted for $k<3$.
\end{enumerate}

Suppose this fails for a sequence $\omega_i\downarrow0$.
For each $i$, choose $l_i$ for which the alternative fails
at arbitrarily small radii. Choose a radius $r_i$ of failure
with $i l_i r_i\to0$ and mark the corresponding center.
We select finitely many more points in the rescaled cluster.

If every point of the cluster has $|\tau|\le\delta^2$,
failure of (i) allows us to select $k$ spatial vectors, each
at distance at least $\delta$ from the span of its predecessors.
Indeed, extend each partial span to a $(k-1)$-plane and take
a point outside its $\delta$-neighborhood. Otherwise mark a
point with $|\tau|>\delta^2$. For $k\ge3$, failure of (ii)
also gives $k-2$ spatial vectors by the same procedure with
$(k-3)$-planes. For $k<3$ the point at separated time suffices.
Pass to a subsequence on which the same selection applies at
every index. For the limiting marks $(p_\alpha,t_\alpha)$,
including $(p_0,t_0)=(0,0)$, the successive distances from
the preceding spans remain at least $\delta$ by induction.
The second selection has $\max_\alpha|t_\alpha|\ge\delta^2$. Thus
\begin{equation*}
 \dim\operatorname{span}\{p_\alpha\}\ge
 \begin{cases}
   k&\text{if all }t_\alpha=0,\\
   \max(0,k-2)&\text{otherwise}.
 \end{cases}
\end{equation*}

At scale $r_i$, denote the rescaled diffuse approximants again
by $u_i$, with thickness $\eps_i\le1/i$ and energy slices $\mu_\tau^i$.
For each marked pole $(p_{\alpha,i},t_{\alpha,i})\to(p_\alpha,t_\alpha)$
choose the approximant so that its Gaussian integrals at radii
$1/i$ and $i$ agree with those of the rescaled limiting flow to
within $1/i$. This uses slice convergence and uniform Gaussian
tails for finitely many tests at each $i$. Since $ir_i<1/l_i$,
the definition of $F_{l_i}$ gives
\begin{align*}
 1+d-1/i&\le\int\Gamma_{p_{\alpha,i},t_{\alpha,i}}(x,t_{\alpha,i}-i^{-2})
                          \dd\mu_{t_{\alpha,i}-i^{-2}}^i(x),\\
 0&\le\int\Gamma_{p_{\alpha,i},t_{\alpha,i}}(x,t_{\alpha,i}-i^2)
                          \dd\mu_{t_{\alpha,i}-i^2}^i(x)\\
 &\quad-\int\Gamma_{p_{\alpha,i},t_{\alpha,i}}(x,t_{\alpha,i}-i^{-2})
                          \dd\mu_{t_{\alpha,i}-i^{-2}}^i(x)
   \le\omega_i+2/i .
\end{align*}
For the limiting flow $\mu_\tau'$ the strict bound above and
monotonicity at $(0,0)$ give
\begin{equation*}
 2-b\ge\int\Gamma_{0,0}(x,-3)\dd\mu_{-3}'(x)
   =\lim_i\int\Gamma_{0,0}(x,-3)\dd\mu_{-3}^i(x)\ge1+d .
\end{equation*}

For the normal projection $\Pi^\perp$ of the limiting rectifiable
varifold we claim that on $-4<\tau<-2$, $\dd\mu_\tau'\dd \tau$-almost everywhere,
\begin{equation}\label{s:eq:splitident}
 \vec H=\frac{\Pi^\perp(x-p_\alpha)}{2(\tau-t_\alpha)}
                  \qquad\text{for every }\alpha .
\end{equation}
Indeed, $|t_{\alpha,i}|\le1$, so the marked Gaussians have a
uniform positive lower bound on each compact subset $K$ of the slab.
By \eqref{s:eq:convex},
\begin{align*}
 &\iint_K\frac{\eps_i}\sigma
  \left(u_{i,\tau}-\frac{(x-p_{\alpha,i})\cdot\nabla u_i}
                         {2(t_{\alpha,i}-\tau)}\right)^2\dd x\dd \tau
       \le C_K(\omega_i+2/i),\\
 &\iint_K\frac{\eps_i}\sigma|\nabla u_i|
  \left|u_{i,\tau}-\frac{(x-p_{\alpha,i})\cdot\nabla u_i}{2(t_{\alpha,i}-\tau)}\right|
         \dd x\dd \tau
       \le C_K(\omega_i+2/i)^{1/2}.
\end{align*}
The gradient bound, vanishing discrepancy and varifold convergence
in Theorem~\ref{s:th:bridge} give
\begin{align*}
 \frac{\eps_i}\sigma\nabla u_i\otimes\nabla u_i\dd x\dd \tau
   &\rightharpoonup\Pi^\perp\dd\mu_\tau'\dd \tau,\\
 -\frac{\eps_i}\sigma u_{i,\tau}\nabla u_i\dd x\dd \tau
   &\rightharpoonup\vec H\dd\mu_\tau'\dd \tau,\\
 \frac{\eps_i}\sigma(\nabla u_i\otimes\nabla u_i)
      \frac{x-p_{\alpha,i}}{2(\tau-t_{\alpha,i})}\dd x\dd \tau
   &\rightharpoonup\frac{\Pi^\perp(x-p_\alpha)}{2(\tau-t_\alpha)}\dd\mu_\tau'\dd \tau .
\end{align*}
The last two limits coincide by the preceding estimate.

At the central pole, \eqref{s:eq:convex} and Cauchy--Schwarz give
\begin{align*}
 &\iint_K\frac{\eps_i}\sigma
    \left|u_{i,\tau}^2-\left(\frac{x\cdot\nabla u_i}{2\tau}\right)^2\right|\dd x\dd \tau\\
 &\quad\le
 \left(\iint_K\frac{\eps_i}\sigma
      \left(u_{i,\tau}+\frac{x\cdot\nabla u_i}{2\tau}\right)^2\dd x\dd \tau\right)^{1/2}
 \left(\iint_K\frac{\eps_i}\sigma
      \left(u_{i,\tau}-\frac{x\cdot\nabla u_i}{2\tau}\right)^2\dd x\dd \tau\right)^{1/2}\\
 &\quad\le C_K(\omega_i+2/i)^{1/2}\longrightarrow0 .
\end{align*}
The second factor is bounded by the local area and dissipation
estimates.
Since $(\Pi^\perp)^2=\Pi^\perp$, \eqref{s:eq:splitident} yields
\begin{equation*}
 \frac{\eps_i}\sigma u_{i,\tau}^2\dd x\dd \tau
 \rightharpoonup\frac{x\cdot\Pi^\perp x}{4\tau^2}\dd\mu_\tau'\dd \tau
       =|\vec H|^2\dd\mu_\tau'\dd \tau .
\end{equation*}

If all $t_\alpha=0$, then $\Pi^\perp p_\alpha=0$ by
\eqref{s:eq:splitident}. The $k$ independent vectors span the
tangent plane almost everywhere. For its fixed unit normal $N$,
\begin{equation*}
 -\int\phi\,\vec H\cdot N\dd\mu_\tau'
  =\int(\Id-\Pi^\perp):\nabla(\phi N)\dd\mu_\tau'=0
  \quad\Longrightarrow\quad\vec H=0
\end{equation*}
by normality. If $t_\alpha\ne0$ for some $\alpha$, then
\begin{align*}
 (\tau-t_\alpha)\Pi^\perp x&=\tau\Pi^\perp(x-p_\alpha),\\
 \Pi^\perp(x-\tau p_\alpha/t_\alpha)&=0,\qquad
 \vec H=\frac{\Pi^\perp p_\alpha}{2t_\alpha}.
\end{align*}
At almost every $\tau$ the first variation gives
\begin{align*}
 \int\big(k\phi+(x-\tau p_\alpha/t_\alpha)\cdot\nabla\phi\big)\dd\mu_\tau'
  &=-\int\phi\,\vec H\cdot(x-\tau p_\alpha/t_\alpha)\dd\mu_\tau'=0 .
\end{align*}
The dilation test gives a cone with vertex $\tau p_\alpha/t_\alpha$.
For clarity, at this fixed time write $p=\tau p_\alpha/t_\alpha$.
Its homogeneity and the first variation give
\begin{align*}
 -\int \vec H(2x-p,\tau)\cdot X(2x-p)\dd\mu_\tau'(x)
 &=2^{-k}\int (\Id-\Pi^\perp):\nabla X\dd\mu_\tau'\\
 &=\tfrac12\int(\Id-\Pi^\perp):\nabla_x[X(2x-p)]\dd\mu_\tau'(x)\\
 &=-\tfrac12\int \vec H(x,\tau)\cdot X(2x-p)\dd\mu_\tau'(x).
\end{align*}
The tangent plane is unchanged along each dilation almost
everywhere, so
\begin{equation*}
 \tfrac12\vec H(x,\tau)=\vec H(2x-p,\tau)
   =\frac{\Pi^\perp p_\alpha}{2t_\alpha}=\vec H(x,\tau).
\end{equation*}

Thus $\vec H=0$ in both cases. For $-4<a<b<-2$, compact spatial
$K$ and $\phi\in C_c^1$ supported in $K$, weak convergence on
the larger open slab gives
\begin{align*}
 \limsup_i\int_a^b\!\int_K\frac{\eps_i}\sigma u_{i,\tau}^2\dd x\dd \tau
  &\le\int_a^b\!\int_K|\vec H|^2\dd\mu_\tau'\dd \tau=0,\\
 \int_a^b\!\int_K\frac{\eps_i}\sigma|u_{i,\tau}\nabla u_i|\dd x\dd \tau
  &\le C_K\left(\int_a^b\!\int_K
                \frac{\eps_i}\sigma u_{i,\tau}^2\dd x\dd \tau\right)^{1/2}\to0 .
\end{align*}
By \eqref{s:eq:energylocal},
\begin{equation*}
 [\mu_\tau'(\phi)]_a^b
  =-\lim_i\int_a^b\!\int\frac{\eps_i}\sigma
   \left(u_{i,\tau}\nabla u_i\cdot\nabla\phi+\phi u_{i,\tau}^2\right)\dd x\dd \tau=0 .
\end{equation*}
Hence $\mu_\tau'=\mu_{-3}'$ at every time of the slab.

By \eqref{s:eq:splitident},
\begin{equation*}
 \Pi^\perp x=0,\qquad
 \Pi^\perp p_\alpha=\Pi^\perp x-2(\tau-t_\alpha)\vec H=0 .
\end{equation*}
The dilation and tangency tests give a stationary cone through
zero invariant along at least $\max(0,k-2)$ directions. By the
cone argument above,
\begin{equation*}
 1+d\le\int\Gamma_{0,0}(x,-3)\dd\mu_{-3}'(x)\in\{0,1\},
\end{equation*}
a contradiction. Thus the same $\omega$ works for every $l$,
with the threshold radius allowed to depend on $l$.

\subsection{Covering and the energy identity}
Use a spatial mesh of size $\delta$ and time intervals of
length $\delta^2$. The numbers of parabolic balls required for
the two alternatives are bounded by
\begin{equation*}
 \text{(i)}\quad C(n)\delta^{-(k-1)},\qquad
 \text{(ii)}\quad C(n)\delta^{-(k-3)}\delta^{-2}
      =C(n)\delta^{-(k-1)}\qquad(k\ge3).
\end{equation*}
Recenter each nonempty ball on the cluster, at most doubling its
radius. For fixed $l$, start with a finite cover of $F_l$ below
the threshold radius. After $m$ steps,
\begin{equation*}
 \sum_{\text{new balls}} r^p
 \le\left[C(n)\delta^{-(k-1)}(C(n)\delta)^p\right]^m
          \sum_{\text{initial balls}}r^p .
\end{equation*}
Taking $m\to\infty$ whenever the bracket is below one yields
\begin{equation*}
    \dim_{\rm par} F_l
     \le \frac{\log(C(n)\delta^{-(k-1)})}{\log(1/(C(n)\delta))}
\end{equation*}
for sufficiently small $\delta$, adjusting $C(n)$. The union in
$l$ is independent of $\omega$, so we may first take this countable
union and then send $\delta\downarrow0$. Taking a sequence
$d\downarrow0$ and a countable compact exhaustion in the chosen
neighborhoods proves the first conclusion of \eqref{s:eq:nodrop}.

Take $\chi\in C_c^\infty(B_{2r})$ with $\chi=1$ on $B_r$,
$0\le\chi\le1$ and $|\nabla\chi|\le C/r$. By \eqref{s:eq:energylocal},
\begin{align*}
 \frac{\eps_i}\sigma\int_{t-r^2}^{t+r^2}\!\int\chi^2u_{i,s}^2\dd x\dd s
   &=-[\mu_s^i(\chi^2)]_{t-r^2}^{t+r^2}
    -\frac{2\eps_i}\sigma\int_{t-r^2}^{t+r^2}\!\int
      \chi u_{i,s}\nabla u_i\cdot\nabla\chi\dd x\dd s,\\
 2|\chi u_{i,\tau}\nabla u_i\cdot\nabla\chi|
   &\le\tfrac12\chi^2u_{i,\tau}^2+2|\nabla u_i|^2|\nabla\chi|^2,\\
 \frac{\eps_i}{2\sigma}\iint_{Q_r}u_{i,s}^2\dd x\dd s
   &\le\mu_{t-r^2}^i(B_{2r})+\frac{C}{r^2}
          \int_{t-r^2}^{t+r^2}\mu_s^i(B_{2r})\dd s\le Cr^k .
\end{align*}
Lower semicontinuity on open boxes and the dimension bound yield
\begin{align*}
 \nu(Q_r)&\le\liminf_i\frac{\eps_i}\sigma\iint_{Q_r}u_{i,s}^2\dd x\dd s
       \le Cr^k,\\
 \nu(\mathscr S\cap\mathcal U)
  &\le C\inf_{\mathscr S\cap\mathcal U\subset\bigcup_jQ_{r_j}}
              \sum_j r_j^k=0 .
\end{align*}
For a smooth test $\phi$ compactly supported on a regular patch,
\eqref{s:eq:energylocal} and the first variation of smooth area give
\begin{align*}
 \int\phi\dd\nu
 &=\int(\partial_t\phi+\nabla\phi\cdot\vec H)\dd\mu,\\
 0=\int_\R\frac d{ds}\mu_s(\phi(\cdot,s))\dd s
 &=\int(\partial_t\phi+\nabla\phi\cdot\vec H-\phi|\vec H|^2)\dd\mu .
\end{align*}
The first identity also gives $\nu=0$ off $\spt\mu$.
Together with $|\vec H|^2\mu\le\nu$ this proves \eqref{s:eq:nodrop}.

Let $\phi\in C_c^\infty(\mathcal U)$ and $a<b$. Since
$\mu=\mu_t\dd t$, we have
\begin{equation*}
 \nu\big(\spt\phi\cap(\R^n\times\{a,b\})\big)
 =\int_{\spt\phi\cap(\R^n\times\{a,b\})}|\vec H|^2\dd\mu=0 .
\end{equation*}
For either endpoint $t$ and $0<h<1$, Cauchy--Schwarz gives
\begin{align*}
 \frac{\eps_i}\sigma\int_{t-h}^{t+h}\!\int
  |u_{i,s}\nabla u_i\cdot\nabla\phi|\dd x\dd s
 &\le\left(\frac{\eps_i}\sigma\iint_{\spt\phi}u_{i,s}^2\dd x\dd s\right)^{1/2}
 \left(\int_{t-h}^{t+h}\!\int|\nabla\phi|^2\dd\mu_s^i\dd s\right)^{1/2}
 \le C_\phi\sqrt h .
\end{align*}
Consequently \eqref{s:eq:energylocal} and \eqref{s:eq:brq} yield
\begin{align*}
 [\mu_t(\phi(\cdot,t))]_a^b
   &=\lim_i\int_a^b\!\int
       \left[\partial_t\phi\,e_{\eps_i}(u_i)
            -\eps_i u_{i,t}\nabla u_i\cdot\nabla\phi
            -\eps_i\phi u_{i,t}^2\right]\frac{\dd x\dd t}\sigma\\
   &=\int_a^b\!\int
       (\partial_t\phi+\nabla\phi\cdot\vec H-\phi|\vec H|^2)\dd\mu_t\dd t .
\end{align*}
At fixed $t$ the parabolic distance is Euclidean. The area
bound and \eqref{s:eq:nodrop} give
\begin{equation*}
 \mu_t\{x:(x,t)\in\mathscr S\cap\mathcal U\}
   \le C\HH^k\{x:(x,t)\in\mathscr S\cap\mathcal U\}=0 .
\end{equation*}
On each regular patch the single graph separates opposite phases
by Theorem~\ref{s:th:single} and slice convergence of $\Phi(u_i)$.
Thus the local perimeter equals area. By a countable cover and
$|D\one_{E_t}|\le\mu_t$,
\begin{equation*}
 \mu_t=|D\one_{E_t}|\quad\text{on }\{x:(x,t)\in\mathcal U\}
 \quad\text{for every }t .
\end{equation*}
If $\Lambda<2$, then $\Theta\le\Lambda<2$ throughout space-time.
This proves Theorem~\ref{s:th:nodrop}.

\begin{remark}
Any excess dissipation is supported on $\{\Theta\ge2\}$. This
set may be nonempty. The balance law also permits a singularity
at which the area decreases continuously to zero.
\end{remark}

\bibliographystyle{amsalpha}
\bibliography{One-axis}

@article{Allard,
 author={Allard, William K.},
 title={On the first variation of a varifold},
 journal={Ann. of Math. (2)}, volume={95}, year={1972}, pages={417--491},
 note={\doi{10.2307/1970868}}
}

@article{AC79,
 author={Allen, Samuel M. and Cahn, John W.},
 title={A microscopic theory for antiphase boundary motion and its application to antiphase domain coarsening},
 journal={Acta Metall.}, volume={27}, year={1979}, number={6}, pages={1085--1095},
 note={\doi{10.1016/0001-6160(79)90196-2}}
}

@article{AW,
 author={Altschuler, Steven J. and Wu, Lang F.},
 title={Translating surfaces of the non-parametric mean curvature flow with prescribed contact angle},
 journal={Calc. Var. Partial Differential Equations}, volume={2}, year={1994}, number={1}, pages={101--111},
 note={\doi{10.1007/BF01234317}}
}

@article{AC00,
 author={Ambrosio, Luigi and Cabr{\'e}, Xavier},
 title={Entire solutions of semilinear elliptic equations in {$\mathbb R^3$} and a conjecture of {De Giorgi}},
 journal={J. Amer. Math. Soc.}, volume={13}, year={2000}, number={4}, pages={725--739},
 note={\doi{10.1090/S0894-0347-00-00345-3}}
}

@article{Ang13,
 author={Angenent, Sigurd},
 title={Formal asymptotic expansions for symmetric ancient ovals in mean curvature flow},
 journal={Netw. Heterog. Media}, volume={8}, year={2013}, number={1}, pages={1--8},
 note={\doi{10.3934/nhm.2013.8.1}}
}

@article{ADS19,
 author={Angenent, Sigurd and Daskalopoulos, Panagiota and {\v S}e{\v s}um, Nata{\v s}a},
 title={Unique asymptotics of ancient convex mean curvature flow solutions},
 journal={J. Differential Geom.}, volume={111}, year={2019}, number={3}, pages={381--455},
 note={\doi{10.4310/jdg/1552442605}}
}

@article{ADS20,
 author={Angenent, Sigurd and Daskalopoulos, Panagiota and {\v S}e{\v s}um, Nata{\v s}a},
 title={Uniqueness of two-convex closed ancient solutions to the mean curvature flow},
 journal={Ann. of Math. (2)}, volume={192}, year={2020}, number={2}, pages={353--436},
 note={\doi{10.4007/annals.2020.192.2.2}}
}

@misc{BL,
 author={Bamler, Richard H. and Lai, Yi},
 title={Classification of ancient cylindrical mean curvature flows and the {Mean Convex Neighborhood Conjecture}},
 year={2026}, note={\arxiv{2512.24524v2}}
}

@misc{ODI,
 author={Bamler, Richard H. and Lai, Yi},
 title={The {PDE-ODI} principle and cylindrical mean curvature flows},
 year={2026}, note={\arxiv{2512.25050v2}}
}

@incollection{BG,
 author={Banerjee, Agnid and Garofalo, Nicola},
 title={{Modica} type gradient estimates for reaction-diffusion equations},
 booktitle={Geometric Methods in {PDE}'s}, series={Springer {INdAM} Ser.}, volume={13},
 publisher={Springer}, address={Cham}, year={2015}, pages={215--242},
 note={\doi{10.1007/978-3-319-02666-4_12}}
}

@article{BH,
 author={Berestycki, Henri and Hamel, Fran{\c c}ois},
 title={Generalized transition waves and their properties},
 journal={Comm. Pure Appl. Math.}, volume={65}, year={2012}, number={5}, pages={592--648},
 note={\doi{10.1002/cpa.21389}}
}

@article{BernsteinWang,
 author={Bernstein, Jacob and Wang, Lu},
 title={A topological property of asymptotically conical self-shrinkers of small entropy},
 journal={Duke Math. J.}, volume={166}, year={2017}, number={3}, pages={403--435},
 note={\doi{10.1215/00127094-3715082}}
}

@book{Brakke,
 author={Brakke, Kenneth A.},
 title={{The Motion of a Surface by Its Mean Curvature}},
 series={Mathematical Notes}, volume={20}, publisher={Princeton University Press},
 address={Princeton, NJ}, year={1978},
 note={\url{https://kenbrakke.com/papers/downloads/motionbook-latex.pdf}}
}

@article{BC3,
 author={Brendle, Simon and Choi, Kyeongsu},
 title={Uniqueness of convex ancient solutions to mean curvature flow in {$\mathbb R^3$}},
 journal={Invent. Math.}, volume={217}, year={2019}, number={1}, pages={35--76},
 note={\doi{10.1007/s00222-019-00859-4}}
}

@article{BCn,
 author={Brendle, Simon and Choi, Kyeongsu},
 title={Uniqueness of convex ancient solutions to mean curvature flow in higher dimensions},
 journal={Geom. Topol.}, volume={25}, year={2021}, number={5}, pages={2195--2234},
 note={\doi{10.2140/gt.2021.25.2195}}
}

@article{BS,
 author={Bronsard, Lia and Stoth, Barbara},
 title={On the existence of high multiplicity interfaces},
 journal={Math. Res. Lett.}, volume={3}, year={1996}, number={1}, pages={41--50},
 note={\doi{10.4310/MRL.1996.v3.n1.a4}}
}

@article{CGS,
 author={Caffarelli, Luis and Garofalo, Nicola and Segala, Fausto},
 title={A gradient bound for entire solutions of quasi-linear equations and its consequences},
 journal={Comm. Pure Appl. Math.}, volume={47}, year={1994}, number={11}, pages={1457--1473},
 note={\doi{10.1002/cpa.3160471103}}
}

@article{CZ,
 author={Calder{\'o}n, Alberto P. and Zygmund, Antoni},
 title={On the existence of certain singular integrals},
 journal={Acta Math.}, volume={88}, year={1952}, pages={85--139},
 note={\doi{10.1007/BF02392130}}
}

@article{Chen,
 author={Chen, Xinfu},
 title={Generation and propagation of interfaces for reaction-diffusion equations},
 journal={J. Differential Equations}, volume={96}, year={1992}, number={1}, pages={116--141},
 note={\doi{10.1016/0022-0396(92)90146-E}}
}

@article{CGHNR,
 author={Chen, Xinfu and Guo, Jong-Shenq and Hamel, Fran{\c c}ois and Ninomiya, Hirokazu and Roquejoffre, Jean-Michel},
 title={Traveling waves with paraboloid like interfaces for balanced bistable dynamics},
 journal={Ann. Inst. H. Poincar{\'e} C Anal. Non Lin{\'e}aire},
 year={2007}, volume={24}, number={3}, pages={369--393},
 note={\doi{10.1016/j.anihpc.2006.03.012}}
}

@article{CGN,
 author={Chen, Xinfu and Guo, Jong-Shenq and Ninomiya, Hirokazu},
 title={Entire solutions of reaction--diffusion equations with balanced bistable nonlinearities},
 journal={Proc. Roy. Soc. Edinburgh Sect. A}, volume={136}, year={2006}, number={6}, pages={1207--1237},
 note={\doi{10.1017/S0308210500004959}}
}

@article{CHH,
 author={Choi, Kyeongsu and Haslhofer, Robert and Hershkovits, Or},
 title={Ancient low-entropy flows, mean-convex neighborhoods, and uniqueness},
 journal={Acta Math.}, volume={228}, year={2022}, number={2}, pages={217--301},
 note={\doi{10.4310/ACTA.2022.v228.n2.a1}}
}

@article{CHH4,
 author={Choi, Kyeongsu and Haslhofer, Robert and Hershkovits, Or},
 title={Classification of noncollapsed translators in {$\mathbb R^4$}},
 journal={Camb. J. Math.}, volume={11}, year={2023}, number={3}, pages={563--698},
 note={\doi{10.4310/CJM.2023.v11.n3.a1}}
}

@article{CHHW,
 author={Choi, Kyeongsu and Haslhofer, Robert and Hershkovits, Or and White, Brian},
 title={Ancient asymptotically cylindrical flows and applications},
 journal={Invent. Math.}, volume={229}, year={2022}, number={1}, pages={139--241},
 note={\doi{10.1007/s00222-022-01103-2}}
}

@article{CDDHS,
 author={Choi, Beomjun and Daskalopoulos, Panagiota and Du, Wenkui and Haslhofer, Robert and {\v S}e{\v s}um, Nata{\v s}a},
 title={Classification of bubble-sheet ovals in {$\mathbb R^4$}},
 journal={Geom. Topol.}, volume={29}, year={2025}, number={2}, pages={931--1016},
 note={\doi{10.2140/gt.2025.29.931}}
}

@misc{CDZ,
 author={Choi, Beomjun and Du, Wenkui and Zhao, Ziyi},
 title={Classification of ancient ovals in higher dimensional mean curvature flow},
 year={2026}, note={\arxiv{2601.09441}}
}

@misc{CHfast,
 author={Choi, Kyeongsu and Haslhofer, Robert},
 title={Ancient cylindrical flows with fast or slow convergence},
 year={2026}, note={\arxiv{2608.30787}}
}

@article{CSS,
 author={Clutterbuck, Julie and Schn{\"u}rer, Oliver C. and Schulze, Felix},
 title={Stability of translating solutions to mean curvature flow},
 journal={Calc. Var. Partial Differential Equations}, volume={29}, year={2007}, number={3}, pages={281--293},
 note={\doi{10.1007/s00526-006-0033-1}}
}

@article{CM,
 author={Colding, Tobias H. and Minicozzi, II, William P.},
 title={Generic mean curvature flow {I}. {G}eneric singularities},
 journal={Ann. of Math. (2)}, volume={175}, year={2012}, number={2}, pages={755--833},
 note={\doi{10.4007/annals.2012.175.2.7}}
}

@article{CMaxis,
 author={Colding, Tobias H. and Minicozzi, II, William P.},
 title={Uniqueness of blowups and {{\L}ojasiewicz} inequalities},
 journal={Ann. of Math. (2)}, volume={182}, year={2015}, number={1}, pages={221--285},
 note={\doi{10.4007/annals.2015.182.1.5}}
}

@article{CMcomplex,
 author={Colding, Tobias H. and Minicozzi, II, William P.},
 title={Complexity of parabolic systems},
 journal={Publ. Math. Inst. Hautes {\'E}tudes Sci.}, volume={132}, year={2020}, pages={83--135},
 note={\doi{10.1007/s10240-020-00117-x}}
}

@article{CIM,
 author={Colding, Tobias H. and Ilmanen, Tom and Minicozzi, II, William P.},
 title={Rigidity of generic singularities of mean curvature flow},
 journal={Publ. Math. Inst. Hautes {\'E}tudes Sci.}, volume={121}, year={2015}, pages={363--382},
 note={\doi{10.1007/s10240-015-0071-3}}
}

@inproceedings{DG,
 author={De Giorgi, Ennio},
 title={Convergence problems for functionals and operators},
 booktitle={Proceedings of the International Meeting on Recent Methods in Nonlinear Analysis (Rome, 1978)},
 publisher={Pitagora}, address={Bologna}, year={1979}, pages={131--188}
}

@article{dMS,
 author={de Mottoni, Piero and Schatzman, Michelle},
 title={Geometrical evolution of developed interfaces},
 journal={Trans. Amer. Math. Soc.}, volume={347}, year={1995}, number={5}, pages={1533--1589},
 note={\doi{10.1090/S0002-9947-1995-1672406-7}}
}

@article{DPKW,
 author={del Pino, Manuel and Kowalczyk, Micha{\l} and Wei, Juncheng},
 title={On {De Giorgi}'s conjecture in dimension {$N\ge9$}},
 journal={Ann. of Math. (2)}, volume={174}, year={2011}, number={3}, pages={1485--1569},
 note={\doi{10.4007/annals.2011.174.3.3}}
}

@article{DPKW13,
 author={del Pino, Manuel and Kowalczyk, Micha{\l} and Wei, Juncheng},
 title={Traveling waves with multiple and nonconvex fronts for a bistable semilinear parabolic equation},
 journal={Comm. Pure Appl. Math.}, volume={66}, year={2013}, number={4}, pages={481--547},
 note={\doi{10.1002/cpa.21438}}
}

@article{dPG1D,
 author={del Pino, Manuel and Gkikas, Konstantinos T.},
 title={Ancient multiple-layer solutions to the {Allen--Cahn} equation},
 journal={Proc. Roy. Soc. Edinburgh Sect. A}, volume={148}, year={2018}, number={6}, pages={1165--1199},
 note={\doi{10.1017/S0308210517000245}}
}

@article{dPG,
 author={del Pino, Manuel and Gkikas, Konstantinos T.},
 title={Ancient shrinking spherical interfaces in the {Allen--Cahn} flow},
 journal={Ann. Inst. H. Poincar{\'e} C Anal. Non Lin{\'e}aire}, volume={35},
 year={2018}, number={1}, pages={187--215}, note={\doi{10.1016/j.anihpc.2017.03.005}}
}

@article{DH,
 author={Du, Wenkui and Haslhofer, Robert},
 title={Hearing the shape of ancient noncollapsed flows in {$\mathbb R^4$}},
 journal={Comm. Pure Appl. Math.}, volume={77}, year={2024}, number={1}, pages={543--582},
 note={\doi{10.1002/cpa.22140}}
}

@article{DZ,
 author={Du, Wenkui and Zhu, Jingze},
 title={Spectral quantization for ancient asymptotically cylindrical flows},
 journal={Adv. Math.}, volume={479}, year={2025}, pages={Paper No.~110422},
 note={\doi{10.1016/j.aim.2025.110422}}
}

@article{ESS,
 author={Evans, Lawrence C. and Soner, Halil Mete and Souganidis, Panagiotis E.},
 title={Phase transitions and generalized motion by mean curvature},
 journal={Comm. Pure Appl. Math.}, volume={45}, year={1992}, number={9}, pages={1097--1123},
 note={\doi{10.1002/cpa.3160450903}}
}

@article{FM,
 author={Fife, Paul C. and McLeod, J. B.},
 title={The approach of solutions of nonlinear diffusion equations to travelling front solutions},
 journal={Arch. Rational Mech. Anal.}, volume={65}, year={1977}, number={4}, pages={335--361},
 note={\doi{10.1007/BF00250432}}
}

@article{FLS,
 author={Fischer, Julian and Laux, Tim and Simon, Theresa M.},
 title={Convergence rates of the {Allen--Cahn} equation to mean curvature flow: {A} short proof based on relative entropies},
 journal={SIAM J. Math. Anal.}, volume={52}, year={2020}, number={6}, pages={6222--6233},
 note={\doi{10.1137/20M1322182}}
}

@article{GG,
 author={Ghoussoub, Nassif and Gui, Changfeng},
 title={On a conjecture of {De Giorgi} and some related problems},
 journal={Math. Ann.}, volume={311}, year={1998}, number={3}, pages={481--491},
 note={\doi{10.1007/s002080050196}}
}

@article{Gui,
 author={Gui, Changfeng},
 title={Symmetry of traveling wave solutions to the {Allen--Cahn} equation in {$\mathbb R^2$}},
 journal={Arch. Ration. Mech. Anal.}, volume={203}, year={2012}, number={3}, pages={1037--1065},
 note={\doi{10.1007/s00205-011-0480-5}}
}

@article{GZ,
 author={Gui, Changfeng and Zhang, Fang},
 title={Symmetry of entire solutions to the {Allen--Cahn} equation},
 journal={Adv. Nonlinear Stud.}, volume={15}, year={2015}, number={3}, pages={587--612},
 note={\doi{10.1515/ans-2015-0304}}
}

@article{GW,
 author={Guo, Hongjun and Wang, Kelei},
 title={Some new bistable transition fronts with changing shape},
 journal={Math. Ann.}, volume={392}, year={2025}, pages={3797--3850},
 note={\doi{10.1007/s00208-025-03188-5}}
}

@article{Hamel,
 author={Hamel, Fran{\c c}ois},
 title={Bistable transition fronts in {$\mathbb R^N$}},
 journal={Adv. Math.}, volume={289}, year={2016}, pages={279--344},
 note={\doi{10.1016/j.aim.2015.11.033}}
}

@article{HMR05,
 author={Hamel, Fran{\c c}ois and Monneau, R{\'e}gis and Roquejoffre, Jean-Michel},
 title={Existence and qualitative properties of multidimensional conical bistable fronts},
 journal={Discrete Contin. Dyn. Syst.}, volume={13}, year={2005}, number={4}, pages={1069--1096},
 note={\doi{10.3934/dcds.2005.13.1069}}
}

@article{HMR06,
 author={Hamel, Fran{\c c}ois and Monneau, R{\'e}gis and Roquejoffre, Jean-Michel},
 title={Asymptotic properties and classification of bistable fronts with {Lipschitz} level sets},
 journal={Discrete Contin. Dyn. Syst.}, volume={14}, year={2006}, number={1}, pages={75--92},
 note={\doi{10.3934/dcds.2006.14.75}}
}

@article{Has,
 author={Haslhofer, Robert},
 title={Uniqueness of the bowl soliton},
 journal={Geom. Topol.}, volume={19}, year={2015}, number={4}, pages={2393--2406},
 note={\doi{10.2140/gt.2015.19.2393}}
}

@article{HH,
 author={Haslhofer, Robert and Hershkovits, Or},
 title={Ancient solutions of the mean curvature flow},
 journal={Comm. Anal. Geom.}, volume={24}, year={2016}, number={3}, pages={593--604},
 note={\doi{10.4310/CAG.2016.v24.n3.a6}}
}

@article{HK,
 author={Haslhofer, Robert and Kleiner, Bruce},
 title={Mean curvature flow of mean convex hypersurfaces},
 journal={Comm. Pure Appl. Math.}, volume={70}, year={2017}, number={3}, pages={511--546},
 note={\doi{10.1002/cpa.21650}}
}

@article{HL,
 author={Hensel, Sebastian and Laux, Tim},
 title={A new varifold solution concept for mean curvature flow: {C}onvergence of the {Allen--Cahn} equation and weak-strong uniqueness},
 journal={J. Differential Geom.}, volume={130}, year={2025}, number={1}, pages={209--268},
 note={\doi{10.4310/jdg/1747065796}}
}

@article{Hersh,
 author={Hershkovits, Or},
 title={Translators asymptotic to cylinders},
 journal={J. Reine Angew. Math.}, volume={766}, year={2020}, pages={61--71},
 note={\doi{10.1515/crelle-2019-0023}}
}

@article{HIMW,
 author={Hoffman, David and Ilmanen, Tom and Mart{\'i}n, Francisco and White, Brian},
 title={Graphical translators for mean curvature flow},
 journal={Calc. Var. Partial Differential Equations}, volume={58}, year={2019}, number={4}, pages={Paper No.~117},
 note={\doi{10.1007/s00526-019-1560-x}}
}

@article{H,
 author={Huisken, Gerhard},
 title={Asymptotic behavior for singularities of the mean curvature flow},
 journal={J. Differential Geom.}, volume={31}, year={1990}, pages={285--299},
 note={\doi{10.4310/jdg/1214444099}}
}

@article{I,
 author={Ilmanen, Tom},
 title={Convergence of the {Allen--Cahn} equation to {Brakke}'s motion by mean curvature},
 journal={J. Differential Geom.}, volume={38}, year={1993}, pages={417--461},
 note={\doi{10.4310/jdg/1214454300}}
}

@misc{LLWWWW,
 author={Liu, Yong and Luo, Tianci and Wang, Kelei and Wei, Juncheng and Wei, Yong and Wu, Ke},
 title={Sheeting property and rigidity for stable solutions to the {Allen--Cahn} equation},
 year={2026}, note={\arxiv{2610.08499}}
}

@article{MSHS,
 author={Mart{\'i}n, Francisco and Savas-Halilaj, Andreas and Smoczyk, Knut},
 title={On the topology of translating solitons of the mean curvature flow},
 journal={Calc. Var. Partial Differential Equations}, volume={54}, year={2015}, number={3}, pages={2853--2882},
 note={\doi{10.1007/s00526-015-0886-2}}
}

@article{Modica,
 author={Modica, Luciano},
 title={A gradient bound and a {Liouville} theorem for nonlinear {Poisson} equations},
 journal={Comm. Pure Appl. Math.}, volume={38}, year={1985}, number={5}, pages={679--684},
 note={\doi{10.1002/cpa.3160380515}}
}

@misc{NWBrakke,
 author={Nguyen, Huy The and Wang, Shengwen},
 title={{Brakke} regularity for the {Allen--Cahn} flow},
 year={2020}, note={\arxiv{2010.12378}}
}

@article{NWsecond,
 author={Nguyen, Huy The and Wang, Shengwen},
 title={Second-order estimates for transition layers and a curvature estimate for the parabolic {Allen--Cahn}},
 journal={Int. Math. Res. Not. IMRN}, year={2024}, number={8}, pages={6759--6789},
 note={\doi{10.1093/imrn/rnad269}}
}

@article{NT05,
 author={Ninomiya, Hirokazu and Taniguchi, Masaharu},
 title={Existence and global stability of traveling curved fronts in the {Allen--Cahn} equations},
 journal={J. Differential Equations}, volume={213}, year={2005}, number={1}, pages={204--233},
 note={\doi{10.1016/j.jde.2004.06.011}}
}

@article{NT25,
 author={Ninomiya, Hirokazu and Taniguchi, Masaharu},
 title={Traveling front solutions of dimension {$n$} generate entire solutions of dimension {$(n-1)$}
        in reaction--diffusion equations as the speeds go to infinity},
 journal={Arch. Ration. Mech. Anal.}, volume={249}, year={2025}, pages={Paper No.~13},
 note={\doi{10.1007/s00205-025-02083-2}}
}

@misc{OpenAI,
 author={{OpenAI}},
 title={A positive resolution of {De Giorgi}'s conjecture in dimension eight},
 year={2026},
 note={\href{https://github.com/openai/math/blob/main/preprints/De-Giorgis-conjecture-in-dimension-eight-September-26-2026/article.pdf}{\mbox{OpenAI Math preprint}}}
}

@misc{Payne,
 author={Payne, Alec},
 title={Mass drop and multiplicity in mean curvature flow},
 year={2020}, note={\arxiv{2009.14163v1}}
}

@article{Savin,
 author={Savin, Ovidiu},
 title={Regularity of flat level sets in phase transitions},
 journal={Ann. of Math. (2)}, volume={169}, year={2009}, number={1}, pages={41--78},
 note={\doi{10.4007/annals.2009.169.41}}
}

@article{SX,
 author={Spruck, Joel and Xiao, Ling},
 title={Complete translating solitons to the mean curvature flow in {$\mathbb R^3$} with nonnegative mean curvature},
 journal={Amer. J. Math.}, volume={142}, year={2020}, number={3}, pages={993--1015},
 note={\doi{10.1353/ajm.2020.0023}}
}

@article{Stone,
 author={Stone, Andrew},
 title={A density function and the structure of singularities of the mean curvature flow},
 journal={Calc. Var. Partial Differential Equations}, volume={2}, year={1994}, number={4}, pages={443--480},
 note={\doi{10.1007/BF01192093}}
}

@article{Sun,
 author={Sun, Ao},
 title={On the entropy of parabolic {Allen--Cahn} equation},
 journal={Interfaces Free Bound.}, volume={23}, year={2021}, number={3}, pages={421--432},
 note={\doi{10.4171/IFB/460}}
}

@article{TT,
 author={Takasao, Keisuke and Tonegawa, Yoshihiro},
 title={Existence and regularity of mean curvature flow with transport term in higher dimensions},
 journal={Math. Ann.}, volume={364}, year={2016}, number={3-4}, pages={857--935},
 note={\doi{10.1007/s00208-015-1237-5}}
}

@article{TanAsym,
 author={Taniguchi, Masaharu},
 title={Axially asymmetric traveling fronts in balanced bistable reaction-diffusion equations},
 journal={Ann. Inst. H. Poincar{\'e} C Anal. Non Lin{\'e}aire},
 volume={36}, year={2019}, number={7}, pages={1791--1816},
 note={\doi{10.1016/j.anihpc.2019.05.001}}
}

@article{TanAxis,
 author={Taniguchi, Masaharu},
 title={Axisymmetric traveling fronts in balanced bistable reaction-diffusion equations},
 journal={Discrete Contin. Dyn. Syst.}, volume={40}, year={2020}, number={6}, pages={3981--3995},
 note={\doi{10.3934/dcds.2020126}}
}

@article{Tan,
 author={Taniguchi, Masaharu},
 title={Entire solutions with and without radial symmetry in balanced bistable reaction--diffusion equations},
 journal={Math. Ann.}, volume={390}, year={2024}, number={3}, pages={3931--3967},
 note={\doi{10.1007/s00208-024-02844-6}}
}

@article{T,
 author={Tonegawa, Yoshihiro},
 title={Integrality of varifolds in the singular limit of reaction-diffusion equations},
 journal={Hiroshima Math. J.}, volume={33}, year={2003}, number={3}, pages={323--341},
 note={\doi{10.32917/hmj/1150997978}}
}

@article{Wang,
 author={Wang, Kelei},
 title={A new proof of {Savin}'s theorem on {Allen--Cahn} equations},
 journal={J. Eur. Math. Soc. (JEMS)}, volume={19}, year={2017}, number={10}, pages={2997--3051},
 note={\doi{10.4171/JEMS/734}}
}

@unpublished{WangWang,
 author={Wang, Kelei and Wang, Lubo},
 title={Classification for entire solutions to the parabolic {Allen--Cahn} equation},
 note={Submitted manuscript}
}

@article{WangWei,
 author={Wang, Kelei and Wei, Juncheng},
 title={Second order estimate on transition layers},
 journal={Adv. Math.}, volume={358}, year={2019}, pages={Paper No.~106856},
 note={\doi{10.1016/j.aim.2019.106856}}
}

@article{XW,
 author={Wang, Xu-Jia},
 title={Convex solutions to the mean curvature flow},
 journal={Ann. of Math. (2)}, volume={173}, year={2011}, number={3}, pages={1185--1239},
 note={\doi{10.4007/annals.2011.173.3.1}}
}

@article{BW,
 author={White, Brian},
 title={Stratification of minimal surfaces, mean curvature flows, and harmonic maps},
 journal={J. Reine Angew. Math.}, volume={488}, year={1997}, pages={1--35}, note={\doi{10.1515/crll.1997.488.1}}
}

@article{White03,
 author={White, Brian},
 title={The nature of singularities in mean curvature flow of mean-convex sets},
 journal={J. Amer. Math. Soc.}, volume={16}, year={2003}, number={1}, pages={123--138},
 note={\doi{10.1090/S0894-0347-02-00406-X}}
}

@article{White05,
 author={White, Brian},
 title={A local regularity theorem for mean curvature flow},
 journal={Ann. of Math. (2)}, volume={161}, year={2005}, number={3}, pages={1487--1519},
 note={\doi{10.4007/annals.2005.161.1487}}
}

@misc{CFFFS,
 author={Chan, Hardy and Fern{\'a}ndez-Real, Xavier and Figalli, Alessio and Florit-Simon, Enric and Serra, Joaquim},
 title={Stable solutions of the {Allen--Cahn} equation in dimension three are one-dimensional},
 year={2026}, note={\arxiv{2609.30194}}
}

@misc{GJLWWZ1,
 author={Gui, Changfeng and Jin, Jiaming and Liu, Yong and Wang, Kelei and Wei, Juncheng and Zhao, Mingfeng},
 title={Finite {Morse} index solutions of the {Allen--Cahn} equation {I}. {N}atural energy growth in every dimension},
 year={2026}, note={\arxiv{2612.20838}}
}

@misc{GJLWWZ2,
 author={Gui, Changfeng and Jin, Jiaming and Liu, Yong and Wang, Kelei and Wei, Juncheng and Zhao, Mingfeng},
 title={Finite {Morse} index solutions of the {Allen--Cahn} equation {II}. {B}lowdown multiplicity},
 year={2026}, note={\arxiv{2612.28762}}
}

@misc{LLWWWW3,
 author={Liu, Yong and Luo, Tianci and Wang, Kelei and Wei, Juncheng and Wei, Yong and Wu, Ke},
 title={Stable {De Giorgi} conjecture of the {Allen--Cahn} equation in {$\mathbb R^3$}},
 year={2026}, note={\arxiv{2609.21680}}
}
\end{document}